\documentclass[11pt]{amsart}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm,headheight=16pt]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Armen Edigarian},pdftitle={Boundary extension of proper holomorphic mappings}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\cL}{\mathcal L}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\cl}[1]{\overline{#1}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\supp}{\operatorname{supp}}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\B}{\mathcal B}
\newcommand{\av}{\mathop{\rm avg}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\HH}{\mathbb H}
\newcommand{\dv}{\operatorname{div}}

\title[Boundary extension of proper holomorphic mappings]{Boundary extension of proper holomorphic mappings}
\author{Armen Edigarian}
\address{Institute of Mathematics, Jagiellonian University, Krak\'ow, Poland}
\date{}
\DeclareMathSizes{10}{10}{7}{6}
\newcommand{\contentsgroup}[1]{%
  \addtocontents{toc}{\protect\medskip\protect\noindent
  \protect\textbf{#1}\protect\par}}
\begin{document}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\begin{abstract}
Let $F:D\to G$ be a proper holomorphic mapping between bounded
pseudoconvex domains with smooth boundaries in $\C^n$.
We prove that $F$ extends H\"older continuously to $\overline D$
when $n=2$. In arbitrary dimension it suffices that no boundary
cluster set of $F$ contain a nonconstant analytic disc. Alternatively,
one may impose this condition on the inverse correspondence. In particular, it suffices
that either boundary contain no such disc. We also obtain
H\"older continuity if $\partial D$ is of finite type at every
boundary accumulation point of the critical set of $F$.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Let $D,G\Subset\C^n$, $n\ge2$, be pseudoconvex domains with
$C^\infty$ boundaries. Let $F:D\to G$ be a proper holomorphic
mapping. Does $F$ extend continuously to $\overline D$?

A classical theorem of Bell and Catlin \cite{BC} and Diederich
and Forn\ae ss \cite{DF82} gives a smooth extension if the Bergman
projection of $D$ preserves $C^\infty(\overline D)$. In particular,
this holds if $D$ is of finite type. We are interested in the case
where points of infinite type are allowed on both boundaries.

\begin{theorem}\label{twodim}
Every proper holomorphic mapping between bounded pseudoconvex
domains with $C^\infty$ boundaries in $\C^2$ extends H\"older
continuously to the closure of its domain.
\end{theorem}

In arbitrary dimension we consider the boundary cluster sets
of $F$ and of its inverse correspondence. For $p\in\partial D$
and $q\in\partial G$ we write
\[
 q\in K_p(F)\quad\Longleftrightarrow\quad
 p\in K_q(F^{-1})\quad\Longleftrightarrow\quad
 (p,q)\in\overline{\{(z,F(z)):z\in D\}} .
\]
By properness $K_p(F)\subset\partial G$ and
$K_q(F^{-1})\subset\partial D$. By an analytic disc in a set
we mean a holomorphic map of the unit disc $\D$ into that set.

\begin{theorem}\label{targetmain}
Suppose that one of the following conditions holds.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item For every $q\in\partial G$, the set $K_q(F^{-1})$ contains
no nonconstant analytic disc.
\item For every $p\in\partial D$, the set $K_p(F)$ contains
no nonconstant analytic disc.
\end{enumerate}
Then $F$ extends H\"older continuously to $\overline D$.

In particular, if $\partial D$ or $\partial G$ contains no
nonconstant analytic disc, then $F$ extends H\"older continuously
to $\overline D$.
\end{theorem}

Our last result involves only the part of $\partial D$
approached by critical points of $F$. Put
\[
  A_F=\partial D\cap\overline{\{z\in D:\det F'(z)=0\}} .
\]

\begin{theorem}\label{criticalmain}
If $\partial D$ is of finite D'Angelo type at every point of
$A_F$, then $F$ extends H\"older continuously to $\overline D$.
\end{theorem}

In particular, every unbranched proper mapping has such an
extension. For biholomorphisms see also \cite{Ed,Li}.

Theorem~\ref{targetmain} allows both boundaries to contain
analytic discs. What matters is whether a whole disc occurs
over a single point of the other boundary. Section~\ref{strategy}
explains the connection with dimension two. We conclude with
examples and a question about discs in $A_F$.

\clearpage
\section{The geometry of the problem}\label{strategy}

\subsection{The two cluster sets}
The two families of cluster sets are the fibres of the two
projections of the closure of the graph of $F$, identified with
subsets of the opposite boundary. If $F$ extends
continuously, then $K_p(F)$ consists of a single point for each
$p\in\partial D$. Thus, by Theorem~\ref{targetmain}, condition
\textup{(ii)} is equivalent to continuous extension, and also to
H\"older continuous extension. For the inverse correspondence we prove
a more precise assertion, which also gives Theorem~\ref{twodim}.

For brevity put $K_q=K_q(F^{-1})$, $q\in\partial G$.
Let $\rho$ be a defining function of $D$, negative in $D$,
and let $\mathcal N_p$ be the null space of the Levi form
on $T_p^{1,0}\partial D$. If $f:\D\to\partial D$ is holomorphic,
then $\rho\circ f=0$ gives
\[
  \partial\rho(f)f'=0,\qquad \cL_\rho(f)(f',f')=0 .
\]
By pseudoconvexity $f'(\zeta)\in\mathcal N_{f(\zeta)}$. Thus a
second independent null direction at a regular point of the disc
exists precisely when the point belongs to the set
\[
 B_D=\{p\in\partial D:\dim_{\C}\mathcal N_p\ge2\}.
\]
Denote by $Q$ the set of points of $\partial G$ through which
no nonconstant analytic disc in $\partial G$ passes.

\begin{proposition}\label{criterion}
If $F$ has no H\"older continuous extension to $\overline D$,
then for some $q\in Q$ the set $K_q\cap B_D$ contains a
nonconstant analytic disc.
\end{proposition}

\begin{proof}[Deduction of Theorems~\ref{twodim} and~\ref{targetmain}\textup{(i)}]
In $\C^2$ the complex tangent space to $\partial D$ is a line,
so $B_D$ is empty. Under \textup{(i)} the disc supplied by
Proposition~\ref{criterion} is excluded since it lies in $K_q$.
\end{proof}

It therefore suffices in \textup{(i)} to consider $q\in Q$ and
to exclude nonconstant discs contained in $K_q\cap B_D$. In $\C^3$,
for instance, these are precisely the discs in $K_q$ along which
the tangential Levi form vanishes identically.

\subsection{The inverse correspondence}
There is a simple reason to work with the entire fibre of $F$.
An inverse branch may cease to exist when it reaches a critical
value. The unordered list of inverse points, counted with
multiplicity, varies holomorphically in the sense that all its
symmetric polynomials are holomorphic. Thus a disc in $G$ gives
a holomorphic family of finite sets with multiplicities in $D$.
If the discs approach a single boundary point $q$, all entries
of any limiting family belong to $K_q$.

Suppose for a moment that $F$ is smooth up to the boundary.
Writing $\delta_D,\delta_G$ for the boundary distances, one has
near $\partial D$, by the Hopf lemma,
\[
       \delta_G\circ F=b\,\delta_D,\qquad b>0 .
\]
Differentiation on the boundary gives
\[
       \partial\delta_G(F(p))F'(p)=b(p)\,\partial\delta_D(p).
\]
Thus the proportionality factor of the two conormals is real
and positive, even at a critical point. The problem is to recover
this information from the interior.

Following the reflection argument of Li \cite{Li}, we work on
complex lines transverse to $\partial G$. We take a symmetric
product of the conormal rows over the inverse fibre. After
multiplication by a positive function and projection onto the
source product we obtain a scalar $M$ with continuous nonnegative
boundary values. Positivity on the boundary gives control of the
individual derivatives, including at a multiple point of a fibre.
Sections~\ref{tracesection}--\ref{new:transport}
give this common part of the proof.

\subsection{How the hypotheses enter}
Suppose first that \textup{(ii)} holds. If a sequence of
discs in $D$ converges to a point $p\in\partial D$, then every
limit of their images under $F$ is a disc in $K_p(F)$ and hence
is constant. In particular, we can take affine discs centred at $p+t\nu_p$
of radius $t$, where $\nu_p$ is the inward unit normal and $t\downarrow0$. In Section~\ref{targetsec} we compare the boundary
distances along these normals to prove positivity of the trace.

For Theorem~\ref{criticalmain} we use finite type only to obtain
local regularity of $F$ near $A_F$. Local $C^2$ regularity there
suffices. On the rest of the boundary, any inverse branch
which we still have to study can be separated from the other
branches. We may then use reflection for the mapping and its
inverse. This is the subject of Sections~\ref{prelim2}
and~\ref{critical}.

The proof of Proposition~\ref{criterion} starts in
Section~\ref{sat:section}. Suppose the boundary value of $M$
vanishes somewhere. Its zero set contains every boundary disc
which meets it. A point $q$ of maximum norm in this set therefore
belongs to $Q$. On the complex normal line at $q$, the order of
the zero determines how far the factors of the product turn on
a small semicircle. The change of argument forces
a nonconstant limit of the inverse fibres. Its entries lie in
$K_q$, so the proof under \textup{(i)} ends in
Section~\ref{phasegroups}.

If the limiting disc can exist but cannot lie in $K_q\cap B_D$,
its tangent somewhere spans the Levi kernel. A slice transverse
to that line is strongly pseudoconvex. We now vary the normal
line by a second holomorphic parameter. The geometry of the
slices forces one and the same inverse point to depend on
both parameters. We shall use recurrence under dilations and
the maximum principle to show that this is impossible.
Sections~\ref{extremalsec}--\ref{block} carry out this last step.

\begingroup\small
\tableofcontents
\endgroup

\contentsgroup{The common argument}
\section{Fibres and boundary distance}\label{tracesection}

We collect the facts about finite holomorphic mappings used in
the proof. The first is a quantitative form of continuity of the
inverse fibres. The second compares the two boundary distances.

Write $\delta_\Omega$ for the distance to the boundary of
$\Omega=D,G$, continued smoothly and positively away from the
boundary. All sums and products over a fibre count multiplicities.
By $A\lesssim B$ we mean $A\le CB$ with a uniform constant, and
$A\asymp B$ means that both inequalities hold.

\subsection{The inverse fibres}\label{fibres}
Compact analytic subsets of $D$ are finite. The proper mapping
theorem and the dimension theorem therefore give $F(D)=G$.
Write $m$ for the degree and count points with their local
multiplicities. Put
\[
                X(w)=F^{-1}(w).
\]
A holomorphic tuple means a continuous unordered tuple whose
symmetric holomorphic polynomials are holomorphic. For tuples of
degree $m$ we use the distance
$d_{\Sym}([a_i],[b_i])=\min_{\sigma\in S_m}\max_i|a_i-b_{\sigma(i)}|$.
The fibres are continuous in the interior by conservation of local
degree in disjoint neighbourhoods of the points of a fibre.
Their symmetric holomorphic polynomials are holomorphic by
removability across the critical values.

For a tuple $Y=[y_i]$ in $\C^n$ let $\B Y$ denote the vector
of coefficients of $\prod_i(v_0+\sum_{a=1}^n v_a y_{i,a})$.
It determines $Y$ by unique factorization. On a compact set of
tuples the inverse coefficient map is continuous. To check
holomorphy it suffices to check the sums $\sum_i y_i^\gamma$
for all multi-indices $\gamma$. Indeed, these determine the
coefficients by Newton's identities applied to linear projections,
and symmetrized monomials are polynomials in the sums, by
inclusion and exclusion of repeated indices.

Every separated group of a holomorphic tuple is itself holomorphic.
Choose a linear form $\ell$ separating the distinct values at the
centre. Integrating
$\sum_i y_i^\gamma/(\zeta-\ell(y_i))$ over small circles around
the projected values, with the factor $1/(2\pi i)$, gives the
corresponding sums for each group. The integrand is holomorphic
in the parameters on these circles, as is seen by taking a common
denominator.

Let $k$ be the maximal number of distinct entries on the parameter
domain. We call a parameter \emph{ordinary} if this maximum is
attained there. Near such a parameter each distinct entry is
holomorphic, being the mean of a separated group of fixed
multiplicity. The exceptional set is analytic. Indeed, put
\[
 D_\ell=\det\left[\sum_i\ell(y_i)^{a+b}\right]_{0\le a,b<k}.
\]
At a point with distinct values $u_1,\ldots,u_k$ of multiplicities
$m_1,\ldots,m_k$, the Vandermonde formula gives
\[
 D_\ell=\prod_{j=1}^k m_j
             \prod_{a<b}(\ell(u_a)-\ell(u_b))^2 .
\]
At all other points $D_\ell=0$ for every $\ell$. Thus the
coefficients of $D_\ell$ as a polynomial in $\ell$ define the
exceptional set.

On a line we take the maximum on the line itself. The exceptional
parameters are then isolated, even on a line of critical values.
Around such a parameter $\lambda_0$ a cycle of $h$ distinct
entries becomes single valued under $\lambda-\lambda_0=\zeta^h$
and extends to $\zeta=0$ by boundedness. By change of variables
its Dirichlet integral in $\zeta$ is the sum of those of the
$h$ entries in $\lambda$. We count this integral with the common
multiplicity of the entries.

We often choose a unit linear functional $\ell$ satisfying
$|\ell(v_j)|\ge c_k|v_j|$ on a prescribed list of $k$ vectors.
For unit vectors the maximum over unit functionals of the minimum
of these absolute values is positive, since a finite union of
proper hyperplanes misses some functional. Compactness makes
the bound uniform. Zero vectors may be omitted.

For bounded holomorphic tuples $[v_i]$ of degree at most $m$
we have, on compact subsets of the parameter domain,
\begin{equation}\label{match}
 d_{\Sym}([v_i(z)],[v_i(z')])\le C |z-z'|^{1/m}.
\end{equation}
Indeed, for $v=v_j(z')$ choose $\ell$ as above for the differences
$v-v_i(z)$. The function $\prod_i\ell(v-v_i(\cdot))$ vanishes at
$z'$, so Cauchy's estimate bounds its value at $z$ by $C|z-z'|$.
Thus $v$ is within $C|z-z'|^{1/m}$ of the initial support.
For nearby parameters apply this bound along the segment joining
them. Each connected component of the union of closed balls of
this radius about the initial entries retains its multiplicity
and has diameter at most $2m$ times the radius. The same proof
applies if the coefficients of the projected polynomials are
merely Lipschitz, with constants depending on their Lipschitz
bounds and the bound on the entries.

Here is a useful variant for a family depending on a small
parameter $p>0$. We write $O(p^{-o(1)})$ for a bound
$C_\epsilon p^{-\epsilon}$ for every $\epsilon>0$.
Suppose the entries are $O(p^{-o(1)})$ and the coefficients
of the projected polynomials have derivatives of every fixed
order $k$ bounded locally by $C_k p^{-A}$, with $A$ independent
of $k$ and of the unit projection. Then
\begin{equation}\label{matchvary}
 d_{\Sym}([v_i(z)],[v_i(z')])\le C_\epsilon p^{-\epsilon}|z-z'|^{1/m}.
\end{equation}
Indeed, for each coefficient $f$ Taylor interpolation gives
$\|Df\|\le C_k(h^{-1}\|f\|+h^{k-1}\|D^kf\|)$ on smaller sets.
Take $h=p^{\epsilon/2}$ and $(k-1)\epsilon/2>A$.
As $\|f\|=O(p^{-o(1)})$, the first derivatives have the same
bound. The preceding proof uses only fixed powers of these bounds.
The conclusion persists under smooth functions with Lipschitz
bounds $O(p^{-o(1)})$ and under division by entries whose
reciprocals have this bound.

\subsection{Boundary distance}
We take the Levi form $\cL_\rho(X,Y)$ to be linear in $X$.
We recall the distance estimate underlying the exhaustion of
Diederich and Forn\ae ss \cite{DF77}. For $\Omega=D,G$, put
$t=\delta_\Omega$, $\rho=-t$, $N=\partial\rho$, $E=4N^*$,
$L=\cL_\rho$, $T_X=X-E NX$. Near the boundary $|N|=1/2$, $NE=1$.
For a fixed large $C$ write
\[
 \sigma(X)=|NX|+\big(L(T_X,T_X)+Ct|X|^2\big)^{1/2}.
\]
Comparison with the nearest boundary point makes the radicand
at least $t|X|^2$. For $H_\Omega=-\log t+C_0|z|^2$, with $C_0$
large and then $\gamma>0$ small,
\begin{equation}\label{normallevi}
 \cL_{H_\Omega}(X,X)\ge
 c\big(|\partial\log t(X)|^2+|X|^2+\sigma(X)^2/t\big)
 \ge 2\gamma|\partial H_\Omega(X)|^2.
\end{equation}
Indeed, the mixed and normal terms in $L(X,X)/t$ have modulus
at most $\tfrac12|\partial\log t(X)|^2+C'|X|^2$.
Thus $-\exp(-\gamma H_\Omega)$ is plurisubharmonic in the boundary strip.
Taking the maximum with a suitable negative constant and continuing
by that constant in the interior gives an exhaustion $-a_\Omega$
with $a_\Omega\asymp\delta_\Omega^\gamma$ and $a_\Omega\in C^\gamma$.

Applying the Hopf lemma to $-a_G\circ F$ and to
$\max_i(-a_D(x_i(w)))$ gives
\begin{equation}\label{tracepowers}
 c\,\delta_D(x)^A\le\delta_G(F(x))\le C\,\delta_D(x)^b,
 \qquad A\ge1,\quad 0<b\le1.
\end{equation}
The maximum is continuous by matching and
plurisubharmonic by removability. We may decrease $b$ so that
$b\le1/A$. Thus, with $s=\delta_G(w)$ and $d_i=\delta_D(x_i)$,
we have $c s^{1/b}\le d_i\le C s^{1/A}$ for every $x_i\in X(w)$.

We shall need a simple consequence for a single holomorphic disc
$h:\D\to G$ with $s=\delta_G(h(0))$ small. On $\tfrac14\D$,
\begin{equation}\label{onedepth}
            \delta_G(h(\zeta))\le C s\log^B(e/s).
\end{equation}
In fact, writing $a=a_G$, the positive superharmonic function
$a\circ h$ has a uniform $C^\gamma$ bound on $\tfrac34\D$ by Cauchy's estimate.
If its value $v$ at $\zeta$ is larger than twice its value at
zero, it is at least $v/2$ on the disc about $\zeta$ of radius
$c s$ since $v\ge c' s^\gamma$. Harmonic comparison in the annulus with this inner
circle and outer radius $1/2$ gives $a(h(0))\ge c'v/\log(e/s)$,
as desired.

\section{Comparison of conormals}\label{comparison}

The conormal identity in Section~\ref{strategy} suggests
multiplying the pulled back conormal by the ratio of the two
distances. We first prove the resulting identity in the limit
in measure. This will determine the sign of the boundary values
in Section~\ref{productscalar}.

Write $d=\delta_D(x)$, $s=\delta_G(w)$, $v=\delta_G\circ F$,
$J=\det F'$ and $N_\Omega=-\partial\delta_\Omega$. Over a regular
value of $F$ let $x_i=x_i(w)$ be the inverse branches and
$d_i=\delta_D(x_i)$. For functions on the graph of $F$ put
\[
 G_r(a)=\int_{r<s<2r}\sum_i a(x_i,w)\,\frac{dV(w)}s .
\]
Convergence in measure below refers to these measures on the
shrinking layers, whose masses are uniformly bounded.

\begin{proposition}\label{normalmean}
Put
\[
 \mathcal A=\frac d s N_G(w)F'(x)-N_D(x),\qquad
 T=1+d\big(|F'(x)|+|\nabla\log v(x)|\big).
\]
Then $G_r(T^2)\le C$ and $|\mathcal A|+d|F'|\to0$ in measure as $r\to0$.
In particular the normalized conormal rows have bounded second
moments. The conclusions hold with $N_G$ replaced by any row
$\widetilde N_G=N_G+O(s)$ on a boundary chart.
\end{proposition}

We first estimate the energy of the forward map in $D$.
To transfer this estimate to $G$ we must control the density
$W=d|J|^2/s$ of the target measure relative to $dV(x)/d$.
The product of the conormals over a fibre will be used to
estimate $\log(d/s)$, and a determinant of holomorphic sums
to estimate $\log W$.

\subsection{The distance along a holomorphic mapping}

Use the notation of Section~\ref{tracesection} in the image
domain of a holomorphic mapping $h$, and put
\[
  u=\delta_\Omega\circ h,\qquad
  a(X)=L(X,E),\qquad \alpha_\Omega=a+\bar a,\qquad A=h^*\alpha_\Omega.
\]
We identify real forms with their Euclidean dual vectors. The
formally adjoint operators
\[
 L_{\pm,A}=\Delta\pm2A\cdot\nabla+(|A|^2\pm\operatorname{div} A)
\]
will also be used on complex lines. The distance inequality
underlying the correction in \cite{Li} is
\begin{equation}\label{onebranch}
 \frac{L_{-,A}u}{u}
 =\operatorname{div}(\nabla\log u-A)+|\nabla\log u-A|^2
 \le C u\big(|h'|^2+|\nabla\log u|^2\big).
\end{equation}
Here $|h'|$ is the Hilbert--Schmidt norm. It suffices to work
on a coordinate line with $X=h_\zeta$,
$NX=-u_\zeta$, and then sum. Write $\nu=\nabla\rho$.
\[
 \begin{split}
 u_{\zeta\bar\zeta}
   &=-L(T_X,T_X)+2\re(a(X)\cl{u_\zeta})
                      +L(E,E)|u_\zeta|^2,\\
 \re\partial_{\bar\zeta}a(X)
   &=(\nabla_\nu L)(X,X)+4\sum_j|L(X,e_j)|^2
    \ge (\nabla_\nu L)(X,X)+|a(X)|^2.
 \end{split}
\]
In the second line differentiate
$4\sum_{j,l}\rho_{j\bar l}X_j\rho_l$, using a unitary frame
$e_j$. After dividing \eqref{onebranch} on the line by four,
the mixed terms cancel, and replacing $X$ by $T_X$ in the
normal derivative of $L$ costs at most
$C u(|X|^2+|\nabla\log u|^2)$. The remaining terms
$-L(T_X,T_X)/u-(\nabla_\nu L)(T_X,T_X)$ are at most
$C u|X|^2$ by Taylor expansion to the footpoint and
pseudoconvexity. This proves the inequality.

\subsection{The two weighted integrals}

Let $h=F$ or $h=x_i$, let $t$ denote the distance in its domain
and $l=\log(t/u)$. Write $f=\log(d/s)$ on the graph of $F$, so
$l=f$ in the forward direction and $l=-f$ in the inverse direction.
We use $\Phi(l)=\log(1+e^l)$ to prove
\begin{equation}\label{normalweighted}
 \int_D d\,\big(\Phi'(f)|\nabla_x f|^2+|F'|^2\big)\,dV(x)<\infty,
 \qquad G_r(f^-)\le C .
\end{equation}
The derivative in the first integral is taken after setting $w=F(x)$.

We justify integration across critical
values. The function $B(w)=\prod_i J(x_i)$ is holomorphic by
local boundedness and removability, and is not identically zero.
The continuous plurisubharmonic function $\sum_i|x_i|^2$ has
Laplacian dominating $4\sum_i|x_i'|^2$ on the regular part.
Consequently the first derivatives of smooth functions of the
branches are locally square integrable, and their ordinary
Laplacians locally integrable. On compact sets use cutoffs
vanishing near $\{B=0\}$, tending to one off it, with Dirichlet
integrals tending to zero. Indeed, after a constant normalization
$|B|\le1$ on a larger relatively compact set, put
\[
 b_j=\max(\log|B|,-2j),\qquad
 \chi_j=\min(1,(b_j+2j)/j).
\]
Locally $\int|\nabla b_j|^2=O(j)$ by testing
$\Delta b_j^2=2b_j\Delta b_j+2|\nabla b_j|^2$ against a fixed
cutoff and using smooth approximations. The masses of $\Delta b_j$
are locally bounded by testing on a larger set, and
$b_j^2\le2j|\log|B||$. Applying the cutoffs first to the sums
of functions and then to their derivatives gives the weak
identities by Cauchy--Schwarz. This applies also to the
divergences of the summed forms used below.

In both directions we have
\[
                        \int t |h'|^2\,dV<\infty .
\]
Here and below we sum over the sheets in the inverse case.
Indeed test $\Delta |h|^2=4|h'|^2$ against $t\eta(t/a)$,
where $\eta$ is smooth, zero below one and one above two.
The Laplacian of the test has uniformly bounded $L^1$ norm.

The choice of $\Phi$ gives $0<\Phi''\le\Phi'\le1$
and $\Phi'=t/(t+u)$. The product rule gives
\[
\begin{split}
 \Delta(t\Phi)+2\operatorname{div}(t\Phi' A)
  ={}&(\Phi+\Phi')\Delta t+t(\Phi'+\Phi'')|\nabla l+A|^2\\
    &+t\big(\Phi'\operatorname{div}A-\Phi''|A|^2
                         -\Phi' L_{-,A}u/u\big).
\end{split}
\]
Holomorphicity gives $|A|^2+|\operatorname{div}A|\le C|h'|^2$.
We use
$t\Phi'u|\nabla\log u|^2\le2tu\Phi'|\nabla l|^2+2$.
By \eqref{onebranch} and \eqref{tracepowers}, in a thin boundary strip,
\[
 \Delta(t\Phi)+2\operatorname{div}(t\Phi'A)
 \ge c t\Phi'|\nabla l|^2-C(t|h'|^2+\log(e/t)).
\]

Test against $\psi(t)=t/(t+r)$ with a fixed cutoff in the boundary strip,
equal to one near the boundary. Since $t\psi'\le1$,
$\int t(\psi')^2\,dV\le C$ and $-t\psi''\ge c/r$ for $r<t<2r$,
integration by parts gives in a smaller neighbourhood of the boundary
\[
 \frac1r\int_{r<t<2r}\Phi(l)\,dV+
            \int t\psi\Phi'|\nabla l|^2\,dV\le C .
\]
Indeed the divergence term is bounded by Cauchy--Schwarz and
the finite weighted energy. For fixed $r$ one first inserts
$\eta(t/a)$. The extra terms from the Laplacian are
$O_r(a\log(e/a))$ and those from the divergence are $O_r(a)$
by the same energy bound. Now let $a\downarrow0$.
In the inverse case $\Phi(-f)\ge f^-$, and in the forward case
$\psi\uparrow1$ as $r\downarrow0$. This proves \eqref{normalweighted}.

\subsection{The second moment on target layers}

Use $H_G$ and $\gamma$ from \eqref{normallevi}, decreasing
$\gamma$ if necessary. On $D$ set
\[
 \Lambda_r(a)=a-\gamma\sqrt{1+(a-\log(1/r))^2},\qquad
 Q_r=|J|^2\exp(\Lambda_r(H_G\circ F)).
\]
As $\Lambda_r'\ge1-\gamma$ and $\Lambda_r''\ge-\gamma$,
we have $\cL_{\Lambda_r(H_G)}\ge c'\cL_{H_G}$ for small $\gamma$.
Taking the Laplacian of $\log Q_r$ off the divisor of $J$ and
then using continuity gives
\[
 Q_rT^2\le C(Q_r+d^2\Delta Q_r)
\]
near $\partial D$. Change of variables and the coarea formula give
\[
 \int_D Q_r\,dV\le Cm\int_G
       \exp(-\gamma|\log(s/r)|)\,\frac{dV}s\le C .
\]
Multiply the differential inequality by a cutoff equal to one
for $a<d<d_0$, supported in $a/2<d<2d_0$, with derivatives of
orders $j\le2$ bounded by $Cd^{-j}$. Integrate by parts, using
the bounded Laplacian of $d^2$ times the cutoff, and let
$a\downarrow0$. On $r<v<2r$ we have $Q_r\asymp |J|^2/v$, whence
\begin{equation}\label{naturalbound}
                         G_r(T^2)\le C .
\end{equation}

\subsection{Two logarithmic estimates}

We shall use the following test function, with $A_0>\sup|\Delta s|$
in a fixed boundary strip,
\[
 \Phi_r(s)=\int_0^s
       \frac{e^{A_0(s-a)}-1}{A_0}\,\mathbf1_{\{r<a<2r\}}\frac{da}a .
\]
It vanishes for $s<r$, satisfies $0\le\Phi_r\le Cs$,
$0\le\Phi_r'\le C$, and
\[
 \Delta\Phi_r(s)=\mathbf1_{\{r<s<2r\}}/s+(A_0+\Delta s)\Phi_r'(s).
\]
The remainder is bounded and nonnegative. We multiply by a
fixed cutoff equal to one in a smaller neighbourhood of the boundary. The resulting
$C^1$ tests with piecewise bounded second derivatives are
admissible by smooth approximation.

First we claim
\begin{equation}\label{productriesz}
       \int_{r<s<2r}\log|B|\,\frac{dV}s\le C,\qquad
       \int_G |B|^{-p}\,dV\le\frac{\operatorname{Vol}D}{m},
       \quad p=\frac2m .
\end{equation}
Choose a linear functional $\ell$ separating one regular fibre.
Set $g=\prod_{i<j}(\ell(x_i)-\ell(x_j))^2$. This is bounded
and holomorphic. The sums below are the ones in Bell's transformation
formula \cite{Proj}. By the Vandermonde formula
\[
 H=\frac gB=\det\left[\sum_i
      \frac{\ell(x_i)^{j+k}}{J(x_i)}\right]_{0\le j,k<m}
\]
off the critical values. Every entry extends holomorphically
by $L^2$ removability, since for a polynomial $P$
\[
 \int_G\left|\sum_i P(x_i)/J(x_i)\right|^2 dV
                  \le m\int_D|P|^2dV .
\]
Thus $H$ is holomorphic, $H\not\equiv0$, and $\log^+|H|$ is
integrable. Testing $\Delta\log|H|\ge0$ against $\Phi_r$ with
the cutoff near the boundary gives
\[
 0\le \int_{r<s<2r}\log|H|\,\frac{dV}s
                         +C\int_G\log^+|H|\,dV+C .
\]
Boundedness of $g$ proves the first inequality.
For the second, the arithmetic--geometric mean inequality gives
\[
 |B|^{-2/m}\le\frac1m\sum_i |J(x_i)|^{-2}.
\]
Integrate and change variables.

We next work on a family of parallel complex lines transverse
to a chart of $\partial G$. We use conformal coordinates $z=x+iy$
on each line with $y>0$ inside, $y\asymp s$, depending smoothly
on the line parameter up to the boundary. Indeed choose smoothly
varying planar subdomains with the given arcs as part of their
boundary. Solve the Dirichlet problem with smooth nonnegative,
nonzero data supported away from the arcs. The solution $y$ has
gradient bounded above and away from zero on smaller charts
by Hopf's lemma and smooth dependence under smooth changes of
domain, obtained by pulling the equation back to a fixed domain
and applying the boundary Schauder estimates. A local harmonic
conjugate gives $x$, with sign chosen so that $x+iy$ is holomorphic.

Let $\partial_0,\bar\partial_0,\Delta_0$ denote the operators
in the original unitary line coordinate. As in
\cite{Li}, extend the boundary row $N_G$ by the
Taylor sum $\sum_{j=0}^M (iy)^j\partial_x^j N_G(x,0)/j!$
in the conformal chart. The resulting row $\widetilde N_G$ satisfies
\[
 |\widetilde N_G-N_G|=O(s),\qquad
 |\bar\partial_0\widetilde N_G|+
 s|\partial_0\bar\partial_0\widetilde N_G|=O(s^M).
\]
Let $K$ be the coefficient vector of the polynomial
$\prod_i(\widetilde N_G F'(x_i)\xi)$ in $\xi\in\C^n$.
Its norm is comparable to the product of the row norms by
compactness for unit rows. Its components are polynomials in
$\widetilde N_G$ with holomorphic coefficients by symmetry
and removability. For $C_1$ independent of $M$,
\[
 |K|\ge c s^{C_1}|B|,\quad |K|+|\partial_0K|\le C s^{-C_1},
 \qquad
 |\bar\partial_0 K|+|\partial_0\bar\partial_0K|\le C s^{M-C_1}.
\]
Indeed multiply each row by $\operatorname{adj}F'(x_i)$ and
use $|F'(x_i)|\le C/d_i$ and \eqref{tracepowers}. The derivative
bounds follow by Cauchy's estimates for the holomorphic coefficients.

For smooth $\chi\ge0$ supported in this chart we claim, for
$k$ large enough and then $M$ large enough,
\begin{equation}\label{rowmean}
 S=|K|^2+s^{2k},\qquad
 \int_{r<s<2r}\chi\log S\,\frac{dV}s\ge-C .
\end{equation}
Direct differentiation gives
\[
 \Delta_0\log S\ge -C-C_k s^{-2}s^{2k}/S .
\]
Indeed, omitting terms with $\bar\partial_0 K$ or
$\partial_0\bar\partial_0 K$ gives the lower bound
$(s^{2k}/S)\Delta_0(2k\log s)$ by Cauchy--Schwarz. The omitted
terms are bounded by the derivative estimates and $S\ge s^{2k}$
for $M$ sufficiently large. Since $p\le2$, taking
$p(k-C_1)\ge2$ gives
\[
 \frac{s^{2k}}S\le
 \min\big(1,C s^{2k-2C_1}|B|^{-2}\big)
 \le C s^2|B|^{-p}.
\]
Thus the negative part of $\Delta_0\log S$ is integrable with
weight $s$ by \eqref{productriesz}. Test with
$\chi\Phi_r(s)/|\nabla_0s|^2$, the denominator bounded away
from zero by transversality. Its line Laplacian is
$\chi\mathbf1_{\{r<s<2r\}}/s+O(1)$. Since
$|\log S|\le C\log(e/s)$, this proves \eqref{rowmean}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{normalmean}]
Since $|N_G(F(x))F'(x)|=|\partial v(x)|$, on each chart
\[
 S\le C\prod_i\big((s/d_i)^2 T(x_i,w)^2\big)
\]
for $k\ge m$, using $\widetilde N_G-N_G=O(s)$.
Take logarithms, apply \eqref{rowmean} with a partition of
unity, and use \eqref{naturalbound}. We obtain $G_r(f)\le C$.
The negative part is controlled by \eqref{normalweighted}, so
$G_r(|f|)\le C$. Now
\[
 \sum_i\log W(x_i,w)=2\log|B(w)|+\sum_i f(x_i,w)
\]
and \eqref{productriesz} give $G_r(\log W)\le C$. Also
$\log^-W\le |f|+W^{-1}e^{-|f|}$ and
\[
 G_r(W^{-1}e^{-|f|})
 =\int_{r<v<2r}e^{-|\log(d/v)|}\frac{dV(x)}d
 \le 2\int_D e^{-|\log(d/r)|}\frac{dV(x)}d\le C .
\]
Consequently $G_r(\log^+W)\le C$.

For $L>1$ the part of the layer where $W>L$ or $f<-L$
has measure at most $C/\log L+C/L$.
On the complement, since $\mathcal A=d\,\partial_x f$, the integral
of $|\mathcal A|^2+d^2|F'|^2$ is at most
\[
 C L (1+e^L)\int_{r<v<2r}d\,
                     \big(\Phi'(f)|\nabla_x f|^2+|F'|^2\big)\,dV(x).
\]
For fixed $L$ this tends to zero by \eqref{normalweighted}
and properness. Let $L\to\infty$ to conclude convergence in
measure. The change of row costs at most $C d|F'|$, and all
the normalized rows are bounded by $C T$.
\end{proof}

\section{A reflected scalar on the target}\label{productscalar}

We work on $G$, so that the matrices we evaluate over an inverse
fibre are $F'(x_i)$ and have no poles. Both the corrected
distance and the scalar to be reflected use the entire fibre.
The real primitive will be constructed on the line itself.

Fix a family of parallel complex lines transverse to a boundary
chart. Write $w$ for a point of a line, $s=\delta_G(w)$,
$x_i=x_i(w)$, $u_i=\delta_D(x_i)$, and
$N_D=-\partial\delta_D$, $N_G=-\partial\delta_G$.
Recall that $u_i\le C s^b$ by \eqref{tracepowers}.
Use the conformal coordinates $z=x+iy$ of Section~\ref{comparison},
with $y>0$ inside and $y\asymp s$. Write $\widetilde N_G$ for
the extension of the target conormal obtained there. We take
its almost holomorphic order so high that the errors in
\eqref{scalarerrors} below have the indicated order $N_0$.
This choice will be made after estimating the real primitive,
which is independent of the extension.

For a row $L$ and a point $x\in\overline D$ we use the enlarged row
\[
 L S(x),\qquad S(x)(v_0,\ldots,v_n)=v_0+\sum_{j=1}^n x_jv_j,
 \qquad v_j\in\C^n .
\]
The extra blocks distinguish the points of the fibre even when
their conormals are parallel. Identify a product of rows with the
coefficient vector of the product of their linear forms in the
same variables. Its norm is comparable to the product of their
norms by compactness on lists of unit rows. Put
\[
 R_0=\prod_i \big(N_D(x_i)S(x_i)\big),\qquad
 K_0=\prod_i \big(\widetilde N_G F'(x_i)S(x_i)\big),\qquad
 e=R_0^*/|R_0|^2 .
\]
Thus $|R_0|\asymp1$, $R_0 e=1$, and $K_0,R_0$ are continuous
even at critical values in the interior.

\begin{proposition}\label{targetreflection}
On smaller charts there is a continuous real function $P$ in
the interior, depending on the family of lines, with
$|P|\le C\log(e/s)$, such that
\[
  U=e^P\frac{s^m}{\prod_i u_i}\le C
\]
and $M=e^P K_0e$ has a jointly continuous, nonnegative
boundary value. For some
$\lambda>0$, $M$ is uniformly $C^\lambda$ on the closed
half-rectangles of the individual flattened lines, and
\[
 |e^P K_0-M R_0|\le C s^\lambda,\qquad
 |M|\le C_\epsilon s^{-\epsilon}U\quad(\epsilon>0).
\]
\end{proposition}

\subsection{Estimates in the line}

Use $\rho,N,E,L,T_X,\sigma$ of Section~\ref{tracesection} on $D$
and write $\alpha=\alpha_D$. We need the boundary form estimate
\begin{equation}\label{scalardalpha}
 |d\alpha(X,Y)|\le C(\sigma(X)|Y|+|X|\sigma(Y)).
\end{equation}
For completeness, on the boundary put $\nu=\nabla\rho$,
$T=i\nu$ and $\theta=\langle T,\cdot\rangle_{\R}$.
The Hessian of the signed distance annihilates $\nu$, so
$\iota_Td\theta=-\alpha$ on real tangents and
$d\theta(X,iX)=4L(X,X)$ on complex tangents. Hence on horizontal
fields $d\alpha=-\mathcal L_T d\theta$, where $\mathcal L_T$
is Lie differentiation. Extend horizontal unit vectors by
orthogonal projection of constant fields. Since
$\theta([T,X])=\alpha(X)$, the two vertical contributions
to $d\theta([T,X],Y)+d\theta(X,[T,Y])$ cancel. The horizontal
parts satisfy the claimed estimate by Levi Cauchy--Schwarz.
To bound $T(d\theta(X,Y))$, polarize with $X\pm iY$ and use
the fact that the derivative of a nonnegative function $f$ with
bounded second derivative is locally $O(\sqrt{f})$, by Taylor's
formula in the direction of decrease. This proves the estimate on the
boundary. Transfer it along real normals with an error
$O(\delta_D|X|\,|Y|)$.

On every line work with the distinct local entries off the
discrete exceptional set, repeated according to multiplicity
as in Section~\ref{tracesection}. Write
\[
 A=\sum_i x_i^*\alpha,\qquad
 H=\sum_i (|x_i'|^2+|\nabla\log u_i|^2),\qquad
 B=\sum_i\sigma(x_i')^2.
\]
For a disc about $w_0$ of radius $ct$, $t=s(w_0)$,
use the rescaled coordinate $(w-w_0)/t$ and denote forms,
derivatives and densities in that coordinate by the same
symbols. For every sufficiently small fixed $\epsilon>0$
there is $\eta>0$ such that on all subdiscs of radius $r$
in a smaller fixed disc
\begin{equation}\label{scalarmorrey}
 \int_{B_r}\sum_i|x_i'|^2\le C r^{1/m},\qquad
 \int_{B_r} H\le C_\epsilon t^{-\epsilon}r^\eta,\qquad
 \int_{B_r} B\le C_\epsilon t^{b-\epsilon}r^\eta.
\end{equation}
In using the cutoffs of Section~\ref{comparison} on a line,
one uses the determinant of Section~\ref{tracesection} for its
distinct entries, even if the line consists of critical values.
In particular $\Delta\sum_i|x_i|^2=4\sum_i|x_i'|^2$ weakly.
Testing with a cutoff on the doubled disc gives the first
estimate by \eqref{match}. For the others take the exhaustion
$-a_D$ of Section~\ref{tracesection} with arbitrarily small
exponent $\gamma$. In the boundary strip \eqref{normallevi} gives
\[
 \Delta\sum_i(-a_D(x_i))
 \ge c_\gamma t^{\gamma/b}(H+t^{-b}B),
\]
since $ct^{1/b}\le u_i\le Ct^b$. The function to which the Laplacian
is applied is uniformly $C^{\gamma/m}$ by \eqref{match}.
Testing again gives the bounds with $\gamma<b\epsilon$.
In particular, by \eqref{scalardalpha}, if $\mu=\operatorname{curl}A$ then
\begin{equation}\label{scalarcurl}
  \int_{B_r}|\mu|\le C t^{b/4} r^\eta,\qquad
  |\operatorname{div} A|\le C\sum_i|x_i'|^2
\end{equation}
after decreasing $\eta$. Neither expression carries point
masses, by the same cutoffs.

\subsection{A real primitive with a small error}

Use the conformal coordinate $z=x+iy$ in the line.
The Dirichlet integral and the curl and divergence measures
of a real one-form are conformally invariant, so
\eqref{scalarmorrey} and \eqref{scalarcurl} still hold on
smaller discs. With a smooth cutoff $\chi$ equal to one on a
smaller chart up to the edge, put
\[
 Q(z)=\frac1{2\pi}\int
      \log\frac{|z-q|}{|z-\bar q|}\,\chi(q)\mu(q)\,dA(q),
 \qquad Z=(-Q_y,Q_x).
\]
Thus $\operatorname{curl} Z=\mu$ and
$\operatorname{div} Z=0$ on this chart. In rescaled coordinates
\begin{equation}\label{scalarZ}
               \int_{B_r}|Z|^2\le C t^{2\kappa} r^{2\theta}
\end{equation}
for some $\kappa,\theta>0$.

Indeed $Q(z)=O(t^{b/4})$, where $t=y\asymp s(z)$.
Within distance $ct$ use \eqref{scalarcurl} and dyadic
summation of the logarithmic kernel. In an annulus of
radius $R\ge ct$ the part at height comparable to $h\lesssim R$
is covered by $O(R/h)$ discs of radius comparable to $h$.
Since $|z-\bar q|^2=|z-q|^2+4t\im q$, the kernel there is
$O(th/R^2)$. The contribution is $O(th^{b/4}/R)$.
Sum first in dyadic $h$, then in dyadic $R$.

On a fixed rescaled disc, $Q/t^{b/4}$ is bounded and its Laplacian
has total variation $O(r^\eta)$ on subdiscs of radius $r$.
Hence it is uniformly $C^\eta$ on smaller discs, taking $0<\eta<1$.
Subtract the local logarithmic potential, estimating the
kernel difference by dyadic summation about the two points up
to twice their distance, and by the mean value estimate beyond
it. The remainder is bounded and harmonic.
Testing the Laplacian against the difference from the central
value times a squared cutoff now gives
\[
 \int_{B_r}|\nabla Q|^2
 \le C\big((\operatorname{osc}_{2B_r}Q)^2+
         \operatorname{osc}_{2B_r}Q\int_{2B_r}|\mu|\big)
 \le C t^{b/2}r^{2\eta}.
\]
One may first mollify on a slightly larger disc.
This proves \eqref{scalarZ}.

On a simply connected smaller chart let $P$ be the real
primitive
\begin{equation}\label{scalarprimitive}
            \nabla P=A-Z,\qquad \Delta P=\operatorname{div} A,
\end{equation}
normalized to zero at a fixed interior point of the line
chart. The primitive exists in the weak sense by closedness,
or by mollification on smaller rectangles. It is uniformly
H\"older continuous on the rescaled discs by \eqref{scalarZ},
\eqref{scalarmorrey} and the Poincar\'e inequality applied on
successive concentric discs. Chaining such discs along a
normal gives $|P|\le C\log(e/s)$.

Normalize at points and choose cutoffs varying smoothly with the
line. Then $P$ is jointly continuous in the interior. Indeed on a
compact parameter disc where the limiting tuple has a constant
number of distinct entries, each corresponding group on nearby
lines converges uniformly to one limiting holomorphic entry,
with its multiplicity. In the pullbacks of $\alpha$ replace its
coefficients in each group by those along this limiting entry.
The error tends to zero in $L^2$ by \eqref{scalarmorrey}, and
the remaining derivatives are derivatives of the holomorphic
group sums, which converge locally uniformly. Thus $A$ converges
in distributions, also across the isolated exceptional parameters
by its uniform local $L^2$ bound. Its curls converge weakly on
compact sets by \eqref{scalarcurl}. The logarithmic singularity
in $Q$ is uniformly integrable there by the same estimate, and
the tails at the edge tend uniformly to zero by the preceding
annular estimates. Hence $Z$ converges in distributions. Local
equicontinuity, \eqref{scalarprimitive} and normalization prove
the assertion about $P$.

\subsection{Comparison with the distance}

Work in a conformal coordinate near the edge of a transverse
line. Its height and the distance $s$ are comparable.

\begin{lemma}\label{localhopf}
Let $h$ be continuous and locally in $W^{1,2}$ on a flattened
half-rectangle, bounded below uniformly on compact interior subsets.
All conclusions below concern a smaller half-rectangle.
Suppose
\[
  \nabla h=\beta+E,\qquad
  \dv\beta+|\beta|^2\le e,\qquad e\ge0
\]
weakly, with $\beta,E\in L^2_{\rm loc}$. Suppose that at every point $z$ of
height $t$ one has, uniformly for $0<r<c$,
\[
  \int_{B(z,rt)}\bigl(e+|E|^2\bigr)\,\dd A\le a(t)r^\eta,
                    \qquad \eta>0 .
\]
If $a(t)=O(t^\gamma)$, $\gamma>0$, then $e^h\ge c't$.

\end{lemma}
\begin{proof}
Use interior tangent discs of a fixed small radius along
the real edge. Let $q$ denote
distance to the circle from inside and put $p=q-\alpha$ with $\alpha>0$.
In the layer $0<p$, $q\le q_0$ compare $e^h$ with
\[
 f=p+p^{1+\delta},\qquad 0<\delta<\tfrac12\min(1,\eta,\gamma).
\]
Suppose the minimum $c_0$ of $e^h/f$ occurs at $z_0$
with $q(z_0)<q_0/2$ and $t=\operatorname{Im} z_0$ small. In
$B=B(z_0,l)$, $l=c_1p(z_0)$, we have $l\le ct$ for small $c_1$.
Write $f_0=f(z_0)$. The harmonic replacement $H$ of $f$ satisfies
\[
 H\asymp f_0,\qquad |\nabla H|\le C f_0/l,\qquad
 H(z_0)\ge (1+c_2 b(l))f_0,
\]
where $b(l)=l^\delta$. Indeed the rescaled boundary data
divided by $f_0$ have bounded $C^2$ norm, and
$\Delta f\ge c f_0 b(l)/l^2$ in $B$ for $q_0$ small.
The function $g=H(h-\log(c_0H))$ is nonnegative on the circle
but $g(z_0)\le-c_3 f_0 b(l)$. Direct differentiation gives
\[
 \Delta g\le He+\dv(HE)+\nabla H\cdot E
                         -H|\beta-\nabla\log H|^2 .
\]
For the Green function $G$ of $-\Delta$ with pole $z_0$,
$\|\nabla G\|_2$ is bounded on each dyadic annulus, and
$\|G\|_{L^2(B)}\le Cl$. The mass estimate and Cauchy--Schwarz give
\[
 g(z_0)\ge-C f_0\bigl[a(t)(l/t)^\eta+
                         \sqrt{a(t)}(l/t)^{\eta/2}\bigr].
\]
Indeed $\int G e$ is bounded by the first term in brackets by
summing $(k+1)2^{-k\eta}$, and the term in $\nabla G$ uses
$\sum_k 2^{-k\eta/2}$. The term in $\nabla H$ uses $\|G\|_2$.
For a weak test take the Green function of a slightly smaller
concentric disc, truncate at the pole and approximate by nonnegative
smooth functions. Continuity of $g$ gives the inner and outer circle
averages in the limit. The bracket is $o(l^\delta)$.
This contradicts the minimum. The remaining part of the layer is
controlled by interior lower bounds. Let $\alpha$ decrease to zero
and use the inward normals, on which $q$ equals height
near tangency.
\end{proof}

Apply Lemma~\ref{localhopf} to $h=\log V$ with
$V=(\prod_i u_i)^{1/m} e^{-P/m}$. In the notation of
\eqref{scalarprimitive} we have
\[
 \beta=m^{-1}\sum_i(\nabla\log u_i-x_i^*\alpha),\qquad
 E=Z/m,\qquad \nabla h=\beta+E .
\]
By \eqref{onebranch}, convexity of the squared norm and
$u_i\le Ct^b$ on a disc of radius $ct$ about a point of height
$t$, we can use $e=C t^b H$ there. The inequalities hold across
collisions by the logarithmic cutoffs. The mass bounds
\eqref{scalarmorrey} and \eqref{scalarZ} give $a(t)=O(t^\gamma)$
with $\gamma>0$. Positivity on compact interior sets is uniform
by \eqref{tracepowers} and the bound on $P$. Hence $V\ge c s$.

\subsection{The reflected scalar and its zeros}

\begin{proof}[Proof of Proposition~\ref{targetreflection}]
The preceding comparison gives $U=(s/V)^m\le C$. We follow the
argument of \cite{Li}, with symmetric products
and local integral estimates replacing pointwise derivative
estimates. On a smaller simply connected chart of each line
there is a holomorphic $B_0$ with $|B_0|\asymp e^P$.
Indeed $|\Delta P|\le C\Delta\sum_i|x_i|^2$ by
\eqref{scalarcurl} and \eqref{scalarprimitive}. Harmonic
replacements on an exhaustion stay within a fixed constant
of $P$ by the maximum principle. Take a harmonic limit, add
$i$ times its harmonic conjugate and exponentiate.

In the flattened coordinates write
\[
 K=B_0 K_0,\qquad R=B_0 e^{-P}R_0,\qquad
 E_0=e^P e/B_0,\qquad J=K-MR,\qquad W=K\wedge R.
\]
Thus $RE_0=1$, $M=KE_0$, $|R|+|E_0|\le C$ and $|J|\asymp|W|$,
the last assertion by contraction with $E_0$. We first have
\begin{equation}\label{scalarK}
 |K|\le C_\epsilon U s^{-\epsilon},\qquad
 |J|\le C_\epsilon U s^{b/2-\epsilon}.
\end{equation}
In fact $|N_G F'(x_i)|\le C_\epsilon s^{1-\epsilon}/u_i$
by applying the distance estimate on holomorphic discs
of radius $c u_i$ at $x_i$. On $\ker N_D(x_i)$ the bound
improves to $C_\epsilon s^{1-\epsilon}/\sqrt{u_i}$ because
discs of radius $c\sqrt{u_i}$ fit in $D$ in those directions.
Indeed, by \eqref{onedepth} the depth on a smaller fixed disc
in rescaled variables is at most $Cs\log^B(e/s)$. Its derivatives
of every fixed order are bounded there by Cauchy's estimates
for the map and smoothness of the distance. Interpolating with
a sufficiently high derivative gives $C_\epsilon s^{1-\epsilon}$
for the first derivative.
The error $\widetilde N_G-N_G=O(s)$ satisfies the same bounds
after multiplication by $F'$ by Cauchy's estimates. Decompose
each row into a multiple of $N_D(x_i)$ plus the remainder
annihilating $4N_D(x_i)^*$. After multiplication by $S(x_i)$ each remainder retains
the extra factor $\sqrt{u_i}\le C s^{b/2}$ relative to the
general upper bound. The product of the main terms is a multiple
of $R_0$ and disappears in $J=K-(KE_0)R$. This proves \eqref{scalarK}, decreasing the individual
$\epsilon$ to $\epsilon/m$.

For a locally square integrable function $f$ in the flattened
rectangle, write $f\in\mathcal E_\tau$ if for each disc
centred at height $y_0>0$ of radius $r y_0$, $0<r<c$,
\[
                 \|f\|_{L^2(B_{r y_0})}\le C y_0^\tau r^\theta
\]
for a fixed sufficiently small $\theta>0$. We allow $\theta$
to decrease finitely many times. There is $\nu\in(0,1)$ for
which
\begin{equation}\label{scalarerrors}
  \bar\partial K\in\mathcal E_{N_0},\qquad
  \bar\partial R\in\mathcal E_\nu,\qquad
  \nabla E_0\in\mathcal E_0.
\end{equation}
To verify this, in analytic coordinates differentiation of
$N_D(h)$ in the antiholomorphic direction, for a holomorphic
disc $h$, gives
\[
 \bar\partial N_D(h)=\cl{a(h')}\,N_D(h)+O(\sigma(h')).
\]
On $E$ the equality holds without error, and on tangents use
the Levi Cauchy--Schwarz inequality at the footpoint and
smoothness. The product rule thus gives the term
$A^{0,1}R_0$ and errors controlled by $C B^{1/2}$.
Subtracting the derivative of $P$ leaves the error $Z$
in \eqref{scalarZ}. Also the derivatives of $B_0$ divided
by $|B_0|$ are $O(1/s)$ by Cauchy's estimate and bounded
oscillation of $P$. The gradient estimate for $E_0$ follows
from the first bound of \eqref{scalarmorrey} and
\eqref{scalarZ}. The extra blocks cause no difficulty since
$S(x_i)$ is bounded and holomorphic on each local sheet and
its derivative is bounded by $C|x_i'|$. In $\bar\partial K$ only
the derivative of $\widetilde N_G$ occurs. The bounds
$|P|\le C\log(e/s)$, $|F'(x_i)|\le C/u_i$ and \eqref{tracepowers}
cost at most a fixed power of $1/s$ before multiplication by the
Taylor error. All identities hold weakly by the interior cutoff
argument above.

If $0<\tau<1$, a function in $\mathcal E_\tau$, extended by
zero below the edge, has $L^1$ mass $O(h^{1+\tau})$ on every
disc of radius $h$ in a smaller rectangle, provided $\tau\le
\theta$. Indeed for $h\ll y_0$ use Cauchy--Schwarz directly,
and otherwise cover the part at height comparable to $l\le Ch$
by $O(h/l)$ discs of radius comparable to $l$ and sum in $l$.
We decrease $\nu$ to be less than $\theta$ and $b/4$.
Using $RE_0=1$ gives
\[
 \bar\partial M=(\bar\partial K-M\bar\partial R)E_0+
                                      J\bar\partial E_0.
\]
Thus $\bar\partial M$ has mass $O(h^{1+\nu/2})$ by
\eqref{scalarK} and \eqref{scalarerrors}. Its Cauchy transform
after a cutoff and zero extension is uniformly $C^{\nu/2}$.
This follows by splitting the kernel difference at twice the
distance of the arguments and summing on dyadic annuli.
Subtracting this transform from $M$ leaves a holomorphic
function $f$ on a smaller open upper rectangle with uniform
bounds $C_\epsilon y^{-\epsilon}$.

We now justify reflection for a product of arbitrarily many
factors. In the layers $r<y<2r$, with measure $dx\,dy/r$
times Lebesgue measure in the line parameter,
\begin{equation}\label{scalartrace}
            M-U\longrightarrow0\quad\text{in measure},\qquad
                         \int |M|^{2/m}=O(1).
\end{equation}
Indeed Proposition~\ref{normalmean} gives convergence in measure of
$(u_i/s)\widetilde N_G F'(x_i)-N_D(x_i)$ to zero, with bounded
second moments, since the change of conormal costs at most
$C u_i|F'(x_i)|$. Multiplication by $S(x_i)$ preserves both
estimates. Now use $M=U\big(\prod_i (u_i/s)\big)K_0 e$, the boundedness
of $U,e$ and H\"older's inequality. Only a fixed finite number of
comparable layers is needed since $s\asymp y$.

Choose $C_*$ larger than the upper bound for $U$ plus the
uniform bound $C_{\rm tr}$ for the subtracted transform plus one.
We have
\[
  \log^+(|f|/C_*)\le\log^+((|M|+C_{\rm tr})/C_*).
\]
The right side is measurable in all parameters. Its layer integral
tends to zero by \eqref{scalartrace}, since $\log t=o(t^{2/m})$
as $t\to\infty$. The same holds for $\min(1,|M-U|)$.
Select layers with summable integrals and in each a height at
which the sum of the horizontal integrals over all lines is at
most twice its average. Fubini gives heights $y_j\downarrow0$
at which both horizontal integrals tend to zero on almost every line.

On any such line, $\log^+(|f|/C_*)$ is uniformly bounded on a
smaller rectangle up to its lower edge. Indeed apply subharmonic
comparison on the rectangle truncated at $y_j$. On the sides
$x=\pm a$ and the top, the bound $C+C|\log y|$ is dominated
by a fixed positive harmonic function of the form
$C'+C''\log(1/|z-a|)+C''\log(1/|z+a|)$.
For the bottom use the upper half-plane Poisson integral
based at height $y_j$ of the bottom values extended by zero.
Its value tends to zero at each fixed point by the $L^1$
convergence. This proves the bound, uniformly away from the
sides. Hence $M$ is bounded as well, and
$M-U\to0$ in $L^1$ along the selected heights. In particular
there is no distributional jump when we reflect $M$ by
conjugation. Indeed integrate by parts above $y_j$ and below
$-y_j$ and use the reality of $U$. The Cauchy transform
estimate now gives a uniform local $C^{\nu/2}$ bound for
the reflected function. The boundary value is nonnegative
by the same $L^1$ convergence. Passing to limits of lines
at positive heights and then using uniform continuity in
height gives the same bound on all lines and joint continuity
of the trace.
\end{proof}

\subsection{The order at a fixed zero}

\begin{lemma}\label{edgezeros}
At a zero of the trace, taken to be $0$ in the line coordinate,
there are an even integer $j\ge2$ and $c,\tau>0$ such that
\[
 M(z)=c z^j+O(|z|^{j+\tau}),\qquad
 |e^P K_0-M R_0|\le C y^\tau |M(z)|\quad(y>0).
\]
The estimates are local at the given zero. An upper bound for
$j$ can be fixed before choosing the Taylor order.
\end{lemma}
\begin{proof}
Extend $W$ by zero below the real axis. There is no jump by
\eqref{scalarK}. For a fixed integer $N$ we have
\begin{equation}\label{edgefloor}
             \sup_{|z|<r}(|M|+|W|)\ge c_1 r^N .
\end{equation}
Indeed, on a disc of radius comparable to $r$ around $ir/2$
the energy of the inverse tuple is bounded by \eqref{scalarmorrey}.
At some ordinary parameter all $|x_i'|\le C/r$. Differentiating
$F(x_i(z))=w(z)$ gives $|\widetilde N_G F'(x_i)|\ge c_2 r$
by transversality. This also applies to the distinct entries
on a line of critical values. Restricting to the first block
gives $|K_0|\ge c_3 r^m$. Since $|B_0|\asymp e^P\ge c_4 r^{C_1}$
there and $|K|\le C(|M|+|W|)$, take any integer $N>m+C_1$.
This choice depends only on the preceding power bounds.
We may now take the Taylor order large enough for $N_0>N+2$
in \eqref{scalarerrors} and for the divisions by the individual
factors in Sections~\ref{phaseenergy} and~\ref{wgtsec} below.

Decrease $\nu$ in \eqref{scalarerrors} to a positive irrational
number less than $\theta$ and $b/4$. We use the following
elementary consequence of the Cauchy formula. If $f$ is continuous
near zero and the total variation of $\bar\partial f$ satisfies
\begin{equation}\label{jetmass}
 |\bar\partial f|(B(z,h))\le C r^p h^{1+\nu}
             \quad (|z|\le 2r,\ 0<h\le r)
\end{equation}
for all small $r$, where $p\ge0$ and $p+\nu$ is nonintegral,
then $f$ is a holomorphic polynomial of degree at most
$k=\lfloor p+\nu\rfloor$ up to $O(|z|^{p+\nu})$.
Indeed, subtract a Cauchy transform of the derivative with a
cutoff equal to one near zero. The remainder is holomorphic.
Expand the kernel in powers of $z$ through degree $k$.
All the coefficient integrals converge since the mass on
$B(0,r)$ is $O(r^{1+p+\nu})$. For $|z|=r$, the integral
over $|\zeta|<2r$ of the kernel and of each Taylor term is
$O(r^{p+\nu})$, by summing on annuli about $z$ and zero,
respectively. Outside this disc the remainder is bounded by
$C r^{k+1}|\zeta|^{-k-2}$, giving the same estimate by summation.

Suppose $|M|+|W|=O(r^p)$ on $|z|\le r$ for all small $r$,
starting with $p=0$. As long as $p\le N$ the inequality
\[
 |\bar\partial W|\le C\big(|\bar\partial K|
                   +(|M|+|W|)|\bar\partial R|\big)
\]
gives \eqref{jetmass} for $W$ by \eqref{scalarerrors} and the
covering argument following it. In this application the
$\mathcal E_{N_0}$ term gains the factor $O(r^{N_0-\nu})$
on $|z|\le 4r$. The polynomial for $W$ vanishes because
$W=0$ on the lower half-disc. Hence $W=O(r^{p+\nu})$.
Moreover $W(r\,\cdot)/r^{p+\nu}$ is uniformly $C^\nu$ on the
unit disc by the same Cauchy transform estimate, using the
bound on the doubled disc and \eqref{jetmass} at scale $2r$.
In particular
\[
                  |J(z)|\le C|W(z)|\le C r^p y^\nu
                      \qquad(|z|\le r,\ y>0).
\]
Since $\nabla E_0\in\mathcal E_0$, this gives \eqref{jetmass}
also for the reflected $M$ by the formula for $\bar\partial M$.

If the resulting polynomial for $M$ vanishes, increase $p$
by $\nu$ and repeat. By \eqref{edgefloor} the procedure stops.
The first term is $c z^j$ with $p<j<p+\nu$, since $M(0)=0$
and the positive multiples of $\nu$ are nonintegral. The
nonnegative real trace forces $c>0$ and $j$ even. Moreover
$j\le N$ by \eqref{edgefloor}. Set
$\tau=p+\nu-j$. The bound for $J$ with $r=|z|$ gives
$|J|/|M|\le C |z|^{p-j} y^\nu\le C y^\tau$.
Finally $|J|\asymp|e^P K_0-MR_0|$ by the definition of $R$.
\end{proof}

\section{The arguments of the conormal derivatives}\label{br:section}

A product of complex numbers can be positive without any of its
factors being positive. In order to pass from the product to
the separate sheets we must control the arguments of the factors.
We use a function of the argument which vanishes on the positive
real axis. A truncation will make the test function vanish in a
neighbourhood of this ray.

\label{nd:sec:dualphase}
We work on a family of transverse lines in conformal coordinates
$z=x+iy$, with $y\asymp s=\delta_G(w)$. On every line the distinct entries have only isolated
exceptional parameters in the open rectangle by Subsection~\ref{fibres}. We integrate on the normalization, counting
multiplicities and using the base coordinate on local sheets.
Put
\[
 d_i=\delta_D(x_i),\quad E_D=4N_D^*,\quad
 L_i=\widetilde N_G(w) F'(x_i),\quad
 k_i=L_iE_D(x_i),\quad A_i=x_i^*\alpha_D .
\]
Use the operators of Section~\ref{comparison} and put
$J(a,b)=(-b,a)$. We say that a nonnegative
density $f$ has local mass bound $c(y)$ if for some $\tau>0$
\begin{equation}\label{nd:dp:mass}
 \int_{B(z,ty)} f\,dA\le c(y)t^\tau,\qquad 0<t<1/2.
\end{equation}
All estimates are uniform on smaller rectangles.

We use $s^{o(1)}$ for a positive quantity bounded above by
$C_\varepsilon s^{-\varepsilon}$ and below by
$c_\varepsilon s^\varepsilon$ for every $\varepsilon>0$.
Here and below the estimates hold with multiplicities.
Write $P=P_{\rm inv}$ for the primitive of Section~\ref{productscalar}
and put
\[
           V_{\rm inv}=\left(\prod_i d_i\right)^{1/m}e^{-P/m}.
\]
It will suffice to control this geometric mean. The individual
depths may have different orders.

\begin{proposition}\label{br:phase}
Suppose that, uniformly on a transverse chart,
\begin{equation}\label{br:mean}
                 \log(V_{\rm inv}/y)=o(\log(1/y)).
\end{equation}
On smaller charts one has, for some $\lambda>0$,
\begin{equation}\label{br:ray}
 \frac{d_i}y\big(\dist(k_i,[0,\infty))+
                         |L_i-k_iN_D(x_i)|\big)\le C y^\lambda .
\end{equation}
If \eqref{br:mean} holds only along a sequence of points in a
smaller chart with $y\to0$, then \eqref{br:ray} holds along
that sequence with a fixed positive exponent.

In particular, on compact subsets of charts where the trace of $M$
is positive, without any further hypothesis,
\[
 L_i=k_i(N_D(x_i)+O(s^\lambda)),\quad
 d_i|k_i|/s=s^{o(1)},\qquad |k_i/|k_i|-1|\le C s^\lambda .
\]
\end{proposition}

The adjoint test will use $d_i$ itself. The geometric mean of two
positive functions in this test gives a negative square. To use
it we first count the scales on which the logarithmic derivatives
of the depths, after subtraction of the forms $A_i$, can differ
appreciably from $\dd\log y$.

Whenever $L_i/k_i=N_D(x_i)+O(y^\gamma)$, differentiation of
$N_DE_D=1$ and the conormal formula from the proof of
\eqref{scalarerrors} give
\begin{equation}\label{logerrs}
 \bar\partial\log k_i=-A_i^{0,1}
       +O\big(\sigma(x_i')+y^\gamma|x_i'|
                         +|\bar\partial L_i|/|k_i|\big).
\end{equation}
We use this identity locally where $k_i\ne0$, with
$u_i=\log|k_i|$ and $\theta_i=\arg k_i$. In real notation
\eqref{logerrs} and \eqref{onebranch} read
\begin{equation}\label{nd:dp:system}
 \nabla u_i+A_i=-J\nabla\theta_i+E_i,\qquad
 L_{-,A_i}d_i\le d_i\omega_i,\quad \omega_i\ge0,
\end{equation}
where $|E_i|$ is bounded by twice the modulus of the error
in \eqref{logerrs}. The notation $E_i$ in this equation refers
to a real vector field on the parameter disc.

\subsection{An estimate summed over the scales}

Put
\[
 R_1=\nabla\log y,\qquad b_i=\nabla\log d_i-A_i,\qquad
 W=\log(V_{\rm inv}/y)+C_0,\qquad S=\sum_i|b_i-R_1|^2 .
\]
The gradient is in the flattened line coordinate.
By the comparison in Proposition~\ref{targetreflection}
we may take $C_0$ so that $W\ge0$. By \eqref{scalarprimitive},
$m\nabla W=\sum_i(b_i-R_1)+Z$ with $\dv Z=0$.
Thus \eqref{onebranch} gives weakly
\begin{equation}\label{br:sum}
 \Delta(yW)\le -y S/m+y\omega,\qquad
 \omega=\frac1m\Big(\sum_i\omega_i+2|Z|/y\Big),\qquad
 \omega_i=Cd_i(|x_i'|^2+|\nabla\log d_i|^2).
\end{equation}
Indeed $\dv b_i\le-|b_i|^2+\omega_i$ and
$\dv R_1=-|R_1|^2$. The density $\omega$ has local mass
bound $Cy^\beta$ in \eqref{nd:dp:mass}, for some $\beta>0$,
by \eqref{scalarmorrey} and \eqref{scalarZ}. Also on each disc of
radius $l/32$ at height $l$,
\begin{equation}\label{br:energy}
 \int\sum_i\big(|A_i|^2+|b_i|^2+|\nabla\log d_i|^2+
                                      |\dv b_i|\big)\,\dd A\le C .
\end{equation}
For $A_i$ use \eqref{scalarmorrey}. For $b_i$ test the divergence
inequality against a squared cutoff in the doubled disc and use
Cauchy--Schwarz. This bounds also the integral of $|\dv b_i|$
since its positive part is at most $\omega_i$ and the signed
integral with the cutoff is bounded by the gradient estimate.

Fix $z_0=x_0+ir$ near the lower edge and put
$R=|z-\bar z_0|$. For each fixed $\tau>0$ and small fixed
$R_*>0$ we have
\begin{equation}\label{br:count}
 \int_{\{8r<R<R_*,\ y\ge\tau R\}} S\,\dd A
                        \le C_\tau(1+W(z_0)).
\end{equation}
Take a half-disc about $x_0$ of fixed radius $B$ in the larger
chart, with $R_*$ sufficiently small compared with $B$.
Its positive Green function $G(z_0,z)$ for $-\Delta$ is bounded
above by the half-plane kernel
\[
 G_0=\frac1{4\pi}\log\left(1+\frac{4ry}{|z-z_0|^2}\right).
\]
On the semicircle $G_0\le C ry/B^2$. Comparison with the harmonic
function $C ry/B^2$ gives $G\ge c ry/R^2$ for $8r<R<R_*$.
By \eqref{br:sum} and $W\ge0$,
\[
 \frac1m\int G\,y S\,\dd A\le r W(z_0)+\int G_0\,y\omega\,\dd A.
\]
One may first use smooth interior exhaustions and then monotone
convergence. The potentials on compact subsets are continuous
by the local power coordinates and the estimates for $Z$.
The last integral is $O(r)$. Indeed on $B(z_0,r/2)$ use the
local mass bound with the logarithmic kernel. Elsewhere
$G_0\le C ry/R^2$. In a dyadic shell $R\asymp u$ the portion
at dyadic height $l\lesssim u$ is covered by $O(u/l)$ discs
of radius comparable to $l$, so its cost is at most
$Cr(l/u)l^\beta$. Summation and the lower bound for $G$ give
\eqref{br:count}. Under \eqref{br:mean} the right hand side is
$o(\log(1/r))$. This is the only use of \eqref{br:mean} in the
proof of \eqref{br:ray}, so it suffices to assume it at the
centres $z_0$ under consideration.

\subsection{The angular function}

Let $1/2<q<3/5$, to be fixed later. There is a smooth periodic
function $g$ of period $2\pi$ with
\[
       g(\theta)\asymp1-\cos\theta,\qquad g''+q^2g\ge c_q>0 .
\]
Indeed take $1/2<a_0<q$ and extend
$\cos(a_0(\pi-\theta))-\cos(a_0\pi)$ periodically from $[0,2\pi]$.
Its second derivative plus $q^2$ times the function is at least
$-a_0^2\cos(a_0\pi)>0$ away from the endpoints and there is a
positive point mass at each multiple of $2\pi$. Convolve with a
sufficiently narrow even nonnegative smooth mollifier and subtract
the value at zero. The strict lower bound persists. In a fixed
small neighbourhood of zero the second derivative is strictly
positive, and away from this neighbourhood positivity follows
by uniform approximation.

Use $\theta_i=\arg k_i$, $h_i=|k_i|^q g(\theta_i)$,
$D_i=d_i^q y^{1-q}$ and $L_\pm=L_{\pm,qA_i}$ on each sheet.
Put $h_i=0$ where $k_i=0$. The disc estimates in the proof of
\eqref{scalarK} give
\begin{equation}\label{br:rows}
 \frac{d_i}y(|L_i|+|k_i|)\le C_\epsilon y^{-\epsilon},\qquad
 \frac{d_i}y|L_i-k_iN_D(x_i)|\le C y^\gamma
\end{equation}
for every $\epsilon>0$ and some fixed $\gamma>0$, since
$d_i\le Cs^{1/A}$. Set $Y_i=(y/d_i)^q y^\delta$ with
$0<\delta<\gamma/4$. Wherever $h_i\ge Y_i$ we have
\[
 d_i|k_i|/y\ge c_q y^{\delta/q},\qquad
                L_i/k_i=N_D(x_i)+O_q(y^{\gamma/2}).
\]
Here $|\bar\partial L_i|/|k_i|\le C_q y$, by the Taylor order
of the extension and Cauchy's estimate. Thus \eqref{logerrs}
gives the first equation of \eqref{nd:dp:system} on this region,
and $\sum_i({\bf1}_{\{h_i\ge Y_i\}}|E_i|^2+
|\operatorname{curl}A_i|+\omega_i)$ has local mass bound
$C_q y^\beta$, decreasing $\beta$ independently of $q,\delta$
by \eqref{scalarmorrey} and \eqref{scalardalpha}.
Fix $\delta$ also smaller than $\beta/4$.
Suppress the subscript $i$ for a moment. By \eqref{nd:dp:system}
we have $\Delta u+\dv A=\dv E$ and
$\Delta\theta=-\operatorname{curl}A+\operatorname{curl}E$. Hence
\[
\begin{split}
 e^{-qu}L_+h={}&qg\,\dv E+g'\operatorname{curl} E+
         (q^2g+g'')|\nabla\theta|^2\\
   &+O_q(|\operatorname{curl}A|+|E|^2+|E|\,|\nabla\theta|).
\end{split}
\]
Move the derivatives of $E$ into a divergence, using
$|\nabla u|\le |A|+|\nabla\theta|+|E|$. The positive coefficient
of the square absorbs the mixed terms with $\nabla\theta$, giving
\[
 L_+ h_i\ge\dv B_i-f_i,\quad
 B_i=|k_i|^q(qg I-g'J)E_i,\quad
 f_i=C_q|k_i|^q\big(|\operatorname{curl} A_i|+
                                  |E_i|^2+|A_i|\,|E_i|\big).
\]

Let $\psi$ be smooth and convex, zero for $t\le1$, with
$\psi'=1$ for $t\ge2$. Put
$t_i=h_i/Y_i$ and $H_i=Y_i\psi(t_i)$. Thus $0\le H_i\le h_i
\le H_i+2Y_i$. The chain rule for the homogeneous function
$Y\psi(h/Y)$ gives the additional term
$\psi''(t)|\nabla h-t\nabla Y|^2/Y$. This absorbs the term
$-\psi''(t)B\cdot(\nabla h-t\nabla Y)/Y$ arising when we move
$\psi'$ under the divergence, at a cost of $C|B|^2/Y$ where
$t>1$. Since $|\psi-t\psi'|\le2$, we obtain
\begin{equation}\label{br:kato}
 \begin{split}
 L_+ H_i&\ge\dv B_i^*-f_i^*,\qquad B_i^*=\psi'(t_i)B_i,\\
 f_i^*&={\bf1}_{\{t_i>1\}}(f_i+C|B_i|^2/Y_i)
          +C Y_i(y^{-2}+|b_i|^2+|\dv b_i|).
 \end{split}
\end{equation}
Indeed $\nabla\log Y_i+qA_i=(q+\delta)R_1-qb_i$, so
the last term bounds $2|L_+Y_i|$. The fields from the
untruncated inequality are used only where $t_i>1$.
On compact subsets the functions are smooth on the normalization,
with $H_i$ identically zero near every zero of $k_i$. The weak
inequalities extend across ramification points by cutting out
small discs with logarithmic cutoffs of Dirichlet integral tending
to zero and using local finite energy.
On any disc of radius $l/32$ at height $l$,
\begin{equation}\label{br:cost}
 \int\sum_i\Big(l^{-2q}d_i^{2q}|B_i^*|^2+
          l^{-q}d_i^q(f_i^*+H_i\omega_i)\Big)\,\dd A
                                     \le C_q l^{2\eta}
\end{equation}
with $0<\eta<1/4$ independent of $q$. Indeed use
\eqref{br:rows} for $d_i|k_i|$, and \eqref{br:energy}
and Cauchy--Schwarz for the mixed term, which costs
$O_{q,\epsilon}(l^{\beta/2-\epsilon})$.
The term with $|B_i|^2/Y_i$ costs
$O_{q,\epsilon}(l^{\beta-\delta-\epsilon})$.
The last term in $f_i^*$ costs $O(l^\delta)$ by
\eqref{br:energy}.

\subsection{The adjoint function}

Choose a sufficiently small fixed $\epsilon>0$ with
$\epsilon<\eta/4$ and put
\[
           a=1-\epsilon,\qquad q=1/2+\epsilon/4 .
\]
In particular
\begin{equation}\label{br:exponents}
 q+a(1-q)+\eta>1,\qquad (a+6\epsilon)(1-q)>q .
\end{equation}
We will use
\[
 \Pi=\left(\frac{ry}{R^2}\right)^a
       \exp\left(-6\epsilon\int_0^{\log(R/r)}\xi(v)\,\dd v\right)
\]
with a smooth $0\le\xi\le1$ and $|\xi'|\le C$, where $C$ is
absolute. We take $\xi=0$ near $\log(R/r)=0$.
In the following estimates $\xi,\xi'$ are evaluated at
$\log(R/r)$. For $U_1=\nabla\log\Pi$ one has
\[
 U_1=aR_1-(2a+6\epsilon\xi)\nabla\log R,\qquad
 |U_1|\le C/y,\qquad
 \frac{\Delta\Pi}{\Pi}\le
       -\frac{a\epsilon}{y^2}
       +\frac{C\epsilon}{R^2}{\bf1}_{\{\xi\ne0\}} .
\]
Indeed $\Delta\log R=0$ and
$R_1\cdot\nabla\log R=(y+r)/(yR^2)\ge0$, so the mixed
term of $-6\epsilon\xi\nabla\log R$ with $a R_1$ is nonpositive.
Its product with $-2a\nabla\log R$ contributes
$24a\epsilon\xi/R^2$ to the square, covered by the error above.
The unmodified factor has Laplacian divided by itself at most
$-a(1-a)/y^2$, since $|\nabla\log(y/R^2)|^2
=y^{-2}-4r/(yR^2)\le y^{-2}$.
Choose a fixed small $\tau>0$ so that for $y<\tau R$ the
last positive term costs at most $a\epsilon/(2y^2)$.
On $y\ge\tau R$, for $\epsilon$ sufficiently small,
\[
                 |R_1-U_1|\ge 3/(2R).
\]

Partition the range of $\log(R/r)$ on the chart into intervals
of length $\log2$ starting at zero, allowing a shorter last
interval. Retain the intervals whose shells
are contained in $8r<R<R_*$ and satisfy
\[
           \int_{\text{shell}\,\cap\,\{y\ge\tau R\}} S\,\dd A
                             \le \rho .
\]
Here $\rho>0$ will be fixed small. By \eqref{br:count} the
number of discarded intervals, including the bounded number
of end intervals, is at most $C_{\tau,\rho}(1+W(z_0))$.
Thus all but $o(\log(1/r))$ intervals are retained when
\eqref{br:mean} holds at the centres. One can choose $\xi$ supported on
the retained intervals and equal to one except within a fixed
distance of the discarded intervals. For example convolve
the indicator of the union of intervals with both neighbours
retained, themselves also retained, with a fixed smooth
nonnegative mollifier of radius $(\log2)/4$ and integral one.
Thus uniformly for $R$ in the chart,
\begin{equation}\label{br:gain}
 \Pi\le r^{-o(1)}
       \left(\frac yR\right)^a\left(\frac rR\right)^{a+6\epsilon}.
\end{equation}

The possible loss in the core of the retained shells is bounded
by the following density on the base, extended by zero elsewhere,
\[
 \mu=\frac{C_1\epsilon}{R^2}
      {\bf1}_{\{\xi\ne0,\ y\ge\tau R,\ S>1/(4R^2)\}} ,
\]
where $C_1$ is a fixed sufficiently large constant. Its mass
on $B(z,cy)$, $c$ small and fixed, is $O(\epsilon\rho)$
since that disc meets a bounded number of shells.
There $\mu\le C\epsilon/y^2$. Fix a small constant $\lambda>0$
and a smooth cutoff $0\le\chi\le1$ supported in $[0,1)$, equal
to one near zero. Put
\[
 \nu(z)=\frac{1}{2\pi}\int
 \chi\left(\frac{|z-w|}{\lambda\im w}\right)
 \log\frac{\lambda\im w}{|z-w|}\,\mu(w)\,\dd A(w).
\]
On the support of a derivative of the cutoff, $|z-w|\asymp y$
and the differentiated kernel of order two is $O(y^{-2})$.
The pole contributes $\mu$ to $-\Delta\nu$. Thus
\[
  0\le\nu\le C\epsilon\sqrt\rho,\qquad
  y|\nabla\nu|\le C\epsilon\sqrt\rho,\qquad
       -\Delta\nu\ge\mu-C\epsilon\rho/y^2.
\]
For the first two bounds the kernels are dominated by
$Cy/|z-w|$ after multiplying the derivative by $y$.
Split at distance $y\sqrt\rho$ and use the pointwise bound
inside and the mass bound outside.

Put $Q=\Pi(1+\nu)$, $G_i=d_i^q Q^{1-q}$. We claim that
\begin{equation}\label{br:adj}
            \frac{L_-G_i}{G_i}\le q\omega_i-c\epsilon/y^2 .
\end{equation}
In fact the exact quotient is
\[
 q\,\frac{L_{-,A_i}d_i}{d_i}
       +(1-q)\frac{\Delta Q}{Q}
       -q(1-q)|b_i-\nabla\log Q|^2 .
\]
For $\rho$ sufficiently small the quotient $\Delta Q/Q$
is at most $\Delta\Pi/\Pi-\mu/2+a\epsilon/(4y^2)$.
When $\xi=0$ or $y<\tau R$ this suffices. In the remaining
region the same conclusion follows from the term $-\mu/2$
if $S>1/(4R^2)$, choosing $C_1$ large before fixing $\rho$.
Otherwise $|b_i-R_1|\le1/(2R)$, whence
$|b_i-\nabla\log Q|\ge 1/(2R)$ by the bound on $\nabla\nu$.
The negative square absorbs $C\epsilon/R^2$ if $\epsilon$
was chosen small enough. This proves \eqref{br:adj}.
The choices are made in the order $\tau,\epsilon,\rho$,
all independent of $r$ and the line.

For the lower edge set $p_i=r^{-2}D_i$ and
$\phi_i=p_iG_i/(p_i+G_i)$. Since $L_-p_i\le q\omega_i p_i$,
the concavity and homogeneity of $(u,v)\mapsto uv/(u+v)$ give
\begin{equation}\label{br:test}
 -L_-\phi_i\ge c r^{-2}d_i^q{\bf1}_{B(z_0,r/4)}
                                      -q\omega_i\phi_i .
\end{equation}
Here $Q\asymp1$ and $p_i/G_i\ge c$ on the central disc.
The potential has locally bounded Laplacian and the other
functions have locally finite energy on the normalization. We have
\[
 \phi_i\le r^{-2}D_i,\qquad
 \phi_i\le C d_i^q\Pi^{1-q},\qquad
 |\nabla\log\phi_i|\le C(y^{-1}+|\nabla\log d_i|).
\]
Thus $\sum_i|\nabla\log\phi_i|^2$ has bounded integral on
each disc in \eqref{br:energy}. On such a disc $\Pi$ is
comparable to its central value.

\subsection{Testing and summation}

On almost every line, along a sequence $\kappa\downarrow0$,
on a fixed smaller horizontal interval,
\begin{equation}\label{nd:dp:bottom}
 \int_{\kappa<y<2\kappa}\sum_i
       (H_i D_i/y)^2\,\frac{dA}{\kappa}\longrightarrow0 .
\end{equation}
Indeed $H_iD_i/y$ is bounded above by
$(d_i|k_i|/y)^q g(\theta_i)$, which tends to zero in measure
over the layers and line parameters by Proposition~\ref{normalmean}.
Its square is uniformly integrable since $2q<2$. Take
summable layer integrals and apply Fubini to obtain the sequence,
which may depend on the line.

Take a smooth cutoff supported away from the top and the vertical
sides, equal to one on a smaller rectangle containing
$B(z_0,r/4)$. Multiply it by a cutoff increasing from zero to one
on $\kappa<y<2\kappa$ and denote the product by $\zeta$.
Test \eqref{br:kato} against $\zeta\phi_i$ and \eqref{br:test}
against $\zeta H_i$. With subscripts omitted and summation over
the sheets understood, we obtain
\begin{equation}\label{nd:dp:testing}
\begin{split}
 cr^{-2}\int_{B(z_0,r/4)} d^qH
 &\le \int (f^*+qH\omega)\zeta\phi+\int |B^*|\,|\nabla(\zeta\phi)|\\
 &\quad +\int H\big(\phi|\Delta\zeta|
                  +2|\nabla\zeta|(|\nabla\phi|+q|A|\phi)\big).
\end{split}
\end{equation}
Both tests follow by bounded nonnegative approximation in the
local energy space. Since $\phi\le r^{-2}D$, the contribution
of the lower transition to the last integral is at most
\[
 C_r\int_{\kappa<y<2\kappa}\frac{HD}{y}
  \big(1+\kappa|\nabla\log\phi|+\kappa|A|\big)\,\frac{dA}{\kappa}.
\]
The second factor has bounded mean square by \eqref{br:energy},
using $O(1/\kappa)$ discs at height comparable to $\kappa$.
Thus this term tends to zero by \eqref{nd:dp:bottom}.
On a covering disc of radius $l/64$ at height $l$, centred at
$z$, the first two integrals cost at most
$C\Pi(z)^{1-q}l^{q+\eta}$ by \eqref{br:cost}, using
Cauchy--Schwarz for the product of $d_i^q|B_i^*|$ with
$|\nabla\log\phi_i|+C/l$. The fixed transition costs at most
$C_{\epsilon'}\Pi(z)^{1-q}l^{q+1-\epsilon'}$ for any
$\epsilon'>0$ by \eqref{br:rows} and \eqref{br:energy}.

For $R\asymp u$, $y\asymp l$ the number of discs is $O(u/l)$.
By \eqref{br:gain} their total cost is bounded by
\[
 C r^{-o(1)}\frac ul\left(\frac lu\right)^{a(1-q)}
        \left(\frac ru\right)^{(a+6\epsilon)(1-q)}l^{q+\eta}.
\]
Summing first over dyadic $l\lesssim u$ gives
$C r^{-o(1)}(r/u)^{(a+6\epsilon)(1-q)}u^{q+\eta}$.
Summing now over $u\gtrsim r$ gives $O(r^{q+\eta_1})$
for some $\eta_1>0$, by \eqref{br:exponents}. Since
$d_i^q Y_i=y^{q+\delta}$, we obtain, decreasing $\eta_1$,
\begin{equation}\label{br:average}
 r^{-2}\int_{B(z_0,r/4)}
       \sum_i(d_i|k_i|/y)^q g(\theta_i)\,\dd A
                                      \le C r^{\eta_1}.
\end{equation}

\subsection{Separation by the depths and passage to the centre}

The following observation applies also to the bidiscs of
Section~\ref{new:transport}. It is independent
of \eqref{br:mean}.

\begin{lemma}\label{br:ranks}
Let $w$ be a holomorphic map of a fixed disc or bidisc into
$G$ with $s(w)\asymp r$ throughout. On every fixed smaller
concentric disc or bidisc the increasingly ordered depths
$d_{(1)},\ldots,d_{(m)}$ of its inverse tuple satisfy
\[
    \operatorname{osc}\log d_{(k)}
               \le C\log\log(e^2/r),\qquad 1\le k\le m .
\]
The constants are uniform for fixed comparison constants.
\end{lemma}
\begin{proof}
Use $a_D\asymp d^\gamma$ of Section~\ref{tracesection} and put
\[
    W_k=\min_{|I|=k}\sum_{i\in I}a_D(x_i).
\]
Then $W_k\asymp d_{(k)}^\gamma$. The minimum is superharmonic
on each coordinate disc, first on the ordinary charts and
then by continuity at the isolated exceptional parameters.
As usual we keep the fixed multiplicities on discs of
critical values. By \eqref{match} and the $C^\gamma$ bound
for $a_D$, it has a uniform $C^{\gamma/m}$ bound on slightly
smaller discs. Moreover $W_k\ge c r^{\gamma/b}$ by
\eqref{tracepowers}.

Fix a point $z$ of a smaller coordinate disc and a fixed radius
$R_0>0$ such that the preceding estimates hold on $B(z,2R_0)$.
For a fixed sufficiently large $B$ we have $W_k\ge W_k(z)/2$
on $B(z,r^B)$. On $r^B<|u-z|<R_0$ compare with
\[
    \frac{W_k(z)}2\,
      \frac{\log(R_0/|u-z|)}{\log(R_0/r^B)} .
\]
It follows that $W_k(u)\ge c W_k(z)/\log(e/r)$ whenever
$|u-z|\le R_0/2$. Joining any two points in the smaller
polydisc by a bounded number of such steps proves the lemma.
\end{proof}

Rescale about $z_0$ in units of $r$. On the disc of radius $1/3$
the oscillation of each ordered value of $\log d_i$ is thus
$o(\log(1/r))$.
Split the ranks at the centre at gaps larger than four times
a common oscillation bound, increased to at least one.
Different groups cannot meet,
so each is a holomorphic subtuple. Within each group there
is a constant $d_*>0$ with $d_i/d_*=r^{o(1)}$, for instance
one depth at the centre. The joint tuple
$[x_i,(d_*/r)L_i]$ in the group satisfies \eqref{matchvary}.
Its entries are $O(r^{-o(1)})$ by \eqref{br:rows}, and the
derivatives of each fixed order of the projected coefficients
cost a fixed power of $1/r$ independent of the order. Indeed
the smooth factors from $\widetilde N_G$ have bounded derivatives,
and the symmetric holomorphic factors involving $F'(x_i)$ have
the stated bounds by \eqref{tracepowers} and Cauchy's estimates
on a slightly larger rescaled disc.

For each group the mean on the rescaled disc of radius $1/4$ of
\[
               \sum_i\dist\big((d_*/r)k_i,[0,\infty)\big)^2
\]
is $O(r^{\eta_1/2})$ by \eqref{br:average},
\eqref{br:rows} and $d_i/d_*=r^{o(1)}$. Here we use
$\dist(v,[0,\infty))^2\le2|v|^2(1-\cos\arg v)$, interpreted
as zero at $v=0$. On the concentric disc of rescaled radius
$r^{\eta_1/8}$ the mean is $O(r^{\eta_1/4})$ and the
oscillation is $O(r^{\eta_1/(8m)-o(1)})$ by \eqref{matchvary},
since evaluation on $E_D(x_i)$, distance to the ray and
squaring cost only arbitrarily small powers. Returning to the
individual depths gives a power estimate at the centre on
the lines for which \eqref{nd:dp:bottom} holds.

For a centre on any other line, approximate the line at the
same flattened height $r$ by one from this full measure family.
By interior continuity we can make the change in $W(z_0)$
less than one and the change in the maximum over the fibre of
the left hand side of \eqref{br:ray} less than $r^2$. The
constants in the estimates are uniform in the line. In particular
if \eqref{br:mean} holds along a sequence of centres, it holds
along the approximating sequence as well. This proves
\eqref{br:ray} in both cases, using also \eqref{br:rows}.

Finally, on a compact chart with positive trace we have
$c\le |M|\le C_\epsilon U s^{-\epsilon}$ by \eqref{scalarK}
and Proposition~\ref{targetreflection}, where
$U=(s/V_{\rm inv})^m\le C$. Thus \eqref{br:mean} holds there.
The bound $c\le C U\prod_i(d_i|L_i|/s)$ and \eqref{br:rows}
give $d_i|L_i|/s=s^{o(1)}$ for every $i$. The same follows
for $d_i|k_i|/s$ by the second estimate of \eqref{br:rows}.
Division in \eqref{br:ray} proves the last assertion of
Proposition~\ref{br:phase}, decreasing the exponent if necessary.
\qed

\section{The derivative estimate when the trace is positive}\label{new:transport}

We now show that positivity of the trace yields an interior
estimate in any one prescribed direction. This step works in arbitrary dimension and degree.
The depths of two points in the same fibre may be of different
orders. We therefore compare the derivatives on each sheet with
its own conormal derivative.

\begin{proposition}\label{geo:pos}
Suppose $\partial G$ admits a covering by transverse charts in
each of which the boundary value of the scalar $M$ of
Proposition~\ref{targetreflection} is strictly positive.
For each fixed unit column $\xi\in\C^n$ there are $\sigma>0$
and $C_\xi<\infty$ such that
\begin{equation}\label{column:one}
    \delta_D(x)|F'(x)\xi|\le C_\xi\delta_G(F(x))^\sigma,
                                 \qquad x\in D.
\end{equation}
\end{proposition}

Choose finitely many smaller charts still covering $\partial G$,
each with closure in a larger one where the trace is positive.
All estimates below will hold with room to enlarge the smaller
charts. Put $s=\delta_G(w)$, $d_i=\delta_D(x_i(w))$ and
$Y_i=F'(x_i(w))$. We use the Hilbert--Schmidt norm for matrices.
In each chart take unitary coordinates with the transverse lines
parallel to the last axis. Write
\[
  \widetilde N_G=c\,a,\qquad a e_n=1,\qquad |c|\ge c_0>0,\qquad
  k_i=\widetilde N_G Y_i E_D(x_i),\qquad l_i=k_i/c.
\]
Here $e_1,\ldots,e_n$ are the coordinate vectors and
$E_D=4N_D^*$. The smooth row $\widetilde N_G$ is the extension
used to construct $M$. In particular $\partial_{\bar w_n}a$
vanishes to order at least two on $\partial G$.

By Proposition~\ref{br:phase}, for $s$ sufficiently small the
$k_i$ never vanish and, uniformly in the chosen charts,
\begin{equation}\label{geo:normalized}
 \begin{gathered}
  aY_i=l_i\big(N_D(x_i)+O(s^\lambda)\big),\qquad
  \left|k_i/|k_i|-1\right|\le C s^\lambda,\\
                 d_i|k_i|/s=s^{o(1)}
 \end{gathered}
\end{equation}
for some $\lambda>0$. The last assertion means that both the
quotient and its reciprocal are $O_\eta(s^{-\eta})$ for each
$\eta>0$. The proof will use only \eqref{geo:normalized} from
the positivity assumption. We may decrease positive exponents
when necessary.

\begin{lemma}\label{new:normalized}
The values of $|k_i|$ for the same entry in two intersecting charts
are uniformly comparable. There is a $\kappa>0$ such that for every
holomorphic disc $\gamma:\D\to G$ in a smaller chart with
$|\gamma'|\le1$ and $t/2\le s\circ\gamma\le 2t$,
\begin{equation}\label{new:quotient}
 (1-|\zeta|)\,\big|(\bar\partial_\zeta(a\circ\gamma))
             Y_i(\gamma(\zeta))\big|\le C t^\kappa |k_i(\gamma(\zeta))|.
\end{equation}
\end{lemma}

\subsection{Translation in the transverse direction}

On the target put $\rho=-s$, $N=\partial\rho$ and $E=4N^*$.
At a boundary point the Levi form on the complex
tangent space is positive semidefinite. We use its matrix in the
smooth frame $e_j-(N_j/N_n)e_n$, $1\le j<n$, and denote the resulting
matrix by $H$. For a real smooth tangent derivative $D_0$ of
bounded length, in a fixed chart,
\begin{equation}\label{nd:Glaeser}
 |(D_0 H)(v,u)|\le C\big(|v|\sqrt{H(u,u)}
                              +|u|\sqrt{H(v,v)}\big).
\end{equation}
For diagonal entries apply the elementary gradient bound for a
nonnegative $C^2$ function to $H(v,v)$ with constant coefficients
$v$. For unit $u,v$ polarize using $v\pm u,v\pm iu$, and rescale.

We begin with two consequences of the distance estimates.
If a holomorphic map of a fixed disc takes values in $G$ at
depth at most $p$, its velocity $X$ on smaller discs satisfies
\[
 |N(q)X|+\cL_\rho(q;T_X,T_X)\le C_\eta p^{1-\eta}
                 \qquad(\eta>0),
\]
where $q$ is any boundary point within $O(p)$ of the image
point and $T_X$ denotes tangential projection along a uniformly
transverse direction at $q$. Indeed all derivatives of fixed
order of the composed distance are bounded on smaller discs
by Cauchy's estimates and smoothness. Interpolation as in
Section~\ref{tracesection} bounds its first and mixed second
derivatives by $C_\eta p^{1-\eta}$. They give the conormal
component and the Levi form, respectively. Moving to $q$
and projecting changes the bounds by at most $O_\eta(p^{1-\eta})$.

The same estimates hold for $X=d_iY_i(w)\xi$, $|\xi|\le 3$,
when $s(w)\asymp p$. In fact $|X|\le C$ by Cauchy's estimate.
For a small fixed $c'>0$ use the disc
$\zeta\mapsto F(x_i+c'd_i\zeta\xi)$. Its depth on a smaller
disc is at most $Cp\log^B(e/p)$ by \eqref{onedepth}, and the
logarithmic factor is absorbed by first decreasing $\eta$.

On an overlap compare the two extensions $R_1,R_2$ of the
conormal in the same ambient coordinates. Write $R_1-R_2=\rho B$
with $B$ a smooth row. At the nearest boundary point $q$ choose
vectors $v_1,v_2$ parallel to the respective line directions
with $N(q)v_j=1$. They are uniformly bounded. With
$\bar\partial_v$ denoting differentiation in the conjugate
direction, $\bar\partial_{v_j}R_j(q)=0$. Thus
\[
 B(q)=\bar\partial_{v_1}(R_1-R_2)(q)
      =-\bar\partial_{v_1-v_2}N(q),
\]
since $v_1-v_2$ is complex tangential. For $X=d_i Y_i(w)\xi$
the preceding estimates and Levi Cauchy--Schwarz give
$|B(q)X|\le C_\eta s^{1/2-\eta}$. It follows that
$|(R_1-R_2)(w)X|\le C_\eta s^{3/2-\eta}$. Take $\xi=E_D(x_i)$
and use \eqref{geo:normalized}. The ratio of the two values
of $k_i$ tends to one uniformly.

Fix a point of the parameter disc of $\gamma$ and rescale about
it in units of one fourth of its distance to the circle.
Denote the new disc again by $\gamma$, with parameter $z$.
Choose a fixed inward unit vector $e$ parallel to the last
complex axis, uniformly transverse on the chart. Consider
the bidiscs
\[
 w=\gamma(z)+(b+p u)e,\qquad p=t+b,\qquad 0\le b\le t^{1/4},
\]
where $u$ varies in a disc of fixed sufficiently small radius.
Then $s(w)\asymp p$. Take $q$ on $\partial G$ on the same
transverse line as $\gamma(z)$, with $|q-\gamma(z)|\le Ct$.
For $X=d_iY_i(w)\xi$ and $Y=\gamma'(z)$ the preceding estimates
give
\[
 H(X',X')\le C_\eta p^{1-\eta},\qquad
 H(Y',Y')\le C_\eta t^{1-\eta}
\]
at $q$, where primes on vectors denote their first $n-1$
coordinates. In the expression $(\bar\partial_Y a)(q)X$ we
may subtract $(N(q)Y/N_n(q))e_n$ from $Y$ and the analogous
multiple of $e_n$ from $X$, since $\partial_{\bar w_n}a(q)=0$
and $a e_n=1$. Differentiation of $a=N/N_n$ in the conjugate
tangential direction gives
\[
               (\bar\partial_Y a)(q)X=H(X',Y')/N_n(q).
\]
Hold $X,Y$ fixed and differentiate along the intersection of
the transverse line with $\partial G$. By \eqref{nd:Glaeser}
the derivative is $O_\eta(p^{1/2-\eta})$. The same bound holds
in the perpendicular direction in that line, since
$\partial_{\bar w_n}\bar\partial_Y a=\bar\partial_Y\partial_{\bar w_n}a$
vanishes at $q$. Taylor's formula with remainder $O(p^2)$
and Levi Cauchy--Schwarz now give
\[
 |(\bar\partial_z a(w))X|\le C_\eta p^{-\eta}
                             \big(\sqrt{pt}+p^{3/2}\big).
\]
Here $t\ge c p^4$, so small power losses in $t$ can be absorbed
in $p^{-\eta}$. Dividing by $d_i|k_i|$ gives
\begin{equation}\label{new:pre}
  \frac{|(\bar\partial_z a(w))F'(x_i)|}{|k_i|}
 \le C_\eta p^{-\eta}\big((t/p)^{1/2}+p^{1/2}\big).
\end{equation}

At $b=t^{1/4}$ the right side is bounded by a positive power
of $t$. We next compare the quotients along the segment down to $b=0$.

\subsection{Estimates for the unordered tuples}

Use the columns $V_0=E_D$, $V_j=E_D+e_j$ with the coordinate
vectors $e_j$. For each $V$ put
\[
 \begin{gathered}
 S_i=aF'(x_i),\qquad Q_i=(\bar\partial_z a)F'(x_i),\\
 r_i=S_i V,\qquad n_i=N_D(x_i)V,\qquad B_i=Q_i V/r_i .
 \end{gathered}
\]
Since $|N_D|=1/2$ and $N_D E_D=1$, we have $|n_i|\ge1/2$
and $|r_i|\asymp |k_i|$ by \eqref{geo:normalized}. Write
$v=(z,u)$ and $\mathcal T(v)=[B_i(v)]$. On smaller bidiscs
we shall use
\begin{equation}\label{nd:matchB}
 d_{\Sym}(\mathcal T(v),\mathcal T(v'))
       \le C_\epsilon p^{-\epsilon}|v-v'|^\beta
       \qquad(\epsilon>0)
\end{equation}
for a fixed $\beta>0$.

To see this, apply Lemma~\ref{br:ranks} on a slightly larger
bidisc. The oscillation of each ordered value of $\log d_i$
is bounded by $L=C\log\log(e^2/p)+1$. At the centre separate
the ranks at successive gaps larger than $4L$. Different groups
remain separated by the depths throughout this bidisc.
Consequently each group is a holomorphic tuple, since the
symmetric functions of the entries in a separated group are
holomorphic, including across collisions. Within a group let
$d_*$ be one of its central depths and set $K_*=p/d_*$.
Then $|\log(d_i/d_*)|\le 4mL$, so
\[
 d_i/d_*=p^{o(1)},\qquad |k_i|/K_*=p^{o(1)} .
\]
By \eqref{geo:normalized} and \eqref{new:pre} the joint tuple
$[x_i,S_i/K_*,Q_i/K_*]$ in this group has entries
$O_\eta(p^{-\eta})$ for every $\eta>0$, as does $K_*/|r_i|$.
Each coefficient of the characteristic polynomial of any unit
linear projection of the tuple is a finite sum of smooth factors
times holomorphic symmetric expressions in $x_i,Y_i$ divided by
fixed powers of $K_*$. The smooth factors have bounded derivatives
of every fixed order. The holomorphic factors, including the
constant denominators, are bounded by a fixed power of $1/p$
by \eqref{tracepowers} and Cauchy's estimate. All their derivatives
of fixed order satisfy the same power bound on smaller bidiscs.
Apply \eqref{matchvary} to this joint tuple, evaluate the columns
$V(x_i)$ and divide by $r_i/K_*$. Combining the matchings in
the groups proves \eqref{nd:matchB} with $\beta=1/m$.

\subsection{A weak identity on each separated group}

Let $I$ be a group of entries of $[B_i]$ continued over a ball
in a smaller bidisc and separated there from the other entries.
At a collision of inverse images the corresponding $B_i$ agree,
so the group includes all or none of the colliding sheets. For
each smooth test function $\varphi$ supported in the ball we claim
\begin{equation}\label{nd:weakB}
 \left|\left\langle \partial_u\sum_I B_i,\varphi\right\rangle\right|
 +\left|\left\langle \bar\partial_u\sum_I B_i,\varphi\right\rangle\right|
      \le C p^\lambda\|\varphi\|_{C^2},
\end{equation}
independently of the separation. On the bidisc use the
determinant of Section~\ref{tracesection} with $k$ the maximal
number of distinct entries there. Off its proper analytic zero
set the distinct entries are locally holomorphic with fixed
multiplicities, even when the entire bidisc maps to critical values.

On these local sheets put $A_i=x_i^*\alpha_D$ and $R_i=r_i/n_i$.
By \eqref{geo:normalized},
\[
 cR_i=k_i(1+O(p^\lambda)),\quad
 \vartheta_i=\arg(cR_i)=O(p^\lambda),\qquad
 S_i/r_i-N_D(x_i)/n_i=O(p^\lambda).
\]
Here $\vartheta_i$ is the principal argument. For $j=z,u$ we have,
after decreasing $\lambda$,
\[
 \bar\partial_j\log R_i
   =\mathbf{1}_{j=z} B_i-(A_i)_{\bar j}+e_{ij},\qquad
 \sum_i\big(\|e_{ij}\|_2+\|dA_i\|_1\big)=O(p^\lambda).
\]
Indeed, differentiation of $V$ contributes
$(S_i/r_i-N_D(x_i)/n_i)\bar\partial_j V(x_i)$.
The derivative of $N_D(x_i)$ gives the asserted main term with
error $O(\sigma(\partial_j x_i))$ by the proof of
\eqref{scalarerrors}, using the source seminorm of
Section~\ref{productscalar}. The term from $\bar\partial_u a(w)$
is bounded by $C p^2 |Y_i|/|k_i|=O_\eta(p^{1-\eta})$,
by \eqref{geo:normalized} and Cauchy's estimate.
For the integral bounds use \eqref{normallevi} on coordinate
discs in either direction. Testing the traces of $|x_i|^2$
and $H_D(x_i)$ against a cutoff and using \eqref{tracepowers}
gives
\[
 \int\sum_i |Dx_i|^2\le C,\qquad
 \int\sum_i\sigma_D(Dx_i)^2\le C(\sup d_i)\log(e/p)
                                   \le C p^\tau\log(e/p)
\]
for some $\tau>0$. The supremum is over all entries on a larger
bidisc and the squared seminorm is summed over the coordinate
directions. The $L^1$ estimate for $dA_i$ follows from
\eqref{scalardalpha} by Cauchy--Schwarz.

Since $A_i$ is real,
$\partial_u\log R_i=-(A_i)_u+\cl{e_{iu}}
             +2i\partial_u(\vartheta_i-\arg c)$.
Commuting the derivatives in $\log R_i$ gives
\begin{align*}
 \partial_u B_i&=(dA_i)_{u\bar z}
    +2i\partial_u\bar\partial_z(\vartheta_i-\arg c)
    +\bar\partial_z\cl{e_{iu}}-\partial_u e_{iz},\\
 \bar\partial_u B_i&=(dA_i)_{\bar u\bar z}
    +\bar\partial_z e_{iu}-\bar\partial_u e_{iz}.
\end{align*}
As $\partial_u\bar\partial_z\arg c=O(p)$, summation over $I$
gives \eqref{nd:weakB}.

These identities hold distributionally after summation.
At fixed $p$ the first differentials are locally square integrable
by the inverse energy estimate and interior bounds on $F',F''$.
Use the logarithmic cutoffs of Section~\ref{comparison} for the
analytic exceptional set in the parameter bidisc. In testing
the exterior derivative of a summed one-form $A$, the cutoff
error is bounded by $C\|A\|_2\|\nabla\chi_k\|_2=o(1)$.
This applies to $A_i$ and $d\log R_i$ after summation.
For the bounded single-valued arguments $\vartheta_i$ take one
weak derivative in this way, then the second distributionally.

\subsection{From sums to entries}

On a smaller bidisc we claim that for some $\lambda'>0$
\begin{equation}\label{nd:transportlocal}
 d_{\Sym}\big([B_i(z,u)],[B_i(z,u')]\big)\le C p^{\lambda'} .
\end{equation}
Project the entries onto a real line in any direction. Let $H_k$
be the sum of the $k$ largest projections, $H_0=0$. The gap
between the $k$th and $(k+1)$st is
$g_k=2H_k-H_{k-1}-H_{k+1}$ for $1\le k<m$.

Take $h=p^d$, $\epsilon=h^{\beta/2}$, where $0<d<\lambda/12$
and $\beta\le1$. By \eqref{nd:matchB} the matching error on
balls of radius $h$ is $o(\epsilon)$. Hence convolution of $H_k$
with a smooth normalized bump of radius $h$ changes it by
$o(\epsilon)$. Wherever $g_k>\epsilon$, the $k$ largest entries
form a separated group throughout this ball. By \eqref{nd:weakB}
both real vertical derivatives of the convolution are
$O(p^\lambda h^{-6})=o(\epsilon)$, since the parameter space
has real dimension four. This holds everywhere for $H_m$.
It follows that $H_k$ varies by $o(\epsilon)$ on the closure
of any vertical segment on which $g_k>\epsilon$.

Parametrize the segment from $(z,u)$ to $(z,u')$ by $0\le r\le1$
and put $D_k=\max_r(H_k(r)-H_k(0))$. Then $D_0=0$ and
$D_m=o(\epsilon)$. For $1\le k<m$, take a point of maximum.
If $g_k>\epsilon$ from the start to this point, then
$D_k=o(\epsilon)$. Otherwise take the last point up to and
including the maximum at which $g_k\le\epsilon$. There
$H_k-H_k(0)=D_k+o(\epsilon)$. Since $g_k(0)\ge0$, in either case
\[
 2D_k\le D_{k-1}+D_{k+1}+\epsilon+o(\epsilon).
\]
Comparison with $(1+k(m-k))\epsilon$, whose second difference
is $-2\epsilon$, gives $D_k=O_m(\epsilon)$. Reverse the segment
and take successive differences of the $H_k$ to match the
ordered projections to within $O_m(\epsilon)$. Choose the line
so that the projection of each of the at most $m^2$ differences
between entries at opposite ends has length at least $c_m$
times its modulus. Such a line exists by excluding short arcs
of directions about the perpendiculars. The same matching proves
\eqref{nd:transportlocal}.

\begin{proof}[Conclusion of the proof of Lemma~\ref{new:normalized}]
At $b=t^{1/4}$, \eqref{new:pre} gives $|B_i|\le Ct^{1/16}$.
From $0$ to $t^{1/4}$ take steps in $b$ of length a small fixed
multiple of $p=t+b$ and a final shorter step. For each column
apply \eqref{nd:transportlocal} with $z=0$ between consecutive
points. At a common endpoint the tuples agree since the derivative
$\partial_z w=\gamma'(z)$ is independent of $b$. There are
$O(\log(e/t))$ steps and $p\le 2t^{1/4}$ throughout, so the sum of
the errors is $O(t^{\lambda'/4}\log(e/t))$.
Thus $|Q_i V|\le C t^\kappa|k_i|$ at the original centre for
all $n+1$ columns, after decreasing $\kappa$. Subtract the estimate
for $V_0$ and undo the initial parameter scaling to obtain
\eqref{new:quotient}.
\end{proof}

\subsection{An interior estimate in a prescribed direction}\label{new:column}

The product over all sheets is single-valued, but at a given
point some of its factors may be small. We shall use products
over fewer sheets. Where such a product is large, the estimate
already proved for products with one more factor distinguishes
the sheets to be retained. A sufficiently high power of a scalar
product will permit us to cut off the resulting column.

\begin{proof}[Proof of Proposition~\ref{geo:pos}]
Decrease $\kappa$ in Lemma~\ref{new:normalized} so that
$0<\kappa<\min(\lambda,1/2)$, with $\lambda$ as in
\eqref{geo:normalized}.
Put
\[
 R_i^\xi=(1+|Y_i\xi|^2)^{1/2},\qquad b_i=d_i R_i^\xi,\qquad
 u_i=s R_i^\xi/|l_i|,
\]
\[
 D_j(w)=\max_{|I|=j}\prod_{i\in I}u_i,\qquad D_{m+1}=0 .
\]
The sets of indices count occurrences. The $D_j$ are continuous in
each chart and comparable on overlaps. We have $b_i\le C$ by
Cauchy's estimate, and the ratios $u_i/b_i$ and $b_i/u_i$ are
$O(s^{-o(1)})$. Suppose inductively that $D_{j+1}\le Cs^\beta$
for some $0<\beta<1$.
Decrease $\beta$ so that $\beta/3<1/A$ in \eqref{tracepowers}.
This holds initially for $j=m$.
We prove a power estimate for $D_j$. In the proof $t$ is small
and $s\asymp t$.

\smallskip\noindent
\emph{The choice of sheets and the cutoffs.}
Write $b_I=\prod_{i\in I}b_i$. On the open set where some
$b_I>t^{\beta/3}$, $|I|=j$, this set of indices is unique.
Indeed, each of its entries has $b_i\ge c t^{\beta/3}$, while
each omitted entry has $b_i\le C t^{\beta-\beta/3-o(1)}$.
For $j=m$ there is nothing to check. Thus this group is preserved
by continuation, including at a collision. On a disc $\gamma$
satisfying the hypotheses of Lemma~\ref{new:normalized}, denote the
inverse image of this open set by $U$. Choose smooth functions
of one real variable to define cutoffs $0\le\chi,\psi\le1$ of $\log b_I/\log t$, extended by
zero outside $U$, such that
\[
 \begin{array}{lll}
 \chi=1 &\text{for } b_I\ge t^{\beta/4},&
 \chi=0\quad\text{for } b_I\le t^{3\beta/10},\\
 \psi=1 &\text{for } b_I\ge t^{\beta/8},&
 \psi=0\quad\text{for } b_I\le t^{\beta/5}.
 \end{array}
\]
The functions of the logarithmic variable are fixed. In particular
$\chi=1$ on a neighbourhood of the relative support of $\psi$.

Here are two bounds on the derivatives of the cutoffs. First, on
the whole parameter disc,
\begin{equation}\label{new:cut}
 |D\chi|^2+|D\psi|^2+\sum_i |Dx_i|^2\le\Delta U_0 ,
                      \qquad 0\le U_0\le C ,
\end{equation}
for a continuous subharmonic function $U_0$. Indeed,
$\log R_i^\xi$ and $-\log d_i+C_1|x_i|^2$ are subharmonic on the
ordinary sheets, the latter by \eqref{normallevi}. Their absolute
values are $O(\log(1/t))$, by \eqref{tracepowers}, Cauchy's estimate
and $R_i^\xi\ge1$. For the first function use the holomorphic
column $(1,Y_i\xi)$ on each ordinary sheet. Divide by $\log(1/t)$ and add a fixed
constant to make both functions positive. The Laplacians of
their squares dominate twice the squared gradients. Sum over
all sheets and add a multiple of $\sum_i|x_i|^2$. This gives
\eqref{new:cut} after multiplication by a fixed constant.
The bounded subharmonic sums extend across isolated collisions.
Throughout this proof a disc contained in the critical values is
treated by taking its distinct local entries with their fixed
multiplicities, as in Subsection~\ref{fibres}. All derivative formulas
for continuous sums across isolated collisions hold weakly by the
logarithmic cutoffs of Section~\ref{comparison}. For fixed $t$ the
summands are smooth functions of the entries with bounded first
derivatives locally, and the entries have locally finite energy.

Secondly, put $\tau=1-|\zeta|$. On a disc about $\zeta$ of
radius $\tau/8$ and any concentric subdisc of relative radius
$0<r\le1$,
\begin{equation}\label{new:crude}
 \left\||D\chi|+|D\psi|+\sum_i|Dx_i|\right\|_{L^2(B(\zeta,r\tau/8))}
                              \le Ct^{-B} (r\tau)^\theta
\end{equation}
for fixed $B,\theta>0$. In fact, for $r\tau\le t/8$ the trace
$\sum_i |x_i|^2$ has oscillation $O((r\tau/t)^{1/m})$ on the
doubled disc by \eqref{match} on a target ball and $|\gamma'|\le1$.
For larger radii use bounded oscillation. A cutoff test gives
the corresponding energy estimate. Differentiating the cutoffs
costs at most a fixed power of $1/t$ times $\sum_i|Dx_i|$,
by Cauchy's estimates for $F''$ and the lower bounds on $R_i^\xi,d_i$.

We denote by $\mathcal D$ the Cauchy transform on $\D$ with kernel
$1/(\pi(z-\zeta))$. We shall repeatedly use
\begin{equation}\label{new:whit}
 \|f\|_{L^2(B(\zeta,r\tau/8))}\le K(r\tau)^\nu
 \quad\Longrightarrow\quad
 \|\mathcal D f\|_\infty\le C_\nu K,\qquad \nu>0 .
\end{equation}
Near the pole sum by Cauchy--Schwarz on concentric dyadic annuli.
In a layer $\tau\asymp h$ the $L^1$ mass on each Whitney disc
is $O(Kh^{1+\nu})$. Outside a ball of radius comparable to the
height of the pole, the sum of the reciprocal distances from the
pole over the centres in this layer is $O(h^{-1}\log(e/h))$,
using discs of a sufficiently small fixed relative radius and
bounded overlap. Summation over dyadic $h$ proves the assertion.

\smallskip\noindent
\emph{The normalizing factor on the selected group.}
There is a holomorphic function $H$ on a neighbourhood in $\D$
of $\supp\psi$ such that
\begin{equation}\label{new:weight}
                   |H|\asymp\prod_{i\in I}|l_i|^{-1}
\end{equation}
with uniform constants. To prove this let $A_i=x_i^*\alpha_D$
and set $A=\chi\sum_{i\in I}(A_i)_{\bar\zeta}$, continued by
zero. Then
\[
 |A|^2+|\partial_\zeta A|\le C\Delta U_0 .
\]
Indeed $\partial_\zeta(A_i)_{\bar\zeta}=O(|x_i'|^2)$ by
holomorphy on the local sheets. The differentiated cutoff is
estimated by \eqref{new:cut}. The derivative of the sum is
distributional by the logarithmic cutoff argument, using local
square integrability of $A$ and integrability of the ordinary
derivatives in this formula.

We need a solution of $\bar\partial u=A$ with bounded real part.
Let $\mathcal G$ be the positive Green operator of $-\Delta$ on
$\D$, with zero boundary data. Put
\[
                v_0=-4\mathcal G(\partial_\zeta A).
\]
Since $U_0$ is bounded and subharmonic, the Green formula on
concentric discs and monotone convergence give
\[
 |v_0|\le 4C\mathcal G(\Delta U_0)\le 4C\sup_{\D}U_0 .
\]
In distributions $\Delta v_0=4\partial_\zeta A$, so
$A-\bar\partial v_0$ is antiholomorphic. Take its antiholomorphic
primitive $h_0$ in $\D$ and set
\[
              u=v_0+h_0-\overline{h_0}.
\]
Thus $\bar\partial u=A$ and $|\re u|\le C$. Also
$u\in W^{1,2}_{\rm loc}$ by the interior estimate for $\bar\partial$,
since $A\in L^2_{\rm loc}$. The term $h_0-\overline{h_0}$ need
not be bounded on the full disc.

On $U$ differentiate $l_i=aY_i E_D(x_i)$ on each ordinary sheet.
Write $\bar\partial\log l_i$ for $(\bar\partial l_i)/l_i$.
We obtain
\[
 \bar\partial\log l_i=-(A_i)_{\bar\zeta}+R_i,\qquad
 |R_i|\le C\left(
 \frac{|(\bar\partial a)Y_i|}{|l_i|}
       +t^\kappa |x_i'|\right).
\]
Indeed $N_D\bar\partial E_D=-(\bar\partial N_D)E_D$ and
$(\bar\partial N_D)E_D=(A_i)_{\bar\zeta}$. The error in replacing
$aY_i/l_i$ by $N_D$ costs $O(t^\kappa|x_i'|)$.
The first term is bounded by $Ct^\kappa/\tau$ by \eqref{new:quotient}
and by $Ct^{-B}$ for a fixed $B$ by the crude estimates.
For the second use \eqref{new:crude}, and also the estimate
$\|x_i'\|_{L^2(B(\zeta,r\tau/8))}\le C$ summed in squares over
the sheets, by a cutoff test. Thus for $f=\chi\sum_{i\in I}R_i$,
extended by zero, we have
\[
  \|f\|_{L^2(B(\zeta,r\tau/8))}
       \le C\min\{t^\kappa,t^{-B}(r\tau)^\theta\},
\]
after increasing $B$ and taking $0<\theta<1$. Indeed the first
term of the pointwise estimate contributes at most $Ct^\kappa r$
and at most $Ct^{-B}r\tau$. Interpolating with a small positive
weight on the second bound gives \eqref{new:whit} with
$K=Ct^\nu$ for some $\nu>0$. Put $v=\mathcal D f$.
On the open region where $\chi$ is identically one set
\[
                 H=\exp(-u+v)\Big/\prod_{i\in I}l_i .
\]
The weak product rule applies since $\exp(-u+v)$ and the
reciprocal of the product are locally bounded and locally in
$W^{1,2}$. For the exponential this follows from the bounds
on $\re u$ and $v$, and $\bar\partial v=f\in L^2_{\rm loc}$.
Where $\chi=1$ we have
\[
  \bar\partial(-u+v)
     =-\sum_{i\in I}(A_i)_{\bar\zeta}+\sum_{i\in I}R_i
     =\sum_{i\in I}\frac{\bar\partial l_i}{l_i},
\]
so $\bar\partial H=0$.
Its holomorphic representative satisfies \eqref{new:weight}
everywhere by continuity of the product. This proof requires
no choice of a logarithm on the group.

\smallskip\noindent
\emph{A maximum and a polarized product.}
Fix $0<\delta<\min(\beta/40,\kappa/4,1/8)$. Suppose $s^{-\delta}D_j$ is
unbounded. For fixed $A_0>0$ form the maxima
\[
 M_k=\max_{2^{-k}\le s\le s_*} e^{A_0|w|^2}s^{-\delta}D_j(w)
\]
over all closed smaller charts. Then $M_k\to\infty$ and
$M_k=O_{A_0}(2^{k/2})$, so $M_{k+1}\le2M_k$ for arbitrarily
large $k$. At a maximizing point $y$ in the chosen chart put
$t=s(y)$, $D_*=D_j(y)$. We have $t\to0$, $D_*\ge t^\delta$
eventually, and on the enlarged chart at $t/2\le s\le 2t$,
\[
           D_j(w)\le C D_* \exp(A_0(|y|^2-|w|^2))
\]
by comparability on overlaps. The maximizing group at $y$
has $b_I\ge t^{\delta+o(1)}>t^{\beta/8}$. Each selected $b_i$ is at least $c t^{\beta/3}$,
while $d_i\le Ct^{1/A}$. Hence $|Y_i(y)\xi|\ge R_i^\xi(y)/2$
for small $t$. Choose a unit row $\eta$ with
$|\eta Y_i(y)\xi|\ge c_m R_i^\xi(y)$ for every selected $i$,
using the finite list observation in Subsection~\ref{fibres}.

For any trial disc $\gamma$ as above centred at $y$ write
$w=\gamma(\zeta)$ and, where $H$ is defined, put
\[
 B=\frac{t^j H}{j}
       \sum_{i\in I}Y_i\xi\prod_{h\in I\setminus\{i\}}\eta Y_h\xi,
 \qquad
 W=\frac{\exp(2A_0\ip{w-y}{y})}{D_*}\,B .
\]
These columns are holomorphic by symmetry and removability.
The pairing $\eta B=t^jH\prod_{i\in I}\eta Y_i\xi$ gives
\[
 |\eta W(0)|\ge c_*>0,\qquad
 |W|\le C_* \exp(-A_0|w-y|^2).
\]
The constants are independent of $A_0$ for large $k$.
Contraction of a single factor gives, for fixed $A_0$,
\begin{equation}\label{new:cont}
 |a W|\le C_{A_0}t^{1-\delta-o(1)},\qquad
 |(\bar\partial a)W|\le
           C_{A_0}t^{1+\kappa-\delta-o(1)}/\tau .
\end{equation}
Indeed, use the row estimate and \eqref{new:quotient} on that
factor and the subpower bounds on the remaining $j-1$ factors.

\smallskip\noindent
\emph{Removal of the cutoff.}
On $\supp D\psi$ the product $b_I$ is at most $t^{\beta/8}$,
so $|W|\le C_{A_0}t^{\beta/8-\delta-o(1)}\le t^{\beta/12}$
for large $k$. Choose a fixed integer $N$ with
$(N+1)\beta/12>B_0+3$, where $B_0$ is the exponent $B$ in
\eqref{new:crude}. Extend $\psi W(\eta W)^N$ by zero and put
\[
       Z=\psi W(\eta W)^N-
              \mathcal D\big((\bar\partial\psi)W(\eta W)^N\big).
\]
By \eqref{new:crude} and \eqref{new:whit} the correction is
$O(t^3)$. Thus $Z$ is holomorphic, $|\eta Z(0)|\ge c'>0$,
and $|Z|\le C'e^{-A_0|w-y|^2}$, absorbing the error for
fixed $A_0$. By \eqref{new:cont}, $aZ=o(1)$ and
\[
   |\bar\partial(aZ)|\le C_{A_0}
          \min(1,t^{1+\kappa/2}/\tau).
\]
The first bound uses $|\gamma'|\le1$. Interpolating with
weight $\lambda<1$ on the second bound, where
$\lambda(1+\kappa/2)>1$, gives a bound
$Ct^{\lambda(1+\kappa/2)}\tau^{-\lambda}$ for fixed $A_0$.
Its $L^2$ norm on $B(\zeta,r\tau/8)$ is at most
$Ct^{\lambda(1+\kappa/2)}(r\tau)^{1-\lambda}$.
By \eqref{new:whit}, $\|\mathcal D\bar\partial(aZ)\|_\infty=o(t)$.
The holomorphic column
\[
              V=Z-\big(aZ-\mathcal D\bar\partial(aZ)\big)e_n
\]
therefore satisfies, after a constant rotation,
\[
 |V|\le C e^{-A_0|w-y|^2},\qquad |N_G(w)V|\le Ct,\qquad
                         \re\eta V(0)\ge c>0 .
\]
Here we used $a e_n=1$ and $N_G-ca=O(t)$. Once again $C,c$
are independent of $A_0$ for sufficiently large $k$.

\smallskip\noindent
\emph{Conclusion.}
Use these columns on $R\D$ by rescaling the trial discs.
Choose $C_0>2C$ and then $R>0$ with $RC_0<1/16$, small
enough to stay in the enlarged chart. Consider the compact family
of discs on $\cl{R\D}$ centred at $y$, holomorphic inside,
with Lipschitz bound $C_0$ and
$\omega=\|s\circ\gamma-t\|_\infty/t\le1/3$, with the uniform norm.
Apply the construction to $\gamma(R\,\cdot)$, whose derivative
is bounded by $RC_0$, and put $V_\gamma(\zeta)=V(\zeta/R)$.
For fixed $t,A_0$ a column satisfying the original estimates
also satisfies both upper bounds with $C_0$ for every disc in
some relative neighbourhood of $\gamma$, by uniform continuity
of the weights and conormals and the uniform bound on the column.
Take a partition of unity subordinate to a finite such covering
and form the corresponding convex combinations of the columns.
This gives a continuous choice in the supremum norm on the
open disc. The row $\eta$ is fixed, so the central lower bound
on the real part persists.
On the entire compact convex family with the same centre and
Lipschitz bound use the map
\[
 \gamma\longmapsto y+\theta(\omega)\int_0^\zeta V_\gamma(\xi)\,\dd\xi ,
\]
where $\theta$ is continuous, equal to one up to $1/6$ and zero
from $1/3$ onwards, using signed distance and the constant disc
outside the indicated family. The integral of each bounded
holomorphic column extends continuously to the closed disc with
Lipschitz bound $C_0$. Thus the displayed map is a continuous
self-map in the uniform topology. At a fixed point given by
Schauder's theorem the cutoff is nonzero and integration on
radii gives $\omega\le2C_0R<1/6$. Hence $\gamma'=V_\gamma$.
In particular $|\gamma'(0)|\ge c$. By Parseval's identity,
\[
 \frac1{2\pi}\int_0^{2\pi}
      |\gamma((R/2)e^{i\theta})-y|^2\,\dd\theta
                      \ge R^2|\gamma'(0)|^2/4 .
\]
The mean inequality for $\log|\gamma'|$ therefore gives
\[
                    \log c\le\log C_0-A_0 R^2c^2/4 .
\]
Choose $A_0$ large after $C_0,R$ and then take $k$ sufficiently
large. This contradiction proves $D_j\le Cs^\delta$.

Descending to $j=1$ and using \eqref{geo:normalized}
gives $d_i|Y_i\xi|\le d_i R_i^\xi\le C_\xi s^\sigma$
for some $\sigma>0$. This proves \eqref{column:one}.
\end{proof}

\begin{corollary}\label{positive}
If the trace of $M$ is positive in a family of charts covering
$\partial G$, then $F$ extends H\"older continuously to $\overline D$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{geo:pos} to the
vectors of one orthonormal basis and take the smallest exponent.
This gives $\delta_D(x)|F'(x)|\le C\delta_G(F(x))^\sigma$. By
\eqref{tracepowers}, after decreasing $\sigma$ if necessary,
\[
         |F'(x)|\le C\delta_D(x)^{b\sigma-1},
                          \qquad 0<b\sigma<1 .
\]
Take two nearby points at distance $r$ in a flattened boundary
chart of $D$. Raise their heights by $r$, join the raised points
by a segment, and return vertically. Distance to the boundary
is comparable to height. On either vertical segment the integral
of the derivative is bounded by $C\int_0^r t^{b\sigma-1}\,\dd t$,
and on the middle segment by $Cr^{b\sigma}$. The finite covering
and interior estimates prove the asserted H\"older continuity.
\end{proof}

\contentsgroup{Forward cluster sets and the critical set}
\section{The cluster sets of the mapping}\label{targetsec}

We prove Theorem~\ref{targetmain} under hypothesis~\textup{(ii)}.
We use only the estimates up to and including
Section~\ref{new:transport}.
Write $d=\delta_D$, $s=\delta_G$, $u=s\circ F$,
$\nu_x=\nabla d(x)$ and $\ell_x=-2N_D(x)$, so $\ell_x\nu_x=1$.
Fix $0<c<b$ in \eqref{tracepowers}.

The hypothesis on $K_p(F)$ gives
\begin{equation}\label{tar:small}
                   d(x)|F'(x)|\longrightarrow0\qquad (d(x)\to0).
\end{equation}
Indeed, for $x_j\to p\in\partial D$ and unit vectors $\xi_j$,
every limit of $z\mapsto F(x_j+d(x_j)z\xi_j)$ on $\D$ has
values in $K_p(F)$ and is constant. Normality and convergence
of derivatives give \eqref{tar:small}.

We would like to compare the distance of $F(x)$ from $\partial G$
with that of $F(x+h\nu_x)$. The normal $\nu_x$ depends on $x$
and is generally not holomorphic along an inverse branch.
We therefore integrate with respect to the length of the
translation. Changing the length by a factor then adds a known
constant to the logarithm of the integral. In the limit this
freedom allows a holomorphic choice of direction.

\subsection{Integration along rays}

For $v$ bounded with $\re\ell_x v$ bounded below by a positive
constant, put $Y_t=F(x+tv)$ and
\[
 I_t(x,v)=\int_0^t\alpha_G(\partial_lY_l)\,\dd l,\qquad
 B(x,v)=-\log\int_0^{t_*}\frac{t^c e^{I_t(x,v)}}{u(x+tv)}
                                             \,\frac{\dd t}{t}.
\]
Take $t_*$ small enough that $d(x+tv)\asymp d(x)+t$. The
correction $I_t$ is needed because the inverse points $x$ may
move along the source boundary in the limit. By \eqref{tar:small},
\[
 |I_t|\le C_\eta+\eta\log(1+t/d)\quad(\eta>0),
 \qquad \sup_{0<t<t_*}|I_t|=o(\log(1/d)).
\]
In particular $I_t$ is bounded for $t\le 2d$. Integration over
$[d,2d]$ gives a lower bound $c_1d^{c-b}$ for the integral
defining $B$. On a fixed interval away from zero the integral
is at most $d^{-o(1)}$, so changing the fixed upper endpoint
costs $o(1)$ in $B$. Uniformly for $a>0$ bounded above and away from zero,
\begin{equation}\label{tar:ray}
 B(x,av)=B(x,v)+c\log a+o(1),\qquad
 B(x,v')=B(x,v)+o(1)\quad\text{if }\ell_xv'=\ell_xv.
\end{equation}
The first equality follows by a change of variable. To see the
second, suppose $C^{-1}r^{1/b}\le d(x)\le Cr^{1/A}$ as $r\to0$.
We may restrict integration to $\mathcal I_r=[r^M,r^\epsilon]$ for
large fixed $M$ and small fixed $0<\epsilon<1/A$. Indeed by
\eqref{tracepowers} the discarded integrals are at most
$C_\eta r^{-\eta}(r^{Mc-A/b}+r^{-\epsilon(A-c)})$ for each
$\eta>0$. The full integral is at least a constant times
$r^{-(b-c)/A}$. Choose $Mc>A/b$ and
$\epsilon(A-c)<(b-c)/A$, then take $\eta$ sufficiently small.
Along the segment between
$x+tv$ and $x+tv'$ a disc of radius comparable to $\sqrt{d+t}$
fits in the direction $v-v'$, by tangency at $x$ and Taylor's
formula. By \eqref{onedepth} and interpolation as in the proof
of \eqref{scalarK}, the derivative of $\log u$ in this unit
direction is $O_\eta((d+t)^{-1/2-\eta})$ for each $\eta>0$.
Hence the change of $\log u$ is $o(1)$ on the truncated range.
To compare $I_t$ use $Y_l(\tau)=F(x+l((1-\tau)v+\tau v'))$,
$0\le\tau\le1$. Cauchy's estimates give
$|\partial_\tau Y_l|\le Cl/\sqrt{d+l}$, $|\partial_l Y_l|\le C/(d+l)$.
Stokes' formula on the rectangle bounds the change in $I_t$
by $C\sqrt t+C\int_0^t l(d+l)^{-3/2}\,\dd l=O(\sqrt t)$.
This proves \eqref{tar:ray}.

For $d\le h\le\sqrt d$ integration over $[h,2h]$ gives
\begin{equation}\label{tar:test}
 B(x,v)\le\log u(x+h\nu_x)-c\log h+o(\log(1/d)).
\end{equation}
For $h=d$ one may replace $u(x+h\nu_x)$ by $u(x)$ and the
error is $O(\log(2+|\log d|))$. Indeed a fixed number of balls
of radii comparable to $h$ joins the points at issue at depths
comparable to $h$. Apply \eqref{onedepth} in both directions
on each step and use the bounds for $I_t$.

\subsection{Translation of the inverse points}

Let $x_i$ be a separated group of inverse points over a
holomorphic disc $W$ in $G$ with $s(W)\asymp r$, $|W'|\le Cr$.
We also allow a single fixed point $x$ with $W=F(x)$ constant.
By \eqref{tracepowers} the bounds on $d(x_i)$ used above hold.
Let $v$ be a bounded holomorphic column on the parameter disc
pointing uniformly inward at every entry of the group.

\begin{lemma}\label{tar:local}
On every smaller disc the functions $B(x_i,v)$ differ uniformly
by $o(1)$ from functions $H_i$ of uniformly bounded total Dirichlet
integral satisfying, on the ordinary sheets,
\[
 \nabla H_i=b_i+E_i,\qquad
 \operatorname{div} b_i+|b_i|^2\le e_i,\qquad
 \int\sum_i(|E_i|^2+e_i)=o(1),\qquad e_i\ge0.
\]
The summed inequality holds in distributions. At the centre of
each fixed smaller disc the sum of the $H_i$ is bounded below
by its disc average minus $o(1)$.
\end{lemma}

\begin{proof}
Suppress the index $i$. With $\mathcal I_r$ as above put
\[
 h_t=\log s(Y_t)-I_t(x,v)-c\log t,\qquad
 H=-\log\int_{\mathcal I_r} e^{-h_t}\,\frac{\dd t}{t}.
\]
Thus $H=B(x,v)+o(1)$. Use brackets for averages with density
$p_t=e^{H-h_t}$ with respect to $\dd t/t$ on each sheet.
For every $\eta>0$, $p_t\le C_\eta r^{-\eta}$. Indeed on
$[t/2,2t]\cap \mathcal I_r$ the oscillation of $h_t$ is
$O(\log(2+|\log r|))$ by the same disc comparison as in
\eqref{tar:test} and the estimate $|\partial_l Y_l|\le C/(d+l)$.
The interval has logarithmic length at least $\log 2$ for small $r$.

Differentiating $I_t$ in the disc parameter $\zeta$ gives the
endpoint terms $Y_t^*\alpha_G-W^*\alpha_G$ and the integral
of $\dd\alpha_G(\dd_\zeta Y_l,\partial_lY_l)$ from $0$ to $t$.
Thus
\[
 \begin{split}
 \nabla h_t&=\beta_t+R_t,\qquad
 \beta_t=\nabla\log s(Y_t)-Y_t^*\alpha_G,\\
 R_t&=W^*\alpha_G-\int_0^t
     \dd\alpha_G(\dd_\zeta Y_l,\partial_lY_l)\,\dd l .
 \end{split}
\]
As usual we identify forms and vectors. By \eqref{onebranch},
\[
 \operatorname{div}\beta_t+|\beta_t|^2\le q_t,\qquad
 q_t=C s(Y_t)(|D Y_t|^2+|D\log s(Y_t)|^2).
\]
We give the local bounds needed to average these inequalities.
For $0\le l\le r^\epsilon$, $C^{-1}r^{A/b}\le s(Y_l)\le Cr^{b\epsilon}$.
For each $l$ the $Y_l$ form a bounded holomorphic tuple,
since their symmetric functions extend through the isolated
exceptional parameters by continuity and removability. On a
subdisc of radius $a$ the tests of \eqref{scalarmorrey} give
\[
 \begin{split}
 \int_{B_a}\sum_i |D Y_l|^2&\le C a^{1/m},\\
 \int_{B_a}\sum_i \big(\sigma_G(D Y_l)^2+q_l\big)
              &\le C r^{b\epsilon/2}a^\mu
 \end{split}
\]
for some $\mu>0$. Indeed test the Laplacians of the sums of
$|Y_l|^2$ and $-a_G(Y_l)$, using for the exhaustion an exponent
$\gamma>0$ so small that $A\gamma/b<b\epsilon/2$. The second
sum is uniformly $C^{\gamma/m}$ by \eqref{match}, and
\eqref{normallevi} bounds its Laplacian below by a constant
times $r^{A\gamma/b-b\epsilon}\sum_i(\sigma_G(DY_l)^2+q_l)$.

For the other velocity we have
$\sigma_G(\partial_lY_l)\le C r^{b\epsilon/4}/(r^{1/b}+l)$
and $|\partial_lY_l|\le C/(r^{1/b}+l)$. Indeed on a ball about
$x+lv$ in units of $d+l$, \eqref{onedepth} and interpolation
bound the first two derivatives of $u$ at the centre by
$C u^{1/2}$. The normal part and the tangential Levi form
of the image velocity in these units are therefore $O(u^{1/2})$,
by boundedness of the velocity and the chain rule.
By \eqref{scalardalpha} the summed $L^2(B_a)$ norm of the
integral in $R_t$ is at most
\[
 C a^{\mu'}r^{b\epsilon/4}\int_0^t\frac{\dd l}{r^{1/b}+l}
\]
for some $\mu'>0$. Since $W^*\alpha_G=O(r)$, the bound for $p_t$
now gives, for some $\lambda,\nu>0$,
\begin{equation}\label{tar:errors}
 \int_{B_a}\sum_i\langle q_t+|R_t|^2\rangle
                       \le C r^\lambda a^\nu .
\end{equation}

Put $b_i=\langle\beta_t\rangle$, $E_i=\langle R_t\rangle$.
Then $\nabla H_i=b_i+E_i$. Since
$\nabla\log p_t=b_i-\beta_t+E_i-R_t$, we obtain
\[
 \begin{split}
 \operatorname{div} b_i+|b_i|^2
 &\le \langle q_t-2|\beta_t-b_i|^2
             -(\beta_t-b_i)\cdot(R_t-E_i)\rangle\\
 &\le \langle q_t+\tfrac18|R_t-E_i|^2\rangle
 \le \langle q_t+|R_t|^2\rangle=:e_i .
 \end{split}
\]
For fixed $r$ the fields $b_i,E_i$ are locally square integrable,
as is seen in power coordinates at collisions. Logarithmic cutoffs
give the summed inequality, and testing with a squared cutoff bounds
$\int\sum_i|b_i|^2$ on smaller discs. Finally
$\Delta\sum_i H_i\le\sum_i e_i+\operatorname{div}\sum_i E_i$.
Test with the positive Green function of a concentric subdisc
with pole at the centre. On an annulus of radius $a$ its
gradient has bounded $L^2$ norm. Thus by \eqref{tar:errors}
the two errors there are bounded by
$Cr^\lambda a^\nu(1+|\log a|)$ and $Cr^{\lambda/2}a^{\nu/2}$.
They are summable over dyadic annuli. One can first truncate
the logarithm at the pole and use continuity of the sum.
Integrating the circle inequalities in the radius gives the
last assertion.
\end{proof}

\subsection{Comparison on the transverse line}

Use the flattened coordinate $z=a+i\lambda$ of
Section~\ref{productscalar}, where $a$ is real and
$\lambda=e^{-T+i\theta}$, $|\theta|<\theta_0<\pi/2$.
Take a smooth probability density $\chi$ on a disc about $1$
in $\C$, small enough that $\re(e^{i\theta}v)>0$ on a slightly
larger closed disc for $|\theta|\le\theta_0$. With $P=P_{\rm inv}$
and $x_i\in X(w(z))$, set
\[
 B_i=\int\chi(v)B(x_i,e^{i\theta}v\nu_{x_i})\,\dd A(v),
 \qquad J=\frac1m\bigg(\sum_i B_i+cP\bigg)-cT .
\]
We claim that for $0<\theta_1<\theta_0$, uniformly on smaller
charts,
\begin{equation}\label{tar:lower}
                 J(T,0)\ge-\frac{\pi}{2\theta_1}T-o(T).
\end{equation}

Consider translates $T=T_j+t$, $T_j\to\infty$, with arbitrary
lines and centres in these charts. Put $r=e^{-T_j}$ and
$\zeta=e^{-t+i\theta}$. All statements are local in this sector.
Here $W(\zeta)=w(a+ir\zeta)$ has $s(W)\asymp r$ and
$|W'|\le Cr$ on compact subsets, as required in Lemma~\ref{tar:local}.
First, for fixed $x$, the $L^2$ oscillation of $B(x,vV)$ about
its average on a disc of $v$'s is bounded whenever $vV$ stays
in a fixed inward cone on a slightly larger disc. This follows
from Lemma~\ref{tar:local} and Poincar\'e's inequality with $x$
constant. Consequently a change of probability density there
costs at most a constant times the $L^2$ norm of the change.

On a small parameter disc separate the entries into groups
near their central values by \eqref{match}. In each group
choose the inward normal $V$ at one central entry. We can
make $A_i=\ell_{x_i}V$ uniformly close to one by choosing
the groups and the disc sufficiently small. By \eqref{tar:ray},
\begin{equation}\label{tar:ave}
 B_i+c\log|\zeta|=
 \int\chi(vA_i)|A_i|^2 B(x_i,v\zeta V)\,\dd A(v)+o(1).
\end{equation}
Indeed project $V$ to $A_i\nu_{x_i}$ and change the integration
variable. All densities have support in a common slightly
larger disc. At bounded cost we can replace the density by
$\chi(v)$ by the preceding oscillation estimate.

We give details of compactness for the original density.
In \eqref{tar:ave} approximate $B(x_i,v\zeta V)$ by the
functions of Lemma~\ref{tar:local}. The approximation is
uniform for $v$ in a compact disc of allowed values, by the
same proof. The resulting sums on the right have
locally bounded Dirichlet integrals. Indeed the differentiated
$H_i$ are covered by the lemma. The derivative of the density
has integral zero and $L^2$ norm in $v$ at most $C|Dx_i|$,
so the oscillation estimate bounds this term by $C|Dx_i|$.
The sum of the integrals of $|Dx_i|^2$ is locally bounded
by testing $\Delta\sum_i|x_i|^2$. The same bounds for $P$
follow from \eqref{scalarprimitive} and \eqref{scalarZ}.
Thus, modulo constants, a subsequence of the translates
converges in local $L^2$ to $J_0\in W^{1,2}_{\rm loc}$ by
Poincar\'e's inequality on overlapping discs and compactness.
In addition, for a fixed smooth nonnegative convolution
kernel of mass one and sufficiently small support, we have
$J\ge J^*-C$ on $|\theta|\le\theta_1$, where $J^*$ is the
convolution. In fact with the fixed density $\chi(v)$ the
sums in \eqref{tar:ave} satisfy the supermean inequality
up to $o(1)$. The oscillation of $P$ is bounded on these
discs by the estimates following \eqref{scalarprimitive}.
The disc mean differs from the convolution by a bounded
amount by the local $L^2$ oscillation just proved. The
disc radii are uniform after recentring, by \eqref{match}.

We now identify the limiting inequality. Extract limits
of the tuples and of $P$ modulo constants, using the local
H\"older bounds after \eqref{scalarprimitive}. On an ordinary
chart group the entries by their distinct limiting maps $f$
into $\partial D$. Write $\dd h_f=f^*\alpha_D$ locally, with
$h_f=0$ at the centre. This is possible by \eqref{scalardalpha}
since $f'$ is Levi null. The limit of $P$ equals $\sum h_f$
up to a constant with multiplicities, by \eqref{scalarZ}
and \eqref{scalarprimitive}. Indeed after replacing the
coefficients of $\alpha_D$ by their limits, the derivatives
in each group sum to the derivative of the holomorphic sum.
The conormal identity following \eqref{scalarerrors} shows
that $e^{-h_f}\ell_f$ is holomorphic. Divide the inward normal
at the centre by its pairing with this row to obtain a
holomorphic column $C_f$ with $\ell_f C_f=e^{h_f}$. On a
smaller disc $\ell_{x_i} C_f=e^{h_f}+o(1)$ on this group.
The change of variable in \eqref{tar:ave}, this time with
$C_f$ in place of $V$, gives
\[
 B_i+c\log|\zeta|+c h_f
      =\int \chi(v) B(x_i,v\zeta C_f)\,\dd A(v)+o(1).
\]
Here the new dilation $e^{-h_f}\ell_{x_i} C_f$ tends to one,
so the density error tends to zero by the oscillation estimate.
After summing and dividing by $m$ the left hand side has
limit $J_0$ modulo constants. On the right all columns are
holomorphic for fixed $v$ and the density is fixed. Apply
Lemma~\ref{tar:local} and average its inequalities in $v$ and
over the entries. The averaged field has divergence plus squared
norm bounded above by a function tending to zero in local $L^1$
by convexity. It differs from the gradient of the corresponding
average of the $H_i$ by $o(1)$ in local $L^2$, hence converges
weakly to $\nabla J_0$. Lower semicontinuity gives
$\Delta J_0+|\nabla J_0|^2\le0$. This extends through the discrete
exceptional set by logarithmic cutoffs and is preserved under
the conformal change to strip coordinates.

It follows that $|\nabla J^*|\le C$ and
$\Delta J^*+|\nabla J^*|^2\le o(1)$ uniformly on
$|\theta|\le\theta_1$. Otherwise translate a violating
sequence and use the smooth convergence of the convolutions
modulo constants. With $k=\pi/(2\theta_1)$, $\phi=\cos(k\theta)$,
integration against $\phi^2$ gives
\[
 \int_{T_0}^T\!\int\phi^2|J_T^*|^2
   \le (T-T_0)\int|\phi'|^2+o(T)
   = k^2(T-T_0)\int\phi^2+o(T).
\]
Indeed the end terms in $T$ are bounded and
$2\phi\phi'J_\theta^*-\phi^2|J_\theta^*|^2\le|\phi'|^2$.
Cauchy--Schwarz bounds the decrease of the weighted mean by
$kT+o(T)$. Its initial value and the angular oscillation are
bounded. The inequality $J\ge J^*-C$ proves \eqref{tar:lower}.

Now on the central radius write $D_i=\log s-c\log d_i-B_i$,
where $s=s(w(z))\asymp e^{-T}$. Then $D_i\ge-O(\log(2+T))$
by \eqref{tar:test}. The identity
\[
 c\log(V_{\rm inv}/s)+\frac1m\sum_iD_i
                 = (1-c)\log s-cT-J
\]
bounds the left side by $(k-1)T+o(T)$. The logarithm on the
left is bounded below by Proposition~\ref{targetreflection}.
As $\theta_1\uparrow\pi/2$ we may choose $\theta_0$ and $\chi$
anew after taking the limit in $T$. The first term thus gives
\eqref{br:mean}. Also $D_i\le m(k-1)T+o(T)$ for each $i$.
Applying \eqref{tar:test} again before letting $\theta_1$
increase gives
\begin{equation}\label{tar:growth}
 \log\frac{u(x+h\nu_x)}{u(x)}
       \ge c\log(h/d)-o(\log(1/d)),\qquad d\le h\le\sqrt d .
\end{equation}
Here we used \eqref{tracepowers} and the fact that every
point of a smaller chart lies on one such radius.

\subsection{The normal derivative}

The growth estimate concerns two points of a normal. To get
a pointwise derivative bound we must retain the linear term in
the extension of the target conormal. Put
\[
 P_F(x)=-\int_0^{r_0}(r\mapsto F(x+r\nu_x))^*\alpha_G,
 \qquad V=u e^{-P_F}
\]
with $r_0$ small and fixed. Integrating \eqref{tar:small}
along the normal gives $P_F=o(\log(1/d))$ uniformly.
Thus \eqref{tar:growth} holds with $V$ in place of $u$.

We record the differential estimates for this correction.
For some $\tau>0$, any unit vector $\xi$ and each $\eta>0$,
at $x=x_i(w)$ one has
\begin{align}
  \partial V&=-e^{-P_F}L_i+O(Vd^{-1+\tau}),\label{tar:row}\\
  \Delta_\xi V&\le C Vd^{-2+\tau},\qquad
  |D^j V|\le C_\eta V d^{-j-\eta}\quad(j=1,3),\label{tar:lap}
\end{align}
where $\Delta_\xi$ is the Laplacian in the complex $\xi$ line.
To check this, work first in units of $d$ on a ball of radius
$d/2$. By \eqref{onedepth} and interpolation, derivatives of
$u$ of each fixed order at the centre are $O_\epsilon(u^{1-\epsilon})$
in these units. Applying the first two bounds to $s\circ F$
and using $d|F'|\le C$ gives
$\sigma_G(d F'\xi)\le C d^{b/4}$, by \eqref{tracepowers}
and the definition preceding \eqref{normallevi}. In fact the
normal component and the full Levi form are
$O_\epsilon(u^{1-\epsilon})$ and the same is true of the
tangential Levi form.

In the original coordinates put $Y=F(x+r\nu_x)$.
Differentiating the segment integral in a unit direction $X$
gives
\[
 (\dd P_F-F^*\alpha_G)(X)=
 -\alpha_G(Y_X(x,r_0))-\int_0^{r_0}\dd\alpha_G(Y_X,Y_r)\,\dd r .
\]
The integrand is $O((d+r)^{-2+b/4})$ by \eqref{scalardalpha}.
Thus in rescaled units the form on the left is $O(d^{b/4})$.
All derivatives of positive order of $P_F$ are bounded in
these units, since differentiating its integrand $j$ times
costs $C_j(d+r)^{-1-j}$ before rescaling. By interpolation
the error form and its first derivatives are $O(d^\tau)$
for some $\tau>0$. Hence in \eqref{onebranch} we can replace
$\nabla\log u-F^*\alpha_G$ by $\nabla\log V$ at the cost of a
positive power of $d$ in these units. This proves \eqref{tar:lap}
by the product rule and \eqref{tracepowers}, decreasing $\tau$
as needed.

Write $\widetilde N_G=N_G+s R$ with $R$ smooth. At a boundary
point $q$ take a multiple $e$ of the transverse direction
with $N_G(q)e=1$. Since $\bar\partial_e\widetilde N_G(q)=0$,
$R(q)X=\cL_{-s,q}(X,e)$. Subtract
$\alpha_G^{1,0}(X)=\cL_{-s}(X,E_G)$.
Since $e-E_G(q)$ is tangent, Levi Cauchy--Schwarz at the footpoint
and smoothness give
\[
              |(R-\alpha_G^{1,0})X|\le C(\sigma_G(X)+s|X|).
\]
Use the preceding estimates for $d F'$ and $\partial P_F$
in $\partial V=-e^{-P_F}(N_G F'+s\,\partial P_F)$ to get
\eqref{tar:row}.

We can now apply Proposition~\ref{br:phase} since we have
proved \eqref{br:mean}. From \eqref{br:ray}, \eqref{br:rows}
and \eqref{tar:row} we find, decreasing $\tau$ to be less
than $1/2$,
\[
  \partial V=e^{-P_F}\re k_i\,\partial d+O(Vd^{-1+\tau}),
  \qquad e^{-P_F}|k_i|\le C_\eta Vd^{-1-\eta}.
\]
Fix $p\in\partial D$ and put $v(t)=V(p+t\nu_p)$.
We claim that $v''(t)\le C t^{-2+\rho}v(t)$ uniformly in $p$
for some $0<\rho<1$. On a ball of radius $t^{1+\tau/2}$
about $p+t\nu_p$, $V\asymp v(t)$ by \eqref{tar:lap} with
$\eta<\tau/2$. Since $|\dd d(i\nu_p)|\le Ct$ there, the
last display gives $|D_{i\nu_p}V|\le C v(t)t^{-1+\tau}$.
A difference quotient of step $t^{1+\tau/2}/2$, with the
third derivative bound of \eqref{tar:lap} for $\eta=\tau/4$,
bounds $|D_{i\nu_p}^2V|$ at the centre by $C v(t)t^{-2+\tau/4}$.
Subtracting this second derivative from the line Laplacian
proves the claim.

Choose $0<\kappa<\min(\rho,\tau,1/2)$ and set $R=t^{1-\kappa}$.
By \eqref{tar:growth} for $V$ with $h=R-t$,
$v(R)/v(t)\ge t^{-c\kappa+o(1)}$. Integrating the bound for
$v''$ twice, with $S=\max_{[t,R]}v$, gives
\[
            S\le v(t)+R(v'(t))_++C t^{\rho-\kappa} S .
\]
Since $S/v(t)\to\infty$ uniformly, it follows that
\[
  \frac{tv'(t)}{v(t)}\ge\frac{t}{R}
                \left(\frac{S}{2v(t)}-1\right)\ge t^\kappa
\]
for small $t$. Now $2\re\partial d(\nu_p)=1$. By the formula
for $\partial V$ the left hand side equals
$d_i\re k_i/s+O(t^\tau)$. Since $t^\tau=o(t^\kappa)$, we get
$d_i\re k_i/s\ge
t^\kappa/2\ge c_\kappa s^{\kappa/b}$. Taking $\kappa$ arbitrarily
small, using the upper bound in \eqref{br:rows}, and dividing
\eqref{br:ray} by $d_i|k_i|/y$, we obtain
\[
 d_i\re k_i/s=s^{o(1)}>0,\qquad
             L_i=k_i(N_D(x_i)+O(s^{\lambda'}))
\]
for some $\lambda'>0$. Contract the product in
Proposition~\ref{targetreflection} with $R_0^*/|R_0|^2$. We obtain
\[
 |M|=(1+o(1))(s/V_{\rm inv})^m\prod_i(d_i|k_i|/s)=s^{o(1)}.
\]
At a zero of the trace, H\"older continuity on the transverse
line would give an upper bound by a positive power of $s$.
Thus the trace is everywhere positive. Corollary~\ref{positive}
proves Theorem~\ref{targetmain} under hypothesis~\textup{(ii)}.
\qed

\section{Local regularity at points of finite type}\label{prelim2}

We need two consequences of local regularity. At a
finite type point of $\partial D$ the mapping $F$ is smooth. At a finite type point
of $\partial G$ we need only know that the rescaled inverse
fibres have constant limits. The same division argument works
in both cases.

We use the convention that the order of contact is the order of
vanishing of a smooth defining function composed with the curve germ.
The multiplicity is the minimum order of its coordinate differences.
A point $p$ has infinite type if the ratios of the order of contact
of a nonconstant holomorphic curve germ through $p$ to its multiplicity
are unbounded.

\begin{lemma}\label{division}
Suppose $H$ and $b$ are holomorphic in a domain near a smooth
boundary point $p$, with $b$ bounded. Assume that $Hb^k$ is smooth
up to the boundary there for all integers $k\ge0$. If $H$ is
not flat at $p$, then $b$ is smooth up to the boundary near $p$.
\end{lemma}
\begin{proof}
We include the division argument of \cite{Li}
in the local form needed here. There are an integer $j\ge0$ and an open
set of unit directions $v$ for which $|D_v^jH|\ge c>0$ in a
fixed neighbourhood. Let $x$ have distance $d$ from the boundary.
On some circle $|t|=r$, $d/4\le r\le d/2$, we have
$|H(x+tv)|\ge c'd^j$. Indeed choose $r$ at distance at least
$d/(16(j+1))$ from the moduli of all roots of the Taylor polynomial
of degree $j$ and absorb the remainder of order $d^{j+1}$.

We prove by induction on $l$ that $D^l b=O_\epsilon(d^{-\epsilon})$
for every $\epsilon>0$, locally uniformly. The case $l=0$ holds
by hypothesis. For $l>0$ let $Q(t)$ be the Taylor polynomial of
$b(x+tv)$ of degree $l-1$. For any fixed $k>0$ the function
\[
 t\longmapsto H(x+tv)(b(x+tv)-Q(t))^k
\]
vanishes to order at least $lk$ at zero. Its $lk$-th derivative
on $|t|\le d/2$ is $O_{k,\eta}(d^{-k\eta})$ for each $\eta>0$,
by expansion in the smooth products and the induction hypothesis.
Taylor's formula and the lower bound on the circle give
$|b(x+tv)-Q(t)|\le C_{k,\eta}d^{l-j/k-\eta}$ there.
Cauchy's estimate bounds $|D_v^l b(x)|$ by
$C_{k,\eta}d^{-j/k-\eta}$. Choose $k$ large and $\eta$ small.
The powers $v^{\otimes l}$ for $v$ in any open set of unit
directions span the symmetric tensors of order $l$, since a
homogeneous polynomial vanishing there vanishes identically.
Thus finitely many directions suffice.
Finally, use the estimate with exponent $1/2$ at order $l+1$
and integrate on inward normals. The derivatives of order $l$
have continuous limits, locally uniformly along the boundary.
\end{proof}

\subsection{The Bergman projections}
By the subelliptic estimate of Catlin \cite{Catlin} and the local
regularity theorem of Kohn and Nirenberg, a point of finite
D'Angelo type satisfies local Condition~R. We use here the
formulation in \cite[Theorems~3.5 and~7.1]{DK}
for the canonical solution on $(0,1)$-forms. Indeed, for $a$
smooth on the closure the function $a-P_Ga$ is the canonical
solution with datum $\bar\partial a$. Hence $P_G a$ is smooth up to the boundary near a point $q$ of finite type.

Here $P_G$ and $P_D$ denote the Bergman projections, and
local Condition~R means smoothness on a common neighbourhood
for all such data.

Put $J=\det F'$ and $\Gamma h=J(h\circ F)$. Change of variables
gives $\|\Gamma h\|_{L^2(D)}=\sqrt m\,\|h\|_{L^2(G)}$ and
\[
        \Gamma^*p(w)=\sum_i p(x_i(w))/J(x_i(w))
\]
at regular values. Both operators preserve the holomorphic
subspaces, by $L^2$ removability across the critical values
for $\Gamma^*$. Hence $\Gamma^*P_D=P_G\Gamma^*$, the
transformation formula of Bell \cite{Proj}.

We recall a useful fact about $P_D$ which applies equally to $P_G$.
For any holomorphic polynomial $p$ we can write $p=P_D a$ with
$a$ smooth and flat at the boundary.
To see this take a real smooth defining function $\rho$ and a
smooth $(1,0)$ vector field $V=\sum V_j\partial_j$ with $V\rho=1$
near the boundary. The operator $Df=\sum\partial_j(V_j f)$ is
orthogonal to holomorphic functions when $f$ vanishes on the
boundary and is supported in the boundary strip. For $L^2$ holomorphic
tests use a cutoff at distance $\eta$ and let $\eta\to0$, using
$f=O(\eta)$ on its transition region. Solve $Df=p$ to infinite
order by successively correcting an error $\rho^k h$ with
$\rho^{k+1}h/(k+1)$ in $f$. Smooth realization of the formal
jet and a cutoff near the boundary give $a=p-Df$.

\subsection{Finite type in the source}

\begin{lemma}\label{regularsource}
If $p\in\partial D$ is of finite type, then $F$ is smooth up to
the boundary near $p$. There $\delta_G\circ F=B\delta_D$ with
$B$ smooth and strictly positive up to the boundary. The last
conclusion holds with $B$ of class $C^1$ wherever $F$ is of
class $C^2$ up to the boundary.
\end{lemma}
\begin{proof}
For each polynomial $P$ take $a$ smooth and flat on $\partial G$
with $P=P_Ga$. By taking adjoints in the projection formula we get
\[
               J(P\circ F)=P_D\Gamma a .
\]
By \eqref{tracepowers} and Cauchy's estimates, $\Gamma a$
extends smoothly by zero across $\partial D$. Hence $J(P\circ F)$
is smooth up to the boundary near $p$.
For an interior $x$ of depth $d=\delta_D(x)$, tuple matching on the target
ball of radius $c d^A$ gives
\[
           B(F(x),c' d^{A+m})\subset F(B(x,d/8)).
\]
Indeed in units of $c d^A$ the matching error is at most
$C(c'd^m/c)^{1/m}$. Volume comparison now gives
$\sup_{B(x,d/8)} |J|\ge c'' d^{n(A+m-1)}$. Taking $x$ on a
normal rules out flatness of $J$. Apply Lemma~\ref{division} to $J$ and each coordinate of $F$.

To prove the last assertion assume only that $F$ is $C^2$
up to the boundary near the point. Put $u=\delta_G\circ F$,
$d=\delta_D$. By properness $u=0$ on this part of $\partial D$.
In the interior near the boundary we have
\[
                      \Delta u\le C(u+|\nabla u|).
\]
To see this project each column of $F'$ to the complex tangent at
the target foot. The tangential Levi form of $-\delta_G$ is bounded below
by $-Cu$ there at the interior level. Each normal coefficient is
a first derivative of $u$ up to sign, and the columns are bounded.
The Hopf lemma gives a positive inward derivative (use a bounded
first order coefficient in the direction of $\nabla u$).
Division by $d$ gives the asserted regularity and positivity of $B$.
\end{proof}

\subsection{Finite type in the target}
Write $\HH=\{\lambda\in\C:\re\lambda>0\}$. This half-plane
appears when we dilate a complex normal line at a boundary point.
The next assertion will be used in Section~\ref{extremalsec}.

\begin{proposition}\label{reg}
Let $q\in\partial G$ and let $e$ be the inward unit normal.
If a sequence of inverse fibres $X(q+s_j\lambda e)$, $s_j\downarrow0$, has
a nonconstant locally uniform limit on $\HH$, then $q$ is of
infinite type.
\end{proposition}
\begin{proof}
Suppose $q$ is of finite type.
For each holomorphic polynomial $p$ put $L_p=\Gamma^*p$.
We first show that $L_p$ is smooth up to the boundary near $q$.
Use $p=P_Da$ with $a$ smooth and flat on $\partial D$.
Put $s(w)=\delta_G(w)$. Then $P_G\Gamma^*a=L_p$ and
$\Gamma^*a$ is square integrable
with every weight $s^{-N}$ by change of variables, flatness and
the boundary distance powers. Choose a smooth positive radius
$R$ on $G$, equal to $s/4$ near the boundary and satisfying
\[
     R(w)\le\tfrac14\min\{s(w),\dist(w,\partial G)\}.
\]
For $u=\Gamma^*a$ put
\[
 \widetilde u(z)=\int_G u(w)\,R(w)^{-2n}
                   \chi((z-w)/R(w))\,dV(w),
\]
where $\chi$ is smooth, radial, supported in the unit ball
and of integral one.
Differentiation and Cauchy--Schwarz give all orders of decay
for every derivative, since $s(z)\asymp s(w)$ on the support.
Fubini is justified by the same bounds with $|u|$.
The mean value property gives $P_G\widetilde u=L_p$.
Thus every $L_p$ is smooth near $q$.

We use the determinant argument of Li \cite{Li}.
For a linear form $\ell$ and a polynomial $p$ set
$S_p=\prod_i p(x_i)$ and $H_\ell=\det[L_{\ell^{a+b}}]_{0\le a,b<m}$.
For any integer $k\ge0$, Vandermonde factorization gives
\[
 H_\ell S_p^k=\det[L_{\ell^{a+b}p^k}]_{0\le a,b<m},\qquad
 H_\ell=\frac{\prod_{i<j}(\ell(x_i)-\ell(x_j))^2}{\prod_i J(x_i)}
\]
on regular fibres, with the first identity extending throughout $G$.

At $q$ take an interior normal ball
of radius $r/4$ at depth $r$. The image of $\{|J|\le r^{n+1}\}$ has
volume $O(r^{2n+2})=o(r^{2n})$, so there is a fibre in the ball with every
$|J(x_i)|>r^{n+1}$. By \eqref{tracepowers} and Cauchy's estimates,
$|F'|\le Cr^{-1/b}$ and $|F''|\le Cr^{-2/b}$ in balls of radius
$c r^{1/b}$ there. The least singular value at each node is at
least $c r^{n+1+(n-1)/b}$. Taylor's formula for two nodes in the same
ball gives $|x_i-x_j|\ge c r^{n+1+(n+1)/b}$, also true for more distant
nodes. One fixed $\ell$ separates these differences up to a fixed
factor along a subsequence by compactness of the unit directions.
Thus $|H_\ell|\ge c r^K$ there for some $K$, ruling out flatness.

By Lemma~\ref{division}, every $S_p$ is smooth up to the
boundary near $q$. Taking $p(x)=v_0+\sum_a v_a x_a$ and using
polynomial interpolation in $v$, we obtain continuity of every
coefficient of the inverse tuple at $q$. The limit on the
normal line is therefore constant.
\end{proof}

\section{Separation of inverse branches away from the critical locus}\label{critical}

We prove the following local form of Theorem~\ref{criticalmain}.
Its usefulness is that the critical values of other inverse
branches need not be excluded from a neighbourhood in $G$.

\begin{proposition}\label{crit:local}
If $F$ is of class $C^2$ up to the boundary near each point
of $A_F$, then $F$ extends H\"older continuously to $\overline D$.
\end{proposition}

The idea is to separate the inverse branches near the part of
$\partial D$ where regularity is unknown. We can then use reflection
in both directions. To exclude a zero we adapt Li's argument
on a strip \cite{Li} to these local inverses.

\subsection{Separation of the branches}

Call a point of $\partial D$ regular if $F$ is locally $C^2$ up
to the boundary there and $F'$ is invertible at the point. By
the Hopf argument of Lemma~\ref{regularsource}, at every point
of local $C^2$ regularity we have $\delta_G\circ F=b\delta_D$
with $b>0$ up to the boundary. At a regular point the real
inverse function theorem therefore gives an inverse on a full
relative neighbourhood of the image.

We first check that at most $m$ points of local $C^2$ regularity
can have the same image
$q\in\partial G$. Indeed, let $t\downarrow0$ along a sequence
on which the inverse tuples over $q+tW$ converge on compact
subsets of $\{\re N_G(q)W<0\}$. The limiting symmetric coefficients
are constant on $N_G(q)W=-1$ by Liouville's theorem. For each
such preimage $p$ take $V$ with $N_G(q)F'(p)V=-1$. Then $p+tV$
is interior by transversality, and
$(F(p+tV)-q)/t\to F'(p)V$. Hence all these points occur in
the same limiting tuple.

Suppose $p\notin A_F$ and $F$ is locally $C^2$ at $p$.
Take a closed ball about $p$ in this neighbourhood missing the
closure of the critical locus and containing no other point
over $F(p)$. Its spherical part in $\overline D$ has image
bounded away from $F(p)$. Over a sufficiently small simply
connected neighbourhood in $G$ of this boundary value each
component meeting the ball thus projects properly and without
ramification, hence biholomorphically. The inverse $g$ on the
component containing the short inward normal $p_t$ tends to
$p$ at $F(p)$. Since $\delta_G(F(p_t))\asymp t$, Cauchy's
estimate gives $t|g'(F(p_t))|=o(1)$. For a unit vector in
the kernel of $F'(p)$ we would have $F'(p_t)V=O(t)$, contrary
to $g'F'V=V$. Thus $p$ is regular.

We have proved that every boundary point outside $A_F$ at
which $F$ is locally $C^2$ is regular. This is the fact that
allows us to separate branches by making a cut in the source.

Let $E_X$ be the compact set where $F$ fails to be locally
$C^2$ up to $\partial D$. If it is empty we are done. Otherwise
choose relative neighbourhoods $U'\Subset U$ of $E_X$ in
$\overline D$ with $\overline U$ disjoint from the closure
of the critical locus. Fix a cluster value $q$ of $E_X$.
Over all sufficiently small simply connected neighbourhoods
of $q$ in $G$ obtained by flattening the boundary, every
component of the inverse image meeting $U'$ stays in $U$.
Otherwise take shrinking neighbourhoods and points of these
components on the relative frontier of $U$. A subsequence
tends to a regular point over $q$. Its inverse on a full smaller
neighbourhood has image disjoint from $\overline{U'}$. The
image of the section is open and closed in the inverse image
of that neighbourhood, a contradiction. Each component meeting
$U'$ therefore gives a single inverse section.

Take finitely many such neighbourhoods whose smaller concentric
ones still cover all the cluster values of $E_X$. Keep a
separate copy of each target neighbourhood for each selected
section. Identify interior points when their sections give
the same source point, and boundary points over the same value
when the sections have the same germ on the interior side.
On a connected common neighbourhood two sections either agree
or are disjoint, by local invertibility. Thus the charts are
Hausdorff and their changes of coordinates are the identity
in projection coordinates. Write $Y$ for this space, $X$
for the source side and $\pi_X,\pi_Y$ for the projections
to the original coordinates.

In the interior the lifted mapping $f$ identifies these
neighbourhoods biholomorphically. Denote by $E_Y$ the limits
in the added faces of images of sequences tending to $E_X$.
This set is compact by the finite covering and diagonal
selection. All cluster points of the inverse at $E_Y$ lie
in $E_X$, since a single regular cluster point forces the
section to agree locally with the regular inverse. The same
argument gives regular inverses on the remaining faces. Thus
\begin{equation}\label{crit:paired}
  x\to E_X\quad\Longleftrightarrow\quad f(x)\to E_Y
\end{equation}
in the sense of approach to compact sets. We may work on
successively smaller neighbourhoods of these sets, taking images
inside larger ones whenever required. On the intervening compact
boundary pieces both maps have bounded derivatives and comparable
boundary distances. Small vector additions will be made in
projection coordinates. The normal coordinates continue the
charts across their faces with identity changes, so compactness
gives a common radius for these additions.

\subsection{The estimates in either direction}

Interchange $X,Y$ if necessary and let $f$ denote either map.
In projection coordinates set
\[
 d=d_X(x),\qquad v=d_Y(f(x)),\qquad B=f'(x)^{-1},
 \qquad A=f^*\alpha_Y .
\]
Here distances, conormals and forms are those of the corresponding
original domains. Write $n_X=\nabla d_X$ and, for small fixed $r_0$,
\[
 P(x)=-\int_0^{r_0}(r\mapsto f(x+r n_X(x)))^*\alpha_Y .
\]
By \eqref{tracepowers} and interior balls in the two charts,
for a common $A_0\ge1$ we have
\begin{equation}\label{crit:powers}
 c d^{A_0}\le v\le C d^{1/A_0},\qquad |f'|\le C/d,\qquad
 |B|\le C/v .
\end{equation}

Apply Proposition~\ref{normalmean} with $f^{-1}$ as forward map,
on layers of $X$. We explain the localization. Multiply the
tests on each side by fixed smooth spatial cutoffs equal to
one on the next smaller neighbourhood, using \eqref{crit:paired}.
For $h=f$ or $f^{-1}$ with source depth $t$, testing
$\Delta|\pi\circ h|^2$ against the truncated depth gives the
finite integral of $t|h'|^2$ as in Section~\ref{comparison},
where $\pi$ is the projection on the image side. In
\eqref{normalweighted} the derivatives of the extra cutoff cost
at most a constant times the integral of $t|h'|^2+\log(e/t)$,
since $t|\psi'|\le1$ and $\Phi=O(\log(e/t))$. In
\eqref{naturalbound} the integral of $Q_r$ is bounded by
change of variables, since layers of thickness $r$ have volume
$O(r)$ on the finite charts. The Laplacian of $t^2$ times the
combined cutoff stays bounded. Here $\log|\det B|$ is harmonic
and $O(\log(e/d))$ in absolute value. Testing against
$\chi\Phi_r(d)$ therefore bounds its integral with weight
$\chi/d$ on $r<d<2r$ in absolute value. Also
$|\widetilde N_X B|\ge cd$ by multiplication by $f'$.
Thus in \eqref{rowmean} we can take $S=|\widetilde N_X B|^2$,
since the almost holomorphic extension of sufficiently high order
and the polynomial bounds on $B,B'$ give $\Delta_0\log S\ge-C$.
The remaining change of measure is unchanged, using
$\int e^{-|\log(t/r)|}\dd V_Y/t\le C$ on the finite charts.

Proposition~\ref{targetreflection} and Lemma~\ref{edgezeros} now
apply with the one entry $f(x)$. The transverse line estimates
are local and the balls and tangential discs fit in the
larger charts. With $P_0$ the primitive of \eqref{scalarprimitive}
we obtain
\begin{equation}\label{crit:ref}
 e^{P_0}d/v\le C,\qquad
 e^{P_0}\widetilde N_X B=M N_Y(f)+O(d^\kappa),\qquad
 |\im M|\le C d^\kappa .
\end{equation}
Here and below $\kappa>0$ may decrease. The trace of $M$ is
continuous and nonnegative. At a positive trace \eqref{scalarK}
gives $e^{P_0}d/v\ge c_\epsilon d^\epsilon$ locally for each
$\epsilon>0$.

For a velocity $V$ at the centre of a holomorphic disc of fixed
radius, $|f'V|\le C$ and $\sigma_Y(f'V)\le C d^\kappa$.
Indeed use \eqref{onedepth}, \eqref{crit:powers} and interpolation
as in Section~\ref{new:transport}. Thus $\dd A$ is $O(d^\kappa)$
on two such velocities by \eqref{scalardalpha}. In particular
$|\dd A|\le C d^{-2+\kappa}$. Differentiating the segment
integral for $P$ gives $A$ at its initial point, a bounded
endpoint term and an error bounded by
$C\int_0^{r_0}(d+r)^{-2+\kappa}\dd r$. Hence
\begin{equation}\label{crit:prim}
 |\dd P-A|\le C d^{-1+\kappa},\qquad |P-P_0|\le C .
\end{equation}
For the second bound rescale a transverse disc at depth $t$
in units of $t$. By \eqref{scalarZ} the $L^2$ norm of
$\nabla(P-P_0)$ on subdiscs of radius $h$ is at most
$Ct^\kappa h^\theta$ for some $\theta>0$. Poincar\'e's
inequality on dyadic discs gives oscillation $O(t^\kappa)$.
Sum over dyadic heights up to a fixed interior height.

For a holomorphic disc $\gamma$ in a smaller chart with
$t/2\le d\circ\gamma\le 2t$ and $|\gamma'|\le1$ put
$\tau=1-|\zeta|$. We shall use
\begin{equation}\label{crit:disc}
 |\gamma^*(\dd P-A)|\le C\tau^{-1+\kappa},\qquad
 |H|\asymp e^{P\circ\gamma}\quad\text{for some }H\in\mathcal O(\D).
\end{equation}
For $t\ge\tau$ the first bound follows from \eqref{crit:prim}.
Otherwise translate the disc of radius $c\tau$ about $\zeta$
by the constant vector $r n_X(\gamma(\zeta))$ for
$r\le\min(\tau,r_0)$. Its depth is comparable to $t+r$ by
transversality. In the differentiated integral the velocities
are $n_X$ and $\gamma'+r Dn_X\gamma'$ in real notation.
Use the translated disc for $\gamma'$ and balls of radius
$c(t+r)$ for the other terms. The integrand is bounded by
$C(t+r)^{-1+\kappa}/\tau$ up to this height, and by
$C(t+r)^{-2+\kappa}$ thereafter. This gives the first bound.
For the second, a potential for the divergence of the error
form is bounded. Indeed convolve its zero extension with the
gradient of the logarithmic kernel and use the mass bound
$O(h^{1+\kappa})$ on discs of radius $h$. After subtraction
the absolute Laplacian is at most
$C\Delta|\pi_Y\circ f\circ\gamma|^2$. Harmonic replacement
on concentric discs changes the function by a bounded amount,
by the maximum principle. Take a limit, adjoin a harmonic
conjugate and exponentiate.

\subsection{The inverse derivative}

We need a bound even at a zero of the scalar. Here one row
suffices. We claim that for some $\delta>0$
\begin{equation}\label{crit:gain}
                          d e^P|B|\le C d^\delta .
\end{equation}

Write $\widetilde N_X=c\,a$, $a e_n=1$, in the transverse
coordinates of Section~\ref{new:transport}. We prove
\begin{equation}\label{crit:transport}
 e^{P(\gamma)}|(\bar\partial_\zeta a(\gamma))B(\gamma)|
                         \le C t^\kappa/\tau .
\end{equation}
No division by the scalar $M$ will be made. Rescale at the point
of the parameter disc in units of $\tau/4$, write $z$ for the
new parameter, and use the bidiscs
\[
  w=\gamma(z)+(b+p u)e,\qquad p=t+b,\qquad 0\le b\le t^{1/4}
\]
of Section~\ref{new:transport}. The estimate immediately before
division in the proof of \eqref{new:pre}, with $vB\xi$ in
place of $d_iY_i\xi$, gives
\begin{equation}\label{crit:pre}
 e^P|(\bar\partial_z a)B|\le C_\eta p^{-\eta}
                        \big((t/p)^{1/2}+p^{1/2}\big)
                         \quad(\eta>0).
\end{equation}
Indeed $e^P\le Cv/p$ by \eqref{crit:ref} and \eqref{crit:prim}.
The discs giving the Levi bound for $vB\xi$ are obtained by
applying $f^{-1}$ to balls of radius $c'v$ on $Y$.

On a smaller fixed bidisc take $L$ by integration of the
pullback of $A$ along radii, with central value $P(w(0,0))$.
Suppress pullbacks. Then $|\dd L-A|\le Cp^\kappa$ by the
curvature bound on disc velocities. The derivatives of $L$
of every fixed positive order are bounded on smaller bidiscs,
by the integral formula and Cauchy's estimates for the projected
map. We have $L-P=O(1)$ there by \eqref{crit:disc} on the translated disc at $u=0$
and \eqref{crit:prim} along the $u$-lines. In applying
\eqref{crit:disc} one may replace $1/2,2$ by fixed positive
bounds, as is clear from the proof. On $z=0$ we have
the better bound $L-P=O(p^\kappa)$, since $w_u=p e$.

With $N=N_Y(f(w))$, set
\[
 V_0=4N^*,\qquad V_j=\frac{V_0+e_j}{1+N e_j}\quad(1\le j\le n),
 \qquad R_j=e^L c\,aB V_j,\qquad Q=e^L c(\bar\partial_z a)B .
\]
The denominators have modulus at least $1/2$. By \eqref{crit:ref},
$R_j=O(1)$, $\im R_j=O(p^\kappa)$ and $R_j-R_0=O(p^\kappa)$.
In either parameter direction
$N\bar\partial V_j=-A^{0,1}+O(p^\kappa)$, by differentiation
of $NV_j=1$ and the calculation following \eqref{scalarerrors}.
Since $B$ is holomorphic, $e^L|B|\le C/p$ and
$\partial_{\bar w_n}\widetilde N_X=O(p^2)$, we obtain
\begin{equation}\label{crit:comm}
 \bar\partial_u R_j=O(p^\kappa),\qquad
 \bar\partial_z R_j=R_j\bar\partial_z\log c+QV_j+O(p^\kappa).
\end{equation}
Indeed the term from $\bar\partial L$ cancels the normal part
of the derivative of $V_j$, and the remaining row error in
\eqref{crit:ref} is multiplied by a bounded derivative.

For either real derivative $D_u$ in the $u$-plane, $D_uR_j$
is $O(p^\kappa)$ against test functions of $C^1$ norm at most
one, by the first equation and the bound on $\im R_j$.
Differentiate the second equation weakly and use
$D_u\bar\partial_z\log c=O(p)$. Also subtract the equations
for $j$ and $0$. We get
\[
 D_u(QV_0)=O(p^\kappa),\qquad Q(V_j-V_0)=O(p^\kappa)
\]
against tests of $C^2$ norm at most one with compact support.

These estimates hold pointwise on smaller bidiscs with a smaller
positive exponent. In fact $QV_j=O_\eta(p^{-\eta})$ for every
$\eta>0$ by \eqref{crit:pre}, and all derivatives of a fixed
order $l$ are bounded by $C_l p^{-M_1}$ with $M_1$ independent
of $l$. To see this use Cauchy's estimates on a larger bidisc
for $B$, the power bounds for $v$ and the derivative bounds for
$L$ and the composed smooth coefficients. Interpolation with
arbitrarily high orders gives $O_\eta(p^{-\eta})$ for derivatives
through order two as well. Convolution in four real variables
at radius $p^\epsilon$ therefore costs $O(p^{\kappa-6\epsilon})$
in the weak estimates and $O_\eta(p^{\epsilon-\eta})$ in the
approximation. Take $0<\eta<\epsilon<\kappa/6$.

On $z=0$ we can now replace $L$ by $P$ in the values of $QV_j$
with a power error. Thus $e^P c(\bar\partial_z a)B V_0$
varies by at most $Cp^{\kappa'}$ along the central $u$-disc,
and the other contractions differ from this one by the same
bound, for some $\kappa'>0$. At $b=t^{1/4}$ all are small by
\eqref{crit:pre}. Join this point to $b=0$ in $O(\log(e/t))$
steps of length at most a small fixed multiple of $p$.
The sum of the errors is bounded by a positive power of $t$.
Since $e_j=(1+Ne_j)V_j-V_0$, undoing the rescaling proves
\eqref{crit:transport}.

For each coordinate column $\xi$ put $D_\xi=d e^P|B\xi|$.
This is bounded. On a closed smaller neighbourhood of $E_X$
it is $O(d)$ near the boundary away from $E_X$ on compact
regular pieces, since $P$ is bounded there. Take $0<\delta<
\min(\kappa/4,1/4)$ for \eqref{crit:transport}. If
$d^{-\delta}D_\xi$ is unbounded, take the maxima $M_k$ of
\[
          e^{A_1|\pi_X|^2}d^{-\delta}D_\xi
\]
on this neighbourhood with $d\ge2^{-k}$. As in
Subsection~\ref{new:column}, $M_{k+1}\le2M_k$ for arbitrarily
large $k$. The maximizing points $y$ approach $E_X$, hence
a fixed chart radius is available inside the neighbourhood.
Put $t=d(y)$ and $D_*=D_\xi(y)\ge t^\delta$ for large $k$.

Use projection coordinates. For a trial disc $\gamma$ as in
\eqref{crit:disc} centred at $y$, put $w=\gamma(\zeta)$ and
\[
 Z=\frac{t H B(w)\xi}{D_*}\exp(2A_1\ip{w-y}{y}).
\]
This column is holomorphic. For the unit row $\lambda$ in
the direction of $(B(y)\xi)^*$ we have
\[
 |\lambda Z(0)|\ge c_*,\qquad |Z|\le C_* e^{-A_1|w-y|^2},
\]
with constants independent of $A_1$, by the maximum inequality.
By \eqref{crit:ref}, \eqref{crit:prim} and \eqref{crit:transport},
\[
 |a Z|\le C_{A_1}t^{1-\delta},\qquad
 |\bar\partial(aZ)|\le C_{A_1}\min(1,t^{1+\kappa-\delta}/\tau).
\]
Interpolation and \eqref{new:whit} give
$\|\mathcal D\bar\partial(aZ)\|_\infty=o(t)$ as in
Subsection~\ref{new:column}. Thus after rotation the holomorphic
column $V=Z-(aZ-\mathcal D\bar\partial(aZ))e_n$ satisfies
\[
 |V|\le C e^{-A_1|w-y|^2},\qquad |N_X(w)V|\le Ct,\qquad
                    \re\lambda V(0)\ge c>0
\]
with $C,c$ independent of $A_1$ for large $k$. Here
$N_X-ca=O(t)$.

The concluding fixed point argument of Subsection~\ref{new:column}
applies in this single chart. In particular the row $\lambda$
is fixed as the trial disc varies, so the real lower bound
survives the partition of unity. With $C_0>2C$ and a fixed
radius $R$ satisfying $C_0R<1/16$, small enough for the chart,
the fixed disc has derivative equal to the selected column.
Parseval's identity and the mean inequality give
$\log c\le\log C_0-A_1 R^2c^2/4$, impossible for large $A_1$.
This proves \eqref{crit:gain}.

\subsection{The two zero sets}

Define $Z_X$ by vanishing of the trace in \eqref{crit:ref}.
By \eqref{crit:prim}, \eqref{crit:gain} and
$N_X-\widetilde N_X=O(d)$ this is equivalent to
$e^P|N_X B|\to0$. At a positive trace this norm is bounded
below. Thus $Z_X$ is independent of the charts, closed and
contained in $E_X$, since both maps are regular elsewhere.
Define $Z_Y$ in the same way for the other direction.

At $p\in Z_X$ take the transverse line containing the inward
normal $p_t=p+t n_X(p)$. Lemma~\ref{edgezeros} gives
\[
 e^{P_0}\widetilde N_X B=M(N_Y(f)+O(t^\nu)),\qquad
                   |M|\le C_p t^2
\]
at $p_t$, for some $\nu>0$. Multiplication by $f'$ gives
$e^{P(p_t)}\le C_p t^{1+\sigma}$ for some $\sigma>0$.
Indeed $|f'|\le C/t$ and $|N_Y(f) f'|\le Ct^{-1+\nu'}$
for some $\nu'>0$ by the velocity estimate preceding
\eqref{crit:prim} on balls of radius $ct$. Hence for small
fixed $t_0$,
\begin{equation}\label{crit:rad}
 R_L=\int_{2e^{-L}}^{t_0}(t\mapsto f(p_t))^*\alpha_Y
             =-P(p_{2e^{-L}})+O(1)\ge(1+\sigma)L-O(1).
\end{equation}

Near a positive trace \eqref{crit:gain} and the lower bound
for $e^{P_0}d/v$ give, for some $\eta>0$,
\begin{equation}\label{crit:pos}
      v\,|(f^{-1})'(f(x))|\le C d^{\delta/2}\le C' v^\eta .
\end{equation}
If $x_j\to p\notin Z_X$ and $f(x_j)\to q$, integrate this
estimate along inward normals from $f(x_j)$ to depth $t$.
Their inverse images remain within distance $Ct^\eta$ of $x_j$,
since the estimate up to the first exit prevents exit for
$t$ small and $j$ large. Thus $f^{-1}(q_t)\to p$ as $t\to0$.
This excludes $q\in Z_Y$ by \eqref{crit:rad} for the inverse.
In fact $\alpha_X(p)$ integrates to a bounded endpoint
difference and the remaining integrand is $o(1)/t$ by
Cauchy's estimate. Interchanging $X,Y$ and using
\eqref{crit:paired} and compactness, we see that if either zero
set is nonempty then both are nonempty and
\begin{equation}\label{crit:pair}
                 x\to Z_X\quad\Longleftrightarrow\quad f(x)\to Z_Y.
\end{equation}

\subsection{Estimates on a strip}

The radial integral in \eqref{crit:rad} grows faster than $L$.
We shall compare it with the integral on a holomorphic strip
in the boundary. The coefficient of $w-u$ in \eqref{crit:strip}
will be essential in this comparison.

Put $\Sigma=\{|\im z|<\pi/2\}$. Let $0\le T=T_L\le C_0L$ and put
\[
 \mathcal R_L(R,s)=\{z:-R<\re z<T_L+R,\ |\im z|<s\}.
\]
Consider a family of holomorphic maps $k_L$ into either boundary
or the corresponding interior. For every fixed $R>0$ and
$0<s<\pi/2$ we require that $\mathcal R_L(R,s)$ be contained
in the domain of $k_L$ for all sufficiently large $L$. In the
interior case we also require
\[
                e^{-CL}\le v_{k_L}\le e^{-cL}
                    \quad\text{on }\mathcal R_L(R,s),
\]
where $C,c>0$ may depend on $R,s$. The family $k_L$ is the
same for all $R,s$. We use this convention also on products
of rectangles. Write $k=k_L$ and define $\phi_k$ by integrating
$A=k^*\alpha$ from zero horizontally and then vertically.

On smaller rectangles $|A|\le C$ and
$\dd A=O(e^{-c'L})$, by the velocity estimates and
\eqref{scalardalpha}. This holds also on products of two
rectangles. Differentiating the integrals gives
$\dd\phi_k=A+O(e^{-c''L})$. For boundary maps the errors
vanish. For interior maps we claim
\begin{equation}\label{crit:strip}
 \left|\log\frac{v_k(w)}{v_k(u)}-\int_u^w k^*\alpha\right|
               \le w-u+o(L),\qquad 0\le u\le w\le T .
\end{equation}
Indeed put $\beta=\dd\log v_k-A$. On each interval of
bounded length the squared integral of $\beta$ on a smaller
rectangle is bounded by testing \eqref{onebranch} with a
squared cutoff and absorbing the term $Cv_k|\beta|^2$.
Fix a nonzero real $\psi\in C^\infty_0(-\pi/2,\pi/2)$ and choose
$s<\pi/2$ with $\supp\psi\subset(-s,s)$. Multiply the same
inequality by $\chi(x)\psi(y)^2$, where $0\le\chi\le1$ equals
one on $[u,w]$, vanishes outside $[u-1,w+1]$ and has bounded
derivative. Completing the square in the $y$ component gives
\[
 \int_u^w\int\psi^2|\beta_x|^2\,\dd y\,\dd x
 \le (w-u)\int|\psi'|^2\,\dd y+O_\psi(1)+o(L).
\]
Here subscripts denote components. The horizontal integral of
$\beta$ over $[u,w]$ at any height in the support differs
from its value at zero height by $O_\psi(\log(e+L))$.
Apply Stokes' formula, using the bound on $\dd A$ and
\eqref{onedepth} in both directions along fixed finite chains
of discs on the vertical sides. By Cauchy--Schwarz the absolute
value of the central integral is at most
$(w-u)\|\psi'\|_2/\|\psi\|_2+o_\psi(L)$, uniformly in $u,w$.
Since the first Dirichlet eigenvalue on $(-\pi/2,\pi/2)$ is
one, $\|\psi'\|_2\ge\|\psi\|_2$. Hence
\[
 \limsup_{L\to\infty}\ \sup_{0\le u\le w\le T_L}
 \frac{1}{L}\left(\left|\int_u^w\beta\right|-(w-u)\right)
 \le C_0\left(\frac{\|\psi'\|_2}{\|\psi\|_2}-1\right).
\]
Now approximate $\cos y$ in $H^1_0(-\pi/2,\pi/2)$ to obtain
\eqref{crit:strip}. On a fixed narrower strip $|\im z|<s$
this argument would give the coefficient $\pi/(2s)$.

We also need holomorphic columns in the projection frame with
\begin{equation}\label{crit:column}
     |V_k|\le e^{\phi_k+o(L)},\qquad
                   N(k)V_k=e^{\phi_k}(1+o(1)).
\end{equation}
For a boundary map we require equality in the second relation
and $V_k(0)=E(k(0))$. Extend $\phi_k$ on the real interval of
a slightly larger rectangle constantly at both ends, obtaining
a Lipschitz function $g$. Put
\[
 J(z)=\pi^{-1/2}\int_\R e^{-(z-u)^2}g(u)\,\dd u,\qquad
                   R_0=e^{J-\phi_k}N(k).
\]
The entire function $J$ differs from $\phi_k$ by $O(1)$
there, by the Lipschitz bound and the integral of the Gaussian.
Thus $|R_0|\asymp1$ and $\bar\partial R_0=O(e^{-c'L})$ by
the conormal identity following \eqref{scalarerrors}.
The Cauchy transform gives a holomorphic row $R$ within
$O((1+L)e^{-c'L})$ of $R_0$. For boundary maps take $R=R_0$.
On a smaller rectangle $|R'|\le C$. Put $b=R^*/|R|^2$ and
solve
\[
 \bar\partial T_0=b(\bar\partial b)^t-(\bar\partial b)b^t
\]
by the same transform. Then $T_0$ is skew symmetric,
$|T_0|\le C(1+L)$ and $b_1=b+T_0 R^t$ is holomorphic with
$Rb_1=1$, since $R\bar\partial b=0$. Thus $V_k=e^J b_1$
satisfies \eqref{crit:column}. For a boundary map first add
$(I-b_1R)e^{-J(0)}E(k(0))$ to $b_1$ to prescribe the value
at zero.

We choose one column for each $L$. Let $s_j\uparrow\pi/2$.
For fixed $j$ carry out the construction on
$\mathcal R_L(j,s_j)$ starting with $\mathcal R_L(j+1,s_{j+1})$.
Choose $L_j\uparrow\infty$ so that for $L\ge L_j$ the upper
bound in \eqref{crit:column} holds with $L/j$ in place of
$o(L)$ and the relative error in the second relation is at
most $1/j$. Use this column for $L_j\le L<L_{j+1}$.
Thus \eqref{crit:column} holds on every fixed rectangle in
the sense specified above.

\subsection{Exclusion of a zero}

\begin{proof}[Conclusion of the proof of Proposition~\ref{crit:local}]
Suppose the two zero sets are nonempty. Put
\[
 a=\max_h\inf_{t>0}\frac{\phi_h(t)}t ,
 \qquad h:\Sigma\to Z_X\ \text{or}\ Z_Y\ \text{holomorphic}.
\]
The families are compact. Indeed Cauchy's estimates on the
projections bound lengths of images of short paths on compact
subsets. Compactness of the target and convergence in local
charts then give normality and convergence of derivatives.
The infimum is upper semicontinuous, and $0\le a<\infty$ by
constant maps and the derivative bound on the real axis.

For families $k$ approaching the respective zero sets uniformly
on each of the above rectangles one has
\begin{equation}\label{crit:slope}
           \left|\int_u^w k^*\alpha\right|\le a(w-u)+o(L).
\end{equation}
Otherwise orient a violating interval so its integral exceeds
$a(w-u)+\epsilon L$. Subtract the linear function of slope
$a+\epsilon/(2C_0)$ from the primitive in this orientation,
where $T\le C_0L$. A minimum $x_L$ is at distance at least $cL$
from the final endpoint by the derivative bound. With the sign
chosen according to the orientation, the maps $k_L(x_L\pm z)$
are eventually defined on every compact subset of $\Sigma$,
since the end margins $R$ are arbitrary. A subsequential limit
maps $\Sigma$ into the corresponding zero set. The minimum
inequality at every fixed positive time gives an infimum of
at least $a+\epsilon/(2C_0)$ for this map. This contradicts
the definition of $a$. By \eqref{crit:strip}, the absolute
logarithmic depth change is thus at most $(1+a)(w-u)+o(L)$.

Choose a maximizing $h$ with values in $Z_X$, interchanging
the spaces if necessary, and put $p=h(0)$. Fix $0<\tau<1$.
Set
\[
 T=\frac{(1-\tau)L}{1+a},\qquad L'=L-T=\lambda L,\qquad
 S_L=-\log d_Y(f(p_{2e^{-L}})).
\]
For $0\le x\le T$ we have $\phi_h(x)=a x+o(L)$ uniformly
by maximality and \eqref{crit:slope}. The gradient bound gives
$\phi_h(x)=a\re x+o(L)$ on each $\mathcal R_L(R,s)$.
Choose $V_h$ as in \eqref{crit:column} and form in projection
coordinates
\[
      B(x,y)=h(x)-e^{y-L}V_h(x),\qquad K=f\circ B .
\]
On each fixed product we have
\[
 -C_{R,s}L\le b:=\re y-L+\phi_h(x)
      \le(1+a)T-L+o(L)=-\tau L+o(L).
\]
The displacement is at most $e^{b+o(L)}$. Taylor's formula
in a projection chart and $\cos(\im y)\ge\cos s>0$ give
\[
      d_X(B)=2e^b\cos(\im y)+O(e^{2b+o(L)})\asymp e^b .
\]
Thus $B$ is interior. Both families have the required exponential
depth bounds and approach the zero sets by \eqref{crit:powers}
and \eqref{crit:pair}. For real $y$ one has $B(0,y)=p_{2e^{y-L}}$.

On $0\le x\le y\le T$ let $I_+,I_-$ be the integrals of
$\alpha_Y$ along $k_+(t)=K(t,t)$ and $k_-(t)=K(t,T)$,
respectively, from $0$ to $T$. Stokes' theorem gives
\[
                    I_+-I_-=R_L-R_{L'}+o(L),
\]
since the remaining side is traversed downwards and the
curvature integral is $O(L^2 e^{-c'L})$. At the common endpoint
$S_*=-\log d_Y(K(T,T))\le A_0\tau L+o(L)$. The logarithmic
depth bound for $k_+$ and \eqref{crit:strip} for $k_-$ yield
\begin{equation}\label{crit:sides}
 S_L\le (1-\tau)L+S_*+o(L),\qquad
 S_{L'}\le T+I_-+S_*+o(L).
\end{equation}

We claim that $S_L>T+I_+$ for all large $L$. Otherwise for
$k=k_+$ there is a first $t_*\le T$ at which
$t_*+\phi_k(t_*)=S_L$. Put $\beta=\tau/(2A_0)$, choose $V_k$
by the same diagonal construction and use the lift
\[
                  \widetilde k(z)=k(z)-e^{z-S_L-\beta L}V_k(z).
\]
On $[0,t_*]$ we have $t+\phi_k(t)\le S_L$. By the gradient
bound and $S_L=O(L)$, on each rectangle for $[0,t_*]$ we have
\[
 -C_{R,s}L\le b':=\re z-S_L-\beta L+\phi_k(z)
                     \le-\beta L+O_{R,s}(1).
\]
Thus \eqref{crit:column}, Taylor's formula and $\cos s>0$ give
\[
 d_Y(\widetilde k)=d_Y(k)+2e^{b'}(\cos(\im z)+o(1))
                          +O(e^{2b'+o(L)})\asymp d_Y(k)+e^{b'} .
\]
Consequently $\widetilde h=f^{-1}\circ\widetilde k$ is defined
there, has exponentially small depth bounded below by
$e^{-C'L}$, and approaches $Z_X$ by \eqref{crit:pair}.
At zero the displacement of $k$ is $o(d_Y(k(0)))$. Apply
\eqref{onedepth} to $f^{-1}$ on line discs in a projection
chart centred in turn at $k(0)$ and $\widetilde k(0)$ with
radii half their respective depths. Both discs contain the
other point in their inner quarter, and the logarithmic losses
are $o(L)$ after taking logarithms by \eqref{crit:powers}. It follows
that $d_X(\widetilde h(0))=e^{-L+o(L)}$. At $t_*$ the depth
of $\widetilde k$ is at least $c e^{-\beta L}$, so that of
$\widetilde h$ is at least $c' e^{-\tau L/2}$. The logarithmic
depth bound applied to $\widetilde h$ gives the contradiction
\[
       (1-\tau/2)L\le(1+a)t_*+o(L)\le(1-\tau)L+o(L).
\]

By the claim, Stokes' formula and \eqref{crit:sides},
\[
          S_L-R_L\ge S_{\lambda L}-R_{\lambda L}-A_0\tau L-o(L).
\]
Both $S_L$ and $R_L$ are $O(L)$ by \eqref{crit:powers} and Cauchy's
estimate. Thus $b_0=\liminf_{L\to\infty}(S_L-R_L)/L$ satisfies
$(1-\lambda)b_0\ge-A_0\tau$. The choice of $p$ was independent
of $\tau$ and $1-\lambda=(1-\tau)/(1+a)$, so $b_0\ge0$.
The first inequality of \eqref{crit:sides} gives
$\limsup S_L/L\le1$ on letting $\tau\downarrow0$. This
contradicts \eqref{crit:rad}. The argument includes $a=0$.

Both zero sets are therefore empty. Apply \eqref{crit:pos}
with $f$ the inverse section. Near $E_X$, by compactness, we
obtain $|F'|\le C\delta_D^{-1+\eta}$ for some $\eta>0$. On
the remaining compact boundary pieces the derivatives are
bounded. Integration along two short inward normals and a
joining segment at depth comparable to the distance between
the given points proves the H\"older estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criticalmain}]
By Lemma~\ref{regularsource}, $F$ is smooth up to the boundary
near each point of $A_F$. Proposition~\ref{crit:local} applies.
\end{proof}

\contentsgroup{Analytic discs in inverse cluster sets}
\section{Propagation of zeros along boundary discs}\label{sat:section}

We turn to Proposition~\ref{criterion}. If the extension fails,
Corollary~\ref{positive} gives a zero of a boundary trace.
We first show that the zero set is intrinsic. This allows us to
choose a point through which no nonconstant boundary disc passes
and then to use the normal line there.

The scalar $M$ depends on the family of transverse lines and on the
normalization of the primitive $P$ in \eqref{scalarprimitive}. We write
$M$ also for its continuous nonnegative trace. In this section we
impose no sign condition beyond this nonnegativity.

\begin{proposition}\label{sat:zeros}
The zero sets of the traces agree on overlapping charts and define
a closed set $Z\subset\partial G$. For every holomorphic disc
$\gamma:\D\to\partial G$ either $\gamma(\D)\subset Z$ or
$\gamma(\D)\cap Z=\varnothing$.
\end{proposition}

We first compare the primitives. Only a bounded difference is
needed, since the primitive enters the formula for $M$ through
a positive real factor.

\subsection{Integrals along straight segments}

Extend $\alpha_D$ smoothly from a neighbourhood of the boundary to $\overline D$.
Let $[f_i]$ be a bounded holomorphic tuple of degree at most $m$
on a fixed disc or bidisc with values in $D$. On a straight
segment in the parameter space, restrict the tuple to its
complex line. A continuous labelling exists by the local power
parametrizations at the isolated exceptional parameters of this
restriction. This holds even for lines contained in the exceptional
set of the original tuple. Each entry is absolutely continuous
on compact segments, by the same parametrizations. We integrate
$A=\sum_i f_i^*\alpha_D$ by summing the integrals along these
entries, counting multiplicities. The result is independent of
the labelling.

\begin{lemma}\label{sat:length}
On every fixed smaller concentric disc or bidisc the total variation
of a full labelling along a straight segment is uniformly bounded.
Translating the segment by a vector of length at most $h$ changes
the integral of $A$ by at most $Ch^\nu$ for some $\nu>0$, uniformly
over the segments and tuples.
\end{lemma}
\begin{proof}
Subdivide the segment into a bounded number of pieces which,
in an affine coordinate, lie in $[-1/2,1/2]$ with the tuple
defined on $\D$. By \eqref{match} each continuous choice has
a uniform $1/m$-H\"older modulus on the original segment.
Indeed, on a subinterval of length $l$ all entries lie in the
union of balls of radius $Cl^{1/m}$ about the initial values,
and each choice stays in one connected component.

For a scalar complex coordinate of the entries write $\lambda_j(z)$.
For real $s$ consider the holomorphic function
\[
 R_s(z)=\prod_{j,k}
       \big(\lambda_j(z)+\overline{\lambda_k(\bar z)}-2s\big).
\]
It is symmetric in each list. For $|s|$ in a fixed bounded range
containing the real projections, Jensen's formula bounds the number
of zeros in $|z|\le1/2$ by $C(1+\log^-|R_s(0)|)$, except at
the finitely many $s$ giving $R_s(0)=0$. This bound is integrable
in $s$ with a uniform integral, since $R_s(0)$ is a product of
at most $m^2$ linear factors of leading coefficient $-2$. Every crossing
of level $s$ by a real coordinate of a lift requires such a zero.
For any partition, sum the lengths of the intervals between
successive real values by integrating the crossing counts.
This bounds the total variation. Use also $-i\lambda_j$ and sum
over all coordinates and entries.

To compare the two integrals, parametrize the segments on $[0,1]$.
Their tuples at the same parameter have matching distance at most
$Ch^{1/m}$ by \eqref{match}.
Use a mesh of size $l=h^{1/(2m)}$ on the unit parameter
interval. On each mesh interval group the initial entries
of the first tuple by taking the connected components of
balls of radius $C_4 l^{1/m}$ about them. Choose $C_4$ large
enough that both labelled families stay in their respective
components and that the endpoint matchings respect these
components. This follows by matching at the initial endpoint,
then using the modulus on the interval. Each component has
diameter $O(l^{1/m})$. Freeze the form at one entry of each
component. The total error on all intervals is
$O(l^{1/m})$ by the variation bound. For the constant forms
the two sums of endpoint differences differ by $O(h^{1/m})$
per interval. The asserted bound follows from
$l^{1/m}+h^{1/m}/l=O(h^\nu)$.
\end{proof}

\begin{lemma}\label{pt:rect}
Suppose that on the bidisc, for fixed $0<c<C$ and sufficiently
small $p>0$,
\[
                 p^C\le\delta_D(f_i)\le p^c
\]
for each entry. On every fixed smaller bidisc every rectangle $B$
which is the product of two straight segments, one in each
coordinate, satisfies
\[
                        \left|\int_{\partial B} A\right|
                                  \le C_1p^\kappa
\]
with $\kappa>0$ independent of $p$ and $B$.
\end{lemma}
\begin{proof}
On an intermediate bidisc the ordinary coefficients of $A$ are
in $L^2$, and distributionally
\begin{equation}\label{pt:curl}
       \dd A=\sum_i f_i^*\dd\alpha_D,\qquad
       \|\dd A\|_{L^1}\le C_2 p^{\kappa_0}
\end{equation}
for some $\kappa_0>0$. Indeed, test the Laplacians of
$\sum_i |f_i|^2$ and $\sum_i H_D(f_i)$ on coordinate discs and
integrate in the other coordinate. By \eqref{normallevi} the
integrals of $\sum_i|Df_i|^2$ and $\sum_i\sigma_D(Df_i)^2$
are bounded by $C_3$ and $C_3p^c\log(e/p)$ respectively, with
squares summed over coordinate directions. Apply
\eqref{scalardalpha} and Cauchy--Schwarz. The exceptional set is
contained in the zero set of a nonzero holomorphic moment
determinant as in Section~\ref{tracesection}. The logarithmic
cutoffs of Section~\ref{comparison} justify the distributional
identity since the error is bounded by the product of the
$L^2$ norm of $A$ and the $L^2$ norm of the cutoff gradient.

Convolve $A$ with a smooth approximate identity of radius $h$
in four real dimensions. By Fubini, the integral of the convolution
on each side is the average of the translated integrals, since
almost every translate meets the exceptional set in a set of
length zero. By Lemma~\ref{sat:length} the error on each side
is $O(h^\nu)$. Stokes' formula for the convolution and
\eqref{pt:curl} therefore bound the circulation by
$C_4(h^\nu+h^{-4}p^{\kappa_0})$. Choose $h=p^{\kappa_0/8}$.
\end{proof}

\subsection{Comparison of the primitives}

Use a finite covering by smaller target charts with room
for enlargement. In each choose a constant strictly inward
unit vector $v$ parallel to its transverse complex line.
For a fixed small $h_0>0$ put
\[
  B_v(w)=-\int_{0}^{h_0}\sum_i
                 \alpha_D\left(\frac{\dd}{\dd r}x_i(w+rv)\right)
                      \,\dd r .
\]
The base point of each form is the corresponding entry.

\begin{lemma}\label{pt:compare}
Uniformly on smaller charts,
\begin{equation}\label{pt:primitive}
                       P(w)=B_v(w)+O(1).
\end{equation}
The primitives in two intersecting charts differ by a bounded
amount on the overlap. If $w:\D\to G$ is holomorphic with image
in a smaller chart and $p^C\le s(w(z))\le p^c$ for fixed $0<c<C$,
then on every fixed smaller concentric disc
\begin{equation}\label{pt:osc}
                       \osc(P\circ w)\le C_1
\end{equation}
uniformly for sufficiently small $p$.
\end{lemma}
\begin{proof}
For \eqref{pt:primitive} subdivide $0\le r\le h_0$ into
$[0,s]$ and dyadic intervals $[l,2l]$ starting at $l=s$,
shortening the last one. At each step of scale $l$ the
difference between the increment of $P$ and
the sum of the integrals is $O(l^\delta)$ for some
$\delta>0$. Indeed in units of $l$ we may cover the segment
by a bounded number of interior discs with a fixed margin.
On these discs $\dd P=A-Z_{\rm err}$ with
$\|Z_{\rm err}\|_2\le C l^\kappa$ by \eqref{scalarZ}. Here $Z_{\rm err}$ denotes the error form $Z$ of \eqref{scalarZ},
pulled back to the affine coordinate, which preserves its
$L^2$ norm as a one-form. Translate a subsegment normally
to itself by distances in $[0,h]$ in these units. The endpoint
values change by $O(h^\nu)$ by the uniform H\"older modulus
of $P$ after rescaling. The integral of $A$ changes
by the same order, decreasing $\nu$, by the translation estimate
of Lemma~\ref{sat:length}. On almost all translates
the identity for the increment holds by absolute continuity
on lines. The average cost of $Z_{\rm err}$ is at most
$C h^{-1/2} l^\kappa$ by Cauchy--Schwarz. Take $h=l^\kappa$.
Summing the resulting powers and using boundedness at
the inner endpoint gives \eqref{pt:primitive}.

For the comparison on overlaps interpolate linearly between
$v$ and $v'$ by $v_z=(1-z)v+zv'$ for $0\le z\le1$ and put
$w(z)=w$, $p=s(w)$, $0<c<1<C$. For \eqref{pt:osc} join the
two given parameters by a segment in the smaller disc, and put
$v_z=v$. In both cases use the holomorphic map of two variables
\[
                        (z,r)\longmapsto w(z)+r v_z .
\]
For real $r\in[0,h_0]$ the depths are comparable to $s(w(z))+r$.
Subdivide the $r$-interval into $[0,p^C]$ and dyadic intervals
$[l,2l]$ starting at $l=p^C$, shortening the last one. Use
$l=p^C$ also on the first interval. In units of $l$ in the
second coordinate these rectangles have complex neighbourhoods
of fixed size on which
\[
                 c_1 l\le s(w(z)+r v_z)\le C_2(l+p^c).
\]
Indeed the inward directions remain strictly transverse for
$z$ in a fixed complex neighbourhood of the segment, and a
small complex perturbation in $r/l$ changes the depth by at
most a small multiple of $l$.

Since $p^c\le l^{c/C}$, the inverse tuple has depths bounded
above and below by fixed powers of $l$ by \eqref{tracepowers}.
Subdividing into a bounded number of rectangles at each scale,
we may therefore apply Lemma~\ref{pt:rect} to bound the circulation
by $C_3l^{\kappa'}$ with $\kappa'>0$. These bounds are summable.
The horizontal integrals cancel except at $0$ and $h_0$, where
they are bounded by Lemma~\ref{sat:length} on the parameter
segments. Thus the two vertical integrals differ by a bounded
amount. Now apply \eqref{pt:primitive}.
\end{proof}

\subsection{Comparison with a positive harmonic function}

\begin{proof}[Proof of Proposition~\ref{sat:zeros}]
First work on the overlap of two charts. Write $Y_i=F'(x_i(w))$
and $d_i=\delta_D(x_i(w))$. For the two extensions $R_1,R_2$
of the target conormal in common coordinates, the overlap
calculation in Section~\ref{new:transport} gives
\[
             d_i |(R_1-R_2)Y_i|
                        \le C_\epsilon s^{3/2-\epsilon}.
\]
This estimate precedes division by $k_i$ and uses only the
estimates on discs in source balls and Levi Cauchy--Schwarz.
Write $K_0^{(j)}$ for the product of enlarged rows formed
with $R_j$. Replace the factors one by one, using
$d_i|R_jY_i|\le C_\epsilon s^{1-\epsilon}$ from \eqref{br:rows}
and $e^{P_1}s^m/\prod_i d_i\le C$ from
Proposition~\ref{targetreflection}. For $m\epsilon<1/6$ we obtain
\[
           e^{P_1}|K_0^{(1)}-K_0^{(2)}|\le C s^{1/3}.
\]
Contraction with $R_0^*/|R_0|^2$ in the notation of
Section~\ref{productscalar} gives
\[
                M_1(w)=e^{P_1(w)-P_2(w)}M_2(w)+O(s^{1/3}).
\]
The real factor is bounded above and away from zero by
Lemma~\ref{pt:compare}. By continuity the two traces have the
same zeros on the overlap. Thus the local zero sets define a
closed subset $Z$ of $\partial G$.

Suppose $\gamma(0)\in Z$. Shrink the parameter disc about $0$
so that its closure maps into one smaller chart, and rescale it
to $\D$. Put
\[
 w_p(z)=\gamma(z)+pv,\qquad P_p(z)=P(w_p(z)),
\]
where $v$ is the fixed inward direction of that chart. Then
$s(w_p(z))\asymp p$ and \eqref{pt:osc} bounds the oscillation
of $P_p$ on $\frac12\D$ independently of $p$. We use unitary
coordinates with transverse lines parallel to the last axis and
write $\widetilde N_G=c\,a$ with $a e_n=1$ and $|c|\ge c_0>0$.
In the next estimates the inverse entries and the quantities
$d_i,Y_i$ are taken at $w_p(z)$.

On $\frac12\D$ we claim that
\begin{equation}\label{sat:translated}
 d_i\big|(\bar\partial_z(a\circ w_p))Y_i\big|
                             \le C_\epsilon p^{3/2-\epsilon}.
\end{equation}
Indeed, use the boundary calculation preceding \eqref{new:pre}
with $q=\gamma(z)$, $Y=\gamma'(z)$ and $X=d_iY_i\xi$,
$|\xi|\le1$. The vector $Y$ is complex tangential and Levi null
by differentiating $\rho\circ\gamma=0$. Thus at $q$ we have
$(\bar\partial_Y a)X=H(X',Y')/N_n(q)=0$. The source ball
estimate of Section~\ref{new:transport} gives
$H(X',X')\le C_\epsilon p^{1-\epsilon}$. Holding $X,Y$ fixed,
the derivative of $(\bar\partial_Y a)X$ along the boundary
curve in the transverse line is therefore
$O_\epsilon(p^{1/2-\epsilon})$ by \eqref{nd:Glaeser}.
The same holds in the perpendicular direction in this line since
$\partial_{\bar w_n}\bar\partial_Y a$ vanishes at $q$. Taylor's
formula now gives \eqref{sat:translated} without using positivity.

Consider the coefficient vector
\[
 B_p(z)=e^{P_p(0)}\prod_{i=1}^m
                     \big(a(w_p(z))Y_i S(x_i)\big).
\]
The coefficients of the product, viewed as a polynomial in
the entries of the row $a$, are holomorphic in $z$ by symmetry
in the inverse tuple. Thus differentiation in $\bar z$ acts
only on $a$, including at exceptional parameters. Applying
\eqref{sat:translated} to one factor and \eqref{br:rows} to
the others gives
\[
 |\bar\partial_z B_p|
 \le C_\epsilon e^{P_p(0)-P_p(z)}
      \frac{e^{P_p(z)}p^m}{\prod_i d_i}\,p^{1/2-m\epsilon}
 \le C p^{1/3}.
\]
By Proposition~\ref{targetreflection} and its H\"older estimate
along the individual transverse lines, for some $\lambda>0$,
\[
 B_p(z)= e^{P_p(0)-P_p(z)} c(w_p(z))^{-m}
       \big(M(\gamma(z))R_0(w_p(z))+O(p^\lambda)\big).
\]
In particular $B_p$ is uniformly bounded.

Contract $B_p$ with the constant column
\[
 \xi_p=c(w_p(0))^m\frac{R_0(w_p(0))^*}{|R_0(w_p(0))|^2},
 \qquad f_p=B_p\xi_p .
\]
This column is bounded since $|R_0|\asymp1$. The bounded
holomorphic tuple $[x_i\circ w_p]$ has a uniform matching
modulus by \eqref{match}. Hence
\[
       c(w_p(z))^{-m}R_0(w_p(z))\xi_p=1+O(|z|^{1/m}).
\]
Its real part is at least $1/2$ on $r\D$ for a fixed $r>0$.
Since the trace is nonnegative and the exponential factor
is real and uniformly bounded above and below, we have
\[
 c_1 M(\gamma(z))-C_1p^\lambda
       \le \re f_p(z)\le C_1\big(M(\gamma(z))+p^\lambda\big)
                   \qquad (z\in r\D)
\]
with $c_1>0$. The Cauchy transform $g_p$ of $\bar\partial f_p$
on $r\D$ satisfies $\bar\partial g_p=\bar\partial f_p$ there
and $\|g_p\|_\infty\le C_2p^{1/3}$ by integration of the kernel.
For $\tau=\min(\lambda,1/3)$ and $C_3$ sufficiently large,
$h_p=\re(f_p-g_p)+C_3p^\tau$ is positive harmonic and satisfies
\[
            c_1 M(\gamma(z))\le h_p(z)
                     \le C_4\big(M(\gamma(z))+p^\tau\big).
\]
As $M(\gamma(0))=0$, Harnack's inequality gives
$M(\gamma(z))\le C_5p^\tau$ on $\frac r2\D$. Letting $p\to0$
proves that this smaller disc maps into $Z$. The same argument
applies about every parameter mapping into $Z$. Thus
$\gamma^{-1}(Z)$ is both open and closed, as asserted.
\end{proof}

\subsection{Choice of a zero}
Write $Z_G=Z$. Suppose from now on that $F$ has no H\"older
continuous extension. The set $Z_G$ is then nonempty.
Fix $q\in Z_G$ maximizing $|w|^2$ on $Z_G$.
Then $q\in Q$. Indeed, by Proposition~\ref{sat:zeros} a boundary disc
through $q$ lies entirely in $Z_G$, and its squared norm has
an interior maximum. The disc is therefore constant.

For the rest of the proof we keep this $q$ fixed and put
\[
           K=K_q,\qquad B=K\cap B_D .
\]
We shall show that $B$ contains a nonconstant analytic disc.
Suppose to the contrary that it does not. The trace on the
complex normal line vanishes at $q$ by Proposition~\ref{sat:zeros}.

\section{Winding numbers at a zero}
\label{phaseenergy}

On a semicircle about the origin the order of the zero fixes
the total change of argument of the product. Our aim is to find
how this change is distributed among the inverse points. We keep
track of each argument only away from a small arc about $1$ in
the unit circle. This avoids having to choose a common labelling
of the inverse points at the two ends of the semicircle.

Choose the family of lines parallel to the complex normal at
$q$. Let $j$ be the order of the zero on the normal line
in Lemma~\ref{edgezeros}. In the flattened coordinate $z$
we have $w(0)=q$ and, after a positive dilation, $iw_z(0)=e$
is the inward unit normal. For $z$ in a small upper half-disc put
\[
 L_i=\widetilde N_G(w) F'(x_i),\quad
 k_i=L_i E_D(x_i),\quad E_D=4N_D^*,\qquad d_i=\delta_D(x_i).
\]
In this section $u_i$ denotes $-\log|k_i|$, and $v_i$ is the argument
of $k_i$ modulo $2\pi$, wherever $k_i\ne0$. Let
$|v|_{\mathbb T}=\dist(v,2\pi\mathbb Z)$. Use
\[
 z=e^{-T+i\theta},\qquad 0<\theta<\pi,\qquad
 b=\min(\theta,\pi-\theta).
\]
Thus $s=\delta_G(w)\asymp e^{-T}b$. All differentials and integrals
on this strip refer to the real parameters $T,\theta$ with Euclidean
metric and area.

Since $M$ does not vanish in the punctured half-disc, none of
the $L_i$ vanishes there. Restrict $R_0$ to the kernel of $L_i S(x_i)$.
Its norm there is $O(y^\tau)$ by Lemma~\ref{edgezeros}, since
$K_0$ vanishes there. By the product norm comparison on this
hyperplane some factor $N_D(x_h)S(x_h)$ lies within
$O(y^{\tau/m})$ of the span of $L_i S(x_i)$. The constants
are uniform by unitary identification of the hyperplanes.
Subtracting the first block times each coordinate of $x_i$
from its corresponding block gives $|x_h-x_i|=O(y^{\tau/m})$
since $|N_D(x_h)|=1/2$. The first block and smoothness of $N_D$
now give, for some $\beta>0$,
\begin{equation}\label{phaseangle}
             L_i=k_i(N_D(x_i)+O(s^\beta)).
\end{equation}
Multiplying and contracting with the right inverse of $R_0$
gives, in the coordinates $z=e^{-T+i\theta}$, $0<\theta<\pi$,
\begin{equation}\label{phaseprod}
           e^P\prod_i k_i=c e^{-jT}(e^{ij\theta}+o(1))
\end{equation}
uniformly as $T\to\infty$.
Since $j\le N$ in Lemma~\ref{edgezeros}, \eqref{phaseprod} and the
power bounds on $e^P$ and the other factors bound $1/|k_i|$
by a fixed power of $1/s$. The Taylor order is fixed in advance.
Indeed, if $|P|\le C_P\log(e/s)$, then $N+C_P+m/b_0+2$
suffices as an exponent for the reciprocal, where $b_0$ denotes
the exponent $b$ of \eqref{tracepowers}. This follows by using
$|k_h|\le C/d_h$ on the other sheets and $s\le C d_h^{b_0}$.
Choose the Taylor order from the outset beyond this exponent plus $1/b_0+2$,
so that $|\bar\partial L_i|/|k_i|=O(s)$ in the original line.
In particular $|L_i|\asymp |k_i|$ and $|u_i|\le C(T+|\log b|+1)$.

Write $A_i=x_i^*\alpha_D$ for the individual real forms.
For a disc in the strip of radius $b/8$ at distance $b$ from the
nearer side use units of $b$. On subdiscs of relative radius $r$
in its inner half we have, for fixed $\eta>0$ and a uniform constant $C$,
\begin{align}
 \int_{B_r}\sum_i (|D x_i|^2+|A_i|^2)
     &\le C r^\eta,\label{phaseAx}\\
 \int_{B_r}\sum_i (|dA_i|+|\mathcal E_i|^2)
     &\le C (e^{-T}b)^\eta r^\eta,\label{phaseerr}\\
 du_i&=A_i+(v_{i,\theta}\,dT-v_{i,T}\,d\theta)
                    +\mathcal E_i.\label{phasecr}
\end{align}

Here $D$ denotes real differentiation in the indicated coordinates.
The first estimate follows from \eqref{scalarmorrey} and boundedness of the form.
The curl estimate follows from \eqref{scalardalpha}.
For the last identity use \eqref{logerrs} in the analytic
line coordinate. The Taylor order is chosen as in the derivation
of \eqref{phaseprod}, so that $|\bar\partial L_i|/|k_i|\le Cs$.
The change $z=e^{-T+i\theta}$ reverses orientation, which yields
the signs in \eqref{phasecr}. The remaining bound follows from
\eqref{scalarmorrey}. These assertions are on local sheets, with
identities involving symmetric sums understood across collisions.
Indeed on a fixed compact substrip all first derivatives involved
are locally square integrable and the logarithmic cutoffs from
Section~\ref{comparison} justify integration by parts. On lines in
the critical values use the distinct local entries with their
multiplicities as in Subsection~\ref{fibres}.

\subsection{The ends of a semicircle}\label{phaseedge}

\begin{lemma}\label{phaseprop}
The arguments $v_i$ converge to zero modulo $2\pi$ uniformly
at both ends of the semicircles when $T$ runs through a fixed
compact subinterval of $(T_0,\infty)$, for $T_0$ large enough.
\end{lemma}
\begin{proof}
The two compact intervals of endpoints lie in the positive
part of the edge by Lemma~\ref{edgezeros}. Apply the last
assertion of Proposition~\ref{br:phase} on a finite covering.
\end{proof}

\subsection{Winding numbers}\label{windinglifts}

Fix a small $\delta>0$. Choose a $2\pi$-periodic $C^1$ function
$0\le h\le1$ of the argument, zero for $|v|_{\mathbb T}\le\delta$,
strictly positive beyond that arc and equal to one for
$|v|_{\mathbb T}\ge2\delta$. Near the ends of the zero arc
take $h$ proportional to $(|v|_{\mathbb T}-\delta)^{2N}$ on
the positive side, with a large fixed integer $N$. Put
\[
  I_h=\int_0^{2\pi}\sqrt h,\qquad
  \mathcal D=\sum_i h(v_i)|\nabla v_i|^2.
\]
Choose $\delta$ so that $I_h^2>2\pi^2$.
For almost every large $T$ the sheets can be followed on
$0<\theta<\pi$ with continuous real lifts of their arguments.
Indeed the exceptional discrete set projects to a null set of
$T$ values. At each endpoint the phase tends to zero modulo
$2\pi$ by Lemma~\ref{phaseprop}. Thus each lift has an actual limit
there in $2\pi\mathbb Z$. Denote its increment by $2\pi n_i$.
Equation \eqref{phaseprod} says that the sum of the lifts
differs from $j\theta$ plus a single multiple of $2\pi$ by
$o(1)$ uniformly, so $\sum_i n_i=j/2$.
\subsection{A cutoff estimate}\label{angularcutoff}
For a real compactly supported Lipschitz cutoff $0\le\chi\le1$ in the
open strip $T>T_0$, put
\[
 \mathcal I=\int\chi^2\mathcal D.
\]
Let $Q(v)$ be the shorter of the two lengths from $0$ to $v$
on the circle with length element $\sqrt h\,|dv|$, and put
$Q_*=(\sum_i Q(v_i)^2)^{1/2}$ and
$\mathcal L=\int|\nabla\chi|^2 Q_*^2$. The weak chain rule
gives $|\nabla Q_*|^2\le\mathcal D$. This holds across collisions
by the cutoffs used above.

We shall use the following estimate. To prove it,
cover the strip by Whitney discs of radii comparable to $b$,
of bounded overlap even after a fixed enlargement. Near $T_0$
one may extend the cover a unit to the left. If a positive
measure $\mu$ on an enlarged disc, rescaled to unit size,
has mass at most $\epsilon r^\eta$ on subdiscs, then
\[
  \int_{\rm inner}|f|^2\,d\mu
       \le C_\eta\epsilon
              \int_{\rm larger}(|\nabla f|^2+b^{-2}|f|^2)\,dT\,d\theta.
\]
To see this, restrict the measure to the inner disc and let
$V$ be its positive Green potential on the larger one. Then
$0\le V\le C_\eta\epsilon$ by dyadic summation. For a test
function $g$ of compact support the identity
$-\Delta V=\mu$ gives
$\int |g|^2\,d\mu/(V+\epsilon)\le\int|\nabla g|^2$
by testing with $|g|^2/(V+\epsilon)$ and completing the
square. One can first smooth the measure, with the same
growth bound up to a constant, then use the uniform potential
bound and pass to the limit. Use a cutoff times $f$ for $g$.
For the absolutely continuous measures here the inequality
extends to $W^{1,2}$ by approximation and Fatou's lemma.

By \eqref{phaseerr} and this estimate, applied
to $f=\chi Q_*$, one obtains
\begin{equation}\label{windhardy}
 \int\chi^2 Q_*^2\sum_i
     (b^{-\eta/2}(|\mathcal E_i|^2+|dA_i|))
       \le o_{T_0}(1)(\mathcal I+\mathcal L).
\end{equation}
Indeed $\int |f|^2/b^2\le4\int|\partial_\theta f|^2$
by the one-dimensional Hardy inequality on both half intervals.
Integration by parts of $|f|^2/\theta^2$ from zero to $\pi/2$
gives this inequality by Cauchy--Schwarz, dropping the favourable
endpoint term. The reflected half is identical.

For a radial cutoff of compact support in $T>T_0$ we can use
the same estimates. Indeed $h(v_i)$ and $Q(v_i)$ vanish identically
near the two sides over this support by Lemma~\ref{phaseprop}.
One may therefore insert an angular cutoff there without changing
any term containing these functions or their derivatives.

\subsection{Energy on parameter discs}
For a bounded holomorphic tuple $x_i$ in $D$ on a parameter
disc or bidisc, let $d_i=\delta_D(x_i)$, $\beta_i=d\log d_i-x_i^*\alpha_D$
and $h=\sup_i d_i$ over that product. For small $h$ and on any
smaller compact product $Q$ we have
\begin{equation}\label{leafenergy}
 \int_Q\sum_i (|D x_i|^2+|D\log d_i|^2+|\beta_i|^2)\le C_Q.
\end{equation}
Indeed test the Laplacian of $\sum_i|x_i|^2$ on the larger product.
On each coordinate disc the calculation in \eqref{onebranch}
gives $\operatorname{div}\beta_i\le-|\beta_i|^2+
C d_i(|D x_i|^2+|D\log d_i|^2)$. Test against a squared cutoff.
Using $|D\log d_i|\le|\beta_i|+C|D x_i|$ and absorbing the term
with $Ch$ proves \eqref{leafenergy}. All tests are
made first away from collisions and then by logarithmic cutoffs
as in Section~\ref{comparison}, using local finite energy for
each fixed tuple before taking uniform estimates.

\section{An angular energy estimate}\label{sharpphase}

For almost every sufficiently large $T$ we use the lifts on the
semicircle of radius $e^{-T}$ from Subsection~\ref{windinglifts}.
The following three quantities compare the individual factors,
the boundary distances and the model on the half-plane.
\[
 a_i=\frac{d_i}{s}|k_i|,\qquad
 \beta_i=d\log d_i-A_i,\qquad
 \Gamma=dT+\cot\theta\,d\theta.
\]
Here $d$ preceding a function denotes the exterior differential.
We record the bounds that hold on the entire semicircle. For
$r=|z|=e^{-T}$, some $J>0$ and every $\eta>0$ we have
\begin{equation}\label{en:crude}
             c_\eta r^J s^\eta\le a_i\le C_\eta s^{-\eta}.
\end{equation}
The second estimate is \eqref{br:rows}. For the first, divide
the modulus in \eqref{phaseprod} by $e^P s^m/\prod_i d_i$,
which is bounded by Proposition~\ref{targetreflection}. Thus
$\prod_i a_i\ge c r^j$. Apply the upper estimate with exponent
$\eta/m$ to the other factors.

For a function $U$ on the strip let
\[
 \mathcal A_L(U)=\frac1{\log L}\int_{T_*}^L
                       \int_0^\pi U(T,\theta)\,d\theta\,\frac{dT}{T},
\]
with $T_*$ fixed sufficiently large. The lower logarithmic density
of a measurable set $E\subset(T_*,\infty)$ is
$\liminf_{L\to\infty}(\log L)^{-1}\int_{E\cap(T_*,L)}dT/T$.
The upper density is defined with the upper limit.
Conditions concerning a
single sheet below are summed over the indicated entries, so
the initial ordering on each semicircle is immaterial.

Set $b_i=\log(d_i|k_i|)+T$. Then
\[
 b_i=\log a_i+\log\sin\theta+O(1),\qquad
 |b_i|\le C(T+1+|\log b|).
\]
We first obtain an estimate valid without any lower bound
on the individual $a_i$ other than the power bounds above.
The coefficient of the energy will be important when we study
the case of equality.
\subsection{Completion of a square}
Put $J\,dv=v_\theta\,dT-v_T\,d\theta$, so that
$J\,dv\wedge dv=|\nabla v|^2\,dT\wedge d\theta$.
Equation \eqref{phasecr} gives
\begin{equation}\label{phaseqidentity}
       db_i=\beta_i-J\,dv_i+dT-\mathcal E_i.
\end{equation}
The single sheet inequality \eqref{onebranch} gives
in strip coordinates
\begin{equation}\label{phaseqdiv}
 \operatorname{div}\beta_i
       \le -|\beta_i|^2+e_i,
       \qquad e_i\ge0.
\end{equation}
On the rescaled discs of \eqref{phaseerr} the sum of
$e_i$ satisfies the same small mass estimate as
$|\mathcal E_i|^2$ there, possibly decreasing $\eta$.
Indeed the initial error is
$C d_i(|D x_i|^2+|\nabla\log d_i|^2)$, to which
\eqref{scalarmorrey} applies. The flattening is conformal and the logarithmic
change is anticonformal. Thus the divergence inequality in its
weak form is preserved.
All these identities may be tested and summed over the local
entries as in Section~\ref{phaseenergy}. In particular the
estimates \eqref{phaseerr} and \eqref{phasecr} used here rely
on \eqref{phaseangle} and \eqref{scalarmorrey}, using only bounded masses in \eqref{phaseAx}.

Fix the periodic cutoff $h$ of Subsection~\ref{windinglifts} with zero arc
of radius $\delta$, and denote
\[
 I=\int_0^{2\pi}\sqrt h,\quad D=\int_0^{2\pi}h,\quad
 \psi(v)=\frac{2\pi}{I}\int_0^v\sqrt h,
\]
\[
 f(v)=\frac{D}{2\pi}(1-\cos\psi(v)),\quad
 r(v)=\frac DI\sqrt h(v)(1-\cos\psi(v)).
\]
The point of these choices is the identity
\begin{equation}\label{phaseqsquare}
 \int_0^{2\pi} r=D,\qquad
       \frac{r^2+(f')^2}{4f}=\frac{\pi D}{I^2}h,
\end{equation}
where the quotient is zero on $\{f=0\}$. A periodic primitive
$H$ of $h-r$ can be chosen zero on the zero arc. With $Q$ as
in Subsection~\ref{angularcutoff}, $f\asymp Q^2$, $f\le C h$,
and $H$ vanishes to order $2N+1$ at the ends of the zero arc.
Constants in cutoff estimates may depend on $\delta$.

For a compactly supported cutoff $0\le\chi\le1$ write
\[
 \begin{split}
 \mathcal I&=\int\chi^2\sum_i h(v_i)|\nabla v_i|^2,\qquad
 \mathcal B=\int\chi^2\sum_i f(v_i)|\beta_i|^2,\\
 \mathcal L&=\int|\nabla\chi|^2\sum_i(h(v_i)+f(v_i)),\qquad
 \mathcal J=\int|\nabla\chi|^2\sum_i b_i^2 h(v_i).
 \end{split}
\]
All integrals in the proof are in $dT\,d\theta$ unless indicated
otherwise. The Green potential and Hardy estimates leading
to \eqref{windhardy}, applied with the additional measures
of \eqref{phaseqdiv}, give
\begin{equation}\label{phaseqsmall}
 \int\chi^2\sum_i\big(
  h(v_i)(|\mathcal E_i|^2+e_i)
                + |H(v_i)|\,|dA_i|\big)
          \le o_{T_0}(1)(\mathcal I+\mathcal L+1)
\end{equation}
for cutoffs supported in $T>T_0$. To see this, use
$|\nabla(\sum_i Q(v_i)^2)^{1/2}|^2\le
\sum_i h(v_i)|\nabla v_i|^2$, and the Green potential and
Hardy estimates there with the measures multiplied by
$b^{-\eta/2}$. Where $(|v_i|_{\mathbb T}-\delta)_+\ge
b^{\eta/4}$, both $h$ and $|H|$ are at most
$C b^{-\eta/2}Q^2$ by the orders of vanishing. On the complement
$h+|H|\le C b^{N\eta/2}$. Choose $N\eta/2>2$ and sum
\eqref{phaseerr} and the analogous bounds of \eqref{phaseqdiv}
over $O(1/b)$ discs per dyadic depth and unit length in $T$,
using the exponential decay in $T$. In particular
no smallness for $|A_i|^2$ has been assumed.

Test \eqref{phaseqdiv} by $\chi^2 f(v_i)$, sum and integrate.
Using $(f')^2\le C f h$, $f\le C h$ and
\eqref{phaseqsmall} gives
\begin{equation}\label{phaseqbeta}
 \mathcal B\le \int\chi^2\sum_i f'(v_i)\beta_i\cdot\nabla v_i
        +2\sqrt{\mathcal B\mathcal L}
        +o_{T_0}(1)(\mathcal I+\mathcal L+1).
\end{equation}
In particular $\mathcal B\le C(\mathcal I+\mathcal L+1)$.
Define
\[
 \mathcal S=\int\chi^2\sum_i f(v_i)
       \left|\beta_i-
            \frac{r(v_i)J\,dv_i+f'(v_i)dv_i}{2f(v_i)}\right|^2,
\]
with zero integrand for $f=0$. Expanding and using
\eqref{phaseqsquare} and \eqref{phaseqbeta} yields
\[
 \int\chi^2\sum_i r(v_i)\beta_i\cdot J\,dv_i
 \le \frac{\pi D}{I^2}\mathcal I-\mathcal S
       +2\sqrt{\mathcal B\mathcal L}
       +o_{T_0}(1)(\mathcal I+\mathcal L+1).
\]
Here we identify real one-forms with their coefficient vectors.
Replacing $r$ by $h$ on the left costs at most
$C\sqrt{\mathcal B\mathcal L}
+o_{T_0}(1)(\mathcal I+\mathcal L+1)$ by integrating
$\beta_i\wedge dH(v_i)$ by parts, using
$d\beta_i=-dA_i$ and $|H|\le C\sqrt{fh}$.
The latter bound follows from the orders $2N+1,N+1,N$
of $H,\sqrt f,\sqrt h$ at the ends of the arc.

Finally wedge \eqref{phaseqidentity} with $h(v_i)dv_i$.
The term involving $db_i$ integrates by parts at cost
$2\sqrt{\mathcal I\mathcal J}$, and the term involving
$\mathcal E_i$ is estimated by \eqref{phaseqsmall}. Thus
\begin{align}\label{phaseqbound}
 (1-\pi D/I^2)\mathcal I+\mathcal S
 &\le\int\chi^2\sum_i h(v_i)v_{i,\theta}
          +2\sqrt{\mathcal I\mathcal J}
          +C\sqrt{\mathcal B\mathcal L}\notag\\
 &\quad+o_{T_0}(1)(\mathcal I+\mathcal L+1).
\end{align}
Take $\chi=\chi(T)$ of compact support. All angular boundary
terms vanish by Lemma~\ref{phaseprop}, since $f\le C h$ and
the arguments stay in the zero arc near both sides. For small
$\delta$ we have $1-\pi D/I^2>0$. The first integral is
exactly $(Dj/2)\int\chi(T)^2\,dT$ by the endpoint conditions
and \eqref{phaseprod}.

\section{The Levi form along a boundary disc}\label{minorssec}
We shall localize the entries for which $a_i$ is small.
The first step is to separate a point of $K\setminus B$ from
$B$ by plurisubharmonic functions. We also need to know how a
boundary disc can meet $B$.

Put $k=n-2$ and let $\sigma$ be the elementary symmetric
function of degree $k$ of the tangential Levi eigenvalues
of $\rho=-\delta_D$ on $\partial D$ in the Euclidean metric.
In dimension two put $\sigma=1$. Extend $\sigma$ smoothly
to nearby level surfaces by the same construction.

\begin{lemma}\label{en:minors}
There is a constant $C$ independent of $\varepsilon>0$ such
that on $\partial D$
\begin{equation}\label{en:minbound}
 \cL_{\log(\sigma+\varepsilon)}(v)\ge-C|v|^2
       \quad\text{for every tangential Levi-null vector }v.
\end{equation}
Consequently there are smooth plurisubharmonic functions in
neighbourhoods of $\partial D$, possibly depending on $\varepsilon$,
whose boundary values are
$\log(\sigma+\varepsilon)+(C+1)|x|^2$.
\end{lemma}

\begin{proof}
The Levi form of a smooth extension of a boundary function on
a null vector is independent of the extension, since the
difference is a smooth multiple of $\rho$. A boundary minimum
has nonnegative Levi form in such a direction. Indeed a complex
tangent line can be moved onto the boundary by a real normal
correction whose first derivatives vanish and whose mixed
derivative at the centre vanishes in a null direction.
This proves \eqref{en:minbound} at $\sigma=0$. There is nothing
to prove at a strictly pseudoconvex point or if $n=2$.

Let the null space be a line at the point, taken to be the
origin. Take unitary coordinates $(z_1,\ldots,z_k,t,w)$ with $w$
normal, $t$ in the null direction and the positive block
diagonal with eigenvalues $\lambda_1,\ldots,\lambda_k$.
By a holomorphic quadratic change of $w$ with identity
differential kill the pure holomorphic tangential second
derivatives of $\rho$ at zero. The change and its inverse
have uniformly bounded jets of every fixed order at zero,
independently of the eigenvalues, since $|\rho_w|=1/2$ there.
Write $\rho$ also for the transformed defining function and put
\[
 V_a=\partial_a-\frac{\rho_a}{\rho_w}\partial_w,\qquad
 H_{a\bar b}=\cL_\rho(V_a,V_b),\qquad
 c=\rho_{t\bar w}/\overline{\rho_w}
\]
for tangential indices, using the value at zero for $c$.
Let $H_+$ be the block with indices $1,\ldots,k$.

All tangential first derivatives of the coefficients of $V_t$
vanish at zero. Since $H_{t\bar t}\ge0$ on the boundary and
is zero at the centre, $\rho_{a t\bar t}=0$ at zero for every
tangential $a$. Consequently both first derivatives in
$t,\bar t$ and the mixed derivative in these variables of
the coefficients of $V_i$ vanish at zero. Thus
\begin{equation}\label{en:det}
 (\log\det H_+)_{t\bar t}
  =\sum_i\frac{\rho_{i\bar i t\bar t}}{\lambda_i}
      -\sum_{i,j}\frac{|\rho_{t i\bar j}|^2}{\lambda_i\lambda_j}.
\end{equation}

For each $i$ consider the boundary surface given by
$z_i=\zeta$, the other tangential coordinates zero and
$w$ real, after making $\rho_w(0)$ real. Then
$w_\zeta(0)=0$ and $w_{\zeta\bar\zeta}(0)=O(\lambda_i)$.
On this surface, near zero, pseudoconvexity gives
\[
 H_{t\bar t}\ge H_{t\bar +}H_+^{-1}H_{+\bar t}
\]
with equality at zero. At zero its left hand side has mixed
derivative
\[
 \rho_{t\bar t i\bar i}
        -2\re(\rho_{t i\bar i}\bar c)+O(\lambda_i).
\]
Indeed the mixed derivative of $-\rho_t/\rho_w$ in $z_i,\bar z_i$
is $-\rho_{t i\bar i}/\rho_w$ there, and the change from the
line to the surface costs $O(\lambda_i)$. On the right
$H_{t\bar +}(0)=0$ and
\[
          \partial_i H_{t\bar j}(0)
                      =\rho_{t i\bar j}-c\lambda_i\delta_{ij}.
\]
The mixed derivative on the right is a sum of two nonnegative
squares for each $j$, with coefficient $1/\lambda_j$.
Keeping the holomorphic derivatives only gives
\[
 \rho_{t\bar t i\bar i}-2\re(\rho_{t i\bar i}\bar c)+O(\lambda_i)
            \ge \sum_j
             \frac{|\rho_{t i\bar j}-c\lambda_i\delta_{ij}|^2}
                  {\lambda_j}.
\]
The two linear terms cancel. Division by $\lambda_i$ and
summation in \eqref{en:det} yield a uniform lower bound,
even when some of the positive eigenvalues tend to zero.

Let $G_+$ be the Gram matrix of $V_1,\ldots,V_k$ in the
original Euclidean metric. It is the identity at the centre
and its first two derivatives there are uniformly bounded.
On the boundary
\[
             \sigma\ \ge\ \det H_+/\det G_+
\]
with equality at the centre. This follows by completing an
orthonormal basis of the indicated subspace and summing
the nonnegative principal minors. The boundary minimum
observation for the difference of the logarithms gives
$\cL_{\log\sigma}(\partial_t)\ge-C$. Composing with the
increasing convex function $u\mapsto\log(e^u+\varepsilon)$,
whose derivative is at most one, proves \eqref{en:minbound}.

For each fixed $\varepsilon$ add $(C+1)|x|^2$. The new Hessian
is positive definite on the null space at each boundary point.
Adding $A_\varepsilon\rho$ with a sufficiently large positive
constant makes it positive definite on all complex tangents.
Otherwise a convergent sequence of unit tangent vectors for
$A_\varepsilon\to\infty$ would give a null vector violating
strict positivity. Finally add $B_\varepsilon\rho^2$ to obtain
positivity in all directions by compactness, and shrink the
neighbourhood.
\end{proof}

Two consequences will be useful. For each $p\in K\setminus B$
there are smooth plurisubharmonic functions $\varphi\le0$
near $K$ with $\varphi\le-1$ near $B$ and $\varphi(p)$
arbitrarily close to zero. Indeed subtract a fixed constant
larger by one than the common upper bound on the boundary
for $0<\varepsilon<1$, multiply by $2/\log(1/\varepsilon)$
and shrink the neighbourhood. On every holomorphic disc $f$
in $K$ the function
\[
 \log(\sigma\circ f)+(C+1)|f|^2
\]
is subharmonic or identically $-\infty$, by decreasing
convergence.

\begin{lemma}\label{new:discrete}
Let $f$ be a holomorphic map of a connected Riemann surface into
$K_q$. Either $f$ has image in $B$ or $f^{-1}(B)$ is discrete.
\end{lemma}
\begin{proof}
Unless the first alternative holds,
$u=\log(\sigma\circ f)+(C+1)|f|^2$ is subharmonic and locally
integrable. If $a\in f^{-1}(B)$, then in a local coordinate
$0\le\sigma\circ f(z)\le C_a|z-a|^2$, by smoothness and the
minimum at $a$. Thus $u-2\log|z-a|$ is subharmonic off $a$ and
bounded above near $a$. Its subharmonic extension gives
$\Delta u\ge4\pi\delta_a$ there. The Riesz measure of $u$ is
locally finite, so the set of such points is locally finite.
\end{proof}

\section{Localization on the normal line}\label{wgtsec}

We continue to work on the normal line at the point $q$ chosen
in Section~\ref{sat:section}. Use its flattened coordinate $z$, with $w(0)=q$, $y=\im z>0$
and $s=\delta_G(w(z))\asymp y$. Write $r=|z|$, $B=K_q\cap B_D$.
Recall that $a_i=d_i|k_i|/s$.

\begin{lemma}\label{en:localized}
Let $z_\nu\to0$, $s_\nu=\delta_G(w(z_\nu))$,
$x_\nu\in X(w(z_\nu))$ and $x_\nu\to p_0$.
If the corresponding $a_i$ satisfy $a(x_\nu)\le s_\nu^\epsilon$
for some fixed $\epsilon>0$, then $p_0\in B$.
\end{lemma}

The point of the proof is to estimate $a_i^{-2}$ in mean on a
group of inverse points approaching $p_0$. An estimate on all
the sheets at once would require control of the Levi form also
at the other points of $K_q$.

Near $\partial D$ write $d=\delta_D$, $\rho=-d$, $N=\partial\rho$,
$E=4N^*$, $L=\cL_\rho$ and $u=-\log d$. Put
$p_i=L_i/k_i-N(x_i)$, so $p_i E(x_i)=0$. For suitable fixed $A>1$,
$\tau>0$ and $J>0$ we have
\begin{equation}\label{wk:1}
 c s^A\le d_i\le C s^\tau,\quad |p_i|\le C s^\tau,\quad
 \prod_i a_i\ge c r^J,\quad
 |\partial_{\bar z}L_i|/|k_i|\le C s^{2A+3}.
\end{equation}
The first two bounds follow from \eqref{tracepowers} and
\eqref{phaseangle}, taking $A$ sufficiently large. Divide
the lower bound for $e^P|\prod_i k_i|$ in \eqref{phaseprod} by
the upper bound for $e^P s^m/\prod_i d_i$ in
Proposition~\ref{targetreflection} to get the third. For the last
bound choose the order of the almost holomorphic extension
sufficiently large from the outset, since $|F'(x_i)|$ and
$1/|k_i|$ have fixed power bounds. The corresponding
estimates for the separate factors were obtained in
\eqref{en:crude}.

\subsection{Groups of inverse points}
Put $y_\nu=\im z_\nu$, $Y_\nu=\log(1/y_\nu)$ and
$R_\nu=\log(1/|z_\nu|)\le Y_\nu$. In the coordinate
$\lambda=(z-z_\nu)/y_\nu$ pass to a limit of the inverse
tuples on $|\lambda|<1/2$. On a sufficiently small fixed disc
the group tending at the centre to $p_0$ is separated from
the other entries and satisfies $|N(x_i)E(p_0)|>1/2$.
On a smaller disc we have
\begin{equation}\label{en:harmonic}
                 -\sum_{\rm group}\log a_i
               = H_\nu+O(\log(2+Y_\nu))
\end{equation}
with $H_\nu$ harmonic. Indeed the logarithms of the ordered
depths in the group have oscillation $O(\log(2+Y_\nu))$
by the proof of Lemma~\ref{br:ranks} applied to the subtuple.
Also $|L_i E(p_0)|\asymp|k_i|$. The nonvanishing product
$\prod_{\rm group} L_i E(p_0)$ has logarithmic
$\bar\partial$ derivative bounded in rescaled units by
\eqref{wk:1}. Subtracting the Cauchy transform of this derivative
from a continuous logarithm gives a holomorphic function with
a bounded error in the original logarithm. This holds across
collisions by continuity and removability after the subtraction.
Taking real parts proves \eqref{en:harmonic}.
Here $\log s=\log y_\nu+O(1)$. The formula applies to
any such rescaling and group, without a restriction on $p_0$
or $a_i$.

\subsection{A comparison on the punctured line}\label{individualsec}
Set $E_0(v)=\cL_{u+C_1|x|^2}(v)$ throughout the boundary
strip in $D$, taking $C_1$ sufficiently large as for $C_0$ in
\eqref{normallevi}. We shall
use the following comparison twice. Work off the isolated
exceptional parameters of the inverse tuple and take derivatives
in $z$.
Set $E_i^0=E_0(x_i')$. Suppose functions $H_i$ are smooth where
positive on ordinary sheets, with continuous positive parts through
collisions as an unordered list. Suppose these parts vanish near
each compact edge arc away from zero, grow at most as
$O(1+\log(1/r))$, and on $H_i>0$ satisfy
\begin{equation}\label{wk:9}
 \Delta H_i\ge\dv U_i-C s^{2\delta}(1+E_i^0),\qquad
 |U_i|\le C s^\delta(1+E_i^0)^{1/2}
\end{equation}
for some $\delta>0$. In the applications $H_i$ is the logarithm
of a norm plus a smooth function. Where the norm vanishes we
set the positive part equal to zero.
Then the $H_i$ are bounded above on a smaller half-disc.
Here we take the positive parts smooth where nonzero
also in the local power parameters at collisions.
The bound is uniform for common constants in \eqref{wk:9}
and a common upper bound on a fixed outer semicircle.

Take a smooth convex nondecreasing function $\psi$ zero up to $1/2$
and with $\psi'=1$ from one onwards. Then $h=\sum_i\psi(H_i)$
satisfies
\[
 \Delta h\ge\dv U-V_0,\quad |U|\le C s^\delta(1+\textstyle\sum_i E_i^0)^{1/2},
 \qquad 0\le V_0\le C s^{2\delta}(1+\textstyle\sum_i E_i^0).
\]
Indeed use $U=\sum_i\psi'(H_i)U_i$ and complete the square in
$\psi''(|\nabla H_i|^2-\nabla H_i\cdot U_i)$. The fields used
below are intrinsic on their regions of definition. At a collision
the local power parametrizations give finite Dirichlet integral
for the cut-off functions, since the nonzero part of each
composition is smooth there in the power parameter. Logarithmic
cutoffs with Dirichlet integral tending to zero give the summed
inequality distributionally.

For every $\xi>0$
and a disc of radius $\theta l$ centred at height $l$, with
$0<\theta<c_1$ small, we have for some $\eta>0$
\[
       \int_{B_{\theta l}}(1+\textstyle\sum_i E_i^0)\,\dd A
                       \le C_\xi l^{-\xi}\theta^\eta .
\]
Indeed the energy is bounded by the Laplacian of a fixed multiple
of $\sum_i(-\log d_i+C_1|x_i|^2)$, with the harmless constant
controlled by adding $|z|^2$. Test against a cutoff in the
doubled disc. The oscillation is bounded by $C\log(2/l)$ by \eqref{wk:1}
and by $C l^{-C_2}\theta^{1/m}$ by the matching estimate of
Subsection~\ref{fibres} in units of $l$. Interpolate the bounds.
Thus the masses of $|U|$ and $V_0$ on such discs are bounded by
$C l^{1+\delta'}\theta^{1+\eta'}$ and
$C l^{2\delta'}\theta^{2\eta'}$, respectively, for positive
$\delta',\eta'$.

Let $G_+$ be the positive Green kernel of $-\Delta$ in the upper
half-plane. Cut the sources off outside a small half-disc, leaving
them unchanged on a smaller one. The potential
\[
 P_1(z)=\int\nabla_\omega G_+(z,\omega)\cdot U(\omega)\,\dd A(\omega)
              +\int G_+(z,\omega)V_0(\omega)\,\dd A(\omega)
\]
is bounded and continuous in the interior, and
$\Delta P_1=\dv U-V_0$ on the smaller half-disc. Indeed, for
pole height $y$ and $R=|z-\omega|$ the two kernels are bounded
by $C/R$ and $C\log(1+Cyl/R^2)$ at source height comparable
to $l$. Near the pole use dyadic annuli and the preceding
mass bounds. Outside $R<c_1 y/2$, sum over squares of side
comparable to $l$ in each dyadic layer. The resulting bounds
are $C l^{\delta'}\log(2/l)$ for the gradient and
$C l^{2\delta'}y/\max(y,l)$ for the Green kernel, by summation
of $Cyl/(\max(y,l)^2+k^2l^2)$ over the horizontal indices $k$.
Both series converge. The same local estimates allow the kernel
singularity to be removed by a limit, proving continuity.
The function $h-P_1$ is subharmonic. Subtract
$\epsilon\re((-iz)^{-1/2})$ with the principal branch, which
dominates any logarithmic growth at zero. The maximum principle
on half-annuli followed by $\epsilon\downarrow0$ bounds $h$
from above. This bounds all the $H_i$ from above.

\subsection{The tangential row}
We claim that
\begin{equation}\label{wk:10}
                 |p_i|\le C_\epsilon d_i^{1/2-\epsilon}
                        \qquad(0<\epsilon<1/2).
\end{equation}
The disc estimate in the proof of \eqref{scalarK} gives
$|\widetilde N_G(w)f'(0)|\le C_\eta s^{1-\eta}$ whenever
$f:\D\to G$ is holomorphic with $f(0)=w$. Apply this to
the images of complex tangent discs of radius $c\sqrt{d_i}$
at $x_i$, using $p_i E=0$. Thus
$|p_i|\le C_\eta\sqrt{d_i}\,s^{-\eta}/a_i$.
By \eqref{en:crude} the function
$H_i=\log|p_i|+(1/2-\epsilon)u(x_i)+C_2|x_i|^2$
satisfies the edge and growth conditions for $2\eta<\tau\epsilon$.

On an ordinary sheet omit the index, write $\mathcal D=\partial_z$,
$\overline{\mathcal D}=\partial_{\bar z}$ for this calculation, and
evaluate source rows and fields at $x=x_i$. Direct differentiation
of $k=L_i E$, $NE=1$ gives, with $\gamma=(\overline{\mathcal D} N)E$,
\begin{equation}\label{wk:11}
 \overline{\mathcal D} p=\gamma p-(p\overline{\mathcal D} E)(N+p)
      -(\overline{\mathcal D} N)(I-EN)+\frac{\overline{\mathcal D} L_i}{k}(I-E(N+p)).
\end{equation}
The norm of $(\overline{\mathcal D} N)(I-EN)$ is at most
$C\sqrt{d E_i^0}$. In fact, for any unit tangential vector $U$
this row applied to $U$ is $L(U,x')$. The normal part of $x'$
contributes at most $C|Nx'|$. For its tangential part use Cauchy--Schwarz
for the Levi form at the foot and the error $O(d|x'|)$ in
moving to $x$. Now apply \eqref{normallevi}.
As $\langle N,p\rangle=0$, on $H_i>0$ we get
\[
 \frac{\langle\overline{\mathcal D}p,p\rangle}{|p|^2}
       =\gamma+R,\qquad
 |R|\le C(C_2) s^\delta(1+E_i^0)^{1/2},
\]
\[
 \frac{|\overline{\mathcal D} p|}{|p|}
       \le C|x'|+C(C_2)s^\delta(1+E_i^0)^{1/2}
\]
for some $\delta>0$ by \eqref{wk:1} and
$1/|p|\le C(C_2) d^{-1/2+\epsilon}$. For the inner product linear
in its first argument, differentiation gives
\[
 \Delta\log|p|=
   4\re \mathcal D\left(\frac{\langle\overline{\mathcal D}p,p\rangle}{|p|^2}\right)
   +2\,\frac{|(\mathcal Dp)^\perp|^2-|(\overline{\mathcal D}p)^\perp|^2}{|p|^2},
\]
where $\perp$ denotes orthogonal projection off the span of $p$.
Here $|\mathcal D\gamma|\le C|x'|^2$ since $x$ is holomorphic. Increasing
$C_2$ absorbs the terms in $C|x'|^2$ by the lower bound for
$\cL_u$, and $4\re \mathcal D R$ is a divergence. We obtain \eqref{wk:9},
which proves \eqref{wk:10}.

\subsection{A weight for one weak direction}
Suppose now that $p_0\notin B$. By Lemma~\ref{en:minors}
choose $\varphi\le0$ smooth and plurisubharmonic near $K_q$,
with $\varphi\le-1$ near $B$ and $h_0=-\varphi(p_0)<1/4$
arbitrarily small. For fixed $\varphi$ work in a neighbourhood
of the compact set
\[
                     K'=K_q\cap\{\varphi\ge-2/3\}.
\]
All inverse entries lie in the domain of $\varphi$ after shrinking
the half-disc, by compactness. Consider $L$ on $\ker N$ at
the interior point itself and let $\lambda_1$ be its smallest
eigenvalue. For $n>2$ the second eigenvalue is $>4\kappa$
for some $\kappa>0$ near $K'$ by compactness. For $n=2$ fix
any small $\kappa>0$.
On $\lambda_1<3\kappa$ we have a smooth eigenline with orthogonal
projection $\Pi$. We call its directions weak and the perpendicular
directions in $\ker N$ strong. In dimension two the whole complex
tangent line is weak and the strong terms below are absent.
For the rest of the weight construction $T$ denotes a
vector field, and $b$ is a small positive exponent.
Take $C_0$ sufficiently large and write
\[
 a=\lambda_1+C_0d\ge d,\qquad
 v=\xi T+V+Nv\,E,\qquad t=|\xi|,\quad n_v=|Nv|/d,
\]
where $T$ is a local unit section of the weak line and $V$ is
strong. The bound for $a$ follows by comparison with the
nearest boundary point. We use smooth frames on finitely many
slightly larger charts, so all fixed orders of derivatives are
uniformly bounded. By \eqref{normallevi} and expansion in
normal and tangential components,
\[
 E_0(v)\asymp n_v^2+(a/d)t^2+|V|^2/d .
\]
For $\lambda_1\ge\kappa$ we have
$E_0(v)\asymp n_v^2+|v_{\rm tan}|^2/d$.

For $0<b<1/16$ we construct smooth functions $S,W$ on
$\lambda_1<2\kappa$ near $K'$ satisfying
\begin{equation}\label{wk:3}
 \begin{gathered}
 d^{-b}\le W\le C d^{-1/2},\qquad W^2\ge c a/d,\qquad
 S=-(1-b)\log d-\log W+O(1),\\
 \cL_S(v)\ge c\big(E_0(v)+d^{2b}W^2t^2\big).
 \end{gathered}
\end{equation}
At each such $x$ a holomorphic disc in $D$ centred at $x$ has
derivative $c T(x)/W(x)$ at zero, with $c>0$ uniform. We can
add any fixed positive multiple of $|x|^2$ to $S$.

\smallskip\noindent\emph{Derivatives in the weak direction.}
Use the fields $\Pi e_j$, $1\le j\le n$, for the standard unit
columns $e_j$, together with their conjugates. Denote by $A_k$
the array of all words of length $k$ in these fields applied to
$a$, with $A_0=a$. In a local unit frame $\Pi e_j=c_j T$ and
$\sum_j|c_j|^2=1$. Thus
\[
                  |T A_k|^2+|\bar T A_k|^2=|A_{k+1}|^2.
\]
In particular the arrays are independent of any choice of phase.
A word of length $k$ in smooth weak fields or their conjugates is
a combination of words through order $k$ in the given fields with
bounded smooth coefficients.

Fix an integer $N_1$ with $N_1b>3$, and set
$\beta_0=\Delta_0=0$. Choose strictly increasing positive
increments $\Delta_k=\beta_k-\beta_{k-1}$, $1\le k\le N_1+2$,
with $\beta_{N_1+2}<b/8$. Put $u=-\log d$, $m_k=k+2$ and
\[
 D_k=\exp((1+\beta_k)u-m_k \omega),\qquad
 z_k=D_k A_k,\qquad y_k=|z_k|^{1/m_k}.
\]
For a small $\varepsilon>0$ take a smooth convex nondecreasing
$\chi$ on $[0,\infty)$, zero up to $\varepsilon$, with
$\chi'=1$ from $2\varepsilon$ onwards and
$0\le\chi''\le C/\varepsilon$. Define $\omega=\log W$ by
\begin{equation}\label{wk:4}
 y_*+\sum_{k=0}^{N_1}\chi(y_k)=1,\qquad y_*=\exp(bu-\omega).
\end{equation}
The left side decreases strictly from infinity to zero, with
negative derivative. The cutoff ensures smoothness even at
vanishing jets. We have $y_k\le1+2\varepsilon$ for $k\le N_1$.
Either $y_*\ge1/2$ or some $y_k$ is bounded below. Since
$2(1+\beta_k)\le m_k$ and all fixed jets are bounded, this
proves the bounds on $W$ in \eqref{wk:3}. The last two $z_k$, for
$k=N_1+1,N_1+2$, are bounded by $W\ge d^{-b}$ as well.

\smallskip\noindent\emph{Differentiation in a strong direction.}
For any smooth strong field $R$ or its conjugate we claim
\begin{equation}\label{wk:5}
        |R A_k|\le C\sqrt d\, W^{k+1},\qquad 0\le k\le N_1+1.
\end{equation}
We give details of the interpolation used here. Starting at $x$,
follow any fixed finite sequence of real weak fields for times
$u_j/W(x)$, $|u_j|\le c$. Here a real weak field is a real or
imaginary part of a smooth weak section. Along all these flows
$d$ is fixed. The Taylor polynomial in the $u_j$ through order
$N_1$ of $a$ at the resulting point is $O(d W(x)^2)$, since
$|A_j(x)|\le C d W(x)^{j+2}$. The remainder is
$O(W(x)^{-N_1-1})=o(d)$. Consequently $a\le C d W(x)^2$
throughout these parameter boxes.

Let $B_1$ be smooth up to the boundary with $|B_1|\le C\sqrt a$
and uniformly bounded derivatives through order $N_1+3$ on
these charts. The same Taylor expansion through order $N_1+2$ has remainder
$O(W(x)^{-N_1-3})$. Its polynomial is bounded on the fixed
box by $C\sqrt d\,W(x)$. Each coefficient has this bound by
equivalence of norms in a finite dimensional polynomial space.
Differentiating once in each of $j$ successive time parameters
at zero gives the corresponding ordered weak word divided by
$W(x)^j$. Hence all weak words of order $j\le N_1+2$ on $B_1$
are $O(\sqrt d\,W^{j+1})$ at $x$, also for complex fields by
linearity. In the following estimates $d,W$ in a bound for a
jet denote their values at $x$.

Apply this to $B_1=Ra$. The bound $|Ra|\le C\sqrt a$ follows
from Taylor's inequality for the nonnegative function $a$ on
a level of $d$, using the uniform second derivative bound.
Commuting $R$ past a weak letter introduces only complex
tangential fields and their conjugates. Indeed like-type brackets
are tangential and the normal components of mixed brackets
vanish by Levi orthogonality. Expand these fields in local frames.
An induction on word length now gives \eqref{wk:5}, also with the strong
letter in any position. A shorter all-weak word of length at most
$k$ is bounded by $C d W^{k+2}\le C'\sqrt d\,W^{k+1}$.

\smallskip\noindent\emph{Variation of the weak line.}
Let $\nabla$ denote ordinary differentiation of fields in ambient
coordinates. For a weak section $U$ and a strong $(1,0)$ field $R$,
differentiate $L(U,R)=0$ along $\bar U$ and subtract the derivative
of $L(U,U)=\lambda_1|U|^2$ along $\bar R$. Symmetry of the third
derivatives of $\rho$ gives
\[
 L(\nabla_{\bar U}U,R)-L(\nabla_{\bar R}U,U)+L(U,[U,R])
                       =-\bar R(\lambda_1 |U|^2).
\]
Here $N\nabla_{\bar R}U=-L(U,R)=0$ and $[U,R]$ is complex
tangential. Thus the last two terms on the left are $O(a)$
and the right side is $O(\sqrt a)$. The strong spectral gap gives
\begin{equation}\label{wk:6}
 |(\nabla_{\bar U}U)_{\rm strong}|\le C\sqrt a,\qquad
 N\nabla_{\bar U}U=-L(U,U)=O(a).
\end{equation}
In particular if $\ell$ is a fixed linear coordinate and $U$
is normalized by $\ell(U)=1$, the whole vector
$\nabla_{\bar U}U$ is $O(\sqrt a)$ since its $\ell$ component
is zero. Such a normalization is available on small charts
with uniform bounds.

\subsection{The Hessian of the weight}
Set
\[
 P_k=W^2 d^{2\Delta_k}|z_k|^2t^2,\qquad
 P_*=\sum_{k=1}^{N_1}P_k,\qquad \mathcal E=E_0(v)+P_* .
\]
Then $P_0\le C(a/d)t^2$, and the last two $P_k$ are $o(t^2)$
by $N_1 b>3$. Write $|DB[v]|^2$ for the sum of squared norms
of the derivatives in directions $v,\bar v$. Uniformly in $v$,
\begin{equation}\label{wk:7}
 \begin{aligned}
 D_k^2 |DA_k[v]|^2&\le C P_{k+1}+o(\mathcal E)
                                    &&(0\le k\le N_1),\\
 \sum_{k=0}^{N_1-1}D_k^2 |DA_k[v]|^2
                         &\ge \tfrac12 P_*-o(\mathcal E),\\
 \sum_{k=0}^{N_1}|z_k|D_k|\cL_{A_k}(v)|&=o(\mathcal E).
 \end{aligned}
\end{equation}
Indeed the squared contribution from the weak part alone is
$P_{k+1}$ by the array identity and $D_k/D_{k+1}=W d^{\Delta_{k+1}}$.
After multiplication by $D_k$ the normal derivative is
$O(D_k d n_v)=o(n_v)$, and the strong derivative is bounded by
$C d^{-\beta_k}|V|/(W\sqrt d)=o(|V|/\sqrt d)$ by \eqref{wk:5}.

For the last estimate, $|\cL_{A_k}(T)|$ is bounded by
\[
 C\big(|A_{k+2}|+|A_{k+1}|+a+\sqrt a\,\sqrt d\, W^{k+1}\big).
\]
In fact the two successive weak derivatives are combinations
of $A_{k+2}$ and $A_{k+1}$, and the correction from differentiating
the field uses \eqref{wk:5}--\eqref{wk:6}. After multiplication by $|z_k|D_k t^2$
the first two terms contribute at most
\[
 C d^{\Delta_{k+1}-\Delta_k}\sqrt{P_kP_{k+2}}
       +\frac{C}{Wd^{\Delta_k}}\sqrt{P_kP_{k+1}}=o(\mathcal E).
\]
The remaining terms contribute at most
$C(D_k a+d^{-\beta_k}\sqrt{a/d}/W)t^2=o(\mathcal E)$.
Indeed, $W\ge d^{-b}$ and $a\ge d$ give
\[
 D_k a\le d^{2b-\beta_k}a/d,\qquad
 d^{-\beta_k}\sqrt{a/d}/W\le d^{b-\beta_k}a/d .
\]
A mixed strong and weak derivative is $O(\sqrt d\,W^{k+2})$ before
weighting. To see this, take the strong derivative of the weak
derivative and use \eqref{wk:5} with $k+1$. The derivative of the weak
field in the conjugate strong direction has zero normal component by Levi
orthogonality. Its weak contribution is bounded by
$C|A_{k+1}|\le C d W^{k+3}\le C'\sqrt d\,W^{k+2}$.
Thus the weighted mixed term is bounded by
\[
 C\frac{d^{-\beta_k-\Delta_k}}{W}\sqrt{P_k}\,|V|/\sqrt d
                                                =o(\mathcal E).
\]
The purely strong part and all terms involving a normal derivative
are bounded by
$C D_k(|V|^2+d n_v|v|)=o(\mathcal E)$. This proves \eqref{wk:7}.

When $y_k\ge\varepsilon$ we have $|z_k|\ge\varepsilon^{m_k}$
and $P_{k+1}=o(\mathcal E)$ by the strictly increasing increments.
Thus \eqref{wk:7} shows that the derivatives of $\log |A_k|$ in the
indicated directions are $o(\sqrt{\mathcal E})$ and its complex
Hessian is $o(\mathcal E)$. Set
\[
 c_*=b,\quad c_k=(1+\beta_k)/m_k,\quad
 q_*=y_*,\quad q_k=y_k\chi'(y_k),
\]
\[
 Q_0=\sum_i q_i,\qquad \mu=Q_0^{-1}\sum_i q_i c_i ,
\]
where the sums include $*$ and $0,\ldots,N_1$. Since
$1\le Q_0\le1+C_{N_1}\varepsilon$, differentiating \eqref{wk:4} using
$\log y_k=c_ku-\omega+m_k^{-1}\log|A_k|$ on the active terms gives
\[
 \partial \omega(v)=\mu\partial u(v)+o(\sqrt{\mathcal E}),\qquad
 \cL_\omega(v)=\mu\cL_u(v)+\nu n_v^2+o(\mathcal E),
\]
\[
 \nu=Q_0^{-1}\left(\sum_i q_i(c_i-\mu)^2+
         \sum_{k=0}^{N_1}\chi''(y_k)y_k^2(c_k-\mu)^2\right).
\]
The variance is at most $1/16$ as $0\le c_i\le1/2$. The remaining
part is $O_{N_1}(\varepsilon)$, so choose $\nu\le1/8$ by making
$\varepsilon$ small. From $\cL_u(v)=n_v^2+L(v,v)/d$ we get
\[
 \cL_u(v)\ge \tfrac9{10}n_v^2+(a/d)t^2+c|V|^2/d-C|v|^2
\]
by absorbing the normal cross terms. Hence the Hessian of
$(1-b)u-\omega$ dominates $c E_0(v)-C|v|^2-o(\mathcal E)$.

For the bounded function $B_0=\sum_{k=0}^{N_1}|z_k|^2$, expansion
of $\cL_{D_k^2|A_k|^2}$ gives
\[
 \cL_{B_0}(v)\ge cP_*-C E_0(v)-o(\mathcal E).
\]
The mixed terms are bounded in modulus by
\[
 \tfrac12\sum_k D_k^2|DA_k[v]|^2+
             C\sum_k|z_k|^2|\partial\log D_k(v)|^2 .
\]
Terms with the Hessian of $A_k$ use \eqref{wk:7}. We also have
\[
|\partial\log D_k(v)|^2+|\cL_{\log D_k}(v)|
\le C E_0(v)+o(\mathcal E)
\]
by the formulas for $\omega$. Now apply
the lower estimate in \eqref{wk:7}. Therefore
\[
                 S=(1-b)u-\omega+\sigma B_0+C_2|x|^2
\]
has Hessian at least $c\mathcal E$ for small fixed $\sigma>0$,
large $C_2$ and a sufficiently thin neighbourhood. If $W\ge2d^{-b}$,
some $|z_k|$ is bounded below, giving
$P_k\ge c d^{2b}W^2t^2$. Otherwise $d^{2b}W^2t^2\le4t^2$.
This proves \eqref{wk:3} for the asserted weight.

\subsection{A disc in the weak direction}
Normalize the field $U$ by $\ell(U)=1$ as in \eqref{wk:6}.
At $x$ take the holomorphic polynomial $h$ with $h(0)=x$ whose
derivative agrees through order $N_1+1$ with $U(h,\bar x)$,
using the pure holomorphic Taylor terms at $x$. Its coefficients
through degree $N_1+2$ are determined successively and are
uniformly bounded. Put $g(\zeta)=h(\zeta/W(x))$ and freeze
$W=W(x)$, $d=d(x)$ in the estimates below. Define
\[
 R=Wg'-U(g),\qquad P=N(g)R=W\partial_\zeta(\rho\circ g).
\]
The pure holomorphic jets of $R,P$ through order $N_1+1$ vanish
at zero, including the values. We prove that all their jets
through this order are respectively $O(\sqrt d)$ and $O(d W)$.

Induct on the order $j\ge1$. For derivatives involving $\bar\zeta$ we use
\begin{equation}\label{wk:8}
 \partial_{\bar\zeta}R=-W^{-1}\nabla_{\overline{U+R}}U,\qquad
 \partial_{\bar\zeta}P=W^{-1} L(U+R,U+R)
\end{equation}
at $g$, and differentiate $j-1$ more times. To detail the chain
rule, decompose $R$ in the moving frame of weak, strong and
normal fields with normal component $P E$. Through order $j-1$
the coefficients of the tangential terms are $O(\sqrt d)$ and
the normal coefficient is $O(dW)$ by induction. A derivative
of a function composed with $g$ introduces $W^{-1}$ times
a weak derivative in $U$ or its conjugate, or $W^{-1}$ times
a derivative in one of the frame fields with the corresponding
error coefficient. Further differentiation can also fall on a
coefficient. Thus every term with a word of length $l$ carries
$W^{-l}$ and one coefficient or derivative thereof for each
error letter.

For $\nabla_{\bar U}U$ the terms with only weak derivatives are
$O(\sqrt d\, W)$ by \eqref{wk:6} and the interpolation along
flows. All other terms are
$O(\sqrt d)$ by bounded smooth derivatives. This proves the
bound for $R$ in \eqref{wk:8}. For $a\circ g$ through order $j-1$ the
terms with only weak derivatives are $O(d W^2)$. A single tangential error is
$O(d)$ for a strong letter by \eqref{wk:5}, and at most $C d W^2$
for a weak letter. Two or more errors, or one normal error,
give $O(d)$ by bounded derivatives and $l\ge1$.
The same bound $O(dW^2)$ holds for the jets of $d\circ g$,
as tangential fields annihilate $d$. Thus $L(U,U)$ at $g$
has jets $O(dW^2)$. In $L(U,R)$ the strong entry vanishes,
the weak one has a factor $\lambda_1=a-C_0d$, and the normal
one has a factor $\bar P$. Finally $L(R,R)$ has jets $O(d)$.
The second equation of \eqref{wk:8} now proves the induction for $P$.

Every nonconstant Taylor coefficient of $\rho\circ g$ through
order $N_1$ is therefore $O(d)$, since $\rho$ is real.
On a fixed small disc the Taylor remainder is $O(W^{-N_1-1})=o(d)$
by the uniform bounds for $h$. As $\rho(g(0))=-d$, restricting
to a sufficiently small fixed disc gives the required inclusion
in $D$. A rotation and a further uniformly bounded reduction
of the radius give the derivative $cT(x)/W(x)$.

\subsection{The estimate on the weak line}
On $\lambda_1<2\kappa$ near $K'$ set
\[
 H_i^0=\log|p_iT|+S(x_i),\qquad
 H_i=H_i^0+C_*R_\nu\left(\varphi(x_i)
             -e^{-R_\nu}\re((-iz)^{-1/2})\right),
\]
where $C_*=10(J+1)$ and we take the principal branch. The added term is nonpositive
and subharmonic on the sheets. Since $|p_iT|$ is independent
of the local unit frame, these functions are well defined.

Apply the disc estimate to the image by $F$ of the disc just
constructed. By \eqref{wk:3} and \eqref{en:crude},
\[
              |p_iT|e^{S(x_i)}
        \le C_\eta d_i^b s^{-\eta}/a_i
        \le C s^{\tau b/2}r^{-J}
\]
for sufficiently small $\eta>0$. This gives the edge and
growth conditions of Subsection~\ref{individualsec}.
Moreover $H_i<0$ on $\{\varphi\le-1/2\}$ for large $\nu$.
Indeed for $\log(1/r)\le2R_\nu$ the term with $\varphi$
suffices. Otherwise use
$\re((-iz)^{-1/2})\ge(2r)^{-1/2}$ and the fact that
$r^{-1/2}/\log(1/r)$ increases as $r$ decreases near zero.
Every entry with $\varphi\ge-1/2$ lies in a fixed smaller
neighbourhood of $K'$ after shrinking the half-disc, by
compactness. On $\kappa\le\lambda_1<2\kappa$ we have
$W\asymp d^{-1/2}$, so \eqref{wk:10} with $0<\epsilon'<b$
in place of $\epsilon$ gives $H_i^0<0$ for small $d_i$.
The positive parts may therefore be extended by zero through
both transitions.

On $H_i>0$ apply \eqref{wk:11} to $T$ and differentiate this column as
well. In any local unit frame,
\[
 \overline{\mathcal D}\log(pT)=\gamma+\langle\nabla_{\overline{x'}}T,T\rangle+R .
\]
Taking $v=x'$ in the preceding notation, the error is bounded by
\[
 C|p|\,|v|+
 \frac{C}{|pT|}\left(
   a t+d n_v+s^{2A+3}+|p|(\sqrt a\,t+|V|+d n_v)\right).
\]
Indeed $(\overline{\mathcal D} N)T=L(T,v)$ has no strong term. The component
of the differentiated column along $E$ is killed by $p$, and
its strong projection is controlled by \eqref{wk:6}. The error $R$ is
unchanged by a unitary change of weak frame, as the logarithmic
derivative of its phase cancels. By \eqref{wk:3}, \eqref{wk:10} and $H_i>0$
we have
\[
 |pT|^{-1}\le C d^{b-1}/W,\qquad
 \frac{|p|(\sqrt a\,t+|V|+d n_v)}{|pT|}
            \le C d^{b-\epsilon'} \sqrt{E_i^0}/W.
\]
Also $(a t+d n_v)d^{b-1}/W\le C d^b\sqrt{E_i^0}$ since
$W^2\ge c a/d$. Thus $|R|\le C s^\delta(1+E_i^0)^{1/2}$
for some $\delta>0$. The first two terms in the logarithmic
derivative are pullbacks of smooth forms, so their $\mathcal D$
derivatives are $O(|x'|^2)$. Increasing $C_2$ in $S$ before
fixing the error constant and taking $4\re \mathcal D$ proves \eqref{wk:9}
for $H_i$, with constants independent of $\nu$. The comparison
of Subsection~\ref{individualsec} gives $H_i\le C_{\varphi,b}$,
since the additional terms only decrease the upper bound on
the fixed outer semicircle.

\subsection{Integration over the separated group}

\begin{proof}[Conclusion of the proof of Lemma~\ref{en:localized}]
Continue to suppose $p_0\notin B$. For each $\eta>0$ choose
the fixed rescaled disc in \eqref{en:harmonic} so small that
$-\varphi(x_i)<h_0+\eta$ on the group considered there for
large $\nu$. If $\lambda_1(p_0)=0$, keep the group in
$\lambda_1<\kappa$. Since $|z|\asymp |z_\nu|$ on this disc,
the term $R_\nu e^{-R_\nu}\re((-iz)^{-1/2})$ is $o(1)$.
Thus the preceding comparison gives
\[
 |p_iT|\le C d_i^{1-b}W(x_i)\exp(C_*R_\nu(h_0+\eta)).
\]
Write $v=\partial_\lambda x_i$. The identity
$L_i v=y_\nu\widetilde N_G(w)w_z$, transversality and
$s\asymp y_\nu$ yield
\[
 \begin{aligned}
 a_i^{-1}
 &\le C d_i^{-1}\big(|N v|+|p_i v|\big)\\
 &\le C\left(n_v+d_i^{-b}W t\exp(C_*R_\nu(h_0+\eta))
                      +d_i^{-1/2-\epsilon'}|V|\right),
 \end{aligned}
\]
using \eqref{wk:10} in strong directions. By \eqref{wk:3},
\[
       a_i^{-2}\le C d_i^{-4b}\exp(2C_*R_\nu(h_0+\eta))
                                                 \cL_S(v).
\]
If $\lambda_1(p_0)>0$, choose $\kappa<\lambda_1(p_0)/2$
and the group in $\lambda_1>\kappa$ instead. In this case
\eqref{wk:10} on the entire tangent space gives the same
bound with $S=u+C_1|x|^2$.

In both cases $|S(x_i)|\le C(1+Y_\nu)$. Test the Laplacian
of $\sum_{\rm group}S(x_i)$ against a nonnegative cutoff equal
to one on a smaller concentric disc $I$ in the $\lambda$-plane.
The sum is subharmonic across collisions by bounded removability
for each $\nu$. Since $d_i^{-4b}\le C\exp(4AbY_\nu)$ there,
\begin{equation}\label{en:smallgroup}
 \int_I\sum_{\rm group}a_i^{-2}\,\dd A(\lambda)
 \le C(1+Y_\nu)\exp\big(2 C_*R_\nu(h_0+\eta)+4AbY_\nu\big).
\end{equation}
The constants outside the exponential can depend on $\varphi,b,\eta$.
If the group has $l$ entries, \eqref{en:harmonic} and Jensen's
inequality give
\[
 \begin{aligned}
 -\sum_{\rm group}\log a_i(z_\nu)
 &\le \frac l2\log\left(\frac1{l|I|}\int_I\sum_{\rm group}
                a_i^{-2}\,\dd A\right)+O(\log(2+Y_\nu))\\
 &\le m C_*R_\nu(h_0+\eta)+2mAbY_\nu+O(\log(2+Y_\nu)).
 \end{aligned}
\]
Indeed the harmonic term is unchanged by averaging over $I$.
The left hand side is at least $\epsilon Y_\nu-o(Y_\nu)$
by the assumption on $x_\nu$ and \eqref{en:crude}. Divide by
$Y_\nu$ and let first $\nu\to\infty$, then $b,\eta\downarrow0$.
This would imply $\epsilon\le m C_*h_0$. As $C_*$ is independent
of $\varphi$ and $h_0$ can be arbitrarily small, this is impossible.
\end{proof}

\section{A logarithmic mean on the normal line}\label{en:section}

To determine the change of argument of an individual factor
we have to rule out a large error in its logarithmic modulus.
An estimate in mean suffices for this purpose.

\begin{proposition}\label{en:main}
For $b_i=\log(d_i|k_i|)+T$ as in Section~\ref{sharpphase},
\begin{equation}\label{phaseqmass}
           \mathcal A_L\left(\sum_i b_i^2/T^2\right)
                                            \longrightarrow0.
\end{equation}
\end{proposition}

\begin{proof}[Proof when $B$ is empty, in particular when $n=2$]
For each $\epsilon>0$ we have $a_i>s^\epsilon$ on a sufficiently
small punctured half-disc. Otherwise compactness and
Lemma~\ref{en:localized} would give a point of $B$. The upper
bound in \eqref{en:crude} now gives $\log a_i=o(\log(1/s))$
uniformly. Since $s\asymp e^{-T}\sin\theta$ and
$b_i=\log a_i+\log\sin\theta+O(1)$, it follows that
$b_i/T\to0$ for every fixed $\theta\in(0,\pi)$. The squares
are dominated by $C(1+|\log\sin\theta|^2)$ for $T$ large.
Dominated convergence in $\theta$ followed by logarithmic
averaging in $T$ proves \eqref{phaseqmass}.
\end{proof}

When $B$ is empty, in particular in dimension two, one may now
turn directly to Section~\ref{phasegroups}. We prove the general
case below.

Lemma~\ref{en:localized} applies where $a_i$ is small by a fixed
power of $s$. We must distinguish the two
quantities $-b_i$ and $-\log a_i$, which differ by an unbounded
term at the ends of a semicircle. This accounts for the term
containing $\cot\theta$ below.
\subsection{Two angular inequalities}

Use the notation of Section~\ref{sharpphase}, in particular
$u_i=-\log|k_i|$, $v_i=\arg k_i$, $\beta_i=d\log d_i-A_i$,
$J\,dv=v_\theta\,dT-v_T\,d\theta$. Introduce
\[
 t_i=\frac{u_i}{T},\qquad
 l_i=\frac{-\log(d_i|k_i|)+\log y}{T}
     =\frac{-\log a_i+O(1)}{T}.
\]
Thus $l_i$ measures the loss relative to the actual height.
Equations \eqref{phasecr} and \eqref{phaseqidentity} give
\begin{equation}\label{en:two}
\begin{aligned}
 T\,dt_i&=J\,dv_i+A_i-t_i\,dT+\mathcal E_i,\\
 T\,dl_i&=J\,dv_i-\beta_i-(1+l_i)\,dT
                      +\cot\theta\,d\theta+\mathcal E_i .
\end{aligned}
\end{equation}
On compact angular intervals $t_i,l_i$ are uniformly bounded
by the power estimates. On the whole strip their absolute
values are $O(1+|\log\sin\theta|/T)$. For some fixed $M>2$
we have, on the slabs $S_k=(k,k+1)\times(0,\pi)$,
\begin{equation}\label{en:slopes}
 \int_{S_k}\sum_i\big(\dist(t_i,[-M,1])^2+
                        \dist(l_i,[0,M])^2\big)\,dT\,d\theta=o(1).
\end{equation}
For $l_i$ use \eqref{en:crude}. The lower bound for $t_i$
follows from the crude powers. For its upper bound differentiate
$F(x_i)=w(z)$ in $T$ on ordinary sheets. Since
$|\widetilde N_G w_z|\ge c>0$ and $|L_i|\asymp |k_i|$,
\[
                 |k_i|^{-1}\le C e^T|\partial_T x_i|.
\]
On every closed interior angular interval use \eqref{phaseAx}
and $\log^+ u\le u$ for $u>0$. At the ends the common
integrable majorant for the squares suffices.

Fix the phase cutoff $h$ with omitted arc of radius $\delta$,
and use $D,I,f,r,\psi,H$ from \eqref{phaseqsquare}, putting
$\kappa=\pi D/I^2$. Thus $\kappa\to1/2$ as $\delta\downarrow0$.
Let $\chi=\phi(T)/\sqrt T$, with $\phi$ equal to one on
$[2T_0,L]$, supported in $[T_0,2L]$, $0\le\phi\le1$,
$|\phi'|\le C/T$. In this subsection brackets mean
\[
 \langle U\rangle=\int\chi^2\sum_i U_i\,dT\,d\theta,\qquad
 I_g=\langle g h(v)|\nabla v|^2\rangle .
\]
An error $o(\log L)$ is understood after division by $\log L$,
first taking the upper limit in absolute value as $L\to\infty$,
then letting $T_0\to\infty$, for fixed $\delta$ and fixed weights.

\begin{lemma}\label{en:bounds}
We have $I_1=O(1+\log L)$, with the upper limit of
$I_1/\log L$ bounded independently of small $\delta$. For fixed
$\delta$ we also have
\begin{equation}\label{en:cost}
 \left\langle \mathbf1_{\{v\in\supp h\}}
   \big(|\nabla v|^2+|\beta|^2+|Dx|^2+b^{-2}\big)
                                \right\rangle=O_\delta(1+\log L).
\end{equation}
With $|\mathcal E|^2+e+|dA|$ in place of the expression in
parentheses the bound is $o(\log L)$.
\end{lemma}
\begin{proof}
In \eqref{phaseqbound} we have $\mathcal J=O(1+\log L)$
by $|b_i|\le C(1+T+|\log\sin\theta|)$ and
$|\chi'|\le CT^{-3/2}$. The first term on the right is
$(Dj/2)\int\chi^2$. Since $\mathcal L=O(1)$ and
$\mathcal B\le C_\delta(\mathcal I+\mathcal L+1)$,
absorption gives the assertion for $I_1$. The coefficient of
$\mathcal J$ after absorption stays bounded as $\delta$ decreases,
since $1-\kappa$ stays positive. The constants depending on the
arc in the lower order terms disappear in the indicated limits.

Repeat the estimate with a smaller omitted arc. On $\supp h$
the new $h,f,Q$ are bounded below by positive constants.
Use \eqref{phaseqbeta} for $\beta$, Hardy's inequality for
$b^{-2}$, and the Green potential estimate before
\eqref{windhardy} with \eqref{phaseAx} for $|Dx|^2$.
The same argument with \eqref{phaseerr} and \eqref{phaseqdiv}
gives the small error bound.
\end{proof}

All weights below are nonnegative bounded functions $g(t,l)$
with bounded first derivatives, with $\sqrt g$ Lipschitz.
It follows from \eqref{en:two} and \eqref{en:cost} that
\begin{equation}\label{en:slow}
 \left\langle\mathbf1_{\{v\in\supp h\}}
       \big(|\nabla g|^2+|\nabla\sqrt g|^2\big)\right\rangle
                            =o(\log L).
\end{equation}
Indeed we gain $T^{-2}$ in the squares, and the term
$\cot^2\theta$ is covered by $b^{-2}$.
Products with the angular functions below vanish at the sides
on compact radial intervals. The integrations by parts can
be made on the normalization, or by logarithmic cutoffs at
the isolated exceptional parameters as in
Section~\ref{phaseenergy}.

\begin{lemma}\label{en:angular}
For each such $g$ we have
\begin{align}
 \langle g h(v)\beta\cdot J\,dv\rangle
                  &\le\kappa I_g+o(\log L),\label{en:beta}\\
 \langle g h(v)v_\theta\rangle
                  &\le\kappa I_g+o(\log L),\label{en:plain}\\
 \langle g h(v)(v_\theta+\cot\theta\,v_T)\rangle
                  &\le\kappa I_g+o(\log L).\label{en:cot}
\end{align}
\end{lemma}

\begin{proof}
Test \eqref{phaseqdiv} with $\chi^2 g f(v)$. As in
Section~\ref{sharpphase}, use
\[
      (rJ\,dv+f'dv)\cdot\beta\le f|\beta|^2+
                                         \kappa h|\nabla v|^2.
\]
Replacing $r$ by $h$ uses the periodic primitive $H$ and
$d\beta=-dA$. Terms containing $d g$ or $d\chi$ are
$o(\log L)$ by \eqref{en:cost}, \eqref{en:slow} and
$\int|\chi'|^2=O(1)$. This proves \eqref{en:beta}.

Put $W=\chi\sqrt g(e^{i\psi(v)}-1)$ on each sheet.
For the second inequality apply the periodic Wirtinger
inequality on $[0,\pi]$ after subtracting the mean, obtaining
$2\int\im(\bar W W_\theta)\le\int|W_\theta|^2$.
For the third inequality the corresponding identity, with
integrals over the strip summed over sheets, is
\begin{equation}\label{en:angularsquare}
\begin{aligned}
 0&\le\int\sum_i|W_\theta-\cot\theta\, W-iW-iW_T|^2\\
  &=\int\sum_i |\nabla W|^2
       -2\int\sum_i\im\big(\bar W(W_\theta+\cot\theta\,W_T)\big).
\end{aligned}
\end{equation}
Indeed $(\cot\theta)'+\cot^2\theta=-1$, the integral of
$\partial_T|W|^2$ vanishes and the mixed Jacobian integrates
to zero by Stokes' theorem on the normalization.
For either derivative $\partial$ we have
\[
 \im(\bar W\partial W)=\frac{2\pi}{D}\chi^2g\,r(v)\,\partial v .
\]
The integral of $\sum_i|\nabla W|^2$ equals
$(2\pi/I)^2 I_g+o(\log L)$ by \eqref{en:slow}.
Replace $r$ by $h$ on the left using $H$ again. In the term
with $\cot\theta$ integrate in $T$ only, using
$\langle|\cot\theta\,H(v)|^2\rangle=O_\delta(1+\log L)$
by \eqref{en:cost}. This proves the two angular bounds with
the same constant.
\end{proof}

\subsection{An exact differential in two variables}

Fix $1<a<2$. Choose a smooth positive bounded nondecreasing
function $g_0$ bounded away from zero, equal to $(a-t)^{-1}$
on $[-M,1]$ and constant on both tails. Choose a smooth
nondecreasing $\rho$ with derivative supported in a compact
subinterval of $(0,\infty)$. We may take both $g_0'$ and
$\rho'$ to be squares of smooth functions, by prescribing
the derivatives first and using sufficiently short transitions
for $g_0$. Put
\[
  \Phi(t,l)=\rho(lg_0(t)),\qquad C=\Phi_t,\qquad D_1=\Phi_l.
\]
Thus $C,D_1$ are admissible weights in Lemma~\ref{en:angular}.
On $-M\le t\le1$ we have
\begin{equation}\label{en:homogeneous}
                   tC+lD_1=aC .
\end{equation}
Its error on the strip has squared integral $o(1)$ on $S_k$
by \eqref{en:slopes}, since the difference is Lipschitz and
vanishes on the indicated range.

\begin{lemma}\label{en:Azero}
We have
\[
                   \langle C h(v) A\cdot J\,dv\rangle=o(\log L).
\]
\end{lemma}
\begin{proof}
We first verify that, for fixed $\delta$, there is $C_\delta$
such that
\begin{equation}\label{en:height}
       \log(1/y)\le C_\delta T\quad
                \text{if }v_i\in\supp h,\quad T\gg1 .
\end{equation}
Otherwise there are centres $z_0$ with $T\to\infty$ and some
$v_i\in\supp h$ for which $T=o(Y)$, where $y_0=\im z_0$ and
$Y=\log(1/y_0)$. Since $s\asymp y_0$, \eqref{en:crude} gives
for every $\eta>0$ and every entry
\[
 -JT-\eta Y-O_\eta(1)\le\log a_i\le\eta Y+O_\eta(1).
\]
Divide by $Y$ and then let $\eta\downarrow0$. Thus
$\log a_i=o(Y)$. By \eqref{phaseprod},
$\prod_i a_i\asymp e^{-jT}(V_{\rm inv}/s)^m$, whence
$\log(V_{\rm inv}/y_0)=o(Y)$ along these centres.
Proposition~\ref{br:phase} now gives \eqref{br:ray} along
this sequence. Dividing by $d_i|k_i|/y_0\asymp a_i=y_0^{o(1)}$
we get $v_i\to0$ modulo $2\pi$ for every entry, contrary to
the choice of the centres.

Now $l\ge c>0$ on $\supp C$, so \eqref{en:height} puts the
support of $C h(v)$ in $a_i<s^\epsilon$ for some fixed
$\epsilon>0$, with room to decrease $\epsilon$.

We prove that the energy of the corresponding inverse points
is small. On the Whitney discs used in the proof of
\eqref{windhardy}, in units of their radius, consider
\[
  \dd\mu=\sum_{a_i<s^\epsilon}|D x_i|^2\,\dd A .
\]
On a fixed smaller disc its mass tends uniformly to zero as
$T_0\to\infty$. To see this, take a sequence of rescaled discs
and pass to a locally uniform limit of the full inverse tuples.
The limit takes values in $K$, since the original discs shrink
to $q$.

For a group tending to a constant $p$ its full energy tends to
zero on smaller discs. Indeed, test the Laplacian of
$\sum|x_i-p|^2$ in that group against a cutoff. If $K$ contains
no nonconstant analytic disc, all limiting entries are constant.
Separating the groups by these values proves the assertion even
for the sum over all entries.

In general, on any compact subdisc only finitely many parameters
are exceptional for the limiting tuple. The nonconstant entries
meet $B$ at only finitely many other parameters by
Lemma~\ref{new:discrete} and our assumption on $B$. Here one
uses the lemma in a local power coordinate at each exceptional
parameter as well. Neighbourhoods of these finitely many points
can be discarded at arbitrarily small cost by \eqref{phaseAx}.
On the remaining compact set a finite number of ordinary charts
suffices. In a group tending to a nonconstant entry there is
no contribution for large indices, by Lemma~\ref{en:localized}.
Together with the estimate for constant limits this proves
the uniform assertion.

Combining it with \eqref{phaseAx} gives
$\mu(B_r)\le o_{T_0}(1)r^{\eta/2}$ in the rescaled discs.
Use the Green potential estimate preceding \eqref{windhardy}
with $f=\chi Q_*$ for a smaller omitted arc. Then $Q_*$
is bounded below whenever some $v_i$ is in $\supp h$.
By Hardy's inequality and Lemma~\ref{en:bounds} the sum of
the resulting bounds is $o_{T_0}(1)(1+\log L)$. In particular
\[
 \left\langle \mathbf1_{\{v\in\supp h,\ a_i<s^\epsilon\}}
                         |A|^2\right\rangle
             \le o_{T_0}(1)(1+\log L).
\]
Cauchy--Schwarz and \eqref{en:cost} prove the lemma.
\end{proof}

Wedge $T\,d\Phi$ with $h(v)dv$ and use \eqref{en:two}.
In the orientation $dT\wedge d\theta$,
$(dT-\cot\theta\,d\theta)\wedge dv$ has coefficient
$v_\theta+\cot\theta\,v_T$.
The integral of the exact term with weight $\chi^2$ is
$o(\log L)$. Indeed $T\chi^2=\phi^2$, so integration by parts
costs at most a constant times
$(\int T|\phi'|^2\,dT)^{1/2}\sqrt{I_1}=O(\sqrt{1+\log L})$.
By \eqref{en:homogeneous}, \eqref{en:slopes},
Lemma~\ref{en:Azero} and Cauchy--Schwarz,
\[
 I_C+I_{D_1}
  =\langle D_1 h(v)\beta\cdot J\,dv\rangle
    +a\langle C h(v)v_\theta\rangle
    +\langle D_1 h(v)(v_\theta+\cot\theta\,v_T)\rangle
    +o(\log L).
\]
In particular Lemma~\ref{en:angular} gives
\begin{equation}\label{en:balance}
            (1-a\kappa)I_C\le(2\kappa-1)I_{D_1}+o(\log L).
\end{equation}
The coefficient on the left tends to $1-a/2>0$. By
Lemma~\ref{en:bounds} the upper limit of $I_{D_1}/\log L$
is bounded independently of small $\delta$. Hence
\begin{equation}\label{en:vanish}
 \lim_{\delta\downarrow0}\limsup_{T_0\to\infty}
                \limsup_{L\to\infty} I_C/\log L=0.
\end{equation}
Given $c_0>0$, we may choose $\rho'$ strictly positive on the
range of $l g_0(t)$ for $c_0\le l\le M+1$, $-M\le t\le1$,
and slightly beyond. The weight $C$ is then bounded below
by a positive constant on a neighbourhood of this rectangle.
Only the derivative $\Phi_t$ needs this lower bound.

\subsection{The mean of the logarithms}

\begin{proof}[Conclusion of the proof of Proposition~\ref{en:main}]
We first note that for every closed interval $I_0\Subset(0,\pi)$,
\begin{equation}\label{en:inner}
 \left\langle\mathbf1_{I_0}
       (|\nabla v|^2+|\beta|^2+|Dx|^2)\right\rangle=O_{I_0}(1+\log L),
 \qquad
 \left\langle\mathbf1_{I_0}|\nabla l|^2\right\rangle=o(\log L).
\end{equation}
Only the phase estimate near $v=0$ requires explanation.
Take a fixed phase cutoff vanishing on a small arc. By
\eqref{phasecr} the divergence of $dv$ is the curl of
$A+\mathcal E$ with the sign determined by $J$. Test with
$\chi^2 f_1(\theta)^2\sin v$, with $f_1$ smooth, compactly
supported and equal to one on $I_0$. This gives the integral
of $\chi^2 f_1^2\cos v\,|\nabla v|^2$ up to sign. Where
$\cos v<1/2$ use Lemma~\ref{en:bounds} with the fixed small
arc. All cross terms are absorbed by a small multiple of
$\int\chi^2 f_1^2\sum_i|\nabla v_i|^2$ and $O(1+\log L)$
by \eqref{phaseAx}, \eqref{phaseerr} and the derivatives of
the cutoff. Here one may integrate the curl of $A$ by parts
as well. The other estimates follow from \eqref{leafenergy}
and \eqref{en:two}. In particular the constants in
\eqref{en:inner} are independent of the later choice of
$\delta$.

Fix a smooth nonnegative $g(l)$ supported in $(0,M+1)$.
For every $f_0\in C^\infty_c(0,\pi)$ we obtain
\begin{equation}\label{en:vterm}
                \langle g(l) f_0^2 v_\theta\rangle=o(\log L).
\end{equation}
Indeed, for the factor $(2\pi/D)h(v)$ inserted in this
integral use \eqref{en:vanish} and Cauchy--Schwarz on the
above rectangle, taking $c_0$ smaller than the lower endpoint
of $\supp g$. The part where $t$ is outside a fixed slightly
larger interval has weighted area $o(\log L)$ by
\eqref{en:slopes}, so \eqref{en:inner} applies there.
The periodic primitive of $1-(2\pi/D)h(v)$ can be chosen
of norm $O(\delta)$. Integrate by parts in $\theta$ and
use \eqref{en:inner} on the derivative of $g$. Divide by
$\log L$ and let $\delta\downarrow0$ after the two limits.

Let $G'=g$ with $G$ bounded. Integrating the $T$ component
of \eqref{en:two} against $\chi^2 g(l)f_0^2$ costs $O(1)$
on the left, by integration of $\phi^2\partial_T G(l)$.
We conclude that
\[
  \langle g(l)l f_0^2\rangle
            =-\langle g(l)(\beta_T+1) f_0^2\rangle+o(\log L),
       \qquad \beta_T=\beta(\partial_T).
\]
Testing \eqref{phaseqdiv} with $\chi^2g(l)f_0^2$ and using
\eqref{en:inner} on derivatives of $g$ gives
\[
 \left\langle g(l)|f_0\beta-f_0'd\theta|^2\right\rangle
                \le\left\langle g(l)|f_0'|^2\right\rangle+o(\log L).
\]
Adding $f_0\,dT$ inside the square and using nonnegativity
therefore yields
\begin{equation}\label{en:last}
  2\langle g(l)l f_0^2\rangle
          \le\langle g(l)(|f_0'|^2-f_0^2)\rangle+o(\log L).
\end{equation}
Both $\sum_i g(l_i)$ and $\sum_i g(l_i)l_i$ can be replaced
by their values at $\theta=\pi/2$, at cost $o(\log L)$
for fixed $f_0$. Indeed on the closed interval joining
$\supp f_0$ to $\pi/2$ the integrals of the absolute angular
derivatives of the sums have this bound by \eqref{en:inner}.
This application of the fundamental theorem of calculus is
on almost every semicircle and the sums are continuous.

Divide \eqref{en:last} by $\log L$ and pass to the two limits.
Choose $f_0$ tending to $\sin\theta$ in $W^{1,2}_0(0,\pi)$.
Then $\int(|f_0'|^2-f_0^2)\to0$ and $\int f_0^2\to\pi/2$.
The central nonnegative sum $\sum_i g(l_i)l_i$ consequently
has zero logarithmic mean. At the centre \eqref{en:crude}
gives $-o(1)\le l_i\le J+o(1)$ uniformly, and we take $M>J+1$.
Choose $g=1$ on $[c_0,M]$, and then let $c_0\downarrow0$.
It follows that $\sum_i l_i^2$ has zero logarithmic mean
at $\theta=\pi/2$. By \eqref{en:inner} the same holds on every
closed interior angular interval, by integration in $\theta$.
At the ends use the integrable majorant
$C(1+|\log\sin\theta|)^2$. Since
$b_i/T=-l_i+(\log\sin\theta)/T$, this proves \eqref{phaseqmass}.
\end{proof}

\section{A nonconstant limit of inverse fibres}
\label{phasegroups}

\subsection{The winding numbers of the factors}
Proposition~\ref{en:main} makes the error involving $\mathcal J$ in
\eqref{phaseqbound} negligible. The resulting upper bound for
the mean energy is attained in the limit as the omitted arc shrinks.

\begin{proposition}\label{phasealternative}
Except on a set of $T$ of logarithmic density zero,
exactly $j/2$ of the increments $n_i$ are one and all the
others are zero. For every $0<c<\pi/2$,
\begin{align*}
 \mathcal A_L\left(\sum_i
      |e^{iv_i}-e^{2i n_i\theta}|^2\right)&\longrightarrow0,\\
 \mathcal A_L\left(\mathbf1_{\{c<\theta<\pi-c\}}
      \sum_{n_i=1}|\beta_i-\Gamma|\right)&\longrightarrow0.
\end{align*}
\end{proposition}

\begin{proof}
Use the notation of Section~\ref{sharpphase}.
Take the radial cutoff equal to $T^{-1/2}$ on $[2T_0,L]$
and zero outside $[T_0,2L]$, multiplying $T^{-1/2}$ by smooth
cutoffs with derivative bounded by $C/T$ on the two transition intervals.
Then $\mathcal L=O(1)$ and $\mathcal J=o(\log L)$ by
\eqref{phaseqmass}. In particular $\mathcal I=O(\log L)$
with a bound uniform for sufficiently large $T_0$.
First divide \eqref{phaseqbound} by $\log L$ and let $L$
tend to infinity. The transition intervals may be discarded
on the left. For each fixed $\delta$, all terms on the left are
integrable on fixed slabs sufficiently far to the right, by
the preceding argument applied with a compact radial cutoff.
In \eqref{phaseqsharp} and the next estimates involving these
energies start the average at such a $T_*=T_*(\delta)$. We can
then let $T_0\to\infty$, since discarding any further fixed
initial interval does not change the upper limit. We obtain
{\small\begin{equation}\label{phaseqsharp}
 \limsup_{L\to\infty}\mathcal A_L\left(
    (1-\pi D/I^2)\sum_i h(v_i)|\nabla v_i|^2+
       \sum_i f(v_i)
          \left|\beta_i-\frac{r(v_i)J\,dv_i+f'(v_i)dv_i}
                                   {2f(v_i)}\right|^2\right)
                  \le Dj/2.
\end{equation}}

To conclude put $w_i=\psi(v_i)$ using the lift starting
at zero. For almost every $T$ the endpoint values are
$0,2\pi n_i$. Consequently
\[
 \int_0^\pi\sum_i|\nabla w_i|^2\,d\theta
 = 4\pi\sum_i n_i^2+
        \int_0^\pi\sum_i|\nabla w_i-2n_i\,d\theta|^2\,d\theta.
\]
The first term is at least $2\pi j$, and if any $n_i$
is outside $\{0,1\}$ it exceeds this by at least $8\pi$.
Since $|\nabla w_i|^2=(2\pi/I)^2 h(v_i)|\nabla v_i|^2$,
the coefficient multiplying the left side in
\eqref{phaseqsharp} is $(I^2-\pi D)/(4\pi^2)$, tending
to $1/2$ as $\delta\downarrow0$. The right side tends to
$\pi j$. Thus the upper logarithmic density of the exceptional
$T$ is zero, and
\[
 \lim_{\delta\downarrow0}\limsup_{L\to\infty}
 \mathcal A_L\left(\sum_i|\nabla w_i-2n_i\,d\theta|^2
  +\sum_i f(v_i)\left|\beta_i-
      \tfrac12(J\,dw_i+\cot(w_i/2)dw_i)\right|^2\right)=0.
\]
Here and above $T$ derivatives on a semicircle mean derivatives
on the local sheets and are independent of the chosen lifts.
The identity for the second summand follows from the definitions.
By the fundamental theorem of calculus in $\theta$, the same
double limit for $\sum_i\sup_\theta|w_i-2n_i\theta|^2$
with measure $dT/(T\log L)$ is zero. Since
$\sup_{v\in\R}|\psi(v)-v|\to0$, this proves the phase
assertion.

On $c<\theta<\pi-c$ and for $n_i=1$, outside the semicircles
where $\sup_\theta |w_i-2\theta|>c$, the function $f(v_i)$
is bounded below and $\cot(w_i/2)$ stays bounded. Hence
the last double limit gives convergence to zero in mean
square of $\beta_i-\Gamma$ on this part, since
$J\,d\theta=dT$. To remove the exceptional semicircles in
mean absolute value, observe that on each unit slab in this
angular range $\int\sum_i|\beta_i|^2\le C_c$. Indeed test
\eqref{phaseqdiv} against the square of a smooth cutoff equal
to one there and supported on a slightly larger central slab,
and use Cauchy--Schwarz and the bounds for $e_i$.
The resulting uniform squared integral bound in the averages
and Cauchy--Schwarz prove the assertion, since the exceptional
semicircles have upper logarithmic density tending to zero
with $\delta$. All the asserted conclusions are independent
of the initial $T_*$.
\end{proof}

\subsection{The two groups of inverse points}
On the right half-plane $\HH$ use the affine
coordinate $q+s_j\lambda e$ on the normal line. For the limiting
angle put $\theta=\pi/2+\arg\lambda$. We write $j_0$ for the
order of the zero, reserving $j$ for the index of the sequence.

\begin{proposition}\label{windinggroups}
There are decreasing measurable sets $E_k\subset (T_*,\infty)$
of lower logarithmic density bounded below by the same positive
constant such that the following holds. For any $t_j\in E_j$,
$t_j\to\infty$, put $s_j=e^{-t_j}$. Then the following assertions
hold along a subsequence.
\begin{enumerate}
\item On compact subsets of $\HH$, for all large $j$, the inverse
tuple on the affine line splits into two holomorphic groups,
with multiplicities $j_0/2$ and $m-j_0/2$, where $j_0$ is
the order in Lemma~\ref{edgezeros}. In the first group
$e^{iv_i}\to e^{2i\theta}$, and in the second $e^{iv_i}\to1$,
locally uniformly.
\item On the same groups, respectively,
\[
 \beta_i\longrightarrow d\log\re(1/\lambda),\qquad
 \beta_i\longrightarrow d\log\re\lambda
                 \quad\text{in summed local }L^2.
\]
\item The groups converge to holomorphic tuples on $\HH$.
The first limit has a nonconstant local entry $h_0$ with
$h_0(\lambda_0)\notin B$ and $h'_0(\lambda_0)\ne0$ at an ordinary
parameter of the full limiting tuple.
\end{enumerate}
The splitting is asserted on the line. An entry of the first
limiting tuple may also occur in the second.
\end{proposition}

\begin{proof}
Use the averages $\mathcal A_L$ of Section~\ref{sharpphase}
and average single-variable functions against $dT/(T\log L)$.
In this proof write $\epsilon_i=1$ on a semicircle for
entries with $n_i=1$ and $\epsilon_i=0$ for the others.
Then, for every smooth periodic function $p$ which vanishes
on a neighbourhood of $0$ modulo $2\pi$,
\begin{equation}\label{localizedphase}
 \mathcal A_L\left(\sum_i
      |p(v_i)\,dv_i-2\epsilon_i p(2\theta)\,d\theta|^2
                         \right)\longrightarrow0.
\end{equation}
Indeed, use the estimate following \eqref{phaseqsharp}
with the omitted arc tending to zero. On the support of $p$
one has $dw_i=(2\pi/I)dv_i$ for small enough arc. The
replacement of $n_i$ by $\epsilon_i$ costs a term tending to
zero since the mean of $\sum_i(n_i^2-n_i)$ tends to zero
by that same estimate. Finally $p(v_i)-p(2\epsilon_i\theta)$
tends to zero in mean square by
Proposition~\ref{phasealternative}.

\smallskip\noindent\emph{The two logarithmic derivatives.}
We claim that for every $a>0$ small,
\begin{equation}\label{bothprofiles}
 \mathcal A_L\left(\mathbf1_{\{b>a\}}\sum_i
   |\beta_i-(2\epsilon_i-1)dT-\cot\theta\,d\theta|^2\right)
                                          \longrightarrow0.
\end{equation}
First the $T$ component of $\sum_i\beta_i$ tends weakly in
the averages to $j_0-m$ on every closed angular interval.
In fact sum \eqref{phaseqidentity}. The $T$ derivative of
$\sum_i b_i$ in that equation contributes zero in the limit
by integration against a smooth radial cutoff equal to $1/T$
on $[2T_0,L]$ as in Section~\ref{sharpphase}, using
\eqref{phaseqmass}. The two transition regions for the original
integral of $\beta_i$ cost $O(1)$ before division by $\log L$,
by the unit slab estimates. Moreover
$\partial_\theta\sum_i v_i$ tends distributionally to $j_0$
by \eqref{phaseprod}, since the error in the total phase has
a uniformly small single-valued lift. The error forms in
\eqref{phaseqidentity} are negligible by \eqref{phaseerr}.
Consequently for any smooth function $f_0$ supported in
$0<\theta<\pi$ we obtain
\[
  \lim_{L\to\infty}\mathcal A_L
    \left(f_0^2\sum_i(2\epsilon_i-1)\beta_i(\partial_T)\right)
                                     =m\int_0^\pi f_0^2\,d\theta.
\]
Here we used mean absolute convergence of the first group
in Proposition~\ref{phasealternative} and convergence in mean
of $\sum_i\epsilon_i$ to $j_0/2$.

Test \eqref{phaseqdiv} by the preceding radial cutoff times
$f_0^2$ and sum. Integration by parts gives
\[
  \limsup_{L\to\infty}\mathcal A_L\left(
            \sum_i |f_0\beta_i-f_0'\,d\theta|^2\right)
                                   \le m\int_0^\pi |f_0'|^2\,d\theta.
\]
The term with the derivative of the radial cutoff is bounded
before division by $\log L$ by the local squared gradient
bounds. The other errors tend to zero in the averages by
\eqref{phaseqdiv}. Combining the last two displays yields
\[
 \limsup_{L\to\infty}\mathcal A_L
  \left(\sum_i|f_0\beta_i-f_0'\,d\theta
                      -(2\epsilon_i-1)f_0\,dT|^2\right)
     \le m\int_0^\pi (|f_0'|^2-f_0^2)\,d\theta.
\]
Approximate $\sin\theta$ in $W^{1,2}_0(0,\pi)$ by smooth
functions of compact support agreeing with it on $b>a$.
The right hand side tends to zero, proving \eqref{bothprofiles}.

\smallskip\noindent\emph{Variation in the first group.}
Choose a nonnegative smooth periodic $p$ supported away from
$0$ modulo $2\pi$, positive on a neighbourhood of $\pi$, and
put $D_p=\int_0^{2\pi}p$. We may take $p$ to be a smooth
square. Then
\begin{equation}\label{windingcurrent}
 \liminf_{L\to\infty}\mathcal A_L
    \left(-2p(2\theta)\sum_i\epsilon_i A_i(\partial_T)\right)
                       \ge (1+\tau)D_p j_0/2>0,
\end{equation}
where $\tau=1/A$ in \eqref{tracepowers}.
To see this, wedge \eqref{phasecr} with $p(v_i)dv_i$
and use integration by parts on the term containing $du_i$.
There is no boundary term at either end since $p$ vanishes near
zero, with \eqref{phaseqbound} giving the required energy
bound. Use the radial cutoff as above. The contribution with
the derivative of this cutoff on the transition intervals
is $o(\log L)$ before normalization, by Cauchy--Schwarz,
the crude logarithmic bound for $u_i$ and \eqref{localizedphase}
applied to $\sqrt p$, chosen smooth. In the term with $A_i$
one may pass to the limit using \eqref{localizedphase}. Indeed
\[
     \mathcal A_L\left(\sum_i
         \mathbf1_{\{v_i\in\supp p\bmod 2\pi\}} |A_i|^2\right)=O(1).
\]
Use the Green potential bound of the proof of
\eqref{windhardy}, with the uniformly bounded masses in
\eqref{scalarmorrey} in place of the vanishing masses, and
$Q$ for a fixed sufficiently small omitted arc. On the
support of $p$, $Q$ is bounded below. The same proof bounds
the term with $\mathcal E_i$ by a quantity tending to zero
in the averages. On the compact angular support of
$p(2\theta)$ the ordinary squared integral of $A_i$ is bounded
on each unit slab. These estimates also show that all
transition intervals in the integrals with $A_i$ and
$p(v_i)|dv_i|^2$ are negligible after normalization. For
the upper interval this follows from \eqref{localizedphase}
for $\sqrt p$ up to $2L$, since its limiting comparison form
has bounded norm and $\int_L^{2L}dT/T=O(1)$.

It follows that
\[
 \mathcal A_L\left(-2p(2\theta)\sum_i\epsilon_i A_i(\partial_T)\right)
 =
 \mathcal A_L\left(2p(2\theta)\sum_i\epsilon_i
                                     (2-u_i/T)\right)+o(1).
\]
In the replacement of $p(v_i)v_{i,\theta}$ on the right we
used the bounded mean square of $u_i/T$. Since
$b_i=\log d_i-u_i+T$ and $d_i\le Cs^\tau$, we have
\[
 2-u_i/T=1-(\log d_i)/T+b_i/T
                \ge 1+\tau+b_i/T-C/T .
\]
By \eqref{phaseqmass} the term with $b_i/T$ tends to zero
in the weighted mean by Cauchy--Schwarz. Now use convergence
in mean of $\sum_i\epsilon_i$ and
$\int_0^\pi 2p(2\theta)\,d\theta=D_p$ to get \eqref{windingcurrent}.

\smallskip\noindent\emph{Selection of scales.}
Write
\[
 f(T)=-2\int_0^\pi p(2\theta)
          \sum_i\epsilon_i A_i(\partial_T)\,\dd\theta,
 \qquad f_1(t)=\int_t^{t+1} f(T)\,\dd T .
\]
By \eqref{phaseAx} and compact angular support, the integrals
of $|f|$ on all unit intervals are bounded by one constant.
Thus $f_1$ is bounded. Choose $2c>0$
strictly below the lower bound in \eqref{windingcurrent}.
Fubini gives
\[
 \liminf_{L\to\infty}\frac1{\log L}
            \int_{T_*}^L f_1(t)\,\frac{\dd t}{t}\ge 2c .
\]
Indeed away from the endpoints the induced weight at $T$ is
$T^{-1}+O(T^{-2})$ for $T>2$, and the unit interval
bounds control the errors and the ends. Therefore $f_1\ge c$
on a set of positive lower logarithmic density.

On each translated rectangle $|T-t|\le R$, $b>a$, consider
the integrals in ordinary area of the following errors
\[
 \begin{split}
 &\sum_i|e^{iv_i}-e^{2i\epsilon_i\theta}|^2,\qquad
          \left|\sum_i\epsilon_i-j_0/2\right|,\\
 &\sum_i|\beta_i-(2\epsilon_i-1)dT-\cot\theta\,d\theta|^2,\\
 &\sum_i|p_n(v_i)dv_i-2\epsilon_i p_n(2\theta)\,d\theta|^2.
 \end{split}
\]
Here $R>0$, $a>0$ are arbitrary and $p_n$ is a fixed
sequence of smooth periodic functions, vanishing near zero
and equal to one for $|v|_{\mathbb T}\ge1/n$.
The expressions have zero logarithmic mean by
Proposition~\ref{phasealternative}, \eqref{bothprofiles} and
\eqref{localizedphase}.
Fubini gives the same conclusion for each fixed translate
average, since the averaging weight is $1/T$.
Take a countable exhaustion by such rectangles and enumerate
the tests, including all $p_n$. Denote the resulting integrals
by $I_r(t)$ and the corresponding half-lengths by $R_r$. Put
\[
 E_k=\left\{t>T_*+\max_{r\le k}R_r:
      f_1(t)\ge c,\quad \max_{r\le k} I_r(t)\le 1/k\right\}.
\]
For fixed $k$ the first restriction discards only a bounded
initial interval, and the tests exclude a set of logarithmic
density zero. Thus the $E_k$ decrease and have the asserted
common lower bound for their lower logarithmic densities.

Along any sequence as in the proposition the error integrals tend
to zero on every such rectangle. The estimates transfer to compact
subsets of $\HH$ in the affine coordinate $\lambda$. The change
from the translated strip to that coordinate converges in
$C^1$ on compact subsets to $\lambda=-ie^{-(T-t_j)+i\theta}$.
The labels $\epsilon_i$ in the new coordinates are transported
by the actual change of variables.

\smallskip\noindent\emph{Separation on discs.}
Pass to a locally uniform limit of the inverse tuples on $\HH$.
Fix a point $\lambda_0\in\HH$, possibly a collision of limit
entries. Choose a complex column $E$ such that $N_D(x)E\ne0$
at each distinct limiting value there. For each of these
values use a separate small source ball about it, and on the
group within that ball rescale $E$ by a constant so that
$N_D(x)E=1$ at the central value. On a sufficiently small
closed parameter disc the groups in these balls are separated
and remain so for all large $j$. Within such a group
$|N_D(x_i)E-1|$ can be made arbitrarily small. Put
$\theta_0=\pi/2+\arg\lambda_0$. The two directions $1$ and
$e^{2i\theta_0}$ are distinct. We show that the phases on a
smaller parameter disc lie in arbitrarily narrow neighbourhoods
of these directions.

On some circle with radius between half and three quarters
of the disc radius, the phases are uniformly close to the
two prescribed directions, to arbitrary accuracy after
choosing the initial radius small. Here the circle may
depend on $j$. For details choose $n$ sufficiently large and
a smooth periodic scalar function $P$ which vanishes in
small arcs about the two directions and equals one off
slightly larger arcs. Choose the arcs and the radius so that
$P(2\theta)=0$ throughout the disc, with $\theta$ in the
original varying coordinates, and $P'$ is supported where
$p_n=1$. The sum of $|P(v_i)|^2$ tends to zero in integral
by the first error estimate. The sum of $|dP(v_i)|^2$
is bounded in integral by the last. Fubini gives a circle
missing the isolated collisions of distinct entries on which
the first integral tends to zero and the second stays bounded.
The one-dimensional Sobolev inequality gives the uniform
assertion by following each entry along the circle. Different
initial and final labels are harmless here.

To pass to the inside, let $N^{(k)}$ be the holomorphic Taylor
polynomial of the extended target row at $q$ in the original
complex line coordinate. The almost holomorphic construction
of Section~\ref{productscalar} gives the approximation to any
fixed order allowed by the initial Taylor order. Take that
order sufficiently large so that on this disc
\[
    K_i=N^{(k)}(w)F'(x_i)E,\qquad
                K_i/k_i=N_D(x_i)E+o(1).
\]
This follows from \eqref{phaseangle}, the power bounds for
$F'$ and the lower power bound for $|k_i|$ after
\eqref{phaseprod}. As there, the required powers can be fixed
before the Taylor order. The parameter here is affine, so
the $K_i$ form a holomorphic tuple within each separated
group. On the chosen circle their values lie in two disjoint
open sectors of angle less than $\pi$ about the prescribed
directions, with vertex zero excluded. For any complex number
$u$ outside the sectors, the product $\prod_i(K_i-u)$ in
that group has winding number zero on the circle. Indeed each
sector admits a single-valued logarithm of $K-u$ and the
sum of those logarithms returns to its initial value.
By the argument principle no $K_i$ can take that value inside.
This proves the assertion inside the circle, since the error in
the argument from $N_D(x_i)E$ can be made arbitrarily small.

By a finite cover on compact subsets of $\HH$, the original
phases thus approach the pair $1,e^{2i\theta}$ uniformly.
Assignment to the nearer direction is locally constant on
the inverse graph, with the same assignment on coincident
entries. It therefore defines holomorphic subtuples by
separation. Their cardinalities are constant on each
connected relatively compact parameter domain for large $j$.
The assignments agree with $\epsilon_i$ except on sets of
area tending to zero, by the first error estimate. Hence the
cardinalities have the asserted values, and
\eqref{bothprofiles} on the selected translates gives the
claimed strong convergence on each group. Indeed the two
comparison forms are bounded on compact subsets and are the
pullbacks in the limit of $d\log\re(1/\lambda)$ and
$d\log\re\lambda$.

Extract locally uniform limits of both groups on an exhaustion.
The first limit cannot be constant. Otherwise, separate the
entries according to their constant limits $p_0$. Let
$I$ be a closed subinterval of $(0,\pi)$ containing the
support of $\theta\mapsto p(2\theta)$. Testing the Laplacian
of $\sum|x_i-p_0|^2$ with a cutoff gives
\[
  \int_{t_j}^{t_j+1}\int_I
                  \sum_{\text{first group}}|D x_i|^2\,
                           \dd\theta\,\dd T\longrightarrow0 .
\]
The changes of variables have uniformly bounded derivatives
on this rectangle. Changing the assignment of the entries on sets
of area tending to zero changes $f_1(t_j)$ by $o(1)$, by
Cauchy--Schwarz and \eqref{phaseAx}. We would have $f_1(t_j)\to0$,
contrary to $f_1(t_j)\ge c$.

Some ordinary entry of the first limit is therefore nonconstant.
Its image is in $K$ and cannot lie entirely in $B$. We can
choose a parameter outside the preimage of $B$ at which its
derivative is nonzero and the full tuple is ordinary.
\end{proof}

\begin{remark}
This proves Theorem~\ref{targetmain} under \textup{(i)}.
Indeed the first limiting group gives a nonconstant analytic
disc in $K_q(F^{-1})$. All that was needed here was the absence
of such a disc for the chosen $q$. In this case the localization
argument of Sections~\ref{minorssec} and~\ref{wgtsec} can be
omitted, as explained in the proof of Lemma~\ref{en:Azero}.
\end{remark}

\contentsgroup{The case of a one-dimensional Levi kernel}
\section{Extremal discs and normal translations}\label{extremalsec}
It remains to prove Proposition~\ref{criterion} in the case
where $K_q$ contains a nonconstant disc but $B=K_q\cap B_D$
contains none. Our chosen zero
$q$ is of infinite type.
Indeed, by Proposition~\ref{windinggroups} the first group has a
nonconstant limiting entry, so the limit of the full tuple is
nonconstant. Apply Proposition~\ref{reg}.

We shall vary a point of the normal line by a second holomorphic
parameter. The discs used for this purpose are chosen by maximizing
the oscillation of their complex tangential coordinates. We will
need the choice for all rational parameter radii, since only after
taking limits will we know the size of the source chart.

Use unitary coordinates $(z,T)\in\C\times\C^{n-1}$ centred
at $q$, with $\delta_G=\re z+O(|z|^2+|T|^2)$ and $T=0$
on the complex normal line. Write $e_z$ for the inward unit
normal at $q$. Near $q$ the domain has equation
$\re z>\psi(\im z,T)$. Extend $\psi$ to a bounded smooth
function with bounded first derivatives, and set
\[
  G_* = \{(z,T): |T|<r,\ \re z>\psi(\im z,T)\}
\]
for small fixed $r>0$. For $0<\rho<1$ put
\[
  \Theta_\rho(s)=\sup_g\ \max_{|\mu|\le\rho}|T(g(\mu))|,
  \qquad g:\D\to G_*\text{ holomorphic},\quad g(0)=(s,0).
\]
The function is increasing in $s>0$, since translation by a positive real multiple of $e_z$
preserves $G_*$. More generally a disc centred at $(s\lambda,0)$
can be translated by $s(C-\lambda)e_z$ into $G_*$ provided
$C\ge\re\lambda+\|\psi_y\|_\infty|\im\lambda|$, where
$y=\im z$. The use of $G_*$ avoids a change of parameter radius
under this translation.

\begin{lemma}\label{extremalscales}
As $s\downarrow0$, for each fixed $\rho$ one has
$\Theta_\rho(s)\to0$ and $\log\Theta_\rho(s)=o(\log s)$.
As $L\to\infty$ outside a single set of logarithmic density
zero, one has for every rational $0<\rho<1$ and all fixed $0<c<C$
\begin{equation}\label{extremalslow}
             \Theta_\rho(Ce^{-L})/\Theta_\rho(ce^{-L})\to1.
\end{equation}
\end{lemma}

\begin{proof}
The discs with centres tending to $q$ form a normal family,
since the $T$-values are bounded and the $z$-values lie in a
fixed right half-plane after translation. Each limiting disc
has a germ through $q$ in $\cl G$. A negative continuous
plurisubharmonic exhaustion of $G$, extended by zero to the
boundary, composed with this germ is subharmonic. Indeed one first translates
the germ a small distance in the inward direction and passes
to the uniform limit on smaller discs. The maximum principle and
the assumption on $q$ make the germ constant. Thus the
original discs tend uniformly to $q$ on each compact subdisc.

For a holomorphic curve germ $\gamma$ through $q$ of multiplicity
$k$ and contact at least $l>k$, its leading vector is complex
tangential, since the term of degree $k$ in $\re(z\circ\gamma)$
must vanish. The discs
\[
             \gamma(c s^{1/l}\mu)+s e_z,\qquad |\mu|<1,
\]
have depth at least $s/2$ for small fixed $c>0$ and small $s$.
Indeed the initial signed distance is $O(c^l s)$ and its
derivative in the direction of translation tends to one.
Consequently $\Theta_\rho(s)\ge c_{\rho,\gamma}s^{k/l}$.
Infinite type allows $l/k$ arbitrarily large, proving the
logarithmic estimate.

For fixed $a>0$ put $b(L)=-\log\Theta_\rho(e^{-L})$.
It is increasing and $o(L)$. The nonnegative differences
$b(L+a)-b(L-a)$ have integral $o(M)$ on $[1,M]$ by
cancellation of the overlapping intervals. By partial integration
their mean with respect to $dL/L$ tends to zero as well.
Enumerate the differences for rational $\rho$ and positive
integer $a$. For each $k$ choose increasing thresholds $M_k$
such that for $M\ge M_k$ the set in $[1,M]$ where any of
the first $k$ differences exceeds $1/k$ has logarithmic
measure at most $(\log M)/k$. On $[M_k,M_{k+1})$ delete
that exceptional set. Since the exceptional conditions are
nested, the union deleted has logarithmic density zero.
Monotonicity gives \eqref{extremalslow}.
\end{proof}

\subsection{The projected tuple and the choice of radius}
\label{extremalheight}
Let $s_j=e^{-L_j}\to0$ satisfy \eqref{extremalslow}. Suppose
$X(s_j\lambda,0)$ converges locally uniformly on $\HH$ and fix a
holomorphic entry $h_0$ of the limiting tuple near an ordinary
parameter $\lambda_0$ with
\[
           h_0(\lambda_0)\notin B,\qquad h_0'(\lambda_0)\ne0.
\]
Let $l$ be its multiplicity. Choose a complex linear functional
$\xi$ with $(\xi h_0)'(\lambda_0)\ne0$ and complete it to linear
source coordinates $(\xi,u)\in\C\times\C^{n-1}$.

Fix an arbitrarily small source chart about $h_0(\lambda_0)$ disjoint
from $B_D$.
Choose a $\lambda$-disc $B_0\Subset \HH$ about $\lambda_0$
with closure in the ordinary set, so small that $h_0$ remains in that chart and its projection is
injective there. For $\xi_*$ in a small fixed
disc $I$ about $\xi(h_0(\lambda_0))$ the equation
$\xi(h_0(\lambda))=\xi_*$ has a single simple root in $B_0$
and none near its circle, with uniform separation there.
We use positive numbers $c_j\to0$ and
holomorphic discs $g_j:\D\to G_*$ centred at $(c_js_j,0)$.
Consider the maps
\[
    W_j(\lambda,\mu)=g_j(\mu)+s_j(\lambda-c_j)e_z.
\]
Uniformly on compact subsets of $\HH\times\D$,
\begin{equation}\label{extremalshift}
  \delta_G(W_j)=\delta_G(g_j(\mu))
                          +s_j(\re\lambda-c_j+o(1)),
\end{equation}
by the compact convergence to $q$ established above.
In particular $X(W_j)$ is defined there for large $j$.

For $\lambda$ in a neighbourhood of $\cl B_0$ and $|\mu|<r_0$,
with $r_0>0$ sufficiently small, the $l$ entries of $X(W_j)$
which approximate $h_0$ at $\mu=0$ form a separated group
in the chosen source chart.
Denote it by $Y_j(\lambda,\mu)$. The product
\[
     \prod_{x'\in Y_j(\lambda,\mu)} (\xi(x')-\xi_*)
\]
has $l$ roots in $B_0$, counted with multiplicity, and none
near its circle. Both assertions hold uniformly for all
choices of the discs $g_j$ by Cauchy's inequality for the
bounded symmetric coefficients, matching of the tuples,
and the argument principle at $\mu=0$. Fix a rational
$0<\rho<r_0/2$. Choose $C$ large enough for translation
from each $(s_j\lambda,0)$, $\lambda\in B_0$, to $(Cs_j,0)$.
We require
\[
     \Theta_\rho(Cs_j)/\Theta_\rho(c_js_j)\to1,
     \qquad
     \max_{|\mu|\le\rho}|T(g_j(\mu))|
                           \ge \tfrac12\Theta_\rho(c_js_j),
\]
where the ratio is required for every fixed $C\ge1$.
Such choices exist by \eqref{extremalslow} and a diagonal
selection. The simultaneous construction will be given in
Section~\ref{block}.

At fixed $\xi_*\in I$ the
points $(\lambda,\mu,u)$ satisfying
\[
   \lambda\in B_0,\quad |\mu|<r_0,\qquad
                (\xi_*,u)\in Y_j(\lambda,\mu)
\]
give a holomorphic tuple of pairs $(\lambda,u)$ of degree $l$
over $r_0\D$ in $\mu$, counting multiplicities. Indeed the
root count and the separation from the circle give this
assertion by the argument following \eqref{pr} below.

\subsection{Strongly pseudoconvex slices}\label{strongslices}
The entries of the limiting tuple belong to $K_q$. Differentiation
of a defining function along $h_0$ shows that its tangent is Levi
null. Wherever $h_0$ avoids $B$ and $(\xi h_0)'\ne0$, its tangent
therefore spans the Levi kernel. The hyperplanes $\xi=\xi_*$
are transverse to $\partial D$ nearby and their sections of $D$
are strongly pseudoconvex, since their complex boundary tangents
miss this kernel. We take the source chart small enough for these
properties before choosing the parameter radii.

\begin{lemma}\label{slicecomparison}
In such a chart let $[u_i(v)]_{i=1}^l$ be a holomorphic tuple in
a fixed slice $\{\xi=\xi_*\}\cap D$ over a parameter ball
$|v|<r$ in any complex dimension. Put
$d_i(v)=\delta_D(\xi_*,u_i(v))$. For $|v|\le c_0r$ the
depths at $v$ and at zero can be matched, with multiplicities,
so that
\[
          d_i(v)/d_i(0)=1+O\big((|v|/r)^{1/l}\big).
\]
The estimate holds for every continuous labelling along the
segment from zero to $v$, and also for the increasing
rearrangements. The constants are uniform on the family of
slices in a sufficiently small chart.
\end{lemma}

\begin{proof}
Fix an initial entry $u_0$ and write $a$ for its distance
to the boundary in the slice. Denote the signed distance
in the slice, positive inside, by $d'$. The quotient
$\delta_D/d'$ is smooth and positive up to the boundary,
with uniform upper and lower bounds and uniformly bounded
first derivatives, by transversality. At the nearest boundary
point in the slice take holomorphic coordinates
$(w,U)\in\C\times\C^{n-2}$ in which $u_0=(a+O(a^2),0)$,
the first coordinate being real there, and
\begin{equation}\label{slicedistance}
\begin{aligned}
 d'&=\re w-L(U,U)+O(|w|^2+|w||U|+|U|^3),\\
 \re w&\ge c(|w|^2+|U|^2)\quad\text{inside}.
\end{aligned}
\end{equation}
Here $L$ is the positive definite tangential Levi form for
$-d'$ at the foot. To obtain these coordinates start with the
unit inward normal and absorb the pure tangential quadratic
terms into the normal coordinate by a holomorphic shear.
Then replace that coordinate $w_1$ by $w=w_1-Aw_1^2$.
In the expression for $d'$ this introduces
$A((\re w)^2-(\im w)^2)$ at second order. For fixed large
$A$, absorb mixed terms into the negative tangential and
imaginary squares, then shrink the chart to absorb the higher
terms. Thus in the interior
$\re w+C(\re w)^2\ge c_1((\im w)^2+|U|^2)$, which gives
the stated inequality on a smaller chart. All choices are
uniform by the smoothness and strict positivity on these slices.
When there are no $U$ variables their terms are omitted.

Let $a_0=a+O(a^2)$ be the real central coordinate, and use the
bounded holomorphic vector
\begin{equation}\label{cayley}
        C_{a_0}(w,U)=
        \left(\frac{w-a_0}{w+a_0},
                         \frac{\sqrt{a_0}\,U}{w+a_0}\right).
\end{equation}
Boundedness follows from \eqref{slicedistance} and
$|w+a_0|^2\ge 2a_0\re w$. Apply the matching estimate \eqref{match} to
the transformed tuple on the parameter line through zero and
$v$. Along the segment its entries remain in the union of
balls of radius $C\epsilon$ about the initial values, where
$\epsilon=(|v|/r)^{1/l}$. A continuous selection starting at
zero stays in the corresponding connected component, which
consists of at most $l$ such balls. Hence $|C_{a_0}|\le C'\epsilon$
on this selection. For small $\epsilon$ this gives
\[
          |w-a_0|\le C a\epsilon,\qquad
          |U|\le C\sqrt a\,\epsilon .
\]
The tangential derivative of $d'$ vanishes at the foot and
is $O(|w|+|U|)$ nearby, so the change in $d'$ is $O(a\epsilon)$.
The smooth quotient gives the same relative bound for the
ambient depth. Apply this argument to each entry of a
continuous labelling along the segment. Such a labelling exists
by continuation of the distinct entries along the line, matching
equal limiting values at the isolated collisions. Ordering preserves the
bound, since it preserves both componentwise inequalities.
\end{proof}

We will also use the scaling of \eqref{slicedistance}. As
$a_0\to0$, after taking a subsequence of the centres and
of the coordinate frames, the scaled variables
$(A,V)=(w/a_0,U/\sqrt{a_0})$ satisfy
\begin{equation}\label{slicelimit}
 \frac{\delta_D(\xi_*,u)}{a_0}
       \longrightarrow c_*\big(\re A-L_*(V,V)\big)
             \quad\text{in }C^1\text{ on compact sets},
\end{equation}
where $c_*>0$ and $L_*$ is positive definite. This follows
by Taylor expansion with uniformly bounded third derivatives
and the smooth quotient of the two defining functions.

\subsection{The Schwarz estimate}\label{sliceschwarz}
In the projected tuple over $r_0\D$ allow $\xi_*$ to
vary with $j$. Centre the coordinates of \eqref{slicelimit}
at the foot of any entry tending to the boundary in this slice.
We claim it is impossible that for each $|\mu|\le\rho$ there
is a projected entry with $(A,V)=(1,0)+o(1)$ uniformly in $\mu$.

Indeed, choose such an entry at zero, lying over
$(s_j\lambda_j,0)$ with $\lambda_j\in B_0$. By \eqref{slicelimit}
a ball of fixed radius about this entry in the scaled variables
lies in the slice of $D$. Compose its parametrization with $F$.
The resulting maps converge locally uniformly to $q$. Their
central values tend to $q$ and by properness each limiting map
takes values in $\partial G$, so the assertion follows by
restriction to lines and the assumption on $q$.
On a ball of half the radius the images therefore lie in
$G_*$ for large $j$. Translate them by $s_j(C-\lambda_j)e_z$
with $C$ as chosen above. On every complex line through the
centre, parametrized by $\D$ in this smaller ball, the
tangential component vanishes at the centre and has modulus
at most $\Theta_\rho(Cs_j)$ on $\rho\cl{\D}$ by definition.
Schwarz's lemma bounds its modulus at the chosen entries by
$o(\Theta_\rho(Cs_j))$ uniformly. Translation preserves $T$
and these tangential values equal $T(g_j(\mu))$. Hence
\[
   \max_{|\mu|\le\rho}|T(g_j(\mu))|=o(\Theta_\rho(Cs_j)),
\]
contrary to the choice of $g_j$.

\subsection{Boundary distances under projection}
Let $[x_{j,i}]_{i=1}^l$ be holomorphic tuples in $D$ on a bidisc
in $(\lambda,t)$, tending locally uniformly to $l$ copies of
$h(\lambda,t)\in\partial D$. Suppose $(\xi h)_\lambda\ne0$
at the centre, for a linear form $\xi$. Write $\lambda=\Lambda(\eta,t)$
for the local inverse of $\eta=\xi h(\lambda,t)$ at fixed $t$.
On a small bidisc in $(\eta,t)$ solve
\begin{equation}\label{pr}
             \xi x_{j,i}(\lambda,t)=\eta
\end{equation}
in a fixed small disc $B_\lambda$ about the original centre.
By Rouch\'e's theorem the product of the $l$ differences has
$l$ zeros in $B_\lambda$ and none near its circle for large $j$.
Retain the pairs $(\lambda,y)$ with $y=x_{j,i}(\lambda,t)$
satisfying \eqref{pr}. Their $\lambda$ coordinates tend locally
uniformly to $\Lambda$.

We show that the pairs form a holomorphic tuple of degree $l$.
For this assertion $t$ may range over any polydisc and we need
only the root count and the absence of zeros near the circle.
Fix $j$. At a root $\lambda_0$ separate the entries according
to their distinct values at $\lambda_0$. For a value $y_0$
with $\xi y_0=\eta$, let $I$ be the group taking this value.
The multiplicity of $(\lambda_0,y_0)$ is the order at $\lambda_0$
of the holomorphic function
\[
               \prod_{i\in I}(\xi x_{j,i}(\lambda,t)-\eta).
\]
Enclose the distinct roots in disjoint small circles on which
the corresponding products do not vanish. Their root counts
persist under small changes of $(\eta,t)$ by Rouch\'e's theorem.
Since the circles and the neighbourhoods of the distinct values
can be taken arbitrarily small, this proves continuity of the
tuple of pairs, including multiplicities.

Choose $\lambda_*$ and $\ell$ so that the determinant
$D_\ell(\lambda_*,t)$ of Subsection~\ref{fibres}, formed with
the maximal number of distinct entries on the product, is not
identically zero in $t$. Outside its zero set the exceptional
parameters on the $\lambda$-disc are isolated. Move the contour
slightly within the annulus free of roots to avoid them. The sum
of a monomial $a(\lambda,y)$ over the pairs is then
\[
 \frac1{2\pi i}\int_{\partial B_\lambda}
 \sum_i a(\lambda,x_{j,i})
       \frac{\partial_\lambda(\xi x_{j,i})}{\xi x_{j,i}-\eta}\,d\lambda.
\]
Indeed, in a power coordinate $\lambda-\lambda_0=\zeta^h$ the
residue counts the order in $\zeta$ of the lifted factor. This
equals the order in $\lambda$ of the product over its $h$
continuations. Each cycle is counted with its multiplicity.
The same contour works for nearby parameters, so the sums are
holomorphic off the indicated analytic set. By continuity they
agree everywhere with their removable extensions. This proves
the assertion. We return to a scalar parameter $t$.

\begin{lemma}\label{pr:transfer}
Let $b_j>0$. If one of the increasingly ordered lists of ambient
distances divided by $b_j$ for the original and the projected
tuples converges locally in measure, then so does the other,
and the limiting lists agree under $(\lambda,t)\mapsto(\xi h,t)$.
This assertion is local about the corresponding centres.
\end{lemma}
\begin{proof}
Both lists are relatively compact locally in measure with values
in $[0,\infty]$. Indeed, replacing $u=d/b_j$ by $u/(1+u)$, with
$d$ the distance of an entry, gives a bounded function with
gradient bounded by $|D\log d|$. Apply \eqref{leafenergy} on
each side, the Sobolev chain rule for ordering, and compactness
in local $L^2$. The change of variables on the original entries is
\[
     (\lambda,t)\longmapsto(\xi x_{j,i}(\lambda,t),t).
\]
Its real Jacobian on the ordinary part is
$|\partial_\lambda(\xi x_{j,i})|^2$. On smaller products,
\[
 \int\sum_i|\partial_\lambda(\xi x_{j,i}-\xi h)|^2\to0,
\]
by testing the Laplacian of the sum of squared differences.
In particular the Jacobians converge in summed $L^1$ to the
corresponding copies of $|\partial_\lambda(\xi h)|^2>0$.

Extract limits for both lists. For any continuous function $f$
on $[0,\infty]$ sum $f$ of the individual normalized distances
against a smooth compactly supported test function on the
projected product. The resulting integral
equals the integral on the original sheets with the test
composed with the projection and multiplied by its Jacobian.
This follows from the area formula off the analytic exceptional
sets, with the original multiplicities. One may use a fixed
smaller support so the preimages stay away from the boundary
of the original product. In passing to the limit the test and
Jacobian can be replaced by those of $(\xi h,t)$, by the
uniform and summed $L^1$ convergences just proved. Ordering
does not change the remaining sum of the $f$-values.
Consequently the two limiting lists agree almost everywhere
after the limiting change of variables, by taking a countable
dense family of functions $f$. This identifies all subsequential
limits as claimed.
\end{proof}

\section{Dependence on the second parameter}\label{mixedgroups}

The normal limit already depends on $\lambda$. The issue here
is whether the same entry can be made to depend on the parameter
$t$ of the extremal disc. Different entries can have the same
limit on $t=0$, so it is important to keep their multiplicities.
We first describe the additional property of the scales that
we shall use. The scales will be chosen in Section~\ref{block}.

Call a holomorphic tuple $Y$ on $\HH\times U_0$ \emph{recurrent}
if there are sequences of positive integers $n_\nu^\pm\to\infty$ with
\[
  Y(e^{n_\nu^+}\lambda,t)\longrightarrow Y(\lambda,t),\qquad
  Y(e^{-n_\nu^-}\lambda,t)\longrightarrow Y(\lambda,t)
\]
locally uniformly in both variables. Here $U_0$ is a disc or the
right half-plane. We use the same definition on $\HH$ alone.
By a component we mean a connected component of the
covering by the distinct entries over the ordinary set. A component
with each of its entries counted once is itself a holomorphic
tuple, by removability of its bounded symmetric coefficients across
the exceptional analytic set.

\begin{lemma}\label{componentreturns}
For a bounded recurrent tuple the dilations in each direction
can be chosen so that all its components return simultaneously.
For $Y$ on $\HH\times U_0$ the same assertion holds for the
components of $Y(\cdot,t_0)$ at a prescribed $t_0\in U_0$,
while retaining the return of $Y$.
\end{lemma}

\begin{proof}
Along a sequence of returns take simultaneous limits of the
dilates of the component tuples $C_i$. Each limit is a union
of $C_k$ with integer multiplicities $m_{ik}$, by inclusion in
the limiting tuple and continuation over its ordinary set.
If $n_i$ denotes the original multiplicity of the entries of
$C_i$, then $\sum_i n_i m_{ik}=n_k$. Each row sum of $(m_{ik})$
is at least one, so summation in $k$ gives equality in every
row. No column is empty. The matrix is therefore a permutation.
Compose as many dilations as its order. For this diagonal choice
approximate the first return on a fixed compact set and the
next on its dilate, successively increasing the compact sets and
decreasing the errors. Applied to the central slice of a tuple,
the same choice preserves the full return by requiring convergence of the two-variable
tuples on the successive compact sets as well.
\end{proof}

Take the discs and the radius $\rho$ of
Subsection~\ref{extremalheight}, and write
\[
 W_j(\lambda,t)=g_j(t)+s_j(\lambda-c_j)e_z,\qquad
 X_j=X\circ W_j,\qquad Y=\lim_j X_j\quad\text{on }\HH\times\D
\]
after extraction. Assume that the two groups on $t=0$ satisfy
the phase and differential limits of Proposition~\ref{windinggroups}.
Call the group with limiting phase $e^{2i\theta}$ the plus group,
and that with limiting phase $1$ the minus group. Put
\[
        H_+(\lambda)=\re(1/\lambda),\qquad H_-(\lambda)=\re\lambda .
\]

\begin{proposition}\label{mixedmove}
Suppose $Y$ is recurrent and $h_0$ is the central entry used
in Subsection~\ref{extremalheight}, with $h_0'(\lambda_0)\ne0$
and $h_0(\lambda_0)\notin B$. For a choice of sequences realizing
the same $Y$, there is an ordinary germ $h$ of $Y$, with values
outside $B$, for which both $h_\lambda$ and $h_t$ are nonzero.
On a bidisc of this germ let $d\psi=h^*\alpha_D$. There exist
$b_j^*>0$ and a single $H\in\{H_+,H_-\}$ such that
\begin{equation}\label{motion:ordered}
 \left[\frac{e^{-\psi}\delta_D(x_{j,i})}{b_j^*}\right]_{\rm ord}
       \longrightarrow [c_i H(\lambda)]_{\rm ord}
                        \quad\text{locally in measure},
\end{equation}
where $c_i\ge0$, $\max_i c_i>0$. The left hand side lists
in increasing order all entries of $X_j$ tending to $h$, with
multiplicities. We may choose $s_j$ decreasing and write the
resulting maps as in \eqref{real} by replacing $g_j$ there
by $g_j-c_js_j e_z$.
\end{proposition}

We prove the proposition in several steps. A central entry may
occur in both groups. We first separate the two signs by a
dilation, and then follow only the entries with the largest
boundary distances. The primitive in the proposition exists by
\eqref{scalardalpha}, since $dh$ takes values in the Levi kernel.

\subsection{Separation by a return}
Let $h_0$ also denote the moving entry on its connected covering
component over the ordinary part of the central line. It has
multiplicity $l$. The number of copies of each sign is constant
on this component by continuation. For each sign separately,
order the logarithms of the boundary distances of the corresponding
entries $x_{j,i}$ over $t=0$. These real functions are defined
on compact subsets of the component for all sufficiently large $j$.
Their differentials converge in local $L^2$ to
\[
                  h_0^*\alpha_D+d\log H_\pm.
\]
Indeed the derivatives of the entries converge in summed local
$L^2$ to $dh_0$ by testing the Laplacian of $\sum_i|x_{j,i}-h_0|^2$.
Use Proposition~\ref{windinggroups} and the fact that ordering
selects one of the differentials almost everywhere. The
logarithmic cutoffs at collisions justify this in $W^{1,2}$.
Subtracting $\log H_\pm$ and a mean on one chart, we obtain
convergence in local $W^{1,2}$ by Poincar\'e's inequality along
finite chains of overlapping charts. This gives a global primitive
$\phi_0$ of $h_0^*\alpha_D$ on the component. With the same primitive
each ordered logarithm is of the form
\begin{equation}\label{mixedconstants}
        b_{j,a}+\phi_0+\log H_\pm+o(1)
                  \quad\text{in local }W^{1,2},
\end{equation}
where $a$ distinguishes both the sign and the rank.

After extraction suppose that all pairwise differences of the
constants have limits in the extended real line. Take returns
$R_\nu\to\infty$ of $Y$ under $\lambda\mapsto R_\nu\lambda$
with all central components returning to themselves, by
Lemma~\ref{componentreturns}. Near $\lambda_0$ the returning
distinct entries are uniquely identified for large $\nu$ by
separation and maximality of their number. The multiplicities
of the two signs are preserved by the return of the components.
For fixed $\nu$ the difference of a plus and a minus logarithm
pulled back by this dilation becomes
\[
 b_{j,a}-b_{j,b}-2\log R_\nu-2\log|\lambda|+o_j(1)
                      \quad\text{in local }W^{1,2}.
\]
The common primitive cancels. In the successive limits
$j\to\infty$, $\nu\to\infty$, the absolute value of the
constant term tends to infinity for every such pair.

Choose $j=j(\nu)$ diagonally, replacing $s_j$ by $R_\nu s_j$
and $c_j$ by $c_j/R_\nu$, keeping the same discs. Require
$R_\nu s_j\to0$ and the extremal ratio of
Subsection~\ref{extremalheight} for $1\le C\le\nu$ with error
at most $1/\nu$, possible since $R_\nu$ is fixed first.
Indeed the new map at $(\lambda,t)$ is precisely
$W_j(R_\nu\lambda,t)$, so the new tuples converge to the same
$Y$ by a diagonal choice and recurrence. On each
fixed compact exhaustion the central splitting, phase and
differential estimates persist. For fixed $\nu$ use the original
estimates on its dilated compact set and the invariance of the
model phases and $d\log H_\pm$ under positive dilations.
Extract the two central limits again. On the chart at $\lambda_0$
impose the displayed difference estimate to error
$1/\nu$ for the finitely many pairs, making the absolute
constant terms tend to infinity. Taking means on the base chart shows
that the new constants in \eqref{mixedconstants} have the
claimed separation. Relabel this realizing sequence by $j$.

\subsection{The largest logarithmic distances}
Pass to limits of differences of the new constants as before.
Let $b_j$ be the largest among them and let $N$ be the number
at bounded distance from $b_j$. These ranks have a single sign.
Put $\zeta=1/\lambda$ for the plus sign and $\zeta=\lambda$
for the minus sign, so $H(\lambda)=H_0(\zeta):=\re\zeta$ for
the chosen sign. Use $h_0$ also for the entry in this coordinate.
Choose a complex linear projection separating
the distinct entries of the slice at $\lambda_0$. If their
number is $k$, let $\mathcal D$ be a constant multiple of the
determinant of the matrix
$[\sum_i \ell(y_i)^{a+b}]_{0\le a,b<k}$, where $\ell$ is this
projection and $y_i$ runs over the central tuple with multiplicity. By
the Vandermonde formula it is bounded, holomorphic and not
identically zero. Normalize so that $|\mathcal D|\le1$. The distance between
different entries at an ordinary point is at least
$c|\mathcal D|^{1/2}$ by the same formula. Remove also the zeros
of $\mathcal D$ and write $S$ for the selected covering component after
this deletion. Removing a discrete subset leaves it connected.
Use the holomorphic graphs
\begin{equation}\label{recipgraphs}
        t=v\,b(\zeta),\qquad
        b(\zeta)=b_* \mathcal D(\zeta)^{2m}e^{-A\zeta},
                    \qquad |v|<1.
\end{equation}
Here $A>0$ is fixed and $b_*>0$ is sufficiently small.
The determinant factor keeps different central entries apart.
The exponential factor will allow comparison far out in the
right half-plane. The matching estimate applied in the $t$ variable shows
that the entries of $Y$ on each graph match those at $t=0$
within $C|t|^{1/m}$. Thus the group of $l$ entries is defined
on $S\times\D$. The corresponding actual groups are defined
on compact subsets for all large $j$. Neither the limiting nor
the actual groups are required to split into single-valued maps.

Denote these actual entries by $y_{j,i}$ and put
$a_{j,i}=\log\delta_D(y_{j,i})$.
Choose $M_j\to\infty$ so slowly that the constants omitted
from these $N$ ranks are below $b_j-10M_j$. Use a smooth nondecreasing function
$\chi_j$ with values in $[0,1]$, zero below $b_j-2M_j$, one
above $b_j-M_j$, and derivative bounded by $C/M_j$. Put
$\Psi_j'=\chi_j$, $\Psi_j(b_j)=0$ and
\[
 w_{j,i}=\chi_j(a_{j,i}),\qquad
 P_j=\frac1N\sum_{i=1}^l\Psi_j(a_{j,i}),\qquad
 B_j=\frac1N\sum_a\Psi_j(b_{j,a}).
\]
At $v=0$ both $\sum_i w_{j,i}$ and $\sum_i w_{j,i}^2$ tend to
$N$ in local $L^2$, and
\begin{equation}\label{mixedcentral}
             P_j(\cdot,0)-B_j\longrightarrow
                   \phi_0+\log H_0
                       \quad\text{in local }L^1.
\end{equation}
Indeed on each interval of fixed radius about a retained constant
$\Psi_j'$ is eventually one, and about an omitted constant it is
eventually zero. The Lipschitz bound and \eqref{mixedconstants}
give these assertions.

\subsection{Comparison of logarithmic means under projection}
By Lemma~\ref{new:discrete}, $h_0$ avoids $B$ except at a
discrete subset of $S$. Use the projection $\xi$ chosen at
$\lambda_0$. Outside a further discrete set $(\xi h_0)'\ne0$.
There take $\xi h_0$ as parameter. On a chart $z\in 2\D$ suppose
\[
  \xi h_0=\xi_0+R z,\qquad
  \max_i\left|\frac{\xi y_{j,i}(z,v)-\xi_0}{R}-z\right|
                                  \le\kappa<1/8
\]
there for $|v|<r\le1$. Require the points to be in a source
chart with the uniform slice estimates of
Lemma~\ref{slicecomparison}. This is possible by the choice
of $\xi$ and the argument in Subsection~\ref{strongslices}.
For fixed $|\xi_*-\xi_0|<R$ the
inverse image under the projection, in $|z|<3/2$, defines a
finite tuple of $u$-values over $|v|<r$, of degree $l$ with
multiplicities. This follows by the argument principle for
$\prod_i(\xi y_{j,i}-\xi_*)$, exactly as for
Subsection~\ref{extremalheight}. Here the number $l$ counts
the zeros with the original multiplicities. Equivalently one
pushes forward the analytic cycle of the actual finite tuple
by $(z,v,y)\mapsto(\xi y,v)$. The map is finite on the part
in question since no zero reaches the $z$-circle. For generic
parameters the multiplicities are the usual ones on the local
sheets. In fact for almost every fixed $v$ and generic $\xi_*$
these are $l$ ordinary simple solutions, counted with the
multiplicities of the actual sheets. No branch can have constant
projection on an open $z$-set since the product would then
vanish identically for that projection value, contrary to the
circle estimate.

By Lemma~\ref{slicecomparison}, the increasing rearrangements
of the log depths of this projected tuple at $v$ and at zero
differ by at most $C(|v|/r)^{1/l}$ for $|v|\le cr$.

Let $\omega$ be a nonnegative smooth area form of mass one
supported in $\D$. For any smooth real function $\Phi$ with
$|\Phi'|\le1$ put $M_{j,\Phi}=l^{-1}\sum_i\Phi(a_{j,i})$.
For $|v|\le cr$ we have, uniformly in $\Phi$,
\begin{equation}\label{logchange}
  \left|\int \big(M_{j,\Phi}(z,v)-M_{j,\Phi}(z,0)\big)\,\omega(z)\right|
                         \le C_\omega\big(\kappa+(|v|/r)^{1/l}\big).
\end{equation}
Indeed, for each fixed $v$ replace $\omega(z)$ in each
summand by its pullback by $p_i(z)=(\xi y_{j,i}-\xi_0)/R$.
The straight homotopy $p_{i,s}=z+s(p_i-z)$ gives
\[
 p_i^*\omega-\omega=dB_i,\qquad
 |B_i|\le C_\omega\kappa(1+|Dp_i|),
\]
where $B_i$ is the integral from $0$ to $1$ of the contraction
of the pulled back form on $(z,s)$ with $\partial_s$.
All the forms have support in $|z|<3/2$. Integrate by parts
on the sheets and sum. The cost is at most $C_\omega\kappa$
by Cauchy--Schwarz, since the summed integrals of
$|Dp_i|^2$ and $|d\log\delta_D(y_{j,i})|^2$ are uniformly
bounded on this smaller disc. The first bound follows from
boundedness of the tuple of $p_i$, the second by the argument
of \eqref{leafenergy} on this single parameter disc. The
constants are independent of $R$ and of the scale in $\zeta$.
Logarithmic cutoffs justify the integration by parts for
each fixed $j$. The change of variables to the projected
tuple and the preceding comparison on the slices now
give \eqref{logchange}, using $|\Phi'|\le1$ in both steps.
No bound on the differences of logarithms on different sheets
is needed.

Apply \eqref{logchange} to $\Psi_j$, $M_j\chi_j/C$ and
$M_j\chi_j^2/C$, with $C$ sufficiently large. On compact
subcharts matching gives $\kappa\le C r^{1/m}+o_j(1)$. For
$P_j$ the right side is multiplied by $l/N$, for the two sums
of weights by $Cl/M_j$. In particular the averages of $P_j$
tend to their central values as $v\to0$ after taking a limit
superior in $j$, by first fixing $r$ and then letting it tend
to zero. We get on $S\times\D$
\[
 P_j-B_j\ \text{bounded in local }W^{1,2},\qquad
 \sum_i w_{j,i},\ \sum_i w_{j,i}^2\longrightarrow N
                             \quad\text{in local }W^{1,2}.
\]
Indeed \eqref{leafenergy} bounds the gradients in local $L^2$
and gives convergence to zero for the gradients of both sums
of weights. The comparison on one chart, integrated against a
fixed smooth test in $v$, and \eqref{mixedcentral} suffice to
control a mean. Poincar\'e's inequality propagates the conclusions
along chains of charts, including the exceptional parameters.

\subsection{The limiting positive function}
Let $\mathcal A$ denote the local $L^2$ limit, after extraction, of
\[
              \mathcal A_j=\frac1N\sum_i
                             w_{j,i}\,y_{j,i}^*\alpha_D.
\]
To see this use a countable cover off the collisions of
distinct limiting values. On each chart and in each
separated group the sum of the weights converges to a
constant after extraction, by boundedness and vanishing
of its gradient. The limit is consequently a sum of the pullbacks
by the distinct limiting entries with nonnegative constant
coefficients of sum one. To justify strong convergence, proceed
as follows. Off collisions test the Laplacian of the sum
of squared differences from the common limiting entry.
Across collisions the measures $\Delta\sum_i|y_{j,i}|^2$
converge weakly on compact sets by uniform convergence of the
potentials. The limit has no mass on the collision locus by
the logarithmic cutoffs. Hence small neighbourhoods of that
locus can be discarded at arbitrarily small energy cost.
The limiting entries take their values in $\partial D$.
Differentiating a defining function on each entry shows that
its differential takes values in the Levi null space. Thus
\eqref{scalardalpha} gives closedness of the limiting form
off the collisions. Since the form is locally $L^2$, the same
logarithmic cutoffs give closedness on the product.

Local weak primitives have continuous representatives.
By \eqref{match} and the Laplacian test for $\sum_i|y_i|^2$,
the limiting entries satisfy
$\int_{B_r}\sum_i|Dy_i|^2\le C r^{1/m}$ on smaller coordinate
discs. Indeed one can subtract the central value of the sum
before testing against a cutoff on $B_{2r}$. Since the gradient
of a primitive is bounded by $C\sum_i|Dy_i|$, this gives uniform
H\"older
bounds on the slices by Poincar\'e's inequality on nested discs.
The slice estimates give joint continuity. Indeed, for almost
every pair of points one can change one coordinate at a time
and apply the two estimates, by Fubini. Taking Lebesgue points
gives the same bound on a dense set.
To identify
the restriction to zero, take generic $v\to0$. On a regular
$\zeta$-chart the limiting entries all tend to $h_0$, and the
summed squared norms of their derivative differences tend
to zero locally by the Laplacian test. Since the coefficients
sum to one, their weighted forms converge to $h_0^*\alpha_D$
on these slices. Passing to the limit in the distributional derivatives of the
continuous local primitives identifies their restrictions at
$v=0$ as local primitives of $h_0^*\alpha_D$. Since
$S\times\D$ retracts onto $S\times\{0\}$, all periods vanish
by the central primitive constructed above.
Choose a global primitive $\phi$ equal to $\phi_0$ there and
put $L_j=P_j-B_j-\phi$. Extract a limit $L$ in local $L^2$
and weakly in local $W^{1,2}$. In any fixed complex direction
write $\beta_{j,i}=da_{j,i}-y_{j,i}^*\alpha_D$ and
$E_j=\mathcal A_j-d\phi$. All actual depths tend uniformly
to zero on compact sets by properness. By \eqref{onebranch} and the local bounds \eqref{leafenergy},
\begin{equation}\label{reciplogineq}
    \Delta L_j\le-\frac1N\sum_i w_{j,i}|\beta_{j,i}|^2
                      +\operatorname{div} E_j+e_j,
     \qquad \|e_j\|_{L^1_{\rm loc}}\to0.
\end{equation}
Indeed the additional chain rule term is
$N^{-1}\sum_i\chi_j'(a_{j,i})\nabla a_{j,i}\cdot\beta_{j,i}$
and is negligible by the squared gradient bounds.
To pass to the limit use, for any smooth real form $V$,
\[
 \frac1N\sum_i w_{j,i}|\beta_{j,i}|^2
 \ \ge\ 2V\cdot(dL_j-E_j)-\frac1N\sum_i w_{j,i}|V|^2.
\]
Testing and then approximating $dL$ by smooth forms gives
$\Delta L\le-|\nabla L|^2$ in each complex direction. Convolve
this inequality
on smaller charts and use convexity of the square to obtain
the same inequality for the convolutions. Their exponentials
are plurisuperharmonic. With radial nonnegative mollifiers
of decreasing radius the convolutions of the superharmonic
function $L$ increase to its precise representative. The
exponentials increase to $\mathcal U=e^L$ and yield a positive
plurisuperharmonic representative, allowing infinite values,
by the supermean inequality since $L$ is finite almost everywhere.

Moreover
\begin{equation}\label{recipslice}
                       \mathcal U(\zeta,0)=H_0(\zeta).
\end{equation}
For a proof average $L$ against $\omega$ in the preceding
$z$-chart and over shrinking discs in $v$. By
\eqref{logchange} and convergence of $L_j(\cdot,0)$ these
means tend to the mean of $\log H_0$. On the other hand
the disc means increase to the slice of $L$ by
plurisuperharmonicity. The comparison charts cover the slice up
to a discrete set. Equality thus holds almost everywhere, and
then everywhere by uniqueness of the superharmonic representatives.

\subsection{Comparison at infinity}

We begin with a half-plane estimate. Its role is to turn
information along a sequence of returns into a lower bound
on the entire half-plane.

\begin{lemma}\label{striplimit}
Let $S\ge0$ be superharmonic on $\HH$, finite somewhere, and put
$c=\inf_{\zeta\in\HH} S(\zeta)/\re\zeta$. As $R\to\infty$,
\[
           S(RZ)/R\longrightarrow c\re Z\quad
                      \text{in }L^1_{\rm loc}(\HH).
\]
\end{lemma}
\begin{proof}
Put $U=S-c\re\zeta\ge0$. Fix $\zeta_0=x_0+iy_0$ where $S$ is
finite. In the strip $0<\re\zeta<t$, $t>x_0$, the Poisson kernel
at $\zeta_0$ on the right edge is
\[
 K_t(y)=\frac{\sin(\pi x_0/t)}
 {2t(\cosh(\pi(y-y_0)/t)+\cos(\pi x_0/t))}.
\]
Thus $U(\zeta_0)\ge\int K_t(y)U(t+iy)\,dy$ by comparison
with continuous compactly supported minorants of the right
boundary data and zero left data, using the exponential map
to a half-plane. For $aR\le t\le bR$, $|y|\le bR$, $0<a<b$,
we have $K_t(y)\ge c_{a,b}x_0/R^2$ once $R$ is large enough
depending on $\zeta_0$. Average in $t$ and change variables to get
\[
 \int_{\{a\le\re Z\le b,\ |\im Z|\le b\}} U(RZ)/R\,dA(Z)
                  \le C_{a,b}U(\zeta_0)/x_0 .
\]
Take the upper limit in $R$ and then the infimum in $\zeta_0$.
This also gives the same bound for $S$ with $S(\zeta_0)$
on the right, by using $S$ in place of $U$ throughout.
\end{proof}

Write $\widehat{\mathcal U}$ for the mean of $\mathcal U$ over the sheets of $S$. At fixed $v$
this is positive superharmonic in $\zeta$, with infinite values
allowed. It extends over the deleted discrete set by removability.
We claim that $\widehat{\mathcal U}(\zeta,v)\ge H_0(\zeta)$ for $|v|<1/2$.

By Lemma~\ref{componentreturns} take simultaneous returns of
all central components. There are $R_\nu\to\infty$ such that
in the coordinates $\zeta=R_\nu Z$ the central components
converge locally uniformly to themselves. For the reciprocal
parameter we use returns towards $\lambda=0$.

Fix a small closed $Z$-disc on which the central entries are
separated, the determinant $\mathcal D$ does not vanish, and
all sheets of the chosen component avoid $B$ and have nonzero
projected derivative. Such discs cover almost every $Z\in\HH$
by Lemma~\ref{new:discrete} and local finiteness of the ordinary
covering. The returning entries and all their derivatives
converge on smaller discs. In particular $\mathcal D(R_\nu Z)$
stays away from zero there for large $\nu$. Thus the projected coordinates give charts of uniform size and
uniform estimates. The slice
hypotheses of Lemma~\ref{slicecomparison} hold uniformly
by transversality and strict positivity on the limiting
charts. Write $\re Z>c>0$ on this
disc. We claim, for every smooth area test $\omega$ supported
in a smaller chart and every smooth test in $|v|<2/3$, that
\[
  L(R_\nu Z,v)-\log R_\nu\longrightarrow\log\re Z
                       \quad\text{in distributions there}.
\]
Indeed, for each fixed $\nu$ first use the actual entries and
let their index tend to infinity. For \eqref{logchange} enlarge the range of $v$ by writing
$v'=\exp(-AcR_\nu/2)v$ and allowing $|v'|<1$. On the
returning chart this enlarged graph still satisfies
$|t|\le b_*\exp(-AcR_\nu/2)$, by \eqref{recipgraphs}. The group is separated there,
and the normalized projection differs from its central value
by $O(\exp(-AcR_\nu/(2m)))+o_j(1)$ by matching.
Consequently the right side of the comparison tends to zero
for the original $|v|\le 2/3$. The tests in the projected
coordinate have uniformly bounded smooth norms by convergence
of the charts. Apply \eqref{logchange} to $P_j$ with the
factor $l/N$. On $v=0$ we have \eqref{mixedcentral}, with
$\log H_0(R_\nu Z)=\log R_\nu+\log\re Z$. The
variation of the limiting primitive in $v$ tends to zero on
the original graph by the following estimate. At fixed $\zeta$ the limiting entries
on $|v|<7/8$ differ from the central value by $O(e^{-A\re\zeta/m})$.
After rescaling this displacement to unit size the squared gradients
have mass $O(r^\eta)$ on subdiscs of radius $r$ by the matching
and Laplacian argument used above for the continuity of $\phi$. The squared
gradient of the primitive is bounded by a constant times the sum
of the squared speeds. Poincar\'e's inequality on nested vertical discs and continuity therefore give oscillation $O(e^{-A\re\zeta/m})$ on
$|v|\le 2/3$. Passing first in $j$, then in $\nu$, proves the claim.
The order of these limits requires no uniform rate in the
original sequence.

Use the supermean inequality with smooth nonnegative radial
averages first in $Z$ and then in $v$. The distributional
convergence for $L(R_\nu Z,v)-\log R_\nu$ gives a lower
bound for its lower limit by the corresponding averages of
$\log\re Z$. Shrinking the radii and exponentiating gives,
for every such $Z$
and $|v|<1/2$,
\[
       \liminf_\nu \frac{\mathcal U(R_\nu Z,v)}{R_\nu}\ge\re Z .
\]
This holds on all sheets of the chosen component. For fixed
$|v|<1/2$ apply Lemma~\ref{striplimit} to $\widehat{\mathcal U}(\cdot,v)$
unless it is identically infinite, in which case the lower
bound is immediate. The preceding lower limit and local
$L^1$ convergence give $\inf_{\zeta\in\HH}\widehat{\mathcal U}(\zeta,v)/\re\zeta\ge1$.
Thus $\widehat{\mathcal U}\ge H_0$.
On each ordinary chart $\widehat{\mathcal U}-H_0$ is now nonnegative
plurisuperharmonic, zero on $v=0$ by \eqref{recipslice}.
The minimum principle shows that it is zero everywhere.
Every summand is therefore pluriharmonic. In fact
\begin{equation}\label{recipidentity}
                    \mathcal U(\zeta,v)=H_0(\zeta)
                       \qquad(|v|<1/2)
\end{equation}
on each sheet. To see this, $\partial_v \mathcal U$ is holomorphic
and bounded by $C_v H_0$ at fixed $v$ by the interior
derivative estimate for positive harmonic functions,
since each $\mathcal U$ is bounded by the degree of the covering
times $H_0$. The sum of $|\partial_v \mathcal U|^2$ over the sheets
is subharmonic on $\HH$, by bounded removability, and bounded
by $C_v(\re\zeta)^2$. Divide by $|1+\zeta|^4$, retaining
subharmonicity by the holomorphic factor on the sheets.
The resulting function tends to zero at infinity and at
the finite edge, hence is zero. This proves \eqref{recipidentity}.

Test \eqref{reciplogineq} with nonnegative cutoffs in the
coordinate directions. Since $L=\log H_0$ and
$\Delta L=-|\nabla L|^2$, the upper bound for the weighted
square norms is attained by the weak limit of
$N^{-1}\sum_i w_{j,i}\beta_{j,i}=dL_j-E_j$. Using also
$\sum_i w_{j,i}\to N$ and expanding the square gives
\begin{equation}\label{mixedenergy}
   \sum_i w_{j,i}|\beta_{j,i}-d\log H_0|^2\to0
                       \quad\text{in local }L^1.
\end{equation}

\subsection{Choice of an ordinary germ}
\begin{proof}[Conclusion of the proof of Proposition~\ref{mixedmove}]
Since $b(\zeta)\ne0$ near the point corresponding to
$\lambda_0$, \eqref{mixedenergy} holds on a small product about
$(\lambda_0,0)$ in the original coordinates, with $H$ in place
of $H_0$. Take the product small enough for the values of the
group to stay in the source chart of
Subsection~\ref{extremalheight}, with projections in $I$.

Choose a smaller ordinary chart for the two-variable tuple.
Within each separated germ sort the logarithms increasingly.
The weights sorted in the same order have gradients tending
to zero in local $L^2$ by \eqref{leafenergy}. On a fixed smaller
connected chart they converge, after extraction, to constants.
Since the constants belong to $[0,1]$ and both their sum and
the sum of their squares equal $N$, exactly $N$ constants are
one, the others zero. Call the former ranks retained. Choose a germ $h$
with a retained rank. Its top rank is retained by monotonicity.
Every rank at bounded mean logarithmic distance from the top
is retained, by the Lipschitz bound on $\chi_j$ and the
$L^2$ oscillation bounds.

Write $\psi$ for a real primitive of $h^*\alpha_D$ here.
On the retained ranks \eqref{mixedenergy} gives convergence in measure
of $\beta_{j,i}$ to $d\log H$ for the single chosen sign.
The $L^2$ bounds give weak convergence. The entry derivatives
converge in summed local $L^2$ to $dh$ by the Laplacian test.
Consequently the ordered logarithms minus their means approach
$\psi+\log H$ minus its mean in local $L^2$, by compactness
and the weak gradient identity. Let $b_j^*$ be the exponential of
the mean of the top logarithm on a fixed smaller product.
After extraction the remaining mean differences either converge
to finite constants or tend to $-\infty$. The latter ranks
contribute zero in measure. This proves \eqref{motion:ordered} for $h$.

If $h$ were independent of $\lambda$, it would be a common
entry of the limiting group for all $\lambda$ in the small
product and $t$ in an open disc, by the identity theorem.
Choose two central parameters at which $h_0$ has different
values. Project by a linear form separating these values.
The resultant of the two monic polynomials of projected
values is holomorphic in $t$, zero on this open disc and
nonzero at $t=0$, a contradiction.

Suppose $h$ is independent of $t$. Continuing the incidence
in $t$ to zero gives $h(\lambda,t)=h_0(\lambda)$ on our
chart. Project the separated group tending to $h$ by solving
$\xi x_{j,i}(\lambda,t)=\eta$ on a small $\lambda$-disc as in
Subsection~\ref{extremalheight}. Over a smaller product of
$(\eta,t)$ the resulting pairs $(\lambda,y)$ form a finite
tuple, with $\lambda$ tending uniformly to the inverse
$\Lambda(\eta)$ of $\xi h_0$. The primitive $\psi$ is independent
of $t$.

Lemma~\ref{pr:transfer} now gives, on this projected group,
\[
 \left[\frac{\delta_D(y)}{b_j^*}\right]_{\rm ord}
       \longrightarrow
        [e^{\psi(\Lambda(\eta))}c_i H(\Lambda(\eta))]_{\rm ord}
                           \quad\text{locally in measure}.
\]
After extraction, convergence holds almost everywhere. By Fubini
we may fix $\eta\in I$ for which the limiting list, constant in
$t$, is attained in the limit at almost every $t$. Fix such an
interior parameter $t_*$. Choose an entry there whose distance
divided by $b_j^*$ tends to a positive constant.
Centre \eqref{cayley} at this entry in the slice $\xi x=\eta$ and
pass to a limit of the transformed tuples. On the nonempty
group tending to zero at $t_*$ the scaled coordinates $(A,V)$
of \eqref{slicelimit} are bounded on a smaller disc, since the
first transformed coordinate stays away from one. Their limiting
tuple equals $(1,0)$ with repetition at $t_*$. The expression
$\re A-L_*(V,V)$ on each limit entry is the limiting ratio to
the distance of the centre. It takes values in a fixed finite
set almost everywhere, hence everywhere by continuity. Thus
it is identically one along each continuation from $t_*$.
Taking the Laplacian gives $V'=0$, then $A'=0$. The transformed
limit therefore contains zero throughout an open disc.

These entries form part of the full projected tuple in
Subsection~\ref{extremalheight} over $r_0\D$ at this same $\eta$.
The transformation is uniformly bounded there. Take a further
limit of the full transformed tuples. For every linear form the
product of its values on the limiting tuple vanishes on an open
disc, hence everywhere. The tuple must contain zero at every
parameter, since a finite set missing zero admits a linear form
nonzero on each of its points. By compact convergence this gives
an entry with $(A,V)=(1,0)+o(1)$ uniformly on $|t|\le\rho$,
contradicting Subsection~\ref{sliceschwarz}. Restriction to a
smaller ordinary bidisc now gives both nonzero derivatives.
\end{proof}

\section{Recurrence and the change of centre}\label{recurrence}

Keep the same $q$, $B=K_q\cap B_D$ and inward normal $e$. In
particular, $B$ contains no nonconstant analytic disc. For $U_0$
a disc or the right half-plane, consider limits of the form
\begin{equation}\label{real}
 W_j(\lambda,t)=g_j(t)+s_j\lambda e,\qquad s_j\downarrow0,
 \qquad g_j\longrightarrow q,\qquad X\circ W_j\longrightarrow Y
 \quad\text{on }\HH\times U_0.
\end{equation}
All convergences of holomorphic maps and tuples are locally uniform.
The maps $g_j$ are holomorphic, eventually defined on each compact
subset of $U_0$, and $W_j$ maps each compact subset of $\HH\times U_0$
into $G$ for large $j$. The entries of $Y$ belong to $K_q$.

We fix $P(\lambda)=\lambda$ or $P(\lambda)=1/\lambda$
and put $H=\re P$.

Let $h$ be a holomorphic entry on an ordinary chart. Since
$\rho\circ h=0$ for $\rho=-\delta_D$, differentiation gives
$\partial\rho\,\dd h=0$ and $\cL_\rho(\dd h,\dd h)=0$ on
every parameter line. By pseudoconvexity $\dd h$ takes values
in the Levi kernel. Hence $\dd(h^*\alpha_D)=0$ by
\eqref{scalardalpha}. Choose a real primitive $\psi$ on a
parameter bidisc. For the actual entries $x_{j,i}$ tending
to $h$ on this chart put
\begin{equation}\label{chart}
       \dd\psi=h^*\alpha_D,\qquad
       r_{j,i}=e^{-\psi}\delta_D(x_{j,i}).
\end{equation}
On a connected overlap of two charts of the same sheet the
primitives differ by a constant. Thus the lists of $r_{j,i}$
change by a common positive constant.

\begin{proposition}\label{main}
There is no recurrent tuple $Y$ as in \eqref{real} with an
ordinary germ $h$ for which neither $h_\lambda$ nor $h_t$
vanishes identically and for which on a bidisc, for some $b_j>0$,
\begin{equation}\label{start}
 \left[\frac{r_{j,i}}{b_j}\right]_{\rm ord}
       \longrightarrow [c_i H(\lambda)]_{\rm ord}
                         \quad\text{locally in measure},
\end{equation}
where the $c_i$ are nonnegative constants, $\max_i c_i>0$.
The list is ordered increasingly and includes all entries
tending to $h$, with multiplicities.
\end{proposition}

Suppose there is such a tuple. Mark a nonempty collection of
components satisfying both hypotheses on the germ. Use a single realization \eqref{real} and the same $P$,
allowing different initial charts and sequences $b_j$. Denote the tuple of
marked distinct entries by $Z$. We will use two returns at widely
separated scales to place a chosen value of $Z$ in every fibre over
the diagonal of a new family. A maximum principle will prevent this.

\subsection{The ordinary charts used in the proof}
On each ordinary chart of a marked component, the points with
$h\notin B$ are dense. Otherwise a nonconstant restriction to
a complex line would give a disc in $B$. At these points the
image of $\dd h$ lies in the Levi kernel, which has dimension
at most one. By continuity $\dd h$ has rank at most one everywhere
on the chart.

On the ordinary base omit first the zero sets of either derivative
of any marked sheet. Locally these are finite unions of proper
analytic sets. For a linear form $\xi$ with $(\xi h)_\lambda\ne0$,
use $(\eta,t)=(\xi h,t)$ as local coordinates. Rank one gives
$h=\gamma(\eta)$ and $\psi=\psi_0(\eta)$. By
Lemma~\ref{new:discrete} the parameters where $h\in B$ form
locally a discrete set in $\eta$ times a disc in $t$. Omit these
sets for the finitely many marked sheets as well. At each step
the preimages of the omitted sets on a marked covering are
proper analytic subsets, so their removal leaves it connected.
Denote by $\mathcal O_*$ the remaining open dense subset of the base.

Over $\mathcal O_*$, the tangent to the curve $\gamma$ spans
the Levi kernel. As $\xi\gamma'=1$, the slices $\xi x=\eta$
are transverse to $\partial D$ and strongly pseudoconvex there,
uniformly on smaller charts. We can shrink the initial bidiscs
of \eqref{start} to lie in $\mathcal O_*$.

\subsection{Propagation of harmonicity}
The sum of the limiting normalized distances will be harmonic in
$t$ at fixed $\eta$. To propagate this property we first estimate
the variation of the projected entries, then separate those whose
mutual distances are large compared with $\sqrt{b_j}$.

\begin{lemma}\label{recpropagation}
On a bidisc $P$ with coordinates $(\eta,t)$ let $[y_{j,i}]_{i=1}^l$
be holomorphic tuples in $D$ converging locally uniformly to $l$
copies of $h(\eta)\in\partial D$. Assume that
$\xi y_{j,i}=\eta$ for a fixed nonzero complex linear form $\xi$
and that the boundary Levi kernel at $h(\eta)$ has dimension one.
Write $d_i=\delta_D(y_{j,i})$ and let $b_j>0$ tend to zero. Suppose
\[
   \sum_i d_i/b_j\to R\ \text{in }L^2_{\rm loc}(P),\qquad
   \int_Q\sum_i |D\log d_i|^2\le C_Q\quad(Q\Subset P).
\]
Here $D$ in the integral is the real gradient on the bidisc.
If $\Delta_t R=0$ on a nonempty open subset, then
$\Delta_t R=0$ throughout $P$.
\end{lemma}
\begin{proof}
Write $\rho=-\delta_D$ and $d=\delta_D$.
We work on smaller bidiscs. At the nearest boundary point to $y$
choose the eigenline of the smallest tangential Levi eigenvalue.
All other tangential eigenvalues, if present, are bounded below
by a positive constant locally,
since $h'$ spans the kernel and $\xi h'=1$. The simple eigenline varies
smoothly. Normalize its vector $V_0(y)$ by
$\xi V_0(y)=1$. All estimates below are local on compact sets.
For $Y=\partial_\eta y_{j,i}$ or $\partial_t y_{j,i}$ put
$a=\xi Y$ (respectively $1$ or $0$), $E=Y-aV_0(y)$,
$N=\partial\rho(y)$ and $r=\rho+K\rho^2$. For large fixed $K$
and $y$ sufficiently near the limiting curve,
\begin{equation}\label{reclevi}
 \cL_r(Y,Y)\ \ge\ c|E|^2-C|a|^2 d(y)-C|a|\,|NY|.
\end{equation}
Indeed decompose $Y$ at the foot into its components on the
chosen line, on its orthogonal complement in the complex tangent
space, and on the complex normal. Call the second component the
strong component. Since $\xi E=0$, $|E|$ is bounded by a
constant times the sum of the lengths of the strong and normal
components. The normal length equals $2|NY|$.
The tangential Levi form dominates a positive constant times
the squared norm of the strong component, up to $O(d|Y|^2)$
at $y$. The remaining terms are bounded in modulus by
$C|NY|(|E|+|a|)$. Use $|Y|\le |E|+C|a|$ and absorb the term
$C|NY||E|$ by the strong component and the term $2K|NY|^2$ in
$\cL_r=(1+2K\rho)\cL_\rho+2K|N|^2$.

Test \eqref{reclevi} with compactly supported nonnegative cutoffs, summing over
the entries and integrating the left side by parts. The $L^1$
norm of $\sum_i r(y_{j,i})$ is locally $O(b_j)$ and
\[
   \int_Q\sum_i |NY|
   \le C\bigg(\int_Q\sum_i d_i^2\bigg)^{1/2}
          \bigg(\int_Q\sum_i |D\log d_i|^2\bigg)^{1/2}=O(b_j).
\]
All trace identities here hold across ramification. On almost
every coordinate line one may first use a power parameter at
the isolated branch points. The resulting bounded holomorphic
entries have finite local Dirichlet integral in the original
parameter by change of variables. Logarithmic cutoffs remove the
points. Integration on parallel lines is justified by testing
the nonnegative Laplacian of the sum of squared norms first.
Thus
\begin{equation}\label{recenerg}
 \int_Q\sum_i\big(|\partial_\eta y_{j,i}-V_0(y_{j,i})|^2+
                        |\partial_t y_{j,i}|^2\big)=O(b_j).
\end{equation}
Since $\sum_i r(y_{j,i})/b_j\to-R$ locally in $L^1$, \eqref{reclevi} for
$a=0$ implies that on every relatively compact subset $Q$ of the
initial open set,
\begin{equation}\label{recvanish}
                  \int_Q\sum_i|\partial_t y_{j,i}|^2=o(b_j).
\end{equation}
Conversely, \eqref{recvanish} on all such subsets implies
harmonicity there by the bounded Hessian of $r$.

We prove that \eqref{recvanish} propagates. Fix an interior
bidisc containing both a smaller open part of the initial set
and a prescribed test point. Allow finitely many successive
shrinkings preserving both. Start with any subsequence and the
whole tuple. For a separated group of $k$ entries write $m_j$
for its holomorphic mean, $v_{j,i}=y_{j,i}-m_j$, and put
\[
        S_j^2=\int_Q\sum_{i=1}^k|v_{j,i}|^2
\]
on the current bidisc $Q$ with closure in the region of separation.
Pass to a further subsequence.

If $S_j/\sqrt{b_j}\to\infty$, the tuple $[v_{j,i}/S_j]$ is
locally bounded by the submean inequality for the sum of squared
norms. Take a locally uniform tuple limit $[v_i]$ using the
symmetric coefficients. We have $\int_Q\sum_i|v_i|^2=1$.
Indeed centering decreases the sum of the squares, and
\[
  \int_Q\sum_{i=1}^k|D v_{j,i}|^2
  \le C b_j+C\int_Q\sum_{i=1}^k |V_0(y_{j,i})-V_0(m_j)|^2
  \le C(b_j+S_j^2)
\]
by \eqref{recenerg}, holomorphicity and the local Lipschitz
bound for $V_0$. Thus the normalized entries have bounded
total Dirichlet integral on $Q$.
The same is true of their joint Euclidean norm by the chain rule
and removability across the exceptional set.
Compactness in $L^2(Q)$ now gives the assertion.

On the ordinary set each limiting entry satisfies
\[
          \partial_t v_i=0,\qquad
          \partial_\eta v_i=D_{\R}V_0(h)[v_i].
\]
To see this, subtract the group mean from
$\partial_\eta y_{j,i}-V_0(y_{j,i})$ and divide by $S_j$,
and do the same for $\partial_t y_{j,i}$. Use \eqref{recenerg}.
The $L^2$ errors tend to zero. Linearizing $V_0$ at $m_j$ leaves
an error bounded by $o(1)|v_{j,i}|/S_j$ before subtracting the
mean. Take means on each separated limiting group to pass to the
limit, even for repeated entries. The coefficients of the limit
tuple are independent of $t$ by the identity theorem. Its distinct
entries cannot collide. Indeed away from the discrete exceptional
set in the $\eta$-disc, the derivative of any difference has
modulus at most $C$ times its modulus on compact sets. Along a
segment approaching a proposed collision with no other exceptional
point, Gronwall's inequality bounds the separation below. Since the
mean is zero and the norm is nonzero, there are at least two groups.
They split globally on a smaller bidisc by simple connectivity
and uniform convergence. Repeat for these strictly smaller groups.

In the other case $S_j=O(\sqrt{b_j})$. The tuple
$[v_{j,i}/\sqrt{b_j}]$ and the holomorphic functions
$\partial_t m_j/\sqrt{b_j}$ are normal on smaller bidiscs by
the submean inequality and \eqref{recenerg}. In a limit the latter function
vanishes on the initial open part and hence everywhere.
For the tuple use the identity
\[
       \Delta_t\sum_i|v_{j,i}/\sqrt{b_j}|^2
                    =4\sum_i|\partial_t v_{j,i}|^2/b_j .
\]
The right side tends to zero locally on the initial open part
since centering decreases the energy. Thus each ordinary limiting
entry is independent of $t$ there. The identity theorem for the
coefficients extends this independence to the entire bidisc.
Local uniform convergence on the left before differentiation now
gives vanishing of the normalized energies on every smaller bidisc.
Adding back the mean proves the desired estimate for the group.

There are at most $l-1$ splittings. Since every subsequence admits
such a further subsequence the estimate holds for the original
sequence near the test point. Here the successive smaller bidiscs
may be fixed in advance, with a final bidisc still containing the
test point and part of the initial open set.
\end{proof}

\subsection{The ordered distances}
Fix a marked component over $\mathcal O_*$ and let $l$ be the
multiplicity of its entries in $Y$.

\begin{lemma}\label{heights}
After extraction, the ordered lists \eqref{start} converge in
$L^p_{\rm loc}$ for every finite $p\ge1$ on its charts.
In each chart write $R_k$ for the sum of the $k$ smallest
limits, $1\le k\le l$, and $R=R_l$. The functions $R_k$ are
nonnegative plurisuperharmonic. On overlaps they transform by the
positive constant in \eqref{chart}. In the coordinates $(\xi h,t)$ on the
parameter space, $R$ is harmonic in $t$ at fixed $\xi h$ in the
distributional sense.
\end{lemma}

\begin{proof}
\emph{Compactness of the ordered lists.}
On each complex coordinate disc in a smaller product,
\eqref{leafenergy} bounds the sum of the Dirichlet integrals
of $\log\delta_D(x_{j,i})$ and of the entries themselves.
The bound is uniform on parallel discs with fixed room in the
larger product. The smooth correction in \eqref{chart} preserves
this bound for $\log r_{j,i}$.
Sorting preserves the sum of squared gradients almost everywhere,
by the chain rule for minima and maxima.

These bounds give uniform exponential moments of every fixed order
for each ordered logarithm minus its mean on a smaller product.
In one disc the estimate
\[
 \|f-\av f\|_{L^p}\le C\sqrt p\,\|\nabla f\|_{L^2},\qquad p\ge2,
\]
with normalized area on a fixed disc follows by averaging the
integral of the derivative along segments from a given point,
then applying Young's inequality to the kernel $C/|z|$ truncated
at the diameter, with exponent $2p/(p+2)$. Expanding the exponential
gives the assertion on discs. Subtract first the mean in one
variable and then the full mean. The gradient of the partial mean
in the other variable has bounded $L^2$ norm by Jensen's inequality.
Fubini gives the assertion on the product.

Consequently, after taking subsequences, the mean of an ordered
$\log(r_{j,i}/b_j)$ on a chart either stays bounded or tends to minus
infinity, initially by \eqref{start} and the hypothesis there.
These alternatives persist along chains of overlapping charts.
Indeed the means of a given rank on two successive charts differ
by a bounded amount. Compare both of them with the mean on a fixed
smaller open subset of their intersection, using the $L^2$
oscillation bounds and the constant change of normalization. Thus compactness in $L^2$ of the logarithms with bounded
means, followed by uniform exponential integrability, proves the
first assertion. Ranks with means tending to minus infinity tend to
zero in every finite $L^p$. Use a countable exhaustion. The top
rank has bounded logarithmic means on each fixed chart.

\smallskip
\noindent\emph{The sign of the complex Hessian.}
In a fixed complex direction of the parameter space let
$\dd$, $\nabla$, $\dv$ and $\Delta$ act on the corresponding
complex lines. Write
\[
  u_i=\log(r_{j,i}/b_j),\qquad E_i=x_{j,i}^*\alpha_D-\dd\psi,
  \qquad \beta_i=\dd\log\delta_D(x_{j,i})-x_{j,i}^*\alpha_D .
\]
Then $\dd u_i=\beta_i+E_i$. The sum of the local squared $L^2$
norms of $E_i$ tends to zero. Indeed $x_{j,i}\to h$ uniformly
on compact sets, and testing $\Delta\sum_i|x_{j,i}-h|^2$ gives
convergence of the derivatives in summed local $L^2$. By
\eqref{onebranch},
\begin{equation}\label{levier}
 \Delta u_i+|\nabla u_i|^2\le\dv E_i+e_i,\qquad
             \sum_i\|e_i\|_{L^1_{\rm loc}}\to0 .
\end{equation}
The error is bounded by the right side of \eqref{onebranch}
and $2|\beta_i||E_i|+|E_i|^2$. Use \eqref{leafenergy} and
uniform convergence of all the distances to zero on compact
sets. These bounds hold also after integration over parallel
lines.

For fixed $M>0$ put $f(u)=M e^u/(M+e^u)$. The first two
derivatives are bounded, $f'\ge0$ and $f''\le f'$. Approximate
the minimum of sums of $k$ of the truncated values $f(u_i)$ by
\[
   -\epsilon\log\sum_{|I|=k}
           \exp\left(-\epsilon^{-1}\sum_{i\in I}f(u_i)\right).
\]
As a function of the truncated values this is concave, with
partial derivatives between zero and one and bounded second
derivatives for fixed $\epsilon>0$. Thus \eqref{levier} bounds
its Laplacian above by a sum of the terms $\dv E_i+e_i$ with
bounded nonnegative coefficients. For fixed $M,\epsilon$ the
gradients of these coefficients are bounded in summed local
$L^2$ by \eqref{leafenergy}. Against a nonnegative test function
integration by parts of the divergence terms therefore costs
$o(1)$. The calculations on the ordinary sheets extend by the
logarithmic cutoffs on generic lines as in \eqref{leafenergy},
first for each fixed $j$. Let $j\to\infty$, then
$\epsilon\downarrow0$, then $M\to\infty$. Local $L^1$
convergence and the distributional tests in every complex
direction show that each $R_k$ has a plurisuperharmonic
representative. The relation between such representatives on
overlaps follows from its almost everywhere version.

\smallskip
\noindent\emph{Harmonicity at fixed projection.}
Write $\eta=\xi h$ and let $\lambda=\Lambda(\eta,t)$ be the
local inverse coordinate. Project the entries by \eqref{pr}.
Lemma~\ref{pr:transfer} transfers the convergence of the lists
of ambient distances divided by $b_j$ to the projected tuples.
Their limits are finite, so the same exponential moment argument
as above gives convergence in local $L^2$. The correction in
\eqref{chart} becomes $e^{-\psi(\Lambda(\eta,t),t)}$, a function
of $\eta$ alone.

On the initial open set, the limiting sum of projected ambient
distances divided by $b_j$ is
\[
    e^{\psi(\Lambda(\eta,t),t)}
           \left(\sum_i c_i\right)H(\Lambda(\eta,t)).
\]
It is harmonic in $t$. We have the energy bound
\eqref{leafenergy} and $b_j\to0$ since the initial list has a
positive term. The limiting projected tuple consists of
copies of a single curve parametrized by $\eta$, with Levi kernel
of dimension one along it. Lemma~\ref{recpropagation} therefore
extends the harmonicity of the limiting sum to the entire
projected bidisc, and the same holds for $R$ by the form of
the correction. On an overlap, the new projected coordinate
is a holomorphic function of $\eta$ alone, with nonzero
derivative, and $R$ changes by a positive constant. Thus a chain
of overlapping charts propagates harmonicity along the component.
\end{proof}

\begin{corollary}\label{der}
On the chosen component one may multiply the local factors $e^{-\psi}$
by positive constants so that the $R_k$ agree on overlaps and
\begin{equation}\label{deriv}
              \partial_V R=\partial_V H,\qquad
 V=\partial_t-\frac{(\xi h)_t}{(\xi h)_\lambda}\partial_\lambda.
\end{equation}
\end{corollary}
\begin{proof}
The field $V$ is determined intrinsically by $\dd h(V)=0$ and
$\dd t(V)=1$, since $h$ has rank one and $h_\lambda\ne0$. In the coordinates $(\xi h,t)$ the negative complex
Hessian of $R$ is a positive matrix of measures with vanishing
$t\bar t$ entry. Its mixed entry vanishes by positivity, so
$\partial_V R$ is holomorphic in both variables. The same holds for
$\partial_V H$, which is nonzero on the part under consideration.
The quotient $\partial_V R/\partial_V H$ is a positive constant
on the initial open set by \eqref{start}, hence also in each
successive chart by the identity theorem and the constant changes
of normalization. Dividing
by this local quotient gives the asserted normalization, independently
of the path.
\end{proof}

\subsection{Returning dilations}\label{dilations}
By Lemma~\ref{componentreturns} we may take simultaneous returns
of all the components, with the original multiplicities.

\begin{lemma}\label{return}
Take simultaneous returns $\lambda\mapsto a_\nu\lambda$ towards the
pole of $H$, so that
\[
 P(a_\nu\lambda)=L_\nu P(\lambda),\qquad L_\nu\to\infty.
\]
On every smaller chart over $\mathcal O_*$, after extraction
we have on each marked sheet
\begin{equation}\label{newheights}
 \frac{R_k(a_\nu\lambda,t)}{L_\nu}\longrightarrow
              c'_k H(\lambda)\quad\text{in local measure},
 \qquad c'_l=1.
\end{equation}
The left sides are taken on the returning sheet, with the normalization
of Corollary~\ref{der}. The constants are nonnegative and may depend
on the chart. The extraction can be made simultaneously on a
countable exhaustion and for all marked components.
\end{lemma}

\begin{proof}
Use $\zeta=P(\lambda)$ and $x=\re\zeta=H(\lambda)$. On a marked
component form the traces over its sheets of
\[
              R_k,\qquad \min(R_k,bH)\quad (b\in\mathbb Q,\ b>0).
\]
Each trace $S(\zeta,t)$ is nonnegative and plurisuperharmonic.
Indeed the minimum preserves plurisuperharmonicity, and the
summands agree in overlapping frames by Corollary~\ref{der}.
Extend the negatives of these traces first through the images of
the sets $h\in B$ on the ordinary base with nonvanishing marked
derivatives, then through the derivative zero sets there and
finally through the collision set. At each step we extend
plurisubharmonic functions bounded above by zero through an
analytic set. The resulting traces are locally integrable.

By Lemma~\ref{striplimit} for almost every $t$,
$S(L_\nu\zeta,t)/L_\nu$ tends in local $L^1$ in $\zeta$ to
a multiple of $x$. This convergence holds also in local $L^1$
on the product. On a given smaller $t$-disc take $\zeta_*$ with
$S(\zeta_*,\cdot)$ integrable there. The last bound of that
lemma supplies a common integrable majorant for the integrals
in $\zeta$, so dominated convergence applies.

On a smaller chart over $\mathcal O_*$ the returning sheets are
uniquely identified for large $\nu$ by separation and maximality
of the number of distinct entries. Convergence of the entries
with their derivatives keeps the returning chart in $\mathcal O_*$.
Their normalized $R_k$ have local $L^1$
bounds by the full trace. Extract local $L^1$ limits $U_i$ on
the sheets by compactness for negative plurisubharmonic functions
applied to the negatives. The truncations then converge to
$\min(U_i,bx)$ in the same norm. For almost every $t$ the sums
over the sheets are harmonic in $\zeta$, both before and after
each rational truncation. The individual terms are superharmonic,
so each is harmonic. If $U_i/x$ were nonconstant on a connected
slice of the chart, choose a rational $b$ strictly between two
of its values. The harmonic minimum would agree with $bx$ on
one open set and be strictly below it on another, a contradiction.
Thus the limits have the form $H(\lambda)c'_k(t)$ on each sheet.
The $\lambda\bar\lambda$ entry of their complex Hessian is zero. Positivity
of the negative Hessian forces the mixed entry to vanish, whence
$c'_k(t)$ is constant. For the full sum, put
$h_\nu(\lambda,t)=h(a_\nu\lambda,t)$ on the identified sheet
and form $V_\nu$ from $h_\nu$ as in \eqref{deriv}. The pullback
of that identity gives
\[
 \partial_{V_\nu}\left(R_l(a_\nu\lambda,t)/L_\nu\right)
                        =\partial_{V_\nu}H(\lambda).
\]
Since $V_\nu\to V$ smoothly, passage to the limit in distributions
gives $c'_l\partial_VH=\partial_VH$, proving \eqref{newheights}.
\end{proof}

\subsection{Changing the centre in the second parameter}
Fix $(\lambda_0,t_0)\in\mathcal O_*$ and a marked entry $h$ there.
Put $p=h(\lambda_0,t_0)$ and choose a projection
$\xi$ as before. Let $\eta_0=\xi p$ and write
\[
       \xi h(\Lambda(\eta,t),t)=\eta,\qquad
       z(t)=\Lambda(\eta_0,t).
\]
Thus $z(t_0)=\lambda_0$ and $z'(t_0)\ne0$.

\begin{lemma}\label{second}
There is a recurrent family $\widetilde Y$ of the form \eqref{real}
on $\HH\times\HH$ such that
\begin{equation}\label{extension}
       \widetilde Y(\lambda,z(t))=Y(\lambda,t)
       \quad(\lambda\in\HH,\ t\text{ close to }t_0).
\end{equation}
All the components of $\widetilde Y$ containing a germ of a
marked entry under this identification can be marked for the
same choice of $P$ and a common realizing sequence.
\end{lemma}

\begin{proof}
\emph{Two scales in one realizing sequence.}
Choose two simultaneous returns $a_\nu,A_\nu$ towards the same pole,
with $a_\nu/A_\nu\to0$, both satisfying Lemma~\ref{return}.
Such pairs can be obtained from a single returning sequence on which
the conclusions hold, by taking two sufficiently widely separated
terms, in the appropriate order. We use \eqref{real} with the same
$j=j(\nu)$ at the two scales
\[
        r_\nu=s_j a_\nu,\qquad S_\nu=s_j A_\nu.
\]
Choose $j(\nu)$ large enough that both scales tend to zero, that the
two tuples
\[
 X(g_j(t)+r_\nu\lambda e),\qquad X(g_j(t)+S_\nu\lambda e)
\]
tend locally uniformly to $Y$, and that on smaller charts about
$(\lambda_0,t_0)$ the two ordered lists for every marked entry
satisfy \eqref{start}, with their own normalizing constants and at
least one positive limiting coefficient at each scale.

Indeed for each fixed returning dilation, Lemma~\ref{heights}
approximates the sums of Lemma~\ref{return} in local measure as
$j\to\infty$. Subtract consecutive sums to obtain the lists.
On the returning chart normalize the primitive by prescribing its
value at the centre, absorbing the constant factor of
Corollary~\ref{der} and the dilation factor $L_\nu$ in the
denominator. These primitives converge smoothly to the one on the
original chart with the same central value, by convergence of the
differentials. Their replacement therefore changes the distances
by factors tending uniformly to one. For each $\nu$ choose the
same $j$ for the finitely many groups at both scales, using an
exhaustion for the convergence of the tuples.

\smallskip
\noindent\emph{The projected tuple at the smaller scale.}
For the chosen entry $h$ use \eqref{pr} at the smaller scale
$r_\nu$. Write
the pairs as $(\Lambda_{\nu,i}(\eta,t),y_{\nu,i}(\eta,t))$.
Put $\psi_0(\eta)=\psi(\Lambda(\eta,t),t)$, independent of $t$.
For the normalization $b_\nu$ of this group,
Lemma~\ref{pr:transfer} gives
\begin{equation}\label{projecteddist}
 \left[\,\frac{\delta_D(y_{\nu,i})}{b_\nu}\,\right]_{\rm ord}
    \longrightarrow
 \big[\,e^{\psi_0(\eta)}c_i H(\Lambda(\eta,t))\,\big]_{\rm ord}
\end{equation}
locally in measure on a fixed product. Here $\max_i c_i>0$.
Choose generic $\eta_\nu\to\eta_0$ so that this convergence
holds in measure in $t$ on a fixed smaller disc. This follows
by Fubini, shrinking the disc in $\eta$ sufficiently slowly.
Likewise we can choose $t_\nu\to t_0$ and an entry $y_\nu^0$
over $(\eta_\nu,t_\nu)$ with
\[
     \frac{\delta_D(y_\nu^0)}{b_\nu}\longrightarrow
             e^{\psi_0(\eta_0)}c_*H(\lambda_0)>0
\]
for one of the positive $c_i$, denoted by $c_*$. All these
projected entries tend to $p$
locally uniformly in $t$ because
$h(\Lambda(\eta_0,t),t)=p$.

Use the coordinates $(w,u)\in\C\times\C^{n-2}$ of
\eqref{slicedistance} at the boundary foot of $y_\nu^0$ in
the slice $\{\xi x=\eta_\nu\}$. Write $(a,0)$ for the
coordinates of $y_\nu^0$, so $a$ depends on $\nu$ and is
asymptotic to the slice depth. Pass to a subsequence so that
\eqref{slicelimit} holds with limiting Hermitian form $L$.
Apply the bounded transformation
\eqref{cayley} to the projected entries at $\eta_\nu$ and
take a tuple limit. Retain the nonempty group with limit zero
at $t_0$. On a fixed smaller disc it stays separated and the
scaled coordinates
\[
        (A_{\nu,i},U_{\nu,i})=(w/a,u/\sqrt a)
\]
are bounded there. Indeed the first transformed component stays
away from one. Extract a limit of the scaled tuples. All its
entries equal $(1,0)$ at $t_0$.

At each ordinary limiting entry $(A,U)$ on this disc we have
\[
           \re A-L(U,U)=H(z(t))/H(\lambda_0).
\]
Indeed by \eqref{slicelimit} the expression on the left is
the limit of the ratios of ambient distances to $\delta_D(y_\nu^0)$,
since the scaled centre is $(1,0)$.
By \eqref{projecteddist} the quotient of the limiting expression
by $H(z(t))$ belongs to a fixed finite set, almost everywhere
and then everywhere by continuity. It is constant along each
continuation. Approach $t_0$ off the discrete exceptional set
to determine the constant. Taking the Laplacian gives
$L(U',U')=0$, so $U=0$ on every entry. The real part of $A$
and its value at $t_0$ now give
\begin{equation}\label{Auto}
        A=J(z(t)),\qquad
        J(z)=\frac{P(z)-i\im P(\lambda_0)}{H(\lambda_0)}.
\end{equation}
In particular $J$ is an automorphism of $\HH$. The convergence
$U_{\nu,i}\to0$ means that the tangential displacement in the
original slice coordinates is $o(\sqrt a)$.

\smallskip
\noindent\emph{Passing to the larger scale.}
In the slice $\xi x=\eta_\nu$ write $f_\nu(A,U)$ for the value
of $F$ at $(w,u)=(aA,\sqrt a\,U)$. It is eventually defined
on compact subsets of
\[
                    \mathcal S=\{(A,U):\re A>L(U,U)\}.
\]
It converges locally uniformly there to $q$. In fact the maps
are bounded, and at $(1,0)$ the value is $F(y_\nu^0)\to q$.
Every limit takes values in $\partial G$, since the source
points tend locally uniformly to $p$ and $F$ is proper. Its
restriction to each sufficiently small complex line disc through
$(1,0)$ is constant by the assumption on $q$. The identity
theorem then gives constancy on $\mathcal S$.

On $\{\lambda\in\HH,\ (J(z),U)\in\mathcal S\}$ consider
\[
        \widetilde W_\nu(\lambda,z,U)
              =f_\nu(J(z),U)+S_\nu\lambda e.
\]
It maps compact sets into $G$ for large $\nu$, by Taylor
expansion of $\delta_G$ in the inward normal direction at
the points tending to $q$. In fact the increment of the
distance is $S_\nu(\re\lambda+o(1))$. Extract a locally
uniform limit of $X\circ\widetilde W_\nu$ on this domain
and denote its restriction to $U=0$ by $\widetilde Y$.
This is a realization of the form \eqref{real}.

For each projected pair of the selected group write
$z_{\nu,i}(t)=J^{-1}(A_{\nu,i}(t))$ and
$\Lambda_{\nu,i}(t)=\Lambda_{\nu,i}(\eta_\nu,t)$. We have
\begin{equation}\label{centrechange}
 \widetilde W_\nu(\lambda,z_{\nu,i}(t),U_{\nu,i}(t))
  =g_j(t)+S_\nu\left(\lambda+
       \frac{r_\nu}{S_\nu}\Lambda_{\nu,i}(t)\right)e .
\end{equation}
Since $z_{\nu,i}(t)\to z(t)$, $U_{\nu,i}\to0$ and the
$\Lambda_{\nu,i}$ are bounded, applying the inverse tuple
and taking limits gives \eqref{extension}.

\smallskip
\noindent\emph{Transferring the distances.}
Equality \eqref{centrechange} compares the original entries
with entries at $U=U_{\nu,i}(t)$. We must recover the distances
at $U=0$ even if the corresponding normalization is much
smaller than $|U_{\nu,i}(t)|$.

Fix any marked germ $h_1$ of $Y$ at $(\lambda_0,t_0)$, of
multiplicity $l_1$, and choose a linear projection $\xi_1$ with
$(\xi_1 h_1)_\lambda\ne0$ there. Write
$\eta=\xi_1 h_1(\lambda,t)$ and $\lambda=\Lambda_1(\eta,t)$.
Take small fixed products about the prescribed parameters.
Project the corresponding separated group of the original
larger-scale tuple, and also the group of the enlarged tuple
$X\circ\widetilde W_\nu$, by $\xi_1 y=\eta$ as in \eqref{pr}.
At $U=0$ the second limiting group is identified by
\eqref{extension}. The root count $l_1$ and separation from
the fixed $\lambda$-circle persist for small $U$ and large $\nu$
by uniform convergence. Hence the second projected tuple is
holomorphic in $(\eta,z,U)$ by the preceding projection argument.

At $(\eta,z_{\nu,i}(t),U_{\nu,i}(t))$ the projected source
entries coincide with those of the original larger-scale
tuple at $(\eta,t)$, including multiplicities. This follows
from \eqref{centrechange}, since the small translation of
$\lambda$ leaves the source entries unchanged and no root
approaches the circle. After shrinking the products and the fixed
$U$-ball, all projected entries of the second tuple lie in one
source chart with uniformly strongly pseudoconvex slices, by local
uniform convergence and $h_1(\lambda_0,t_0)\notin B$.

Fix $\eta$ and apply Lemma~\ref{slicecomparison} in the joint
variables $(z,U)$. On a smaller product the balls about
$(z(t),0)$ can be taken of a common radius $r>0$. Put
\[
 \epsilon_\nu=\sup_{i,t}
       \big(|z_{\nu,i}(t)-z(t)|+|U_{\nu,i}(t)|\big)\longrightarrow0 .
\]
The increasingly ordered distances at
$(z_{\nu,i}(t),U_{\nu,i}(t))$ and $(z(t),0)$ therefore have
ratios $1+O((\epsilon_\nu/r)^{1/l_1})$ uniformly.
For $n=2$ we simply omit $U$.

The original projected ambient distances, divided by the
larger-scale normalization for $h_1$, converge locally in
measure to the ordered list
\[
 \left[e^{\psi_1(\Lambda_1(\eta,t),t)}
               \widehat c_i H(\Lambda_1(\eta,t))\right]_{\rm ord}
\]
by Lemma~\ref{pr:transfer}, where $\dd\psi_1=h_1^*\alpha_D$
and $\widehat c_i\ge0$, with at least one positive. In particular
the normalized lists are locally bounded in measure. The uniform
ratio estimate thus gives the same limit at $(\eta,z(t),0)$
with the same normalization. Since $z'(t_0)\ne0$, the fixed
change of variables $(\eta,t)\mapsto(\eta,z(t))$ preserves local
convergence in measure after shrinking the product.

Use now the converse in Lemma~\ref{pr:transfer}
for the projected entries at $U=0$. The primitive for the new
limiting germ is $\psi_1$ composed with the parameter change,
up to an additive constant. This gives \eqref{start} on a
smaller product for that germ. Its two derivatives are nonzero
at the marked parameter by $z'(t_0)\ne0$, and its value is
outside $B$. The same realizing sequence works for all marked
germs. These are ordinary germs of $\widetilde Y$, since the
identity \eqref{extension} holds on an open product and $z(t)$
is locally invertible.

Finally \eqref{extension} implies recurrence for $\widetilde Y$.
On any returning sequence for $Y$, every subsequential limit of
the corresponding dilations of $\widetilde Y$ agrees with
$\widetilde Y$ on $\HH$ times an open $z$-disc. The identity
theorem on coefficients proves equality everywhere. This proves
the lemma.
\end{proof}

\subsection{The maximum principle}\label{maximumsec}

\begin{proof}[Proof of Proposition~\ref{main}]
Suppose there is a marked component. Among all recurrent
realizations \eqref{real} at this $q$ and with the chosen $P$
take the largest possible degree $d_0$ of the marked tuple $Z$,
so $1\le d_0\le m$.

Apply Lemma~\ref{second} to any such maximally marked family.
Mark every component of $\widetilde Y$ containing a germ of the
transported $Z$. There are at least $d_0$ marked entries at an
ordinary point of the new product, by \eqref{extension}. By
maximality there are exactly $d_0$. In particular no entry is
added on continuing these germs and
\begin{equation}\label{marked}
  \widetilde Z(\lambda,z(t))=Z(\lambda,t),\qquad
                  p\in\widetilde Z(z,z)\quad(z\in\HH).
\end{equation}
For the second assertion, $h(z(t),t)$ lies on the fixed local
graph and has projection $\eta_0$, so equals $p$. This gives
incidence on an open disc. It extends by the identity theorem,
for instance by testing all linear projections against $p$.
Using the largest degree before the maximum argument is essential,
since a local group need not be a union of global components after
the change of parameter.

Any such family has a nonconstant slice $Z(\cdot,t)$, since
a marked germ has nonzero $\lambda$-derivative at some point.
Fix $\lambda_1,\lambda_2\in\HH$ and an index $a$ for which
\[
 L(Z_0)=(\B Z_0)_a(\lambda_1)-(\B Z_0)_a(\lambda_2)
\]
is nonzero on one such slice $Z_0$. Fix a disc $I\Subset\HH$ and
take the supremum $M_0$ of
\[
 \mathcal J(Z_0)=|L(Z_0)|^2\left(1+\int_I|\B Z_0|^2\,dA\right)
\]
over all slices of maximally marked families. The coefficients
are bounded, so $0<M_0<\infty$.
Choose slices $Z_\nu(\cdot,t_\nu)$ tending to this supremum and extract
a limiting tuple $Z_*$ on $\HH$. It is nonconstant since
$\mathcal J(Z_*)=M_0$.

Choose an ordinary parameter $\lambda_*$ of $Z_*$ and a moving
entry with value $p_*\notin B$ there, distinct from every constant entry
and with nonzero derivative. This is possible since the entry
takes values in $K$ and $B$ contains no nonconstant disc. For each $\nu$ choose a point
$(\lambda_\nu,t'_\nu)$ of the type required in Lemma~\ref{second}
with $\lambda_\nu\to\lambda_*$ and a marked value $p_\nu\to p_*$,
keeping $Z_\nu(\cdot,t'_\nu)\to Z_*$. This is possible by density of
the ordinary points with the stated derivatives and continuity
on successive compact subsets. In particular we may take these
points in the corresponding sets $\mathcal O_*$.
Apply Lemma~\ref{second} there.
The new marked tuples on $\HH\times\HH$ have a subsequential
limit $Z^\sharp$ there. By \eqref{marked},
\[
 Z^\sharp(\lambda,\lambda_*)=Z_*(\lambda),\qquad
                     p_*\in Z^\sharp(z,z).
\]
The function $z\mapsto\mathcal J(Z^\sharp(\cdot,z))$ is
subharmonic, bounded by $M_0$ and equal to $M_0$ at $\lambda_*$.
It is constant. Write $A(z)=L(Z^\sharp(\cdot,z))$. Taking a
quarter of the Laplacian gives
\[
 |A'(z)|^2+\int_I\big|\partial_z(A(z)\B Z^\sharp(\lambda,z))\big|^2
                                           \,dA(\lambda)=0 .
\]
Thus $A$ is a nonzero constant and $\B Z^\sharp$ is independent
of $z$ on $I\times\HH$, hence everywhere. The diagonal identity
places $p_*$ in every fibre of $Z_*$, contradicting its choice.
\end{proof}

\section{Exclusion of a zero on the normal line}\label{block}

\begin{proof}[Conclusion of the proof of Proposition~\ref{criterion}]
Recall that we have fixed a zero $q$ of maximal norm. By
Proposition~\ref{windinggroups} there is a moving limiting entry on
the normal line with a value outside $B$. We need the same
conclusion for a choice of scales which yields recurrence in
both parameters. We shall make the choice simultaneously for
all rational radii, since the permissible radius in
Subsection~\ref{extremalheight} depends on the limiting entry.

\smallskip\noindent\emph{Choice of the discs.}
Let $E_n$ be the sets of Proposition~\ref{windinggroups} and
$\delta>0$ a common lower bound for their lower logarithmic
densities. Here $n$ is just an index.
Enumerate the rational radii in $(0,1)$. Choose $T_n\to\infty$
so that at least $\delta n/2$ of the times $T_n+k$, $0\le k<n$,
belong to $E_n$ and
\begin{equation}\label{slow}
 \frac{\Theta_\rho(n e^{-T_n})}
      {\Theta_\rho(e^{-T_n-2n})}\le 1+1/n
\end{equation}
for the first $n$ radii. Indeed each fixed translate of $E_n$ has
the same lower logarithmic density, and averaging the count gives
a set of positive upper logarithmic density. For fixed $n$
the excluded set for \eqref{slow} has logarithmic density
zero by Lemma~\ref{extremalscales}.

For each of the first $n$ radii choose a disc
$g_{n,\rho}$ centred at $(a_n,0)$, $a_n=e^{-T_n-2n}$,
attaining at least half the supremum $\Theta_\rho(a_n)$.
Keep this same disc throughout the block. For $s_{n,k}=e^{-T_n-k}$ consider the simultaneous lists
\[
       X(g_{n,\rho}(t)+(s_{n,k}\lambda-a_n)e).
\]
They are defined eventually on each compact subset of $\HH\times\D$,
uniformly in $k$ for each fixed radius, by the inward Taylor
estimate. At fixed $(n,k)$ all radii give the same central tuple
$X(q+s_{n,k}\lambda e)$ at $t=0$.

\smallskip
\noindent\emph{Simultaneous recurrence.}
Use the tuple coordinates $\B$ of Subsection~\ref{fibres}.
Consider the coefficient vectors for all rational radii on a fixed
countable dense set of parameter pairs invariant under
$\lambda\mapsto e^{\pm1}\lambda$. Assign zero to any unavailable
coordinate, including those for radii beyond the first $n$.
Attach to each list the indicator of $T_n+k\in E_n$. This
gives points in a fixed compact metrizable product of closed
balls and a two-point set. Give each list in the block mass
$1/n$ and pass to a weak limit of these probabilities.

Every point in the support is a subsequential limit of actual
lists, since every neighbourhood of it has positive limiting
mass. Normality and a diagonal exhaustion show that each radius
then gives a holomorphic tuple on $\HH\times\D$. The limiting
mass of the event that the indicator equals one is at least
$\delta/2$, since this is an open and closed event.
The marginal law of the lists alone is invariant under the
invertible shift $\lambda\mapsto e^{-1}\lambda$. Indeed on
any fixed finite set of coordinates this shift carries the list
at $k$ to that at $k+1$ for large $n$, because the same discs
are used and $s_{n,k+1}=e^{-1}s_{n,k}$. Only the two ends of
the block contribute to the difference of the empirical
averages of a continuous cylinder function. This difference
tends to zero, proving invariance.

Almost every list returns to itself in both time directions.
Indeed for each open set the points in it which never return
have disjoint positive iterates of equal measure. This proves
infinite return almost everywhere in that set, by also deleting
the countably many preimages of the nonreturning part. Apply the
same proof to the inverse and use a countable base. Convergence
on the dense set implies locally uniform convergence here by
normality. Choose a recurrent list in the support with indicator one
and a realizing sequence of good times. We need recurrence of
the list alone, so no return condition on the indicator is
required.

Along this subsequence $T_n+k\in E_n$ and $n\to\infty$.
Since the sets $E_n$ decrease, we can apply
Proposition~\ref{windinggroups} to the common central tuple. Choose an ordinary
parameter $\lambda_0$ and an entry $h_0$ there with
$h_0(\lambda_0)\notin B$ and $h'_0(\lambda_0)\ne0$.
Choose the chart and then the rational radius $\rho$ of
Subsection~\ref{extremalheight}.
The list includes every such radius. For $s_j=s_{n,k}$ and $c_j=a_n/s_j\le e^{-n}$,
monotonicity and \eqref{slow} give, for every fixed $C\ge1$
and all sufficiently large $n$,
\[
  1\le\frac{\Theta_\rho(Cs_j)}{\Theta_\rho(c_js_j)}
  \le\frac{\Theta_\rho(ne^{-T_n})}{\Theta_\rho(a_n)}
  \le 1+1/n .
\]
The same argument verifies \eqref{extremalslow} along these
scales for all fixed positive comparison factors.

\smallskip\noindent\emph{Exclusion of the zero.}
Proposition~\ref{mixedmove} now gives a realization \eqref{real}
of this same recurrent tuple and an ordinary germ $h$ outside
$B$ with both derivatives nonzero. By \eqref{motion:ordered},
the germ satisfies \eqref{start} with $P(\lambda)=1/\lambda$
or $P(\lambda)=\lambda$. This contradicts Proposition~\ref{main}.
Thus $K_q\cap B_D$ contains a nonconstant analytic disc, as
asserted.
\end{proof}

\addtocontents{toc}{\protect\medskip}
\section{Examples and a question}\label{examples}

The distinction between a disc in the boundary and one in a
cluster set is already visible for the polynomial mapping
$F(z,w)=(z^2,w)$. Put
\[
 \varphi(t)=\int_0^t e^{-1/s}\,\dd s\quad(t>0),\qquad
 \varphi(t)=0\quad(t\le0),\qquad \chi(t)=\varphi(t-1).
\]
These functions are smooth, convex and nondecreasing.
In each example $G$ is obtained by replacing $|z|^4$ by $|Z|^2$
in the definition of $D$. The defining
functions are plurisubharmonic, their gradients do not vanish
on the boundary, and the domains are bounded. The map is proper
of degree two since $D$ is the full inverse image of $G$ under
the proper polynomial mapping $F$ of the ambient spaces. By continuity
$K_p(F)=\{F(p)\}$, and $K_q(F^{-1})$ consists of at most two
points since it is contained in the polynomial fibre over $q$.

\subsection*{No boundary discs, but infinite type on $A_F$}
Let $w\in\C^{n-1}$, $n\ge2$, and put
\[
                 D=\{|w|^2+\varphi(|z|^4)<1\}.
\]
The defining function is strictly plurisubharmonic for $z\ne0$.
A nonconstant boundary disc would therefore have to lie in
$\{z=0,\ |w|=1\}$, which is impossible by strict
plurisubharmonicity of $|w|^2$ in $w$. Yet
$A_F=\{z=0,\ |w|=1\}$ consists entirely of points of infinite
type, as is seen on the curves $\zeta\mapsto(\zeta,w)$.
The same argument with $|Z|^2$ in place of $|z|^4$
excludes nonconstant analytic discs in $\partial G$ as well.

\subsection*{Finite type on $A_F$, but discs in both boundaries}
Let $w\in\C^2$ and put
\[
                 D=\{|z|^4+\chi(|w|^2)<1\}.
\]
Now $A_F=\{z=0,\ \chi(|w|^2)=1\}$. Since $\chi'>0$ at the
corresponding radius squared, $G$ is strongly pseudoconvex
at the images of these points. Their type in $\partial D$
is exactly four. Indeed squaring the first coordinate at
$z=0$ increases the order of any nonconstant curve germ by
at most a factor of two, and the contact order downstairs
is at most twice the order of the image germ. Varying only
$z$ gives equality. On the other hand
$\{z=1,\ |w|<1\}\subset B_D$ since the defining function
is independent of $w$ there. Thus the finite type condition
on $A_F$ applies even in the presence of a complex surface
in each boundary.

\subsection*{Discs in both boundaries and infinite type on $A_F$}
Finally, with $w\in\C^2$ as above, put
\[
               D=\{\varphi(|z|^4)+\chi(|w|^2)<1\}.
\]
The curves $\zeta\mapsto(\zeta,w)$ again have infinite order
of contact at every point $(0,w)\in A_F$. Choose $a>0$ with
$\varphi(a^4)=1$. Both boundaries contain complex surfaces,
given by $z=a$ and $Z=a^2$, respectively, with $|w|<1$.
Thus neither boundary is free of discs and all the points of
$A_F$ are of infinite type. Yet both cluster set conditions of
Theorem~\ref{targetmain} hold.

\subsection*{A question}
Theorem~\ref{criticalmain} suggests restricting the condition
on the Levi form to the part of the boundary approached by
critical points.

\begin{conjecture}
If $A_F\cap B_D$ contains no nonconstant analytic disc, then
$F$ extends continuously to $\overline D$.
\end{conjecture}

If extension fails, Proposition~\ref{criterion} gives a
nonconstant disc in $K_q(F^{-1})\cap B_D$ for some $q\in Q$.
It would suffice to find such a disc contained in $A_F$.
The difficulty is to separate inverse branches near points of
the disc outside $A_F$ without assuming the local regularity used
in Section~\ref{critical}.

\end{document}